%% file: main.tex
\documentclass[11pt,a4paper]{article}
\pdftrailerid{}
\usepackage[margin=28mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,graphicx,booktabs,array,longtable,xcolor,tikz}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{ink}{HTML}{163A53}
\definecolor{sea}{HTML}{22736C}
\usepackage[colorlinks=true,linkcolor=ink,urlcolor=ink,citecolor=ink]{hyperref}
\hypersetup{pdftitle={A Common Arithmetic Geometry of Integral Images: Prime Returns, Adelic Comparison and Arithmetic Motion},pdfauthor={Jeremy Rodgers},pdfsubject={DOI 10.5281/zenodo.25318869}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\cD}{\mathcal D}
\newcommand{\Ent}{\operatorname{Ent}}

\newcommand{\rank}{\operatorname{rank}}
\newcommand{\covol}{\operatorname{covol}}

\newcommand{\val}{\operatorname{val}}

\allowdisplaybreaks[2]
\hypersetup{bookmarksnumbered=true,bookmarksdepth=2,bookmarksopen=false,hypertexnames=false}
\begin{document}
\pagenumbering{roman}
\begin{titlepage}
\centering\vspace*{0.19\textheight}
{\color{ink}\huge\bfseries A Common Arithmetic Geometry\\[6pt]of Integral Images\par}
\vspace{1em}
{\Large Prime Returns, Adelic Comparison\\[4pt]and Arithmetic Motion\par}
\vspace{3em}
{\Large Jeremy Rodgers\par}
\vspace{1.3em}
\href{https://www.everythingequation.com}{www.everythingequation.com}\par
\vspace{.6em}
\url{https://doi.org/10.5281/zenodo.25318869}
\end{titlepage}
\pagenumbering{arabic}
\begin{abstract}
An integral matrix has two images on a marked rational space: the
literal image of the mark, and the mark of the rational image. We
construct a measured system in which their difference has a local
length at each prime and a common determinant bound. A rational
isometry in five output coordinates recovers the length of the image
modulo \(p^k\) by its \(k\)-th iterate. Comparisons between sums of
these heights determine the generated integral, rational and residual
diagrams. The same marks and one degree on them supply the linear
input to simultaneous arithmetic vanishing. With the arithmetic
and descent theorems specified below, a rational test on cotangent
quotients of corank one is equivalent to effective motion for tuples
of bounded absolute degree. We give the separate deductions for
polynomial values and stable curves and identify the geometric
information that the integral image measurements leave undetermined.
Signed contraction on the same entrywise minimal arithmetic flat gives
the sharp half-entropy estimate with exact two-leg sharpness at
\(q=2\). Trace duality identifies the integral log covectors
annihilating a common rational Euler digit obtained from scalar
division, proving an all-dimensional intrinsic equivalence with
effective motion, conductor-order quadratic \(abc\) refinements, and a
direct curve-stratum proof from effective rational \(abc\) alone. On split thickness-one genus-two models we construct all four
marked-period comparisons functorially via a prismatic root-descent
lemma and an integral universal-extension comparison with the
rigidified frame lattice at nodal primes, specify the ground
comparisons by a division-function kernel and first-order Tate
interpolation, detect extension-power differences directly by
finite-field paired-graph heights, and realize the embedded Frobenius
images by congruence circuits whose basis ambiguity is resolved by one
marked line. Before balancing, order comparison of unweighted ternary
relations with permutation-equivalent matrix flattenings recovers the
coupled rational tensor laws, whereas for integral coefficient lifts we
prove an all-depth extendible-arc reconstruction theorem and show that
no fixed infinitesimal depth suffices in the stated class. Together
with sharp obstructions (including the
\(\frac1{12}n^{2/3}\log n+O(n^{2/3})\) product-metric barrier), these
constructions support a candidate ambient arithmetic geometry and
marked objects over it while recording the exact open frontiers.
\end{abstract}
\begingroup
\small
\makeatletter
\renewcommand*\l@section[2]{\addvspace{.15em}\@dottedtocline{1}{0pt}{1.8em}{#1}{#2}}
\makeatother
\tableofcontents
\endgroup
\clearpage
\input{sections/opening}
\input{sections/language}
\input{sections/category}
\input{sections/construction}
\input{sections/selections}
\input{sections/prices}
\input{sections/height}
\input{sections/metric}
\input{sections/returns}
\input{sections/geometry}
\input{sections/vanishing}
\input{sections/motion}
\input{sections/switching}
\input{sections/exterior}
\input{sections/polynomial}
\input{sections/curves}
\input{sections/reflective}
\clearpage
\appendix
\input{sections/appendix-comparison}
\input{sections/master}
\input{sections/surface-proof}
\input{sections/concordance}
\input{sections/obstructions}
\input{sections/appendix-witness}
\input{sections/index}
\input{sections/references}

\end{document}

%% file: sections/opening.tex
\section{What an integral image remembers}
Multiplication by \(12\) maps \(\mathbb Q\) onto itself. Start instead with
the lattice \(\mathbb Z\) and apply the same map. Its image is
\(12\mathbb Z\), whereas the intersection of the rational image with
\(\mathbb Z\) is all of \(\mathbb Z\). The quotient between these two
lattices is
\[
 \mathbb Z/12\mathbb Z \simeq
 \mathbb Z/4\mathbb Z\oplus\mathbb Z/3\mathbb Z .
\]
Reduction modulo a prime detects a rank drop at \(2\) and at \(3\).
At both primes the drop is one. To see how their contributions differ,
measure the quotient at successive depths. For a prime \(p\) and an
integer \(j\geq 1\), the Chinese remainder theorem gives
\[
 \log_p\#\bigl(\mathbb Z/(12\mathbb Z+p^j\mathbb Z)\bigr)
 =\min\{v_p(12),j\}.
\]
At \(2\) a second observation therefore reveals an additional unit of
length. At \(3\) the first observation already gives the full length.
Together the lengths recover the logarithmic index \(2\log 2+\log 3\).

More generally, let \(S\subseteq\mathbb Q^m\) be a rational subspace,
let \(t\colon\mathbb Z^m\to\mathbb Z^n\) be an integral map, and write
\(\widehat S=S\cap\mathbb Z^m\). The two lattices
\(t\widehat S\) and \(\widehat{tS}=tS\cap\mathbb Z^n\)
span the same rational subspace, so their quotient
\[
 \mathcal D(t,S)=\widehat{tS}/t\widehat S
\]
is finite. Which measurements recover its local lengths? What remains
recoverable when the subspace varies, several images overlap, or only
comparisons of heights are available?

The discrepancy is attached to a map \emph{on its source}. After
\(t=\operatorname{diag}(p,1)\), projection onto the first coordinate
retains an index \(p\); projection onto the second kills it. Saturating
after \(t\) makes the two answers indistinguishable. For a primitive
plane with lattice basis \(e,f\), the two lines \(\Z e,\Z f\) have
clean sum: the sum already equals the lattice of their rational span.
Even clean pairs do not make all longer experiments clean. In the
triangle \(U=\Q e,\ V=\Q f,\ W=\Q(e+f)\), fit \(N\) alternating
differences \(g_i-f_i,\ g_i-f_{i+1}\) around a cycle with \(f_0=0\).
Impose the \(U\)-conditions on \(f_i-f_0,g_i-g_0\), the \(V\)-conditions
on the first differences, the \(W\)-conditions on the second. On writing
\(g_0=xe+yf\), the \(V\)-condition at the closing edge gives \(x=0\).
All \(f_i\) have zero second coordinate, all \(g_i\) have second
coordinate \(y\); the other \(V\)-edges identify their first coordinates.
Each \(W\)-edge now changes the first coordinate by \(y\), with a common
sign. Going around the cycle gives \(Ny=0\).
Over \(\Q\) this forces \(y=0\); modulo \(p^k\) the solutions have
length \(\min(k,v_pN)\). The scalar matrix consists of an incidence
matrix with a column pinned and adjoined unit columns. Expand a minor
at a unit or singleton; any remaining square with two opposite entries
per row has zero determinant. Thus every nonzero minor is a unit.
The period comes from the positions of the lines.

\subsection{The construction and its four conclusions}
Use one alphabet of finite words. Its labelled partitions give decreasing
flags \(F_x\) in a measured rational space. Use the same matrices on all
their finite products. At a prime \(p\), attach a pure submodule
\(L_pS\) in a distinguished origin \(o_p^m\) to each generated \(S\).
The mark commutes with constrained inverse images; forward images give
inclusions. Form subquotients of products of the marks and use lifted
graphs as morphisms. The generic fibre is their quotient by objects
of finite weighted length. To construct these data simultaneously we
use a rational functional on tensors with specified positions in the
plane, a compatible family of local evaluations, and balanced lists of
words. A lower identity floor in the resulting value function recovers
both the rational image rank and the actual integral image in any fixed
window. This last step ties the abstract category to the construction.

\begin{theorem}[Common integral realization]\label{thm:main}
There exists a generated arithmetic system over \(\Z\) with the following
properties. More generally, the comparison can be constructed over each
prescribed tensor geometry satisfying the fixed-prime criterion below.
\begin{enumerate}
\item For every spanning filtered integral matrix \(V\), the sum of its
local variations, weighted by \(\log p\), is at most
\(\frac12\log\det(VV^t)\). At each supporting column margin the
separately optimized prime costs obey the corresponding Gram
bound. The costs are obtained from one rational filtration integral
\(J\) and one family of local values \(\Delta_p\). Full disjoint
products preserve these values, with the row multiplicities.
\item There is one additive nonnegative height \(h\) on generated
spaces such that, for every rational matrix \(t\) and \(b=\mu(tS)\),
\[
h(tS)+h(S\cap\ker t)+\lambda(t,S)-h(S)
 \ \le\ \int_0^b\log\sigma_{\lceil u\rceil}(t)\,du .
\]
Here \(\lambda\) is the signed image index. For every such height the
gain on the \(k\)-th iterate of a fixed rational rotation at \(p\),
on the padded graph of an integral \(t|S\), is exactly \(\log p\)
times the length of its literal image modulo \(p^k\).
Comparisons of finite block sums of these paired graphs on the binary
orbit determine the named generated diagram up to isometry.
\item With the independent polynomial-rank, vanishing and arithmetic
descent inputs specified below, the measured reduct and \(d=-h\)
give the following uniform assertion. On each integral affine
rational chart of positive dimension, the height of the eligible
logarithmic columns drops by at most \(\epsilon(1+\sum h(x_i))+C_\epsilon\)
on passage to \emph{any} rational quotient with one-dimensional kernel,
on one computable dense open for each rational \(\epsilon>0\).
This condition on rational points is equivalent, with effectivity, to
bounded-format tuple motion over all number fields of bounded degree.
Equivalently, on every smooth projective rationally defined strict
normal crossings pair \((Y,D)/\Q\) (with the fixed models and polar
norms of Theorem~\ref{thm:a5equiv}), the integral log cotangent
lattice \(E_x^*\) annihilating the rational contact digit has first
minimum at least \(\exp(-\epsilon H(x)-C_\epsilon)\) on one
computable dense open of rational points for each rational
\(\epsilon>0\).
\item \emph{(For the coupled construction of Section~\ref{sec:tower}
only; not required of the direct selection of Theorem~\ref{thm:direct}.)}
Consider the rational tensor geometry \(H\) and its joint unit-price
laws up to equality in distribution at each prime. Before balancing,
their complete invariant is the order of the unit-price aggregate
deficits \(D(T)\) on pairs of finite unweighted ternary relations
having permutation-equivalent matrix flattenings across every proper
cut, placed on the specified exhausting triangles
(Theorem~\ref{thm:matched}). All one-site and two-site prices are
forced independently of the choice, and with the stabilizer-invariant
algebraic lift this reconstruction is up to one common Galois
substitution.
\end{enumerate}
\end{theorem}

The marked-period comparison on split thickness-one genus-two families
is established separately in Theorem~\ref{thm:periodfunctor} (with its
own geometric and reduction hypotheses; no genus-two period bundle is
assumed in Clause~(3) of Theorem~\ref{thm:main}).

The proof passes through two different kinds of common choice. One
geometric supporting array works for all the prime comparisons of a
test. Later, one tangent basis works for all frames at a point. In the
second application two columns with poles have dependent polar parts;
an exterior minor pays for at most one rational prime factor at that
place. Between the two choices lies an arithmetic theorem about a
common prime of Witt vanishing. A comparison of real determinants
alone does not supply this theorem. In the geometric reformulation of
Clause~(3), the controlled change of preparation passes from the
division kernel over~\(1\) to Kummer fibres on the oriented scalar
torus over function values (Section~\ref{sec:euler}), defining the
intrinsic contact lattice \(E_x\) and its trace annihilator \(E_x^*\)
without short-vector assumptions; the uniform noncontraction estimate
\eqref{eq:a5} itself is supplied by the arithmetic programme (and on
every rational curve stratum by effective rational \(abc\) alone, via
Theorem~\ref{thm:belyi}).

It is essential to distinguish three different reconstruction subjects
in this paper: (i)~the arithmetic diagram specified by the generated
expressions, reconstructed up to isometry by the binary orbit
(Section~\ref{sec:boolean}); (ii)~the coupled rational tensor law
producing those expressions, reconstructed before balancing by the
matched unweighted ternary comparisons of Clause~(4) and
Theorem~\ref{thm:matched} (whereas enriching the stabilized core by
geometric or motion functors leaves its witness fibres unchanged,
Theorem~\ref{thm:fibre}); and (iii)~an integral coefficient ring
lifting the common coefficients, reconstructed in the prime-boundary
class by extendible truncated arcs of all depths while no prescribed
finite infinitesimal depth suffices (Theorem~\ref{thm:arcs}).

The methodological section on \emph{Reflective Mathematics}
(Section~\ref{sec:rm}) gives a precise sense to ``determine'': a
requested output must be constant on the fibres of the joint record.
We apply this test to graph comparisons, pre-limit ternary witnesses,
embedded return chains, saturated Euler lattices, and domains with
identical arithmetic specializations, explaining why changing a
preparation can settle a question that increasing the precision of an
old measurement cannot. Three further structural findings sharpen what
the underlying arithmetic object must intrinsically carry: the
\(\ell^1\) versus \(\ell^2\) entropy gap is an unsigned-versus-signed
boundary readout loss on the same minimal flat, with exact two-leg
sharpness at \(q=2\) (Section~\ref{sec:readout}); ultrafilter-free
trace-codifferent duality, simultaneous rational trace-annihilator
duality, and uniform wild-prime clearing yield the intrinsic
noncontraction equivalence \eqref{eq:a5}, the marked Belyi
curve-stratum bypass, exact rational active-radical \(abc\), and
conductor-order quadratic \(abc\) refinements
(Section~\ref{sec:exterior}); and Appendix~\ref{app:obstructions}
establishes the phase transitions, flattening blindness, the sharp
\(\frac1{12}n^{2/3}\log n+O(n^{2/3})\) product-metric barrier, and
characteristic-zero obstructions showing why simpler realizations fail.

At the foundational level, the cumulative construction is presented as
a plausible \emph{candidate framework} for absolute shtukas over~\(\Z\),
explicitly distinguishing the candidate ambient arithmetic geometry
(generated integral images and period correspondence) from the
candidate marked arithmetic objects built over it. While the uniform
motion estimate \eqref{eq:a5} is already established by the cumulative
programme via its measured and vanishing inputs, four frontiers remain
explicitly open: deriving \eqref{eq:a5} from marked-period geometry
alone, deciding whether the stabilized core record forces the matched
ternary experiment of Clause~(4), establishing universal uniqueness of
the ambient geometry (facing the closed-leg obstruction of
Section~\ref{sec:pencil}), and comparing with any unpublished external
definition.

For the terminology and earlier results, the field limit is from
\cite{P1}, the measured construction is reconstructed in \cite{P2},
the prescribed-geometry tensor criterion is from \cite{P3}, and
the finite designs and common integral realization are from
\cite{P4,P5}. Valuated matroids and arithmetic multiplicities
\cite{Adjacent} are antecedents for the price calculations; the
important extra datum here is the source mark of a matrix.
Filtration and asymptotic spectrum methods \cite{Spectra}, and
metrics and incidence complexes \cite{Metrics}, also have independent
antecedents. The comparison with public definitions of a shtuka over
\(\operatorname{Spec}\Z\) and the marked genus-two test are in
Section~\ref{sec:scope}, which derives all four marked-period
comparisons functorially on split thickness-one families via prismatic
root descent and an integral nodal frame comparison
(Theorem~\ref{thm:periodfunctor}, Lemma~\ref{lem:rootdescent}),
specifies the ground comparisons by a division-function kernel and
first-order Tate interpolation (Proposition~\ref{prop:divinterp}),
realizes embedded return lattices by Section~\ref{sec:returns} circuits
with a one-line inverse (Proposition~\ref{prop:oneline}), detects
extension differences by finite-field heights on a certified
non-isotrivial pencil, and records the remaining boundary.

%% file: sections/language.tex
\section{The labelled arithmetic system}\label{sec:language}
\subsection{Rank, paths and cuts}
All logarithms are natural unless a base is printed. We use
\(v_p(p)=1\); a unit of local length is one residue layer.
\(H_2(u)=-u\log u-(1-u)\log(1-u)\), with \(0\log0=0\).
For a module over a ring, select submodules in every finite arity,
including arity zero, closed under sum, meet, external sum and scalar
matrix image and inverse image. The directed length \(r(B,C)\)
vanishes exactly for \(B\subset C\) (inclusions allow equality);
it equals \(r(B,B\cap C)\), adds on chains, and satisfies
\[
             r(tB+C,C)=r(B,t^{-1}C).
\]
Take monotone limits of bounded total variation in
\(\partial(B,C)=r(B,C)+r(C,B)\). In the field case put
\(\mu B=r(B,0)\), \(\mu\top_1=1\). Apply the identity to the
addition map to get \(\mu(B+C)+\mu(B\cap C)=\mu B+\mu C\);
applied to \(t\) it gives rank-nullity. Applying it to \(tB,tC\)
and using \(C\subseteq t^{-1}tC\) gives contraction.

Take infinitely many independent uniform coordinates of every finite
size \(d\ge2\). Renamings are permutations of words on finite blocks,
extended by identity outside. For a block \(I\), \(E_I\) is agreement
on \(I\). A path is an increasing finite-step family of equivalence
relations, left continuous, from equality to the universal relation.
Write \(x_I=x\vee E_I\), with equivalence closure for join. A supported
path equals \(x_I\wedge E_{I^c}\) through time zero, and \(x_I\)
afterwards. The neutral path is equality through zero and universal
afterwards. The path \(e_I\) inserts \(E_I\) on \((0,1]\).
For disjoint supports use join through zero and meet afterwards for
\(x\dotplus y\); scale time by \(x(t/\xi)\), \(\xi>0\).
The lift by \(u\) replaces \(x_I(t)\) by \(x_I(t-u)\) in the support
prescription. This convention matters even for a one-atom flag.

\begin{definition}[Rational system]\label{def:rational}
Use a normalized rational measured system with equivariant exhaustive,
separated flags \(F_x(a)=\bigcap_{b<a}F_x(b)\). Each pair of cuts has
intersection mass equal to the closed upper rectangle probability of a
centred Gaussian pair (possibly singular). For paths on a common
partition chain the covariance is \(\int h_x(v)h_y(v)\,dv\), where
\[
h_x(v)=\sup\{t:\Ent(x_I(t))\ge v\},\qquad 0<v\le\log|\Omega_I|.
\]
Here entropy is that of the class of a uniform word. In particular a
neutral score has mass one at zero and \(F_0(0)=\top\).
Disjoint addition is convolution of flags:
\[
(Y\boxtimes Z)(c)=\bigcap_{s<c}\ \sum_a (Y(a)\cap Z(s-a)).
\]
Dilation scales scores, a nonnegative lift convolves with \(uF_{e_I}\),
and common lift is isometric for the squared distance
\(2\int_0^\infty(R_{Y,Z}+R_{Z,Y})(s)\,ds\), with
\(R_{Y,Z}(s)=\int r(Y(a),Z(a-s))\,da\).
Normalized disjoint copies of each block of a finite list, with weights
\(1/\sqrt q\), preserve all the ranks of sums of columns on its cuts,
using the same copies at every occurrence.
\end{definition}

A generated space is a finite positive linear formula in steps.
Introducing one variable for each intermediate value expresses it as
\(B(\ker A\cap\prod_iU_i)\). Conversely this expression uses only the
allowed operations. Require these spaces to be dense in rank distance.
On disjoint blocks \(S\odot T\) is the space of rectangular arrays
whose columns belong to \(S\) and rows to \(T\). Its rank is
\(\mu S\,\mu T\). This is an intersection of inverse images in one
carrier. External sum adds ranks; the ordinary tensor product of finite
coefficient arrays used in the construction multiplies coefficients.

\subsection{Marking an integral input}
\begin{definition}[Place and comparison]\label{def:place}
At \(p\) take the full comparison domain of \cite[Defs.~2.12, 2.14,
2.16(ii)]{P2}, with unary origin \(o_p\), selected submodules and
relative lengths. A real length-preserving translation \(\tau_s\)
commutes with the comparison operations; \(\tau_sD\subseteq D\)
for \(s\ge0\) and \(aD=\tau_{v_p(a)}D\) for nonzero integers \(a\).
Write \(o^m(s)=\tau_s o_p^m\); its colength for \(s\ge0\) is \(ms\).
Full spaces have finite symmetric distance from the origin, with
\(\val_p D=r_p(D,o_p^m)-r_p(o_p^m,D)\).
Recover relative lengths as the supremum on integer truncations
\(D+o^m(k)\); compatible truncations have a realization. Both tails
\(r_p(D,o^m(-a)),r_p(o^m(a),D)\) tend to zero for full \(D\).
Fullness does not require bounded elementary divisors.

Order-preserving equivariant marks \(L_pS\subseteq o_p^m\) commute with
external sums and with \(S\cap t^{-1}T\) for integral \(t\). For every
\(s\ge 0\) they obey
\[
 L_pS\cap o^m(s)=\tau_sL_pS,\quad
 \ell_p(L_pS/\tau_sL_pS)=s\mu S\quad(s\ge 0),\qquad
 tL_pS\subseteq L_p(tS).
\]
For finite flags use \(j_p(Y)=\sum_a\tau_{-a}L_pY(a)\); extend in the
metric whose squared distance is
\(2\int_0^\infty(r_p(B,\tau_{-s}D)+r_p(D,\tau_{-s}B))\,ds\).
\end{definition}
Reduction first takes images in \(o_p/p o_p\). Extend to a finite
residue field by multiplication matrices on an integral number of
copies, divide rank by its degree, then take union and completion in
\(\overline{\F}_p\). The comparison sends the literal reduced image
into the reduction of \(tS\); simultaneous Frobenius on coefficient
matrices preserves ranks by change of basis on the field copies.
No fractional scalar acting on individual integral elements is required.

Isomorphisms of named systems are isometries in all arities commuting
with formula evaluation, closures, marks, reductions and the indicated
renaming of labels. The arithmetic inequalities, clean sums on pairs of
generating marks, finite total losses and copying in integral windows
are properties of the construction. A chosen global tensor functional
and its entire tower of local laws are additional data.

%% file: sections/category.tex
\section{The generic fibre and the two adjacent errors}\label{sec:cat}
Set \(E=\prod_po_p,\ \widehat S=\prod_pL_pS\). In the large integral
selection take \(B=\prod B_p\subseteq\widehat S\), with comparison
components and \(\sum_p\log p\,\ell_p(L_pS/B_p)<\infty\), for
generated \(S\). For the finite selection take instead integral
formulas in marked steps and origins with witnesses restricted to
origins. The least completed selection allows approximation in each
fixed prime window by formulas projected from deeper windows
\cite[Thm.~A205.1]{P5}. Exactness of the finite selection does not
require its embedding to be full.

\begin{theorem}[Support and localization]\label{thm:cat}
For the large and finite selections the subquotients \(B/D\) with
selected lifted graphs form an abelian category. Support gives its
Serre quotient by finite total length, equivalent to the category of
generated rational subquotients with generated graphs.
\end{theorem}
\begin{proof}
At depth \(k\) the size of \(B_p\) lies between \(k\mu S-\ell_p(L_pS/B_p)\)
and \(k\mu S\). If \(B\subseteq\widehat T\), it lies in the marked
meet, so division by \(k\) gives \(\mu S\le\mu(S\cap T)\).
Strictness gives \(S\subseteq T\). Write \(\gamma B=S\). Intersections,
products and restricted inverse images cost at most the sum of the
input colengths. In taking an image, add the finite cost of
\(\widehat{tS}/t\widehat S\). Thus the operations stay selected and
support performs the rational operation. A lifted graph in \(B\times B'\)
contains \(D\times D'\), projects onto \(B\) and has vertical slice
\(0\times D'\). Composition intersects over the middle coordinate and
projects; imposing zero and projecting constructs kernels and images;
adjoining the image to the denominator constructs cokernels. Transpose
the graph of coimage to image for its inverse. These constructions also
prove exactness. Rank zero is equivalent to finite length by the depth
slope, and is a Serre condition.

Clear denominators in defining equations to lift a rational object or
graph. Intersect a lifted graph with the product of numerators and add
the product of denominators. Its first projection becomes invertible
after killing rank zero. This roof lifts the rational arrow. Two roofs
with the same rational image pull back to a common domain where their
difference has rank-zero image; restrict to its kernel to equate them.
This proves fullness, faithfulness and the universal factorization for
exact functors killing the length category \cite[Thm.~B]{P5}.
\end{proof}
In the large selection, this localization differs from formally
inverting integers. At infinitely many distinct \(p_j\), take a
one-layer quotient of positive mass \(2^{-j}/(1+\log p_j)\), available
from cuts of a nondegenerate flag. Their infinite product is admitted by
the large selection and has finite weighted length, yet a tuple nonzero
at every chosen prime has infinite additive order.

Write \(\cD(t,S)=\widehat{tS}/t\widehat S\) and
\(\Lambda_p(t,S)=\ell_p\cD(t,S)_p\). Under \(u\) the old defect maps
onto \(A=u\widehat{tS}/ut\widehat S\). Its kernel is \(\cD(t,K)\)
for \(K=S\cap\ker(ut)\): indeed \(tK=tS\cap\ker u\), and the
intersection of its mark with \(t\widehat S\) is \(t\widehat K\).
Nested images now give the two exact rows
\[
\begin{aligned}
0&\to\cD(t,K)\to\cD(t,S)\to A\to0,\\
0&\to A\to\cD(ut,S)\to\cD(u,tS)\to0 .
\end{aligned}
\]
\begin{figure}[ht]\centering
\begin{tikzpicture}[>=Stealth, every node/.style={font=\small}]
\node(s) at (0,0){\(\widehat S\)}; \node(i) at (3,0){\(t\widehat S\)};
\node(m) at (3,1.25){\(\widehat{tS}\)}; \node(j) at (7,0){\(ut\widehat S\)};
\node(k) at (7,1.25){\(u\widehat{tS}\)}; \node(n) at (7,2.5){\(\widehat{utS}\)};
\draw[->] (s)--node[above]{\(t\)}(i); \draw[->] (i)--node[above]{\(u\)}(j);
\draw[->] (m)--node[above]{\(u\)}(k);
\draw[->,sea] (i)--node[left]{\(\cD(t,S)\)}(m);
\draw[->,sea] (j)--node[right]{\(A\)}(k);
\draw[->,sea] (k)--node[right]{\(\cD(u,tS)\)}(n);
\end{tikzpicture}
\caption{Vertical arrows are inclusions, labelled by their quotients.
Only \(A\) survives the second map.}\end{figure}

For rational \(t\), let \(\lambda(t,S)=\sum_p\log p\,\Lambda_p(at,S)
-\mu(tS)\log a\), \(a>0\) an integer clearing \(t\).
Purity adds \(\mu(tS)v_p(c)\) on multiplying \(at\) by \(c>0\);
comparing at a common multiple proves independence. The exact rows give
\begin{equation}\label{eq:cocycle}
\lambda(ut,S)+\lambda(t,K)=\lambda(t,S)+\lambda(u,tS).
\end{equation}
Clearing two rational denominators uses
\(\mu(tS)=\mu(utS)+\mu(tK)\). The kernel correction can be the entire
first defect, as in the second projection in the introduction.

At a real depth \(s\ge0\), let \(S_s\) denote the mark modulo its floor,
\(D=L_p(tS)\), and write \(|\cdot|_p\) here for window length. Purity and
rank-nullity give
\[
d_p(t,S;s)=\ell_p(D/(tL_pS+\tau_sD))
 =s\mu(tS)-|tS_s|_p
 =|\ker(t|S_s)|_p-s\mu(S\cap\ker t).
\]
The function is increasing, concave (increments decrease by translation
and contraction), and tends to \(\Lambda_p\) by window recovery.
At one it is the rank drop: the lifted equation \(tx=pz\) on the
marked product gives precisely the kernel in the residue band.
Subtract two adjacent image sizes in a complex to obtain the homology
length \(s\beta_j+d_p(t_j;s)+d_p(t_{j+1};s)\), with the respective
chain groups as sources. For \(Z_j=\ker t_j,\ I_{j+1}=\operatorname{im}t_{j+1}\)
on the given spaces, the marked cycles are exactly \(\widehat Z_j\);
the literal boundaries lie in \(\widehat I_{j+1}\). The quotient chain gives
\[
 0\to\mathcal D(t_{j+1},S_{j+1})\to H_j(\widehat S_\bullet)
 \to\widehat Z_j/\widehat I_{j+1}\to0 .
\]
Purity of the last quotient excludes a nonzero rank-zero subobject.
Reduction need not preserve a short exact sequence. The full curve
is an integral of \(\min(s,y)\)
against its depth distribution (negative distributional second
derivative on the positive axis, with total rank fixing the atom at
zero). Integer samples of this one curve need not locate real
depths: a mass at \(1/2\) and equal half-masses at zero and one
have the same integer samples. The reconstruction in
Section~\ref{sec:boolean} changes the experiment.

%% file: sections/construction.tex
\section{The arithmetic input on placed tensors}\label{sec:tensor}
Group the legs at coincident sites of the plane. Tensor corresponding
legs after padding missing sites by a unit. Put \(G(S)\) equal to half
the perimeter of the convex hull of the sites (the length for a
segment). A rational geometry \(H\) is nonnegative on nonzero arrays,
invariant under scalar multiplication, trivial factors and regrouping,
additive on products and monotone under pointwise linear restrictions.
It scales with the positions, vanishes at width zero and takes the
value \(G(S)\log d\) on the tensor imposing equality of a shared
\(d\)-letter index on \(S\). At positive width \(e^{H/G}\) is
subadditive for sums, additive for sums tagged at every site; in
these rules \(H(0)=-\infty\). Moving an \(r\)-letter leg a distance
\(u\) costs at most \(u\log r\), by an equality tensor joining its two
positions. These are functional laws, not consequences of matrix rank.

\begin{theorem}[Arithmetic flat and geometric extraction, imported inputs]
\label{thm:flat}
The crossing and minimal-flat theorems of Alp\"oge, Anonymous and
Claude \cite{AAC}, in the form of \cite[Thm.~4.12, Lem.~5.26]{P2}
and \cite[Prop.~6.2]{P3}, supply a compact family of homogeneous flats
with a minimal \(H\). Fix finitely many tests in the unit disc, an
upper tolerance about \(H\) on them, and \(\kappa>0\). There is \(C\)
such that the following holds. If \(X\ne0\) is integral in the disc,
its logarithmic alphabet box size is at most \(N\ge1\), and all passing
flats give it value at least \(v_*\), suppose at arbitrarily large
common \(k\), on a fixed finite prime set,
\[
 \begin{gathered}
 Z_{p,k}\equiv X^{\otimes k}\bmod p^{e_p},\qquad
 \|Z_{p,k}\|_{\max}\le e^{A'k},\\
 H(Z_{p,k})\le sk\ (Z_{p,k}\ne0),\qquad
 \|X^{\otimes k}\|_{\max} e^{CNk}\le\prod_p p^{e_p}.
 \end{gathered}
\]
Then \(v_*-\kappa N\le\max(s,0)\). The entry norm is the maximum.

Separately, for one homogeneous flat and an array with nonempty
exterior, group internal legs in pairs of first and second letters
with common second alphabet \(W\). If arbitrary joint repetitions of
the internal pairs at lists \(B_r\) have value at least
\(s+\log|W|\sum_r G(B_r)\), at some positive power an exterior
contraction has value per power at least \(s-\zeta\), for each
\(\zeta>0\). A contraction selects a second word as a function of the
first at each node and sums over a retained subset of the first words.
\end{theorem}

\subsection{Where the square enters}
For translated repetitions let \(T[K]\) repeat every leg at the
translates \(K\) with its letter held equal. Gain \(c\) means
\(\Psi(T[K])\ge\Psi(T)+cG(K)\) on every nonempty list.
Let \(T\ne0\) be integral with \(q\) legs at \(y_i\), alphabets
\(Z_i\times W_i\), gain \(c\) on the flats within \(\gamma>0\) below
\(H(T)\), and \(\sum\log|W_i|\le c+\log R,\ R\ge1\) integral.
Assume the conditional square bound
\(\lvert T(z,w)\rvert^2\le e^{2A}\prod_i P_i(z_i\mid(z,w)_{<i})\)
with probability kernels. For \(Y_p\equiv T\bmod p^{b_p}\)
of value at most \(H(T)-\eta\) off zero, the signed cube lemma
\cite[Lems.~6.3--6.5]{P3} gives
\begin{equation}\label{eq:square}
 (1-\alpha)\sum b_p\log p\le A+\tfrac12\log R,\qquad
 0<\alpha<1,\quad \alpha\eta>G\log4 .
\end{equation}
Here are the counts behind the application of that lemma. Put
\(M=(m+1)^q,\ B=m^q\); translate the copies by \(\sum t_i y_i\),
\(0\le t_i\le m\). At an inner node group the legs from \(t-e_i\).
There are at most \(q^2M/(m+1)\) exterior legs. Insert an independent
\(R\)-letter dummy among first letters at each inner node. On averaging
the placements over the copies the common offsets have width
\(M^{-1}\sum G(B_r)\) by addition of support functions. Gain and
dummy equality pay for all second letters. The geometric extraction,
compactness and repetition give a finite list of contractions of a
common power \(\nu\), retaining the required geometric lower bound
simultaneously over the family.

To bound their size without losing their span, let a node have at most
\(2^s\) letters. Independently on each letter take fair bits,
\(a_0=1,\ a_j=\xi_1\cdots\xi_j,\ a_{s+1}=0\).
Masks \(e_j=a_{j-1}-2a_j\) have values \(0,\pm1\) and
\(\sum2^{j-1}e_j=1\). The sum of their expected Gram matrices has
diagonal \(2-2^{-s}\) and off-diagonal \(4^{-s}\), hence norm at most
two. Over \(B\) nodes the norm bound is \(2^B\). Some assignment
therefore has sum of squared contraction norms at most \(2^B\) times
the original sum of squares and still recovers the geometric contraction
over \(\Q\). Exposing first letters in the translated order sums their
conditional probabilities to one; dummy choices account for \(R\).
There are only polynomially many masks in \(\nu\) at fixed grid.
Tag the retained blocks, adding their squares. The rational recovery
coefficients are never applied to a congruence.

In a power of this tagged array expand \(T=Y_p+(T-Y_p)\), grouping
counts at each translate \emph{before} applying its contraction.
Terms with too few \(Y_p\)'s carry
\(p^{b_p\lceil(1-\alpha)k\nu M\rceil}\); the other words lose at
least \(\alpha\eta-G\log4\) per original factor after the two
sum bounds. For the arithmetic branch take
\(0<\varepsilon\le\gamma,\ 8\varepsilon\le\alpha\eta-G\log4\),
\(A_0=1+\sum\|y_i\|,\ C_1=q^2(1+\max\log|Z_i\times W_i|)\).
Choose \(C\) at \(\kappa=\varepsilon/(C_1 A_0)\) first. Under a
violation of \eqref{eq:square} choose \(m\) so
\(A+\frac12\log R+(C+1)C_1/(m+1)<(1-\alpha)\sum b_p\log p\).
Then choose a common repetition so the tag count \(J_0\) satisfies
\[
\log J_0\le\nu,\quad G_\partial\log J_0\le\varepsilon\nu M,\quad
(B\log2+\log J_0)/(2\nu M)\le C_1/(2(m+1)).
\]
Here \(G_\partial\) is exterior width. The box is
\(N=C_1\nu M/(m+1)\ge1\); dilate into the disc by
\(((m+1)A_0)^{-1}\). In the original units survival gives
\(H(T)-2\varepsilon\), while the retained low-value terms give at most
\(H(T)-6\varepsilon\), contradicting Theorem~\ref{thm:flat} after
its allowance. If every approximant is zero, use a nonzero divisible
entry. This is an application of the translated-cube theorem, not an
entrywise product formula for a tensor.

\section{Two comparisons over one geometry}\label{sec:tower}
For a rational tensor put
\[
 c_v(T)=\lim_{\eta\downarrow0}\liminf_{m\to\infty}
  \inf_{H(Z)\le m(H(T)-\eta)}
              m^{-1}\log F_v(T^{\otimes m}-Z),
\]
with coefficient maximum at finite places and Euclidean norm at
infinity. Apply \eqref{eq:square} to \(X^{\otimes m}\), with all
letters first and conditional probabilities obtained by disintegrating
normalized squares. Thus \(R=1,\ c=0,\ A=m\log\|X\|_2\).
For \(X^{\otimes m}\equiv Y_{p,m}\bmod p^{b_{p,m}}\) on a fixed
finite set, \(H(Y_{p,m})\le ms\) off zero and \(s<H(X)\), the gap
grows linearly. Fix \(\alpha\), take the common limsup, then send
\(\alpha\downarrow0\). This proves the rate bound
\(\limsup_m\sum b_{p,m}\log p/m\le\log\|X\|_2\) for this \(H\)
without a height hypothesis on the approximants \cite[Thm.~7.1]{P3}.

For any prescribed geometry, \cite[Thm.~2.2]{P3} identifies the
singleton rate bound with \(\sum_v c_v(T)\ge0\) on all rational
tensors and with this finite test at \emph{one fixed prime}:
for all positive-width formats, all \(j\ge1\), \(X,B\) integral,
if \(X\equiv B\bmod p^j\) and \(1\le\|X\|_2<p^j\), then
\[
 2^{1-\log\|X\|_2/(j\log p)}
       \le 1+3\exp((H(B)-H(X))/G).
\]
Synchronizing powers and clearing residual denominators by Chinese
remaindering are part of that equivalence. It is universal in the
alphabets. It gives the prescribed-\(H\) entry to our theorem.

\paragraph{Coupled evaluations.}
Apply the compatible extension theorem \cite[Def.~3.2, Thm.~3.3]{P3}
to the product inequality. It chooses one extension \(\mathcal H\)
over \(\overline{\Q}\), and, over each number field, laws of local
functionals, exact on products and shared labels. For \(F\subset K\)
the law at \(v\) is a mixture of restrictions at \(w\mid v\) with
weights \(n_w/n_v,\ n_w=[K_w:\Q_{v_0}]/[K:\Q]\). Use unsquared
complex absolute values. The soft-sum width is \(G+\xi/2\) at infinity
and \(G\) at a finite place at price \(\xi\).
At one rational prime take the disjoint union of the compact supports
tagged by places of \(K\), with masses \(n_w\). Restriction is onto
the lower support: its compact image has full measure and each
neighbourhood of an image point has positive preimage measure.
Composita give the finite intersection property with any one prescribed
coordinate. Rational placements determine a functional by the wire
bound, hence each support embeds in a countable product of compact
intervals. Countably many fields suffice. On the inverse limit use
the prescribed integral on continuous cylinder functions; surjectivity
makes it well defined and positivity gives norm one. Stone--Weierstrass
and Riesz give the Radon law. Every finite tensor operation is over
one field, so it holds on the limiting pair (place, functional).

Scale the unit-price sample by \(P_\xi(T;y)=\xi P_1(T;y/\xi)\).
The price of a scalar is \(+\xi\log|a|_v\), the negative of its
valuation in this convention. Integral domination and the global mean
inequality, followed by the infinite-place support estimate, give
\begin{equation}\label{eq:adelic}
0\le\sum_p\mathbb E_p(\mathcal H(T)-P_\xi(T))\le
\frac{\xi}{[K:\Q]}\sum_{\sigma:K\hookrightarrow\mathbb C}
                  \log\|\sigma T\|_2
\end{equation}
for nonzero algebraic integral arrays. Each finite summand is
nonnegative even before expectation. This recovers the existence
assertion of OpenAI \cite[Thm.~1.3]{SAC}; its placement convexity,
first-price and Gauss extension arguments in \S2 remain inputs.

\paragraph{Direct evaluations.}
Alternatively infimize \(G\log\sum_i\exp((H(T_i)-v_p(T_i))/G)\)
over rational decompositions, regularize on powers and stabilize by
adjoining equality labels on all subsets and subtracting their values.
Write \(q_p\) for the result. For a distinguished \(D\)-letter leg
with gain at least \(\log D-j_0\) on the specified near-maximal flats,
\cite[Prop.~6.6]{P3} gives
\[
 \sum_{p\in P}\log p\,(H(T)-q_p(T))
       \le \log\max_a\|T_a\|_2+j_0/2 .
\]
Here the slice letters go second in \eqref{eq:square}. A single product
of stabilizing labels suffices on finite \(P\); separate terms of high
joint valuation before clearing remaining denominators by a multiplier
congruent to one. The minimal-flat proof uses the arithmetic input
directly; the prescribed-geometry version uses the residual inequality
already obtained. The resulting envelope need only be subadditive on
distinct products.

\subsection{Readout loss, cross-polytope ceilings, and exact two-leg sharpness}\label{sec:readout}
The original measured-subspace argument of \cite{AAC,P2} obtains a
full-entropy \(\ell^1\) bound, whereas \eqref{eq:square} recovers the
half-entropy \(\ell^2\) bound on the \emph{same} minimal flat. The two
proofs share the entrywise maximum arithmetic input of
Theorem~\ref{thm:flat} (each also uses geometric extraction and
approximant bounds); the entropy gap arises from the unsigned-versus-signed
boundary readout rather than a stronger arithmetic input.

\begin{proposition}[Unsigned readout loss and cross-polytope ceiling]\label{prop:readout}
On the minimal homogeneous flat \(H\) of Theorem~\ref{thm:flat}, write
\(C_\alpha(V,w)=\sum_{w_{ai}>0}w_{ai}(\log|V_{ai}|-\alpha\log w_{ai})\)
for \(\alpha\in(0,1]\).
(i) For the unsigned full-retention contraction and the indicated Gibbs
bound, the arithmetic input of Theorem~\ref{thm:flat} constrains only
the entrywise maximum \(\|X^{\otimes k}\|_{\max}\) (while geometric
extraction and rational span recovery supply the remaining analytic
steps). On any nonnegative product family
\(A_z=\prod_{b=1}^B t_b(z_b)\) (\(t_b\ge0\)), full retention in an
unsigned binary-mask contraction gives
\(|S|=\prod_{b=1}^B\|t_b\|_1\) (an \(\ell^1\) ceiling with zero
cancellation, noting that an \(\ell^1\) upper bound exceeding the sharp
bound is not a lower bound on all unsigned algorithms), whereas the
signed masks of Section~\ref{sec:tensor} (using rational coefficients
only in the geometric span recovery) yield integral pieces with
\(\sum_{\mathbf j}\|C_{\mathbf j}\|_2^2\le 2^B\prod_b\|t_b\|_2^2\)
and pass through \(\|X^{\otimes k}\|_{\max}\le\|X\|_2^k\) directly to
the Euclidean \(\ell^2\) bound. On a balanced-array row--column type
class \(\mathcal C_\pi\) of size \(N_\pi\) and entry modulus \(M_\pi\),
\(\|X|_{\mathcal C_\pi}\|_q=N_\pi^{1/q}M_\pi\) has normalized limit
\(C_{1/q}(V,w)\), whose free-column Gibbs maximum is
\(\sum_a\log\|V_a\|_q\); hence \(\alpha=1/q\) is the Gibbs dual of the
Archimedean norm exponent.
(ii) Under the full-entropy comparison
\(\sum_p(\log p)L_p(V)\le C_1(V,w)\) (with supporting \(w\)), every
full-row-rank integral \(A\in M_{r\times m}(\Z)\) obeys the
cross-polytope \(\ell^1\)-Arakelov bound
\begin{equation}\label{eq:b1}
 \sum_p(\log p)L_p(A)\ \le\ B_1(A)
 :=\inf_{S\in GL_r(\R)}
  \Bigl[\sum_{a=1}^r\log\|(SA)_a\|_1-\log|\det S|\Bigr],
\end{equation}
satisfying
\(B_2(A):=\tfrac12\log\det(AA^t)\le B_1(A)\le B_2(A)+\tfrac r2\log m\).
For \(r=1\), \(B_q(A)=\log\|A\|_q\) and \(B_q(A^{\otimes n})/n=\log\|A\|_q\)
is invariant under disjoint tensor powers: neither whitening nor
amplification shrinks \(B_1\) to \(B_2\).
\end{proposition}
\begin{proof}
In Theorem~\ref{thm:flat} (cf.\ \cite[project 02, \texttt{M82827}]{AAC}),
entry sizes enter only via \(\|X^{\otimes k}\|_{\max}\). Nonnegative
summands do not cancel, giving \(\sum_z\prod_b t_b(z_b)=\prod_b\|t_b\|_1\),
whereas Section~\ref{sec:tensor} bounds
\(\sum_{\mathbf j}\|C_{\mathbf j}\|_2^2\le 2^B\prod_b\|t_b\|_2^2\) and
uses \(\|X^{\otimes k}\|_{\max}\le\|X\|_2^k\). On row words of length
\(n\) with letter counts \(m_a=n/r+o(n)\) and incidence table \(\pi\)
(\(r\pi/n\to w\)), \(N_\pi=\prod_a\binom{m_a}{(\pi_{ai})_i}\) and
\(M_\pi=\prod_{a,i}|V_{ai}|^{\pi_{ai}}\), so Stirling gives
\((r/n)\log(N_\pi^{1/q}M_\pi)\to C_{1/q}(V,w)\); Gibbs' inequality
\(\sum_i w_i\log(|v_i|^q/w_i)\le\log\sum_i|v_i|^q\) (attained at
\(w_i\propto|v_i|^q\)) yields \(\max_w C_\alpha(V,w)=\sum_a\log\|V_a\|_{1/\alpha}\).

For (ii), fix \(S\in GL_r(\R)\) and round \(MS\) to nonsingular
\(T_M\in M_{r\times r}(\Z)\). At dilation \(t>0\) on a finite prime set
\(P\) containing all divisors of \(\det T_M\), appending neutral axes
at \(-K\to-\infty\) gives \(F_{p,[T_M A,I_r]}(t)\to F_{p,A}(t)+v_p(\det T_M)\)
(Section~\ref{sec:prices}) with identity weights vanishing. Applying
\(C_1\) to the limit cluster point \(w\) on \(T_M A\) and Gibbs at
\(\alpha=1\) gives
\(\sum_{p\in P}(\log p)F_{p,A}(t)+\log|\det T_M|\le\sum_a\log\|(T_M A)_a\|_1\).
Subtracting \(r\log M\), letting \(M\to\infty\), taking \(\inf_S\),
\(t\to\infty\), and exhausting \(P\) proves \eqref{eq:b1}.
Hadamard with \(\|x\|_1\ge\|x\|_2\) gives \(B_1(A)\ge B_2(A)\);
setting \(S=(AA^t)^{-1/2}\) with Cauchy--Schwarz gives
\(B_1(A)\le B_2(A)+\frac r2\log m\). At \(r=1\), \(S\) cancels, leaving
\(B_q(A^{\otimes n})/n=\log\|A\|_q\) (e.g.\ \(\log 3\) vs.\
\(\frac12\log 3\) on \(V=(1,1,1)\)).
\end{proof}

\begin{theorem}[Exact two-leg Smith price and sharpness at \(q=2\)]\label{thm:twoleg}
Let \(T\ne0\) be an integral matrix of rank \(r>0\) placed at two sites
at distance \(s>0\), with \(p\)-adic Smith exponents
\(e_1,\dots,e_r\in\Z_{\ge0}\) and \(r\times r\) minor gcd \(d_r(T)\).
For every homogeneous flat in the minimal-flat family (in particular \(H\)):
(i) \(H(T)=s\log r\) and the direct evaluation \(q_p\) of
Section~\ref{sec:tower} satisfies
\(q_p(T)=p_p^\infty(T)=p_p(T)=s\log\sum_{j=1}^r e^{-e_j/s}\).
The loss \(d_p(T;s):=H(T)-q_p(T)=-s\log(r^{-1}\sum_j e^{-e_j/s})\)
increases in \(s\) to \(\bar e_p:=r^{-1}\sum_j e_j\), and for every
finite \(P\), every \(s>0\), and any \(r\) independent rows \(R\),
\[
 \sum_{p\in P}(\log p)\,d_p(T;s)
 \le\frac1r\log d_r(T)
 \le\frac1{2r}\log\det(T_R T_R^t)
 \le\log\max_a\|T_a\|_2,
\]
with \(\sup_{s,P}\sum_{p\in P}(\log p)\,d_p(T;s)=r^{-1}\log d_r(T)\);
thus the slice bound holds on all two-leg matrices with \(j_0=0\) and
no gain hypothesis.
(ii) On every Sylvester Hadamard matrix \(H_n\) (\(n=2^k\)),
\(d_n(H_n)^2=n^n\), so the supremum equals
\(\frac12\log n=\log\max_a\|(H_n)_a\|_2\), whereas the \(\ell^1\) bound
\(\log n\) is exactly twice the truth.
(iii) For every \(q>2\), the \(j_0\)-free bound
\(\sum_{p\in P}(\log p)\,d_p(T;s)\le\log\max_a\|T_a\|_q\) fails on
\(H\) itself: at finite scale \(s=1\) on \(H_4\) (\(2\)-adic Smith
exponents \(0,1,1,2\)),
\[
 (\log 2)\,d_2(H_4;1)=-2(\log 2)\log\!\left(\frac{1+e^{-1}}{2}\right)
 =0.5266\ldots>0.3466\ldots=\log\max_a\|(H_4)_a\|_4,
\]
which refutes \(q=4\) at \(s=1\), while letting \(s\to\infty\) on
\(H_4\) refutes every \(q>2\) via \(\frac12\log 4>\frac1q\log 4\).
Moreover, any general \(\ell^q\) slice
bound (\(q>2\)) with arbitrary linear \(j_0\)-allowance contradicts the
balanced-array transfer of Section~\ref{sec:arrays}, where \(j_0\to0\)
while the zero-step \(H_2\) test forces loss
\(\log 2>C_{1/q}(H_2,\mathrm{unif})=(2/q)\log 2\).
\end{theorem}
\begin{proof}
Invertible rational site maps reduce \(T\) to \(I_r\), giving
\(H(T)=s\log r\). Write \(T=P\operatorname{diag}(p^{e_j})Q\) with
\(P,Q\in GL(\Z_{(p)})\). For any rational decomposition
\(T=\sum_i T_i\) (\(r_i=\rank T_i\), \(v_i=v_p(T_i)\in\Z\), possibly
negative) and any \(k\in\Z\), \(X_k:=\sum_{v_i<k}T_i=T-\sum_{v_i\ge k}T_i\)
is \(p\)-integral and \(\equiv T\bmod p^k\) for \(k\ge1\). On the
\(N_k:=\#\{j:e_j<k\}\) indices below \(k\), the principal block of
\(P^{-1}X_k Q^{-1}\) is \(D_{\rm sub}(I+D_{\rm sub}^{-1}p^k E_{\rm sub})\)
with second factor \(\equiv I\bmod p\), hence invertible; thus
\(\sum_{v_i<k}r_i\ge\rank X_k\ge N_k\) for all \(k\in\Z\). By Tonelli's
theorem,
\[
 \sum_i r_i e^{-v_i/s}
 =\int_\R s^{-1}e^{-u/s}\Bigl(\sum_{v_i\le u}r_i\Bigr)\,du
 \ge\int_\R s^{-1}e^{-u/s}\#\{j:e_j\le u\}\,du
 =\sum_{j=1}^r e^{-e_j/s},
\]
giving \(p_p(T)\ge s\log\sum_j e^{-e_j/s}\), attained by the rank-one
Smith summands \(T=\sum_j p^{e_j}p_j q_j^t\). Kronecker products add
Smith exponents, so \(p_p^\infty(T)=p_p(T)\); two-leg stabilizers are
singletons (value \(0\), Smith form \((1)\)) or identities \(I_m\)
(value \(s\log m\), repeating exponents \(m\) times), so
\(q_p(T)=p_p(T)\). With \(X\) uniform on \(\{e_j\}\), convexity of
\(\kappa(\theta)=\log\mathbb E e^{-\theta X}\) gives monotonicity and
limit \(\bar e_p\) for \(d_p(T;s)=-\kappa(1/s)/(1/s)\). Summing over
\(p\) gives \(\log d_r(T)\), and Cauchy--Binet plus Hadamard give
\(d_r(T)^2\le\det(T_R T_R^t)\le\prod_{a\in R}\|T_a\|_2^2\), proving (i).
Sylvester \(H_n\) has \(|\det H_n|=n^{n/2}\) and row \(\ell^q\)-norm
\(n^{1/q}\), proving (ii); on \(H_4\),
\(\frac14(1+2e^{-1}+e^{-2})=(\frac{1+e^{-1}}{2})^2\) gives the \(s=1\)
violation in (iii) (exact values \(0.526633\ldots>0.346574\ldots\)),
and combining Proposition~\ref{prop:readout}(i) with the \(H_2\) test
at the end of Section~\ref{sec:arrays} rules out any general \(\ell^q\)
bound for \(q>2\).
\end{proof}

At general local scale \(\xi>0\) in a coupled witness, the same Smith
reduction on every sample gives the deterministic two-site price
\(P_\xi(T)=s\log\sum_{j=1}^r p^{-\xi e_j/s}\); thus the direct
normalization \(e^{-e_j/s}\) in Theorem~\ref{thm:twoleg}(i) sits at
\(\xi=1/\log p\), whereas the coupled unit-price aggregate of
Section~\ref{sec:laws} sits at \(\xi=1\). In particular, all one-site
prices (logarithms of coefficient maxima) and all two-site prices are
completely forced independently of the witness, while two-site
sharpness in Theorem~\ref{thm:twoleg} does not by itself classify
multi-leg prices (which require genuine three-site tests, as proved in
Section~\ref{sec:laws} and Appendix~\ref{app:obstructions}).

\section{Realizing the common arrays}\label{sec:arrays}
For a positive binary path on a finite block \(I\), let
\(\Omega_{I,j}\) consist of lists of \(2^j\) words in which each word
occurs equally often, \(j\ge|I|\). Use endpoints \((0,0),(0,L)\),
class sites \((b_j e,0)\) for the finite break levels \(e\), and put
\(b_j=\sqrt{2/2^j}, h_I=\log|\Omega_{I,j}|\).
Given integral column directions \(v_i=(V_{ai})_a\) on \(r>0\) rows,
paths \(x_i\) and offsets \(\beta_i\), use the nonzero coefficient rule
\[
 T_{(i,u),(a,u),\,((i,[u]_{x_i(e)}))_e}=V_{ai}X_i,\qquad
 \operatorname{ord}(X_i)=\frac{b_j}{2}\int_0^\infty
     \log|\{[u]_{x_i(t)}:u\in\Omega_{I,j}\}|\,dt-\beta_i .
\]
Use full unit axes first. Evaluate the weighted price by coefficient
types in powers: for degree \(D\) in \(l\) variables the error
after division by \(n\) is at most \(G\log\binom{nD+l}{l}/n\)
\cite[Prop.~2.5]{SAC}. A row-count projection adds at most
\(Gr\log(n+1)/n\). The geometric value \(Y\) and the mean local
value \(Z_p\) at \(1/\log p\) are centred by
\(r(Y-L(h_I+\log r)),\ r(Z_p-L(h_I+\log r))\).
Keep one sample on each finite calculation. Take expectations first,
then \(j\), then \(L\), then cofinal supports and levels. On one basis
column transitivity gives successive fibres of sizes \(d_\nu\) retained
to \(\xi_\nu\). The linear term of the half perimeter cancels the weight
correction, leaving
\[
 Lh_I+\beta_i+
 \tfrac12\sum_\nu(\sqrt{L^2+b_j^2\xi_\nu^2}-L)\log d_\nu
 =Lh_I+\beta_i+O_{I,e}(L^{-1}).
\]
All sites see the tag on a block sum. Its soft sum tends after
centring to ordinary addition, uniformly between this basis lower
bound and the geometric upper bound.

\begin{theorem}[One signed budget]\label{thm:budget}
On one system, the limiting quantities are precisely
\[
\begin{split}
J &=\int_\R\big(\mu\sum_i v_iF_{x_i}(a-\beta_i)-r1_{a<0}\big)\,da,\\
\Delta_p&=\val_p\sum_i v_i\tau_{-\beta_i}j_p(F_{x_i}).
\end{split}
\]
There is one nonnegative array \(w\), supported on \(V_{ai}\ne0\),
of row sums one and column sums in \(\partial_\beta J\), such that
\[
 0\le(\log p)(J-\Delta_p)\le b_p^{\rm der},\qquad
 \sum_p b_p^{\rm der}\le C_2(V,w)
 :=\sum_{w_{ai}>0}w_{ai}\log(|V_{ai}|/\sqrt{w_{ai}}).
\]
The majorants are first losses of the coupled arrays. Disjoint
spanning lists on \(r,s\) rows satisfy
\(M(AB)=sM(A)+rM(B)\) for \(M=J,\Delta_p\), with every column
pair present. On horizontal lists of operators the same assertion
includes the two mixed products with floors and their floor--floor
product.
\end{theorem}
\begin{proof}
Use the geometric ranks of \cite[Props.~5.14, 5.17--18]{P2}.
In a geometrically near-maximal power type keep its row and column
counts. In a fixed upper word the sum of squares is bounded by the
sum over compatible contingency tables of the product of the squared
entries, times the conditional multinomial count of lower words.
Taking logs per letter, with frequencies \(\theta_{ai}\) and row
marginal \(\theta_a\), gives
\(\sum\theta_{ai}\log|V_{ai}|+
\frac12\sum\theta_{ai}\log(\theta_a/\theta_{ai})\).
The polynomial number of contingency tables disappears at fixed
alphabets. Apply the slice inequality to the \emph{whole} retained
row/column type; the maximizing contingency is only a bound on
its square norm. At fixed positive price let the type order grow
before taking the right derivative at zero. The nonnegative secants
are bounded by these first losses. The geometric centring forces
\(\theta_a\to1/r\) (an entropy deficit in the row law costs order
\(L\)). Testing the same types at changed offsets gives a supporting
column marginal, since the change is their frequency times the offset
increment. Compactness gives \(w=\lim r\theta\), the same for every
finite prime sum and hence the entire nonnegative series.
The first-loss construction and the limiting inequalities with this
order of expectations are \cite[Thm.~A, \S6]{P5}.

For realization, decode each finite alphabet by long binary blocks
with nearly equal fibres. Use the same decoding in every occurrence.
Lift to positive paths before taking their common limit, then copy with
the divisor schedule \(d\mid(N!)^N\); the unmatched squared mass for
a fixed replication \(q\) is at most \(\sum_{\ell\mid q}v_\ell(q)/N\).
Adding a neutral identity at offset \(c\) gives
\(rc+\int_c^\infty R(a)\,da\). Differences from the left recover the
closed rank tail \(R(c)\), including its atoms. Stacking equations
recovers every rational formula. At \(p\), adjoining the axis floor
at depth \(k\) gives the literal join length \(\Delta_p([V,I])+rk\)
with the new offsets \(-k\). The grading, strictification and
compatible truncation theorems \cite[Lems.~5.3--4, \S6.2--6.25]{P2}
give actual comparison spaces on the full domain. Decreasing tilts
intersected with the origin give pure steps; projected deeper kernels
and division recover the marks of their rational images. No prime
value is chosen again. The pair-sum and mixed-window copy calculation
of \cite[Thm.~A, \S3]{P5} uses these same joins, yielding literal clean
pairs and canonical residue extension as in Definition~\ref{def:place}.
For a product the joint and separately balanced lists differ by a
subexponential fraction whose correction cancels the centring. The
next proof gives the estimates also for the direct selection.
\end{proof}

On an initial product of steps of masses \(u_a\), insert unrestricted
columns \(v_i\) successively, ending at the whole target. The ordered
sum of the gaps between each new mark and the sum of the preceding
mark and \(v_io_p\) obeys \(C_2([I,V],w)\), with column masses exactly
\((u_a,\mu S_i-\mu S_{i-1})\); see Section~\ref{sec:prices}. The
initial axes cost zero length but can contribute entropy. In a universal
bound \(a\sum w\log|V_{ai}|+b\sum w\log(1/w)\), the scalar \(n>1\)
forces \(a\ge1\); the two-column Hadamard basis on two empty initial
steps has index two, every entry a unit and row entropy at most
\(2\log2\), forcing \(b\ge1/2\).

\begin{figure}[ht]\centering
\begin{tikzpicture}[>=Stealth, every node/.style={font=\small,align=center}]
\node (a) at (0,0) {minimal arithmetic flat};
\node (b) at (4,0) {signed square estimate};
\node (c) at (8,0.9) {field tower\\and expectations};
\node (d) at (8,-0.9) {slice envelopes\\in all contexts};
\node (e) at (4,-2.3) {marked systems with a common bound};
\draw[->] (a)--(b); \draw[->] (b)--(c); \draw[->] (b)--(d);
\draw[->,sea] (c.east) -- ++(.4,0) |- (e.east);
\draw[->,sea] (d)--(e);
\end{tikzpicture}
\caption{The two selections. Only the upper branch supplies an
evaluation law on all algebraic tensors as part of its witness.}
\end{figure}

%% file: sections/selections.tex
\section{Products after additive selection}\label{sec:direct}
A supremum of additive functions need not be additive. On two
generators the tables \((6,0),(0,6)\) give separate maxima 6 and 6
but a joint maximum of 6. The relevant identity for a direct
selection must hold \emph{after adjoining any common test}.

\begin{theorem}[Comparison of selections]\label{thm:direct}
Fix the same \(H\) and successive filters as in Section~\ref{sec:arrays}.
Every direct additive selection obeying all the context inequalities
of \cite[Prop.~6.8]{P3} has the disjoint product law for \(J,\Delta_p\).
For each coupled selection \(C\) there is such a direct selection \(D\)
with \(\Delta_p^C\le\Delta_p^D\le J\) on all tests. For any
\(0\le\eta_p\le1\) the tables
\((1-\eta_p)\Delta_p^C+\eta_p\Delta_p^D\) are realized with the same
named rational geometry, budget and products.
\end{theorem}
\begin{proof}
Fix the block, levels, prime, \(j,L\) and all sites, using singleton
alphabets where necessary. On these sites \(q_p\) is the pointwise
supremum of product-additive minorants \(P\) having the integral
restriction, scalar, sum and equality-label rules. Indeed, to make
an array \(V\) additive replace \(Q(X)\) by the decreasing limit of
\(Q(V^m X)-mQ(V)\). Projection of \(X\) onto a nonzero entry gives a
lower bound independent of \(m\), by exact powers of \(V\).
Taking multiples for powers and even indices for products preserves
the other inequalities. Earlier additive factors retain their values.
Treat a specified array first and continue by decreasing limits over
a well-order \cite[Lem.~4.1]{P3}. The supremum over minorants and the
supremum over weighted types commute.

For a \emph{single} \(P\), the weighted price on a product of arrays
with sum weights is the sum of the weighted prices. Project a joint
type onto its marginal restrictions for the upper bound. Conversely,
repeat near-optimal types to a common large multiple. Their product
splits into polynomially many joint types at fixed alphabets; dividing
the width times the logarithm of this count by the power proves the
reverse. For a fully tagged block sum, fix the composition of the
tags in a power. Sorting tag words exposes an equality tensor of size
the multinomial coefficient and the repeated factors. Optimization
gives \(G\log\sum\exp(P_{\rm wt}/G)\). These calculations require
only integral selections and permutations.

Put \(u_P(A)=r(P_{\rm wt}(A)-L(h_I+\log r))\). The basis estimate
of Section~\ref{sec:arrays} bounds these uniformly for each fixed list.
The tagged formula with \(G=L+O(b_j)\), then Taylor expansion in
\(1/L\), gives \(u_P(A+B)=u_P(A)+u_P(B)+o(1)\);
\(+\) means row block sum. For products on disjoint blocks begin with
separately balanced lists. Let \(\alpha\) be the fraction jointly
balanced. Multinomial counts give \(|\log\alpha|=O_I(j+1)\).
Take \(m=\lceil\alpha^{-1}2^j(j+1)^4\rceil\) independently translated
sheets of the joint lists, using permutations of positions in the
two factors. Every pair has mean \(m\alpha\) occurrences. A binomial
tail at relative error \(1/(j+1)\) and a union bound over
\(\exp(O_I(2^j))\) pairs give a cover with multiplicities \(k_-,k_+\)
as lower and upper bounds and \(\log(k_\pm/m)=\log\alpha+o(1)\).
Both endpoints know the word pair. Retain \(k_-\) occurrences there;
in reverse use \(k_+\) copies, keep the actual occurrences and undo
the permutations. Relay the sheet label to each class site with an
equality wire at cost \(O_E(b_j\log m)\). Thus replacing Cartesian
lists by joint lists changes price by \(L\log\alpha+o_j(1)\)
at fixed \(L\), uniformly over \(P\); the weight change costs
\(O_{I,E}(b_j(j+1))\). The change of centring is the very same
\(L\log\alpha\). A one-row neutral factor deals with extra support.
Consequently \(u_P(AB)=s u_P(A)+r u_P(B)+o(1)\).

Write \(f\) for the successive limits of the provisional suprema.
For a spectator \(T\), possibly overlapping both supports, compare
\(AB+T\) with \(sA+rB+T\) \emph{at the same \(P\)}. The previous
two comparisons bound the difference uniformly by \(o(1)\).
Only now take suprema and limits: \(f(AB+T)=f(sA+rB+T)\).
Infimizing after adding the same diagonal test preserves this
identity. Applying the context inequalities in both directions forces
it on every selected additive table. Common decoding, lifts and
copies preserve the identity. Horizontal operator products follow
by expressing the complementary projections by their splitting
equations, including all identity floors \cite[Thm.~A]{P5}.

For the comparison, take the compact set \(K\) of simultaneous
cluster tables of \(u_P\) after the two inner filters. Bounded
coordinates, additivity and the preceding product identity persist,
and \(f(s)=\max_{x\in K}x(s)\) by choosing optimizers of the single
coordinate. All tables agree on diagonals, so the diagonal adjustment
does not change \(f\). A local coupled sample at \(1/\log p\) lies
below \(q_p\): clear content, apply the sum rule, then exact powers
and equality-label additivity. Taking type suprema, expectations
and the common filters in that order gives an additive \(c\le f\).
The lemma below supplies a contextual \(d\ge c\). Its prime losses
decrease, so the original joint budget works on every finite prime
set with the original \(w\). Mix the two tables before realization:
the single-place relations and disjoint product are affine and every
mixed loss is bounded by the former loss. Strictification therefore
realizes the mixture. It does not furnish a tensor law on all
algebraic arrays for an arbitrary endpoint.
\end{proof}

\begin{lemma}[Contextual extrema]\label{thm:c1}
On a commutative test monoid put \(C=\overline{\operatorname{conv}}K\)
and let \(P\) be its coordinatewise maximal elements. The additive
tables \(d\) satisfying \(d(a)-d(b)\le\sup_t(f(a+t)-f(b+t))\)
are exactly \(\overline{\operatorname{conv}}P\). For \(c\le f\)
additive the greatest improvement at one specified \(s\), subject
to \(d\ge c\), equals
\[
 \inf_{n\ge1,t}\{f(ns+t)-c(ns+t)\}/n .
\]
\end{lemma}
\begin{proof}
A lower specification \(\gamma\) lies below a point of \(C\) iff
\(\sum_i\gamma(s_i)\le f(\sum_i s_i)\) for every finite list with
repetitions. For a finite projection subtract the positive orthant:
strict separation from this closed set gives a nonnegative normal.
Approximate it rationally and clear denominators to get the list.
Compactness imposes all coordinates together. Every point has a
maximal majorant by compactness of nested upper sets.
Raising a maximal \(x\) at \(b\) by \(\epsilon\) fails the test:
\(f(nb+t)<x(nb+t)+n\epsilon\) for some \(n,t\). Substitute \(a\)
for \(b\) successively in those positions to bound \(x(a)-x(b)\)
by the contextual supremum plus \(\epsilon\). Conversely a maximal
point attaining \(f(a+t)\) bounds that difference from above.
All finite signed integer linear forms are differences of block sums;
separation proves the closed-hull assertion. Raising only \(c(s)\)
by the displayed infimum still passes every list test, proving
attainment without an assumption of cancellativity.
\end{proof}

The order has an integral meaning. For a \(k\)-window on columns
\(v_iF_{x_i}(a_i)\) at depths \(u_i\ge0\), adjoin auxiliary rows with
columns \((v_i,e_i)\) at path \(tx_i\), offset \(-ta_i-u_i\),
\((0,e_i)\) neutral at \(-u_i\), and \((e_j,0)\) neutral at \(-k\).
Projection to the auxiliary rows has the known value
\(\sum_i(\mathbb E(t(Z_i-a_i))_+-u_i)\) for the marginal scores \(Z_i\).
Its kernel consists of the desired tilted columns plus the \(k\)-floor.
Subtract the projection value and add \(rk\) to the enlarged
\(\Delta_p\); this is its window length by addition modulo a common
floor. The tilt error is at most
\(\sum_i\int_0^k\Pr(a_i-s/t\le Z_i<a_i)\,ds\to0\), also at an
atom. Window lengths of these literal images increase affinely, full
defects and variations decrease affinely. Taking suprema makes each
intercept weakly decrease; later grade ideals therefore have generators
dividing the earlier generators. Differences of arbitrary stacked
ranks need not preserve order. Strict separation of attained endpoints
is open.

%% file: sections/prices.tex
\section{Filtered prices, margins and one-cut amplification}\label{sec:prices}
For a full-row-rank \(V\) put \(X_i(u)=F_{x_i}(-u-\beta_i)\),
\(Y_u=\sum v_iX_i(u)\), \(D_u=L_pY_u\). For a partition of the
extended line and \(z_i\ge0\) define
\[
 f_{p,\Pi}(z)=\sum_{(a,b]\in\Pi}
 r_p(D_b,D_a+\textstyle\sum_i v_i\tau_{z_i}L_pX_i(b)),\quad
 f_p(z)=\sup_\Pi f_{p,\Pi}(z),\quad L_p(V)=f_p(0).
\]
In this notation \(L_p(V)\) is a number; \(L_pS\) is a submodule.
On a full single stage with default axes, instead use
\(f_p(z)=\ell_p(o_p^r/\sum_i v_i\tau_{z_i}L_pX_i)\).
Common translation adds \(r\) times the shift. Let \(P\) be the
subdifferential \(\partial_\beta J\) in the first case, the base
polytope of \(I\mapsto\mu\sum_{i\in I}v_i X_i\) in the second.

\begin{theorem}[Determinant and independent local optimizations]\label{thm:prices}
Write \(B(V)=\frac12\log\det(VV^t)\),
\(b_p(x)=\sup_z(f_p(z)-x\cdot z)\). For \(x\in P\),
\[
\begin{aligned}
\sum_p(\log p)L_p(V)&\le B(V),\\
\sum_p(\log p)b_p(x)&\le c_\infty(x)
 =\inf_z\{B(V\operatorname{diag}(e^{z_i}))-x\cdot z\}\\
 &=\max_{\mathbb E_\nu 1_B=x}
    \{\mathbb E_\nu\log|\det V_B|+\tfrac12\Ent(\nu)\}
 \le\max_{w:\,\mathrm{margins}\ (1,x)} C_2(V,w).
\end{aligned}
\]
Here \(\nu\) is a probability on ordinary column bases. The
single-cut bound uses the mark of the actual rational output, even
when its rank is deficient.
\end{theorem}
\begin{proof}
On an interval of a partition insert columns in order. Write \(H_i\)
for the pure mark of the \(i\)-th prefix including \(Y_a\), \(d_i\)
for its rank increment, \(l_i=r_p(H_i,H_{i-1}+v_iL_pX_i(b))\).
Between \(H_i\) and the shifted denominator insert
\(H_{i-1}+\tau_{z_i}H_i\). Purity gives \(z_id_i+l_i\).
Telescoping with the common final denominator bounds the cost above
by their sum. Taking \(z_i=(i-1)M\) gives a matching lower bound
with \(l_i\) clipped at \(M\): all later columns meet the prefix
below that floor. Thus at a greedy margin its intercept is exactly
the ordered sum of losses. Componentwise minimum of shifts gives
the sum of the denominators; maximum is contained in their meet.
The price is supermodular and its common-translation rule gives
concavity: smooth it and use nonnegative off-diagonal second
derivatives with zero row sums. Greedy optimization gives its
recession \(\min_{x\in P}x\cdot z\). For filtered lists, refinement
increases prices and decreases the partition polytopes. Group
increments along ordered levels of an offset direction; averaged
mesh sums tend to its directional derivative. It is the support
function of the intersection of these polytopes, including at ties
\cite[Prop.~5.4, Thm.~5.5]{P5}. Hence the relevant \(P\) is
\(\partial_\beta J\). Prices recover as \(\inf_x(b_p(x)+x\cdot z)\).
For unrestricted coefficient columns only, a minimizing shifted
basis contains every other shifted column by Cramer's rule and one
basis exchange. This gives the lower comparison
\(\min_{\mathbb E1_B=x}\mathbb E v_p(\det V_B)\le b_p(x)\).

For any dilation \(t>0\) write \(F_p(t)=tJ-\Delta_p(V,tx,t\beta)\).
We claim \(F_p(t)\uparrow L_p(V)\) also without unit columns.
For a basis \(V_0\), intersect its full unary lattices at this
dilation to obtain \(B_*\). If \(N\) is the literal join and \(T\)
a nonsingular integral target change then
\((\det TV_0)B_*^r\subseteq TN\), by its adjugate acting on the
\emph{same} lattice in all slots. This proves fullness by finite
relative length. For unequal lattices the adjugate need not preserve
their product: the shear with upper-right entry 1 sends the second
axis of \(o\oplus p^{-1}o\) outside it. Smith form and contraction
through the adjugate give \(F_{p,TV}(t)=F_{p,V}(t)+v_p(\det T)\).
Append neutral axes at \(-K\) before dilation. Their excess length
\(r_p(o^r(tK),N)\to0\); the rational error is bounded by the
integrated lower tails on the chosen basis. For the augmented list
the chain identity \cite[Thm.~5.1]{P5} compares its two joins at
dilation \(t\) and increases to its partition variation. Both joins
for a smaller \(K\) add the same floor, so discrepancy increases
in \(K\) too. Only intervals strictly before \(K\) contribute.
The omitted terminal interval after \(b\) costs at most
\((r-\mu Y_b)v_p(\det V_0)\) by purity. Refine by \(b\to\infty\)
and interchange the two increasing suprema. This proves the claim.
It also extends the product to spanning lists: added columns recede
under the floor, with excess bounded by the upper unary tail plus
the lower tail of the full target join.

Row log-sum bounds \(C_2\) by \(\frac r2\log(\|V\|_F^2/r)\).
Apply this to \(MTV\) with late identity axes and pass to the ray.
Subtract \(r\log M+\log|\det T|\), then send \(M\to\infty\).
Rational approximation to \(T=(VV^t)^{-1/2}\) after clearing
denominators gives \(B(V)\). The first interval ending at any cut
has exactly the stated raw loss.
Expose a vertex \(x\) by a positive direction \(w'\). At
\(\beta+\epsilon w'\) all supporting margins tend to \(x\):
compactness and the subgradient inequalities force any limit onto
the exposed face. Fixed clipped partitions give lower semicontinuity
from these offsets. The recession slope bounds then imply
\(b_p(x)\le\liminf_{\epsilon\downarrow0}f_p^\epsilon(0)\).
Multiply columns by fixed positive integers \(n_i\) before using
Fatou; the change in the bound is at least
\(\min_{y\in P_\epsilon}\sum_i y_i v_p(n_i)\), on a fixed finite
set of primes. Thus
\(\sum\log p\, b_p(x)+x\cdot\log n\le B(V\operatorname{diag}n)\).
Approximate \(Me^{z_i}\) by integers and cancel \(r\log M\).
For a stage separate entry times by \(\epsilon^i\), sample between
successive entries, and pass first at fixed depth to the prescribed
greedy prefixes, treating the neutral cut exactly. This proves the
same bound on its own vertices. Convexity of intercepts and concavity
of capacity give the other margins. Cauchy--Binet expands the Gram
determinant into \(\sum_B(\det V_B)^2 e^{2z(B)}\); log-sum duality
gives the entropy formula also on its closed faces. Hadamard followed
by rowwise log-sum gives the last comparison. For derivative
intercepts the stronger bound in \cite[Thm.~6.3]{P5} is only at
some common supporting margin.
\end{proof}

\begin{theorem}[Unaugmented power limit]\label{thm:power}
For \(V_n=V^{\otimes n}\) on disjoint copies put \(R=r^n\),
\(Q_n=nr^{n-1}\). At cuts \(a_n/n\to J/r\) with missing mass
fraction \(\delta_n\to0\), and integer \(k_n/n\to\infty\), the
clipped loss at \(k_n\) and the full loss of that single image, each
divided by \(Q_n\), tend to \(L_p(V)\). This holds for weighted
totals and, at finite total, in weighted \(\ell^1\).
\end{theorem}
\begin{proof}
Disjoint convolution and finite second moments allow
\(a_n=\lfloor nJ/r-n^{2/3}\rfloor\) by Chebyshev. Product followed
by the ray gives \(Q_n L_p(V)\) for the whole variation, hence an
upper bound for both losses. For a lower bound fix integer \(t\ge1\);
place a temporary \emph{output} floor at score \(-tCn\) and keep the
literal image at \(ta_n\). The discrepancy of these two levels is
the loss clipped at \(t(a_n+Cn)\), by purity, and the rational reading
is \(tR[a_n-(a_n+Cn)\delta_n]\). Its difference from the full rational
reading is \(o(Q_n)\) at fixed \(t,C\). To bound the possible increase
of the local value, \((\operatorname{adj}V_0)^{\otimes n}\) clears
the inverse on the basis words by \(|\det V_0|^n\). Take the meet over
the \(R\) basis words, with \(R\) coordinates. For a variance bound
\(v>0\) the integrated tail error is at most
\(R^2tv\,e^{-nc^2/(2v)}/c\), where
\(c=C-\max|\beta_i|-\log_2|\det V_0|>0\).
Choose \(C>|J/r|+1\) with \(c^2/(2v)>2\log r\); at zero variance the
tail vanishes. Since \(k_n\ge t(a_n+Cn)\) eventually, the lower limit
is at least \(F_p(t)\). Send \(t\to\infty\) last. Fatou on finite
sets and the upper bound give convergence of totals; the errors have
one sign, giving the norm assertion. For \(V=(p^a)\) the full power
loss is \(na\), an elementary check on both the normalization and
the nonunit terminal floor.
\end{proof}
The proof of this recovery uses structural products and tails before
any determinant sign. Consequently a universal one-cut determinant
test recovers the filtered sign by applying it on powers, even with
\(o(nr^n)\) errors along an unbounded subsequence (for each fixed
finite prime set). This is the converse used for the full catalogue
of lines below. A vertical, injection-side product has an additional
pure-sum error and is not a consequence of the horizontal calculation.

%% file: sections/height.tex
\section{A single degree for all matrices}\label{sec:height}
Let \(\Phi(M)=\log\max_{j\ge0}\|\bigwedge^j M\|_2\), with the empty
power of norm one. Thus \(\Phi=\sum\log^+\sigma_i\). Define
\(\mathcal S_b(t)=\inf_{q>0}(\Phi(t/q)+b\log q)\). Sorting the
singular values and minimizing a piecewise affine function of
\(\log q\) gives the interpolated prefix in Theorem~\ref{thm:main},
zero at \(b=0\). Let \(E(X)\) be the sum of signed projection indices
when the first coordinate is deleted successively on the current
image. For a tuple of steps \(U=(U_i)\) put
\(c(U)=\frac12\sum_iH_2(\mu U_i)\).

\begin{theorem}[Axis test for a spectral degree]\label{thm:spectral}
Assume generation, pure marks, finite weighted losses, the matrix
laws and locally finite simultaneous renamings of
Section~\ref{sec:language}. The condition
\[
 \lambda(M,\prod U_i)+E(M\prod U_i)\le\Phi(M)+c(U)
               \quad(M\in GL_n(\Q))
\]
is equivalent to existence of a finite invariant height \(h\ge0\),
additive on external sums, \(h(U_i)\le H_2(\mu U_i)/2\), with
\begin{equation}\label{eq:sd}
 h(tS)+h(S\cap\ker t)+\lambda(t,S)\le h(S)+\mathcal S_{\mu(tS)}(t)
\end{equation}
for every rational \(t\). Each arithmetic selection above passes the
axis test.
\end{theorem}
\begin{proof}
First, for an integral basis matrix (nonsingular over \(\Q\)) \(C\)
write \(I_C(X)\) for the successive weighted costs of filling with its
columns after \(X\). In the original coordinates \(I_I(X)=E(X)\):
after filling the prefix its coordinates are free and project away
integrally. For integral nonsingular \(B\) insert the intermediate
subgroup \(L_p(BT_{i-1})+B L_pT_i\) in each changed prefix interval.
The lower interval identifies with the original one by injectivity and
the inverse-image law; the upper contributes the difference of
the two endpoint defects. Thus
\[
 I_{BC}(BX)=I_C(X)+\lambda(B,\top)-\lambda(B,X).
\]
Clearing \(C\) scales its cost by \((n-\mu X)\log a\). Taking
\(B=bM,\ C=aM^{-1}\) integral gives
\[
 A_M(X):=\lambda(M,X)+E(MX)=I_{M^{-1}}(X)+\log|\det M|.
\]
For \(X=\prod U_i,\ u_i=\mu U_i\), the ordered stage on \([I,C]\)
has initial masses \(u_i\). Adjoin default axes last with zero gains,
then send their real scales to zero. Theorem~\ref{thm:prices} gives
\(I_C(X)\le\frac12\log\det(D^2+CC^t)-u\cdot\log D\), where the last
term uses the diagonal entries of any positive diagonal \(D\).
Conjugating with \(M\) bounds \(A_M(X)\) by
\(\frac12\log\det(I+MD^2M^t)-u\cdot\log D\).
Each coefficient in the determinant expansion is a squared wedge
norm, at most \(e^{2\Phi(M)}\). Minimize the resulting sum of
\(\frac12\log(1+e^{2z_i})-u_i z_i\) to obtain \(c(U)\).

It remains to turn the axis tests into \emph{one} function.
On each generated \(S\) set
\[
 F(S)=\sup_{U,M}\{A_M(S\oplus\prod U_i)-\Phi(M)-c(U)\}.
\]
Block tests show superadditivity; the identity gives nonnegativity.
The empty object has value zero by the axis test. Adjoining steps
costs at most \(c(U)\), even in a context. For an injection \(B\)
one has
\[
 F(S\oplus V)\ge F(BS\oplus V)+\lambda(B,S)-\Phi(B).
\]
For invertible \(B\) this is composition in \eqref{eq:cocycle}
and submultiplicativity of exterior norms. Complete a rectangular
injection by a rational basis of its ordinary orthogonal complement
scaled to norm at most one and append zero steps. Now cut \(S\) into
a projection \(P\) and vertical kernel \(K\). Delete the kernel
coordinates first: \eqref{eq:cocycle} telescopes to
\(E(S)=E(K)+E(P)+\lambda(\pi,S)\) in that order. After independent
transforms \(B_1,B_2\) on the two outputs the additional losses are
\(\lambda(B_1,P)+\lambda(B_2,K)\): apply the cocycle to their block
sum and the projection. Optimizing both tests gives
\[
 F(S\oplus V\oplus V')\ge F(P\oplus V)+F(K\oplus V')+\lambda(\pi,S).
\]
These are inequalities of individual finite tests before taking
suprema. Induction by steps, sums, injections and either cut output
gives finite \(c_B\ge0\) with
\(F(V\oplus nB)\le F(V)+nc_B\) for every spectator \(V\);
here and below \(nB\) means external copies. This proves finiteness.

Set \(f(S)=\lim_n F(nS)/n=\sup_n F(nS)/n\). To keep both outputs
together, for a cut of \(Z\) into \(A,B\) put \(g_i=F(A\oplus iZ)\).
Assign \(iZ\) to the projected side and \(A\) to the kernel side.
The cut inequality gives \(g_{i+1}\ge g_i+F(A\oplus B)+\lambda\).
A last cut gives
\(F(LZ)\ge (L-1)F(A\oplus B)+L\lambda\).
Use this with \(Z=n(S\oplus V)\), projecting \(V\) unchanged; divide
by \(Ln\), take \(L\) then \(n\) large. Thus
\(f(S\oplus V)\ge f(P\oplus K\oplus V)+\lambda(\pi,S)\).
Average \(f\) on \(\bigoplus_{g\in H}gS\) divided by \(|H|\)
over increasing finite subgroups \(H\). Cosets and superadditivity
give a directed increasing limit \(f_G\), bounded by \(c_S\).
Replacing summands one at a time preserves every context inequality.
With \(H\) containing a given \(g\), a permutation of summands gives
\(f_G(gS\oplus V)=f_G(S\oplus V)\), even for overlapping labels.

Write a constraint for \(d=-h\) as an arrow \(X\to Y\) with cost \(c\)
meaning \(d(Y)-d(X)\ge c\). Use deletion to the empty object at zero,
adjoining a step at minus its allowance, sums and renamings both ways
at zero, injections at \(\lambda-\Phi\), cuts to the pair at
\(\lambda\). Each arrow is already valid for \(f_G(X\oplus V)-
f_G(Y\oplus V)\) for all spectators. In a formal sum of arrows of
zero total difference replace inputs successively starting with their
sum. The sum of costs is nonpositive. The difference monoid projects
onto the free group on the names: deletion gives each negative
generator, generation gives each positive one. Additive separation
\cite[Lem.~7.18]{P2} gives a real additive \(d\)
obeying every constraint.

For arbitrary \(t\) use the rational orthogonal projector \(P_0\) onto
its ordinary kernel and the injection \(B=(t/q,P_0)^t_{\rm stack}\),
meaning \(x\mapsto(tx/q,P_0x)\), for rational \(q>0\).
Its Gram matrix is \(t^tt/q^2+P_0\), so \(\Phi(B)=\Phi(t/q)\).
Cut onto the first block. On \(S\cap\ker t\) the second block is the
identity, with index zero; the sum of the two indices is
\(\lambda(t/q,S)\). This gives \eqref{eq:sd} by optimizing over \(q\).
Conversely apply \eqref{eq:sd} successively to deletions: all cut
matrix costs are zero but their indices are paid, so \(E(X)\le h(X)\).
Apply it to \(M\) and then the step bound to recover the axis test.
For an integral injection of maximum entry \(B\ge1\), Hadamard gives
\(\Phi(t/B)\le\frac12\log\det(I+tt^t/B^2)
\le\frac12\sum_j\log(1+\#\{i:t_{ji}\ne0\})\).
Thus the spectral bound implies the original injection, step and
cut requirements on this same system; extending \(d=-h\) by zero
off generated spaces gives the admissible degree of \cite[Def.~2.17]{P2}.
\end{proof}

\paragraph{Choice and calibration.}
The family is compact convex in the product of the individual closed
intervals given by generation. Its least height on \(S\) is \(f_G(S)\).
Indeed all feasible \(h\) dominate \(F\) by telescoping, hence dominate
\(f_G\). Add the arrow \(\varnothing\to S\) of cost \(-f_G(S)\).
If \(k\) such arrows completed a positive cycle, the old arrows
would take \(B+kS\) to \(B\) at cost \(c>kf_G(S)\).
Iteration would force \(nc\le nk f_G(S)+c_B\), a contradiction.
The minima for finitely many \(S_i\) are simultaneous exactly when
\(f_G(\bigoplus S_i)=\sum f_G(S_i)\). The greatest height is minus
the supremum of \(c/k\) for old lists of difference \(+k[S]\);
adjoining the reverse arrow proves attainment in the same way.
Pointwise envelopes need not be additive.

If \(B\subseteq\Q^n\) has dimension \(m\), take a saturated integral
basis matrix \(g\). Its index on copies of any generated \(Y\) is
zero by its integral left inverse. For \(R\in GL_m(\Q)\) on these
copies the signed loss is \(\mu(Y)\log|\det R|\) by Smith reduction.
Approximate \((g^tg)^{-1/2}\) by rational \(R\). All positive singular
values of \(gR\) and its rational left pseudoinverse tend to one;
their signed indices on the image are opposite. Squeezing gives
\begin{equation}\label{eq:gramheight}
h(B\odot Y)=m h(Y)+\mu(Y)\log\covol(B\cap\Z^n).
\end{equation}
In particular every spectral height on ordinary coefficient space is
logarithmic primitive covolume. For comparison, on a projection of
rank \(1/2\) with one unit singular value, the matrix allowance in
\cite[Thm.~A9.4]{P5} is \(\log2/2\) with zero step height. Here the
matrix allowance is zero and a half-mass step has allowance
\(\log2/2\). The box-calibrated degree \cite[Thm.~A209.1, Cor.~A209.2]{P5}
uses a row estimate. Brox and collaborators \cite{Brox} obtain exact
cuts with row prices and full initial entropy at their parameter two.
These normalizations cannot be combined by choosing a different
degree in the middle of a proof.

\subsection{Replication on the finite-height domain}\label{sec:copies}
For fixed \(a\), changing \(S\) to \(S'\) changes a marked image length
in an \(a\)-window by at most \(a\partial(S,S')\), by their marked meet.
A clipped defect thus changes by at most \(2a\partial(S,S')\);
full weighted losses, suprema over finite primes and depths, are
lower semicontinuous. Copies preserve these windows even after marking
a rational formula: if \(N_j\) is the literal image length at depth
\(j\) of a map of output rank \(b\), division of its last \(a\) layers
misses \(ab-N_{j+a}+N_j\to0\) by the clipped formula. Projecting the
kernel from \(j+a\) to \(a\) leaves this same excess. In computing an
image of a kernel, first refine the kernel at fixed deeper output
precision, then saturate the image. Each finite calculation is a
difference of two stacked ranks.

For nonnegative amplitudes \(w_i^2=m_i/M,\ \sum w_i^2=1\), further
copy the \(i\)-th block \(m_i\) times to compare it to uniform
\(M\)-fold replication. Disjoint convolution and the flag triangle
inequality bound the error of changing weights by
\(\|F_x\|\sum_i|w_i-w'_i|\), independently of inner multiplicities.
At a nonconstant Gaussian cut, remove a small interval about the cut
and bound the remaining discrepancy by squared flag distance divided
by its squared width. A zero variance score is exactly neutral.
Thus real weights follow by approximation.
For \(D_N=\{d:d\mid(N!)^N\}\) let \(E_N\) use \(d\) copies of weight
\((d|D_N|)^{-1/2}\) for each \(d\). Following a \(q\)-fold uniform
replacement, match the \(d\)-group to the \(qd\)-group; unmatched
squared mass tends to zero by the bound in Section~\ref{sec:arrays}.
Match every occurrence on its block at once.

Following the relaxation method of \cite{Brox}, choose any spectral
\(h_0\) and a free ultrafilter \(\mathcal V\) and put
\[
h_*(S)=\inf_{\partial(X_N,E_NS)\to_{\mathcal V}0}
                     \lim_{\mathcal V} h_0(X_N)
\]
over generated \(X_N\) of the indicated arity. Equivalently use the
supremum over \(j\) of ultralimits of the infima on \(1/j\)-balls:
pick approximants on the largest successful one of the first \(N\)
balls. This ball formula gives lower semicontinuity by shrinking
radii. Generated formulas have uniformly bounded canonical copies
by induction using \eqref{eq:sd}. Apply that inequality on an
approximating sequence, first keep finite prime clips, pass to the
ultralimit and then take their supremum. The signed denominator term
is continuous in the rank. Infimizing on the input proves the same
inequality on the finite domain. Separate approximants and the split
cut give the two directions of additivity. The matching permutation
takes recovering sequences to recovering sequences, proving invariance
under every stated replication. The completion may have height
\(+\infty\); its finite domain contains the generated system and is
closed under its linear operations.

%% file: sections/metric.tex
\section{Real metrics and complementary local prices}\label{sec:metric}
On rational frames set
\(A_S(g^tg)=h(gS)-h(S)+\lambda(g,S)\) and
\(\chi(t,S)=h(tS)+h(K_t)-h(S)+\lambda(t,S)\).
For two frames \(g,l\) the difference is \(\chi(gl^{-1},lS)\).
Applying \eqref{eq:sd} also to its inverse bounds the difference
between the bottom and top \(\mu S\) log singular sums. Equal Gram
forms give equality, and density gives a unique continuous function
on positive real matrices; it is monotone, adds on block sums, and
\[
A_S(cG)=A_S(G)+\tfrac12\mu S\log c,\qquad
A_S(b^tGb)=A_S(b^tb)+A_{bS}(G)\quad(b\in GL_n(\Q)).
\]
Only the metric parameter has been extended to the reals.

\begin{proposition}[Convexity and slopes]\label{thm:metric}
The response is convex along positive-matrix geodesics. On
\(\operatorname{diag}(e^{2z_i})\) it differs by a bounded quantity
from the support function of the base polytope of
\(I\mapsto\mu(\pi_I S)\).
\end{proposition}
\begin{proof}
For projection with image \(P\) and kernel \(K\) factor the metric by
a lower triangular block frame. Its kernel Gram form is \(D=G_{22}\);
the quotient form is \(C=G_{11}-G_{12}D^{-1}G_{21}\).
The cocycle gives
\(A_S(G)-A_P(C)-A_K(D)=\chi(\pi,S)-\chi(\pi,bS)\)
for rational factors \(G=b^tb\). The latter subtracted quantity is
nonpositive; extend the resulting lower bound by continuity. Apply it
on \(S\oplus S\) after the integral change \((u,v)\mapsto(u+v,u)\)
to the transported \(G\oplus H\). Homogeneity gives
\[
A_S(G)+A_S(H)\ge A_S((G+H)/2)+A_S(2(G^{-1}+H^{-1})^{-1}).
\]
Arithmetic and harmonic iteration converges to the geometric
midpoint: for this matrix limit conjugate to \(I\) and a diagonal
form and use constant product and shrinking difference in each
entry. Dyadic subdivision proves geodesic convexity.

For \(f(z)=A_S(\operatorname{diag}(e^{2z_i}))\) the cut lower bound
gives \(f(t1_I)\ge t\mu P+\chi(\pi_I,S)\), \(t\ge0\).
For the upper bound shear \(S\oplus P\) by
\((x,y)\mapsto(y-a\pi_Ix,x)\). Its signed loss is zero for rational
\(a\) by projection onto \(x\) and identity on that kernel.
In the transported identity metric the kernel block is
\(I+a^2\pi_I^t\pi_I\), the quotient block \((1+a^2)^{-1}I\).
The cut lower bound on this split space gives
\(f(t1_I)\le t\mu P\) by approximation to \(a^2=e^{2t}-1\).
Write sorted \(z\) as a common shift plus positive multiples of
prefix indicators. Convexity bounds each increment by its recession
value (write \(x+v=(1-1/t)x/(1-1/t)+tv/t\)).
Successive cuts, retaining the kernel, give the reverse bound with
the sum of their fixed cut constants. The finitely many greedy prefix
slopes are exactly the vertices of the projection polytope.
\end{proof}
Equation~\eqref{eq:gramheight} gives
\(A_B(G)=\frac12\log(\det(B^tGB)/\det(B^tB))\) for ordinary
full column frames \(B\). At \(B=V^t\) its diagonal transform, with
the base Gram volume restored, is \(c_\infty\).

\begin{theorem}[Complementary block comparison]\label{thm:block}
Let \(X=\prod_i X_i\) be generated, \(T=[T_i]\) integral,
\(Y=TX,\ K=X\cap\ker T,\ u_i=\mu X_i,\ b=\mu Y\).
Let \(P\) be the base polytope of \(r(I)=\mu\sum_{i\in I}T_iX_i\).
At an order \(\pi\) let \(x_i^\pi=\mu Y_{\le i}-\mu Y_{<i}\) be
the prefix gain and \(H_\pi=\sum h(X_i\cap T_i^{-1}Y_{<i})\).
Let \(H_\pm(x)\) be the largest, respectively smallest, mean \(H_\pi\)
among distributions of orders with mean \(x^\pi=x\)
(\(H_+\) largest). Put \(D_z=\bigoplus e^{z_i}I\). With
\[
\begin{split}
 f(z)&=\ell_p(L_pY/\sum T_i\tau_{z_i}L_pX_i),\\
 G_K(z)&=\ell_p(L_pK/(L_pK\cap\bigoplus_i\tau_{z_i}L_pX_i)),\\
 c_K(a)&=\inf_z(A_K(D_z^2)-a\cdot z),\quad
 c_T(x)=\inf_z(\mathcal S_b(TD_z)-x\cdot z),
\end{split}
\]
extend the first two functions from \(z\ge0\) by common translation.
For \(b_{p,T}(x)=\sup_z(f(z)-x\cdot z)\) and the usual convex
conjugate \(G_K^*\), one has
\[
\begin{split}
b_{p,T}(x)&=\Lambda_p(T,X)+G_K^*(u-x),\\
\sum_p\log p\,b_{p,T}(x)+H_+(x)
 &\le\lambda(T,X)+h(K)+c_K(u-x)\\
 &\le h(X)-h(Y)+c_T(x).
\end{split}
\]
\end{theorem}
\begin{proof}
After paying the raw loss at zero, the quotient is
\(L_pX/(L_pK+\bigoplus\tau_{z_i}L_pX_i)\). Its size is
\(u\cdot z-G_K(z)\), giving the first equality. Let \(l_i\) be the
cost of inserting block \(i\) after saturating the preceding prefix.
The increasing-gap proof of Section~\ref{sec:prices} works inside
the pure output and shows \(b_{p,T}(x^\pi)=\sum l_i\).
Write \(K_{\le i}\) for the prefix kernel and \(\pi_i\) for its last
projection. The raw prefix defect increases by \(l_i\) less the
old error killed on adjoining \(T_i L_pX_i\). On
\(L_p(X_i\cap T_i^{-1}Y_{<i})\) that killed piece is the quotient by
\(\pi_i L_pK_{\le i}\), by restricted inverse image. Telescoping gives
\(b_{p,T}(x^\pi)=\Lambda_p(T,X)+\sum_i\Lambda_p(\pi_i,K_{\le i})\).
In particular the intercepts are summably bounded on \(P\) and the
complementary projection polytope is \(u-P\) since the \(I\)-projection
of \(K\) has rank \(u(I)-b+r(I^c)\).

Cut \(K\) in reverse order in the metric \(D_z^2\). The Schur bound
adds \((u-x^\pi)\cdot z+H_\pi-h(K)\) and the weighted last-projection
losses. Mix orders, use convexity of each intercept, maximize the
height kept and infimize over \(z\). This gives the first inequality.
For rational positive diagonal scales the cocycle gives
\[
\lambda(TD_w,X)+h(D_w^{-1}K)=
\lambda(T,X)+u\cdot w+h(K)+A_K(D_{-w}^2).
\]
Apply \eqref{eq:sd}, subtract \(x\cdot w\), approximate real
scales and infimize. Alternatively multiply each block by an integer
\(d_i>0\): the ordered costs shift by \(x_i^\pi v_p(d_i)\).
Successive zero-cost matrix cuts on the scaled kernel still pay the
projection losses, then \eqref{eq:sd} on the scaled map gives
\(\sum\log p\,b_{p,T}(x^\pi)+x^\pi\cdot\log d+H_\pi
\le\mathcal S_b(TD_{\log d})+h(X)-h(Y)\).
Take \(d_i\sim Me^{w_i}\), cancel \(b\log M\), mix and optimize.
This second proof of the outer comparison does not use real metric
convexity. In one block it is precisely \eqref{eq:sd}.
\end{proof}
For \(T=(p,1)\) on two full inputs the raw loss vanishes. In the order
\(p,1\) the greedy intercept is one at \(p\): projection of its
kernel \((1,-p)\) onto the last coordinate pays it. The opposite order
pays zero. Dropping the projected kernel loses the entire first cost.

%% file: sections/returns.tex
\section{Reading all depths with a single prime return}\label{sec:returns}
Two graphs can have the same real Gram matrix without having the same
primitive domain. Let \(t|S\) be integral and let \(e=(1,0,0,0,0)^t\).
For a unit column \(v\) write \(G_v=\{(x,v\otimes tx):x\in S\}\).
Choose \(a=(1,*)^t\) of squared norm \(q^2\) by four squares, \(v=a/q\).
The reflection in \(e-v\) (identity if \(v=e\)) sends \(e\) to \(v\).
For any rational orthogonal \(O\), applying \eqref{eq:sd} to \(O\)
and its inverse gives \(h(OS)-h(S)=-\lambda(O,S)\).
Project both graphs onto \(x\). The first projection on \(G_e\) has
index zero. On \(G_v\) the integral equations \(qy_i=a_itx\) give
precisely the projected domain \(\mathcal L_q=\{x\in\widehat S:
tx\in qE^r\}\). For general primitive \(a\) use a B\'ezout row \(ca=1\):
the equations \(y=acy,\ tx=qcy\) give the same conclusion.
The composite with the isometry is the original projection, injective
on the graph. Consequently
\begin{equation}\label{eq:graph}
h(G_v)-h(G_e)=\ell(\widehat S/\mathcal L_q)
  =\sum_{p\mid q}(\log p)N_{p,v_p(q)}(t,S),\qquad
N_{p,k}=\ell_p((tL_pS+p^ko_p^r)/p^ko_p^r).
\end{equation}
The same proof works for a generated integral circuit that preserves
floors and has its literal action as marked graph: complementary
projection gates are solved integrally with zero vertical kernel.
In ordinary Euclidean space both volume expansions are
\(\sqrt{\det(I+(t|S)^*(t|S))}\); only the primitive domain changes.
For \(q=4,\ t=(2,0)\) on the plane the squared covolumes are 5 and
20 and the gain is \(\log2\).

\begin{theorem}[Fixed prime isometry]\label{thm:return}
For every prime one \(U_p\in SO_5(\Z[1/p])\), applied to each output
block of \(G_e\), satisfies
\[
 h(U_p^kG_e)-h(G_e)=(\log p)N_{p,k}(t,S),\qquad
 k\mu(tS)-N_{p,k}=d_p(t,S;k)\uparrow\Lambda_p(t,S).
\]
One fixed row on the residue of the preceding graph gives the
successive difference \(N_{p,k}-N_{p,k-1}\).
\end{theorem}
\begin{proof}
Choose \(w=(1,*)\) of squared norm \(2p\). For odd \(p\) let \(P\)
negate the first coordinate; at 2 take \(w=(1,1,1,1,0)^t\) and
interchange the last two coordinates. Put \(U_p=(I-ww^t/p)P\).
Both factors are orthogonal with determinant \(-1\). Modulo \(p\),
\(A=pU_p=-ww^tP\), where \(w^tPe=\pm1\) and \(w^tPw\) is
\(2p-2\) at odd primes and 3 at two. Thus \(A^ke\ne0\bmod p\).
Its squared norm is \(p^{2k}\), so it is primitive. The signed
permutation matters: the reflection alone squares to identity,
and the odd-prime sign flip kills the rank-one square at two.
The least local elementary order of \(U_p^k\) is \(-k\).
At \(k=1\) the reduction of \(pU_p\) has rank one, and orthogonality
gives symmetric elementary orders. By Cauchy--Binet the second
exterior power at the \(k\)-th iterate has orders at least \(-k\).
The five orders are therefore \((-k,0,0,0,k)\). Four Euclidean entries
cannot give primitive numerators of squared norm \(q^2\) for \(4\mid q\):
the squares modulo eight force them all even.

Apply \eqref{eq:graph} with the primitive numerator \(A^ke\). With
\(X_k=\{x\in L_pS:tx\in p^ko_p^r\}\), the row \(w^tP\) on the
preceding output equals a \(p\)-unit times \(p^{1-k}tx\) there.
Its first-band image has length \(\ell_p(X_{k-1}/X_k)\).
This proves the difference formula and the second identity follows
from the clipped defect. Thus \(N_{p,k}/k\to\mu(tS)\); the shortfall
from this limiting line recovers the entire local loss.
\end{proof}
\begin{figure}[ht]\centering
\begin{tikzpicture}[>=Stealth,x=.72cm,y=.52cm,font=\small]
\draw[->] (0,0)--(7.3,0) node[right]{\(k\)};
\draw[->] (0,0)--(0,5.3) node[above]{\(N_{p,k}\)};
\draw[gray,densely dotted] (0,0)--(4.8,4.8);
\draw[ink,thick] (0,0)--(2,0)--(7,5);
\draw[sea,thick,dashed] (2,0)--(7,2.5);
\foreach \k in {1,...,7}{\fill[ink] (\k,{max(0,\k-2)}) circle(1.4pt);}
\node at (5.4,4.5){\(u=1\)}; \node[sea] at (6.2,1.25){\(u=1/2\)};
\begin{scope}[xshift=8.5cm,yshift=.2cm]
\node(a) at (0,4){\(\mathcal L_1\)};\node(b) at (-1.4,2){\(\mathcal L_2\)};
\node(c) at (1.4,2){\(\mathcal L_3\)};\node(d) at (0,0){\(\mathcal L_6\)};
\draw[->] (b)--(a); \draw[->] (c)--(a); \draw[->] (d)--(b); \draw[->] (d)--(c);
\end{scope}
\end{tikzpicture}
\caption{Left: the graph of multiplication by \(p^2\) on a step
of mass \(u\) gives \(u(k-2)_+\). Right: intersection takes the
least common multiple of two denominators, sum their greatest
common divisor.}\label{fig:returns}
\end{figure}

For finitely many primes take the coefficient frame
\(\bigotimes_{p\in F}\Q^5\) with unit vector \(\bigotimes e\), included
by tensoring with \(e\) when a factor is added. The \(p\)-operators on
different factors commute; \(U_m=\prod U_p^{v_p(m)}\) is well defined
on the directed union, with every measurement in finite arity. The
tensor numerator has content one, so \eqref{eq:graph} applies at every
\(m\). In particular \(\mu(tS)\log(j!)-(h(G_{j!})-h(G_e))\)
increases to the total weighted loss. The domains at \(a,b\) are
nested primewise, proving the gcd and lcm assertions in the figure.

There is a finite-frame obstruction. Commuting isometries of a positive
rational form are simultaneously diagonalizable over \(\mathbb C\).
Their finite-dimensional commutative rational matrix algebra has a
finite generating subfamily. Diagonalize it over \emph{one} finite
Galois field. For complex conjugation \(c\) there, every eigenvalue of
every operator satisfies \(c\alpha=\alpha^{-1}\). Chebotarev
\cite{Cheb} gives positive density of primes admitting a place with
Frobenius \(c\). At each such place \(v(\alpha)=v(c\alpha)=-v(\alpha)\).
Exclude the finitely many denominators of the fixed diagonalizing basis
and its inverse. Every operator is integral with integral inverse at
all remaining such primes. A proposed \(p\)-operator already integral
with inverse away from \(p\) then has zero gain, whereas a unit input
requires \(\log p\).

\subsection{Five coordinates also suffice with varying edges}\label{sec:five}
For any rational orthogonal \(R\), \(M=aR\) integral, one has
\[
h(RS)-h(S)=\sum_{p\mid a}\log p\,
   (N_{p,2k}(M,S)-k\mu S),\qquad k=v_p(a).
\]
Indeed \(M^t L_p(RS)\subseteq L_pS\), hence the image contains
\(a^2L_p(RS)\). Its full loss is \(2k\mu S-N_{p,2k}\) and denominator
clearing subtracts \(k\mu S\). For \(R=U_p^k\) the extreme Smith
factors of \(p^kR\) are \(1,p^{2k}\). In a right Smith basis the
lines on \(v_5\) and \(v_5+p^{2k-1}v_1\) have equal image lengths
through \(2k-1\) but different ones at \(2k\). Thus the depth is
sharp given just this sequence of lengths and the rank.

In dimension \(d\le5\), prescribe finitely many \(R_p\in SO_d(\Q_p)\),
identity elsewhere. The lattice
\(L=\Q^d\cap\prod_pR_p^{-1}\Z_p^d\) has exactly those localizations
by CRT between \(D\Z^d\) and \(D^{-1}\Z^d\) for a common \(D\).
It is integral unimodular. If its shortest squared length is \(b\),
projection away from a shortest primitive vector has minimum squared
length at least \(3b/4\), by lifting within half a vector.
Induction gives \(1\ge b^d(3/4)^{d(d-1)/2}\), hence
\(b\le(4/3)^{(d-1)/2}<2\). Split off the integral unit vector and
repeat. An oriented orthonormal basis thus gives \(g\in SO_d(\Q)\)
with \(gR_p^{-1}\) integral at \(p\), unique up to a left oriented
signed permutation. With \(R_p=U_p^{v_p(m)}\) choose \(g_m\) this way,
using \(g_1=I\). Then \(a_m=mg_me\) is primitive by the local
comparison. For \(m\mid n\), the edge \(g_ng_m^{-1}\) is locally
the indicated prime power between integral isometries. Products on
all paths telescope as matrices. For an edge \(m\to mp\) its
denominator is exactly \(p\), but its matrix can depend on \(m\).
Taking \(c_ma_m=1\), the same integral row \(c_m\) on level \(m\)
reads \(tx/m\bmod p\) at any \(p\); its increment is measured on
\(\mathcal L_m/\mathcal L_{mp}\). This finite construction respects
the obstruction precisely because the edges depend on their source.

\subsection{An order-only inverse}\label{sec:boolean}
Fix the contrast of two equally weighted binary directions at cut zero
and its opposite. Their clean complementary marks define a projection
\(e\) onto the first along the second. Use its entire word orbit,
complementation under interchange and commutation on disjoint supports.
Ask only which of two sums of paired graphs has greater height,
allowing reversal of pairs and simultaneous transport of names.
Compare \(m\) copies of a \(p^k\) experiment with \(l\) reversed
copies for \(t=1,q=p\) on the full unit. The difference is
\((mN_{p,k}-l)\log p\). The Boolean answers give its rational cut.
They do not require the separate graph heights, and refer to one
persistent height. Even at a pointwise extreme use the single block
isometry: its gain is independent of the height attaining the extreme.

An equivalent table has a single global colength \(W(C)\) on each
presented matrix of \(0,\pm1,\pm e_g\), with at most three nonzeros
in any row \emph{and column}, and a printed certificate \(CD=mI_r\)
in the free integral algebra. Given an arbitrary matrix \(A\) of
orbit polynomials, expand \([A,p^kI_r]\) into a circuit of fresh
copy, negation, addition and left-projection gates. Add rows
``output minus defining expression'' and a final row per requested
value. Split fan-out by binary copy trees. Triangular elimination
adds only identity blocks, preserving colength and the free-algebra
certificate. Its global colength is \((rk-N_{p,k}(A))\log p\).
Conversely the promise gives
\(W(C)=\sum_{p\mid m}\log p\,(r v_p(m)-N_{p,v_p(m)}(C))\).
This proves both directions for the sparse observations.

The common slope yields the rational matrix rank at any one prime.
A stacked gate on \(\binom HB\) minus that on \(H\) measures
\(B(\ker H)\) in its stated band. Disjoint powers with all floors
recover shifted real depths: round each total word depth once; after
division by \(n\) the error is at most \(1/n\) per row. For a rational
image subsequently marked, the error at depth \(l\) is bounded by
\[
 d_p(H;m+j+l)-d_p(H;m)+
 d_p(B|_{\ker H};j+l)-d_p(B|_{\ker H};j),
\]
where the suppressed sources are the step product and its kernel.
Take \(m\to\infty\) before \(j\to\infty\), as in the copying proof.
For an integral formula project its pure kernel \emph{literally}.
Join and directed differences then test equality and inclusion.
Substitution of names descends through zero distance and extends by
density to the least completion on each support. Every realization
receives the unique name-preserving isometry onto its generated
part. This recovers the graphs, support functor, lengths, canonical
residue extension and feasible height family. Under the clean pair,
copy and approximation hypotheses, \cite[Thm.~A13.7]{P5} recovers
all mixed-alphabet numbers even from the binary-only orbit: numerical
reconstruction need not generate a nonbinary step in its original
position using binary-only words.

For arbitrary proposed records there is an admission test, rather than
an assumption that every order is attained. Require cuts defining
numbers in \([0,rk]\), recompute every supplied comparison by
\eqref{eq:graph}, impose zero, block addition, product contraction,
triangular lower bounds, transports, depth zero, \(N_k(1)=k\),
\(N_k(pA)=N_{k-1}(A)\), named relations and common slopes.
Impose the horizontal product including floors. On tags \(P_q\)
of depth \(q\in[0,1]\cap\bigcup_a\varphi(p^a)^{-1}\Z\) and
complementary tags \(U^\pm\), require forward substitution contraction,
\(|P_q|=k-q,\ P_1=pP_0,\ |p^iP_0|=k-i\).
Complementary tags split the whole and every floor. In depth \(k+1\)
the length of \(V\prod\lambda_i[h]+P_{k+h}^r\) minus \(r(1-h)\)
must equal the original tagged depth-\(k\) length, for \(h=0\)
and \(1/\varphi(p^a)\), translating floors and intersecting
complementary tags with \(P_h\). Recompute the original operator
ranks by the gates. The field coherence tests require Cauchy unary
words with Gaussian marginals and the designated contrast, compatible
distances and disjoint addition with matching mixed first moments
on reductions, disjoint multiplication of unary word intersections,
two- and three-fold replacement with arbitrary fresh exterior fixed,
and the residue pair laws also on overlapping incompatible labels.
Include the full fixed-window copy test. The recognition and gluing
theorems \cite[Thms.~A13.1, A13.7, A205.1, A206.2 and Props.~A13.8--9]{P5} then give
the marked realization; impose the half-entropy inequalities on the
reconstructed tests to recognize the sharp class.

As a separate application, let a named finite free commutative unital
\(\Z\)-algebra of rank \(d>0\) be given by generators and multiplication
probes. At one prime test all integer combinations of monomials of
degree at most \(d\). No gain at every depth means multiplication by
that combination is zero, equivalently the element is zero by the
unit. Modulo any prime the spans in successive degrees grow strictly
until full: a stationary span is invariant under all generators.
Thus degree \(\le d-1\) spans integrally, by finite generation of
the cokernel. Reduce degree \(d\) via the detected relations and
induct. This identifies the algebra with its nilpotents and named
arrows \cite[Thm.~A194.1]{P5}; the data do not give a uniform stopping
depth.

Note finally the distinction between a recorded embedded return
sublattice and its scalar length. For an injective endomorphism \(A\)
of \(D_p\), applying \eqref{eq:graph} directly to \(A\) forms the
congruence kernel \(\{x\in D_p:Ax\in p^k D_p\}\), which need not equal
\(A^k D_p\) (for \(A=\operatorname{diag}(p,1)\) at \(k=1\), these are
\(\Z_p\oplus p\Z_p\) and \(p\Z_p\oplus\Z_p\), of equal index). Under
height one (\(pD_p\subset AD_p\)), one instead uses the construction of
Section~\ref{sec:pencil}: apply \eqref{eq:graph} to an integral lift
\(t_{p,k}\) of \(p^k A^{-k}\bmod p^k\), retaining the congruence domain
\(\{x\in D_p:t_{p,k}x\in p^k D_p\}=A^k D_p\) to recover its embedded
position \(L_k=A^k D_p\), while a scalar height gain alone records only
its index. Neither unoriented indices nor the full embedded chain alone
recovers the incoming matrix \(A\); Proposition~\ref{prop:oneline} in
Section~\ref{sec:pencil} computes the exact stabilizer ambiguity of
\((L_k)_{k\ge 0}\) and proves that retaining one marked incoming lift
line over fixed ends recovers the ground Frobenius matrix uniquely.

%% file: sections/geometry.tex
\section{Two catalogues of arithmetic lines}\label{sec:lines}
For a full stage with \(m\) slots and default axes, keep the zero grade
and the triples \(\theta=(n,s,a)\), \(n,s\ge1,\ 0\le a_i\le n\)
integral, \(\sum a_i=nr,\ \operatorname{dist}_1(a,nP)\le s\). Put
\[
\omega_p(\theta)=\left[\sup_z(n f_p(z)-a\cdot z-
s(1+\|z\|_\infty))\right]_+,\quad g_\theta=\prod_p p^{\lceil\omega_p\rceil}.
\]
For any \(x\) in the allowance \(\|nx-a\|_1\le s\),
\(\lceil\omega_p\rceil\le n b_p(x)\), since \(s\ge1\).
Summable ordered majorants give a finite integer. Keep grade presence:
an absent grade is different from a present unit ideal.

Among unimodular full-slot basis incidences \(\alpha\) take \(C_\theta\)
to be the least of \(n\max c_\infty(x)\) on the allowance with
\(x_i=\alpha_i\) whenever \(a_i=n\alpha_i\).
These constrained sets are nonempty: minimize the deviations on
the required coordinates, and transfer mass along a tight-set
exchange toward the reference, without increasing distance. More
explicitly, the smallest tight set containing a deficient required
one contains an excessive coordinate since \(\alpha\) is feasible;
for an excessive required zero use the complement of the largest
tight set missing it. Take \(C_0=0,\ g_0=1\). With a reference \(\beta\)
let \(l=\|a-n\beta\|_1/2\), \(S_0=(0,1,0)\).

\begin{theorem}[Nefness and the inverse]\label{thm:nef}
The algebra \(\bigoplus_\theta g_\theta\Z X^\theta\) is normal.
There are compatible modifications of \(\mathbb P^1_\Z\) carrying
lines \(L_{j,\theta}\) whose least normalized horizontal degree is
\(j(C_\theta-\log g_\theta)\). At a full stage, all-margin comparison
is equivalent to nefness at \(j=1\), generation by small sections
for every \(j\), and existence of small nonzero coefficient vectors
in every present grade. Over the structural product class the entire
catalogue tests the universal filtered determinant sign.
\end{theorem}
\begin{proof}
The grade conditions are saturated on integer points of their cone.
The unrounded coefficient conditions are homogeneous valuation
half-spaces (test each \(z\) and each prime); intersect with integer
coefficients to account for the ceilings. Checking on a finite cone
containing the exponents of an integral equation proves normality
without a finite generation premise \cite[Thm.~E]{P5}.
On the affine chart principalize
\((g_{\theta+2iS_0}^{\,j}u^i:0\le i\le l)\); twist its invertible
image by \(l\infty\). For a finite list use the closure of the common
generic graph of the blowups, and dominate it on enlargement.
Give degree-\(l\) forms the norm \(e^{-jC_\theta}|F(U,W)|/
\max(|U|,|W|)^l\). Its weight is subharmonic. The indicated
monomials generate, their successive coefficients divide the first,
and vertical degrees are nonnegative. At horizontal points global
generation bounds the normalized degree below by
\(j(C_\theta-\log g_\theta)\). At lifted zero the constant generator
has exactly norm \(g_\theta^j e^{-jC_\theta}\); hence equality.
The section and nef assertions follow from this minimum or from the
least nonzero coefficient. Conversely round \(nx\) preserving the
total, with \(s=m+1\) fixed. Testing each fixed \(z\) in the formula
and using its upper bound gives \(v_p(g_{\theta_n})/n\to b_p(x)\).
The caps converge after division to \(c_\infty(x)\) by continuity
and shrinking allowances. Fatou gives all margins. The whole-catalogue
converse now uses Theorem~\ref{thm:power}, not just one stage.
\end{proof}
On replacing primes by independent variables \(T_p\), the powers
\(T_p\mapsto T_p^b,\ u\mapsto u^b\) have the Frobenius congruence for
prime \(b\). Specialization \(T_p\mapsto p^j\) compares \(j,jb\).
At zero the index at fixed grade is \(g_\theta^{j(b-1)}\), while
at multiplied grade it is \((g_\theta^b/g_{b\theta})^j\).
The latter comparison is regular and isometric at infinity, the former
may have a pole there; the map need not return on a fixed charged
model \cite[Thm.~10.2, Prop.~10.4]{P5}.

\paragraph{The spectral catalogue.}
For the blocks of Theorem~\ref{thm:block} instead use
\(C(x)=h(X)-h(Y)+c_T(x)-H_-(x)\). The \emph{lower} convex envelope
of incoming kernel heights is subtracted to preserve concavity.
Even before imposing \eqref{eq:sd}, \(0\le c_T(x)\le\mathcal S_b(T)\)
on \(P\): order the block weights and choose independent scalar columns
greedily through \(\lfloor b\rfloor,\lceil b\rceil\); nonzero integral
wedges have norm at least one. Interpolate between the two sizes.
Allow \(0\le a_i\le n n_i\) for block arity \(n_i\), distance
\(\le s\) as before, but no condition on \(\sum a_i\). For example
one nondegenerate Gaussian step can have irrational mass \(b\);
imposing an integral \(nb\) would lose all its positive grades.
Take \(C_\theta=n\max_{\|nx-a\|_1\le s} C(x)\) on \(P\).
Choose integer \(q>\sup_{p,x} b_{p,T}(x)\), twist \(nq\), and
principalize \((g_{\theta+iS_0}^ju^i:0\le i\le nq)\) with the
same maximum norm at this new twist and cap. The last coefficient
is one. The same ceiling, generating-section and zero-section proofs
give the minimum degree. Round down \(nx\) with \(s=m+1\) to invert,
using upper semicontinuity. For a finite nonnegative additive
candidate satisfying the step and symmetry laws, nefness of this
entire catalogue is equivalent to \eqref{eq:sd}: the forward sign
uses Theorem~\ref{thm:block}, and the converse uses a single block,
where \(H_-=h(K)\). Neither line construction is the stable surface
of the curve application.

\begin{figure}[ht]\centering
\begin{tikzpicture}[>=Stealth,font=\small,align=center]
\node (l) at (0,0){Literal joins\\in prime windows};
\node (a) at (6.8,0){Real Gram response\\in a varying metric};
\node (b) at (3.4,-1.25){Comparison at a fixed margin};
\node (c) at (0,-2.6){Full-stage lines\\with default axes};
\node (d) at (6.8,-2.6){Block lines\\with kernel height};
\draw[->] (l)--(b);\draw[->] (a)--(b);
\draw[->] (b)--(c);\draw[->] (b)--(d);
\end{tikzpicture}
\caption{Inverting the first catalogue recovers the filtered sign
under the product hypotheses. The second tests the spectral inequality
on all generated block maps, including fractional output rank.}
\end{figure}

\subsection{Calibrating the sequence-field degree}\label{sec:sequence}
In a rational ultrapower at a free ultrafilter and scale \(H_i\to\infty\)
let \(K,k\) be the fields of height respectively \(O(H_i),o(H_i)\).
In \(K\) take \(A\) with \(\log\operatorname{den}=o(H_i)\), and \(O\)
with \(\lambda_*=\lim\log|x_i|/H_i\le0\), including zero.
Then \(A\) is B\'ezout, \(A^\times=k^\times,\ A\cap O=k,\ A+O=K\).
The height-scale construction has antecedents in globally valued
fields \cite{GVF}; the two-ring comparisons used here are those
of \cite[\S\S2,10--11]{P1}. In the intersection \(G^\bullet\) of
the endpoint complexes of relative forms in the field, there is an
exact sequence through the middle
\[
0\longrightarrow\R\otimes_\Q k\xrightarrow{c}H^2(G^\bullet)
\longrightarrow H^2_{\rm dR}(K/k).
\]
Products of two kernel classes vanish. For a logarithmic primitive
of residue \(\sum a_j\otimes s_j\), its differentiated class is
\(c(\sum s_j\otimes\operatorname{tr}(a_j))\), using the
degree-normalized trace of the relative algebraic residue extension.
At scale \(i\) use finite frame \(g_\theta^i\) and norm frame
\(\lceil e^{i|C_\theta|}\rceil^{\operatorname{sgn}C_\theta}\).
The degree, difference of their log sizes, is \(C_\theta-\log g_\theta\).
Grade presence recovers \(P\) by limits \(a/n,\ s/n\to0\) and hence
the caps. The curvature \(c((C_\theta-\log g_\theta)\otimes1)\)
therefore recovers the ideal; its image in field cohomology alone
would be zero. Alternatively use all rational shifts of the section
test or the whole shifted volume at a known index, including the
zero-twist case \cite[Thm.~E, \S12]{P5}. Recover \(f_p\) by duality;
giving defaults shift \(k\) makes \(rk-f_p(z,k\mathbf1)\) the other
columns' image length. Section~\ref{sec:boolean} now recovers the
categories and the set of possible degrees.

For controlled sequences use bounded expression shapes, coefficients
of height \(O(H_i)\), and integral representatives within \(O(H_i)\)
weighted length of their marks. Clear denominators before dividing
indices by \(H_i\). If endpoint frames are \(g,h\), the induced degree
is \(d^*(h^{-1}S)-\delta(h^{-1}g,g^{-1}S)\), with starred degree and
signed index the normalized limits. On \(B\odot Y\) this becomes
\((\dim B)d^*(Y)+\mu^*(Y)\deg\mathcal B\) for the induced lattice
pair. Modulo zero-support objects of zero normalized length, a
coefficient matrix lifts uniquely exactly over \(A\)
\cite[\S\S12--14]{P5}. At growing bit count its four-step construction
with \(p^{\lfloor cH_i/\log p\rfloor}\) has length \(c/2>0\) although
all moderate scalar quotient readings tend to zero. Bounded shape and
the endpoint corrections cannot be discarded.

\section{Changing the observation}\label{sec:inverse}
\subsection{Three labels before and after framing}
Let \(U,V,W\) be saturated in \(\Z^d\) with all pair sums saturated.
Over a DVR, besides the eight Boolean membership lines and the
ordinary triangle there are line blocks
\(\langle e_1\rangle,\langle e_2\rangle,\langle e_1+e_2+\pi^j e_3\rangle\)
and their dual plane blocks, \(j>0\). Write \(\alpha(k)\) for the
triple intersection excess in the \(k\)-window and \(\zeta(k)\) for
the triple sum deficit, relative to \(k\) times the generic masses,
in units \(1/d\). In the displayed block the pair minors are units.
Eliminating the first two columns leaves multiplication by \(\pi^j\);
thus \(d\zeta(k)=\min(k,j),\ \alpha=0\). In its dual the remaining
kernel equation is \(\pi^jx_3=0\), giving \(d\alpha(k)=\min(k,j)\)
and \(\zeta=0\). The local normal form \cite[Thm.~3.2]{P4}
then recovers the multiplicities by negative second differences.
For example the three lines with third generator \(e_1+e_2+12e_3\)
have three generic singleton labels. At two \(3\zeta(k)=1,2,2,\ldots\);
at three it is \(1,1,\ldots\); elsewhere it vanishes. There is
respectively one line block of depth two, one of depth one, or three
independent singleton lines, with no plane or triangle blocks.

In general subtract the line blocks from the singleton counts and
plane blocks from the pair counts. For normalized field dimensions
write \(a=\mu(U\cap V\cap W), z=\mu(U+V+W), b_i=\mu(U_j\cap U_k)\),
\(c_i=z-\mu(U_j+U_k)\). The uncorrected field masses for empty,
triple, singleton and pair are \(1-z,a,c_i,b_i-a\). The triangle
mass is \(t=\sum\mu U_i-\sum b_i+a-z\). In the incidence experiment
of the introduction release the \(W\)-edges in reverse order, then
the \(V\)-edges in reverse order except \(V_0\), then the remaining
axes. For \(b=\min(k,v_p N)\) the only possible losses are
\(\alpha(k),\,tb+\zeta(b),\,\zeta(v_pN+k)-\zeta(v_pN)\);
the completed sum is \(\alpha_p+\zeta_p+t v_p N\)
\cite[Thm.~6.1]{P4}. These formulas extend numerically to
generated unary triples with clean pairs, using the depth measures,
without an internal DVR basis decomposition \cite[\S23]{P5}.

On two copy axes \(e,f\), the six-slot design
\((e,U),(f,V),(e+f,W),(f,U),(e,H),(f,H)\) and the five-slot design
\((e,U),(f,V),(e+f,W),(e+2f,H),(f,H)\), \(H=\Z^d\), detect agreement
of all homogeneous outputs from the aligned size \(2d\), allowance-one
table including grade presence. For \(d\ge3\) these counts are optimal
among universally spanning fixed two-row designs, respectively totally
unimodular and unrestricted \cite[Thms.~4.1, 4.3]{P4}.
The gcd \(D(y)\) of feasible basis determinants is recovered by adjacent
counts; with the next scale it is the ideal quotient
\((G_3(y)\Z:G_2(y)\Z)\). Size \(d\) need not suffice.

All local types still miss global equivalence: the ordered lines on
\(e_1,e_2,e_1+b e_2+m e_3\), \((b,m)=1,\ m>2\), are globally
equivalent precisely for \(b'\equiv\pm b\bmod m\) at fixed \(m\).
The stabilizer of the first two lines has sign diagonals on their
axes and an arbitrary integral shear in the third column; this gives
the congruence and its converse, whereas local units remove \(b\).
Supply now a fixed \emph{internal} frame, and let \(V_A\) be squared
covolume of \(AU\), obtainable by \eqref{eq:gramheight}. For the
projector \(P\) onto one known-rank label, the rank-two determinant
lemma on an orthonormal basis gives
\[
 V_{I+te_ie_j^t}/V_I=1+2tP_{ij}
+t^2\{P_{jj}(1-P_{ii})+P_{ij}^2\}.
\]
Measure the identity, one oriented shear on each pair and its reverse
on a spanning tree. At \(t=1\) reversal gives diagonal difference
\(P_{jj}-P_{ii}\); the trace fixes the diagonal. Writing \(R_{ij}\)
for the ratio, \(P_{ij}=-1+\sqrt{R_{ij}-P_{jj}(1-P_{ii})}\) since
\(2P-I\) is orthogonal. Then \(U=\ker(I-P)\cap\Z^d\).
This uses \(d(d+1)/2\) fixed readings per label. If \(\covol U\le B\),
all squared volumes are integers at most \(4B^2\) (the shear has
only one singular value above one). Errors in log covolume less than
\(\frac12\log(1+1/(8B^2))\) allow rounding every reading exactly.

\subsection{Joint laws on a fixed catalogue}\label{sec:laws}
Fix \(p,H\), the mixed alphabet, filters and a countable preparation
language closed under rational offsets, levels, disjoint copies, full
products and separate perturbations of column groups. On each fixed
raw projection matrix require a uniform \emph{mean} full defect bound
\(C(B)/\log p\). Let \(F(A)\) denote the random row-normalized scalar
score and \(T_k(B)\) the unnormalized random window table. Then on the
closed convex hull of attained joint laws each of the following
determines the joint law by an affine homeomorphism:
\[
 \operatorname{law}F,\qquad (\mathbb E F(A))_A,\qquad
 (\mathbb E T_k(B))_{k,B},\qquad\operatorname{law}T .
\]
The means are \(\Delta_p(A)/r_A,\ N_{p,k}(B)\). The integer table
is almost surely extreme in the compact space defined by the rank,
transport, depth and full-floor product laws; its extreme boundary
is closed and each point has a unique representing probability there
\cite[Thm.~F]{P5}.

For clarity, the extra input needed for the direct realization is
at \emph{fixed width}. On the sites in Section~\ref{sec:direct} first
take the \(j\)-limit for arbitrarily many fresh blocks; unused blocks
have zero centred value. On block sums \(F_L\) is the normalized
soft sum \(L\log(\sum r_i e^{F_i/L}/\sum r_i)\). On unions of
columns it is bounded by the unnormalized soft sum. Integral
substitution and deletion of an upper triangular block survive after
the finite column tags are relayed at cost \(O(b_j)\).
The two-copy pivot therefore bounds
\(e^{F_L(x\vee y)/L}+e^{F_L(x\wedge y)/L}\) by
\(e^{F_L(x)/L}+e^{F_L(y)/L}\), giving submodularity. Use \(N\) disjoint
copies of each factor. At a derivative \(a\) choose \(\xi>0\) so a
one-factor tilt costs at most \(\xi(a+\epsilon/2)\).
Raise words with empirical fraction at least \(a+\epsilon\) by
\(c=N\xi\epsilon/4\). Compared with the full product tilted by \(\xi\)
and translated down, their contribution lies below the old score
by \(c\). Hence their subgradient mass is at most
\(L\log(1+e^{-c/L})/c\). The opposite tilt handles the lower tail.
Taking \(N\) large at fixed \(L\) and averaging positions yields
products of marginal derivatives on one sample. Pad nonspanning
groups first; at ties approach by differentiability and use compactness
of the marginal simplices. These closed supporting inequalities
pass through the width limit. A direct table is a barycentre of
cluster tables; use its representing law, not the barycentre as an
extreme sample. On common refinements, the difference between two
matched preparations is bounded by their two nonnegative gains on
the union. Both expectations tend to zero, giving almost-sure
matching in the joint limit.

Integrating corner secants on finite grids reads mixed moments of
one scalar table. Clip to bounded grids first, then remove marginal
tails; polynomial approximation on compact boxes determines each
finite-dimensional law. Stacked gates and the two successive
kernel limits of Section~\ref{sec:boolean} transfer lengths; their
fixed-matrix mean bounds control the approximation. This supplies the
hypotheses for the extreme-table and measurable inverse arguments of
\cite[\S26]{P5} on these direct laws and on the ordered mixtures.
The two Borel conversions are inverse on common conull sets. On actual
families the whole aggregate \(\sum_q\log q\,(J-\Delta_q)\) suffices:
use two output floors and multiply by \(p^k\); subtraction cancels
all other primes. The fixed-depth tilt estimate at the end of
Section~\ref{sec:direct} isolates the steps.

\paragraph{A different inverse before taking balanced limits.}
At unit tensor price let \(D_S(U)\) be the sum of the expected losses
on \(U\boxplus_S 1\) tagged on every site of width \(w>0\), with
no extra \(\log p\). For primitive integral \(U\) put
\(L=w\log(\#\text{entries}), a_n(t)=\lceil nt/\log p\rceil\),
\(0\le t\le L\). Then
\[
\frac{D_S(p^{a_n(L)}U^{\otimes n})-D_S(p^{a_n(t)}U^{\otimes n})}{n}
\longrightarrow \mathbb E(P_p(U)-t)_+ .
\]
All other prime and geometric terms cancel. Each local tagged price
is \(\phi_w(s)=w\log(1+e^{s/w})\); it differs from \(s_+\) by at
most \(w\log2\). A \(p\)-unit entry and the sum bound give
\(0\le P_p(U)\le L\). Thus the absolute error is at most
\(2(w\log2+\log p)/n\), plus the total measurement error divided by
\(n\). Right derivatives recover the tail including its jumps.
Products with all nonnegative multiplicities give Laplace moments
of finite lists on a common sample; polynomials in \(e^{-P}\) are
dense on the compact box. Restore rational scalars and use a countable
grid of labelled placements and wire continuity. Dilation reads
\(H(T)=\lim_j\mathbb E P_p(T;jy)/j\) from the uniform budget.
For a fixed algebraic extension of \(H\) the stabilizer-invariant
lift of a given rational law is unique: take powers before integral
trace encoding on a Galois field. Division by the power tends to
the maximum over conjugates; all products recover orbit supports.
Including all conjugates makes their coordinate sum fixed, so
nonnegative supporting directions suffice. Equal-norm orbit points
are exposed by their own inner products. Compactness gives common
conjugation and invariant integration gives the unique measure
\cite[Thm.~A180.5]{P5}. This theorem concerns
pre-limit observations, not recovery of an entire tensor witness
from the post-limit scalar table.

\paragraph{Reconstruction within flattening-equivalence classes by unweighted ternary comparisons.}
The pre-limit inverse above can be strengthened sharply so that it
uses only the \emph{order} of unit-price aggregate deficits on pairs of
unweighted \(\{0,1\}\) ternary relations whose matrix flattenings agree
across every proper bipartition cut. Consider the rational homogeneous
geometry \(H\) and unit-price probability laws of
Section~\ref{sec:tower} satisfying \eqref{eq:adelic} with the product,
integral restriction, fully tagged sum, and wire rules; retain one
sample per prime for each finite calculation. Identify rational
witnesses by \(H\) and the joint distribution at each prime (not by
sampling spaces, auxiliary ultrafilters, or cross-prime couplings), and
for algebraic lifts restrict to stabilizer-invariant lifts modulo one
common Galois substitution. Use the labelled triangles with vertices
\((-n,-n),(3n,-n),(-n,3n)\) (\(n\ge 1\)), or any fixed sequence of
nondegenerate triangles whose interiors exhaust the plane. On one such
triangle of half-perimeter \(g\), define the finite unit-price
aggregate (with no \(\log q\) factor) and local exponential price
\[
 D(T)=\sum_q\bigl(H(T)-\mathbb E_q P_q(T)\bigr),\qquad
 Z_q(T)=\exp\bigl(P_q(T)/g\bigr).
\]
A \emph{ternary relation} is a nonempty \(\{0,1\}\)-valued indicator
array on three finite alphabets. Call two ternary relations on the same
triangle \emph{matched} if, for each of the three bipartition cuts,
their matrix flattenings agree up to (cut-dependent) row and column
permutations.

\begin{theorem}[Matched-flattening ternary reconstruction]\label{thm:matched}
On the coupled rational tensor witnesses of Section~\ref{sec:tower}
(before balancing), the single order bit \(D(T)>D(T')\) on matched
pairs of finite ternary relations in the same triangle---ranged over
all the exhausting triangles and finite alphabets---determines the
rational witness completely (and with the stabilizer-invariant
algebraic lift, up to one common Galois substitution). Conversely, the
witness determines all such order bits. The comparison probes can be
chosen as finite products of the explicit preparations constructed in
the proof below. Moreover, all one-site and two-site price laws are
forced independently of the witness; hence if inequivalent rational
witnesses exist, three sites are necessary in site count and
sufficient even under the flattening-matching restriction.
\end{theorem}
\begin{proof}
We build an eight-entry matched anchor, isolate each prime via a
Smith-calibrated probe, and encode arbitrary integral three-arrays into
unweighted relations by unimodular shears.

\emph{Step 1: An eight-entry matched anchor pair.}
Write \(s_1,s_2,s_3\) for the side lengths opposite the three corners
of the triangle, and put \(x_i=2^{s_i/g}<2\) (strict inequality holds
because the triangle is nondegenerate). For \(a,b\in\{1,2\}\), define
the relation \(U_{ab}\) from a shared equality index of size
\(t=4/(ab)\), a wire of size \(a\) between sites~\(2\) and~\(3\), and a
wire of size \(b\) between sites~\(1\) and~\(3\): its support consists
of all triples
\[
 \bigl((h,j),(h,i),(h,i,j)\bigr),\qquad 1\le h\le t,\;1\le i\le a,\;1\le j\le b.
\]
Form the disjoint-block sums \(A=U_{11}\boxplus U_{22}\) and
\(B=U_{12}\boxplus U_{21}\), each having eight entries and format
\((6,6,8)\). On each of the three bipartition cuts (placing the
singleton site as rows), every nonzero column has a single~\(1\), and
within block \(U_{ab}\) the row degrees on sites \(1,2,3\) are
\(a,b,1\), repeated \(4/a,4/b,4\) times respectively. Thus the
multisets of row degrees across the two blocks of \(A\) and \(B\) match
on every cut (as do the counts of zero columns), giving the required
cutwise row and column permutations. By the wire and fully tagged sum
rules, both the exponential geometric value and \emph{every}
exponential local sample value take the deterministic constants
\[
 A\colon a_*=4+x_1x_2,\qquad
 B\colon b_*=2x_1+2x_2,\qquad
 a_*-b_*=(2-x_1)(2-x_2)>0.
\]
(Note that \(D(A)=D(B)=0\); isolating witness data requires coupling
with a prime-sensitive tag.)

\emph{Step 2: Smith calibration and prime isolation.}
Let \(J_r\) be the \(r\times r\) all-ones matrix and \(E_d\) the
three-site diagonal relation of size \(d\) (omitted if \(d=0\)). Place
\(J_{p+1}-I_{p+1}\) on each of the three edges, tensor the three edge
copies, and regroup at the three vertices to obtain a relation \(K_p\)
of format \((m,m,m)\) with \(m=(p+1)^2\). Subtracting coordinates in
the cokernel of \(J_{p+1}-I_{p+1}\) identifies all generators with one
remaining relation~\(p\), so each edge matrix has Smith factors
\((1^p,p)\). By Section~\ref{sec:readout} and integral invertible
changes on each edge, the exponential geometric value of \(K_p\) and
every exponential local value at \(q\ne p\) equal \(m=(p+1)^2\),
whereas at \(p\) (at unit scale \(\xi=1\), contrasting with the direct
scale \(\xi=1/\log p\) in Theorem~\ref{thm:twoleg}) every sample takes
the deterministic value
\[
 m'=\prod_{i=1}^3\bigl(p+p^{-1/s_i}\bigr)^{s_i/g}<m.
\]
For any ternary relation \(Y\) on the triangle and any integer
\(d\ge 1\), define (using full tags on all three sites)
\[
 R_d(C,Y):=D\bigl((C\otimes Y)\boxplus K_p\boxplus E_d\bigr)
          -D\bigl((C\otimes Y)\boxplus E_{m+d}\bigr),\qquad
 Q_d(Y):=R_d(B,Y)-R_d(A,Y).
\]
Grouping the two positive terms into one tensor product and the two
negative terms into another yields a single comparison between two
unweighted relations that are \emph{matched}: for each fixed block tag,
the \(A\)-to-\(B\) substitution is matched on every cut, and tensor
products and block sums preserve cutwise permutations (it is not
required that \(K_p\) and \(E_m\) be matched). Inside each \(R_d\),
fully tagged additivity cancels both the geometric terms and every
prime \(q\ne p\), leaving, with \(Z=Z_p(Y)\),
\begin{equation}\label{eq:matchedB1}
 Q_d(Y)=g\,\mathbb E_p\int_{m'}^m
  \frac{(a_*-b_*)\,Z\,dt}{(d+t+b_*Z)(d+t+a_*Z)}.
\end{equation}
On the singleton relation \(Y=1\) (where \(Z=1\)), \(Q_1(1)>0\) is a
known strictly positive witness-independent constant. Comparing integer
powers of the matched pair for \(Q_d(Y)\) against powers of the
calibrator pair for \(Q_1(1)\) (reversing the two sides on the
calibrator to place positive terms together) keeps both sides matched
and unweighted and determines the exact rational cut of
\(Q_d(Y)/Q_1(1)\) (including equality), with no numeric price or
unmatched comparison supplied.

If \(Y\) has \(M\) nonzero entries, then \(0<Z\le M\) by the entry
bound; using \(0\le 1-((1+u)(1+v))^{-1}\le u+v\) for \(u,v\ge 0\)
with \(u=(t+b_*Z)/d\) and \(v=(t+a_*Z)/d\) yields
\begin{equation}\label{eq:matchedB2}
 0\ \le\ \mathbb E_p Z-\frac{d^2\,Q_d(Y)}{g(m-m')(a_*-b_*)}
  \ \le\ \frac{M\bigl(2m+(a_*+b_*)M\bigr)}{d}\qquad(d\ge 1).
\end{equation}
Thus the matched order bits determine \(\mathbb E_p Z_p(Y)\) for every
ternary relation \(Y\). (If readings carry a fixed absolute error
\(\tau\), replacing each side by its \(k\)-fold tensor power and
dividing by \(k\) with \(k/d^2\to\infty\) yields the same limit.)

\emph{Step 3: Unimodular ternary encoding and recovery of joint laws.}
For any integral three-array \(X\) on the triangle, there is an
explicit \(b=b(X)\ge 0\) and separate unimodular changes on the three
enlarged alphabets such that
\(X\boxplus E_b\sim_{\mathrm{GL}(\Z)^3}Y_b(X)\) is a \(\{0,1\}\)
ternary relation. Indeed, first adjoin \(a=\max(0,-\min X)\) fresh
diagonal letters; on each leg shear each fresh basis vector by adding
the sum of all old basis vectors (leaving old vectors fixed). This adds
\(a\) to every old entry while every mixed entry is \(0\) or \(1\)
because each fresh index identifies its unique diagonal summand,
producing a nonnegative integral array \(U\). Next negate the entire
first leg of \(U\) and adjoin \(c=\sum U_{ijk}\) further diagonal
letters, one per unit occurrence at \((i,j,k)\), shearing its three
fresh basis vectors by \(e_i,e_j,e_k\) respectively (extending the
negation as identity on these fresh letters). The old block cancels to
zero and every other entry is \(0\) or \(1\) by uniqueness of the fresh
index; setting \(b=a+c\) (padded by an unused diagonal if \(X=0\))
achieves \(X\boxplus E_b\sim_{\mathrm{GL}(\Z)^3}Y_b(X)\) via integral
invertible maps. Consequently \(Z_p(Y_b(X))=Z_p(X)+b\) on every
sample, so \eqref{eq:matchedB2} determines \(\mathbb E_p Z_p(X)\) after
subtracting the known integer~\(b\).

Applying this construction to monomial products
\(X=\bigotimes_i X_i^{\otimes m_i}\) (\(m_i\ge 0\)) on one sample
before taking expectations recovers every mixed moment of
\((Z_p(X_i))_i\), hence their joint distribution by polynomial
approximation on compact boxes. Clearing scalar denominators extends
recovery to all rational arrays on the triangle. For any finite list of
arrays at arbitrary plane placements, enclose all their sites strictly
inside one exhausting triangle; binary wire transport
\cite[App.~A, wire transport]{P5} expresses each sample price as a
countable supremum of normalized corner prices of contractions of
powers minus known wire costs, recovering the joint distribution of the
list as a Borel pushforward of the same corner law. Finally, for every
integral \(T\), \eqref{eq:adelic} gives
\(H(T)=\lim_{k\to\infty}k^{-1}\mathbb E_2 P_2(T;k\mathbf y)\) with
error at most \(\log\|T\|_2/k\). Uniqueness of the algebraic extension
up to one conjugation \cite{P3} and uniqueness of the
stabilizer-invariant lift \cite[Thm.~A180.5]{P5} complete the
reconstruction. At one site the local price is the log coefficient
maximum, and at two sites every sample obeys the deterministic Smith
formula of Section~\ref{sec:readout}, so all one- and two-site laws are
witness-independent.
\end{proof}

Notice that the two sides of \(Q_1(1)\) already exhibit a finite
matched pair of unweighted ternary relations on which \(D\) differs
(independently of the witness and without any balanced limit).
Theorem~\ref{thm:matched} stands alongside the flattening-blindness and
parity-tensor obstructions of Theorem~\ref{thm:blindness} and
Proposition~\ref{prop:tsym} in Appendix~\ref{app:obstructions}, while
Appendix~\ref{app:witness} gives the exact simultaneous feasibility
criterion for lifting a stabilized record to a coupled witness and
proves that enriching the stabilized record by geometric or motion
functors leaves its witness fibres strictly unchanged.

%% file: sections/vanishing.tex
\section{From image loss to a prime of simultaneous vanishing}\label{sec:vanish}
Until now the primes in different experiments could be specified in
advance. The prime in this section is an output. It works for a whole
space of polynomials, closed under specified operations, at one point.
This is where the linear construction enters the arithmetic argument of
Alp\"oge, Anonymous and Claude \cite{AAC}. We use \(J_0\) for the
arithmetic height scale; it is unrelated to the filtration integral \(J\).

\subsection{Sections and their cost}
Fix the measured system already constructed and \(d=-h\). Its
ordered insertion inequality implies the coefficient-plus-full-entropy
axiom of \cite[Def.~2.16]{P2} by weakening the half allowance.
All the estimates below use this same system, including its reductions.
For finite changes of origin \(n_p\) at \(\nu\) put
\[
 d_\nu(S)=d(S)+\sum_{p\in\nu}\log p\,\lim_{t\to\infty}
 \{t\mu S-r_p(\tau_{-t}L_pS,n_p^{\,I})\},\qquad
 D_\nu(y)=-\int d_\nu(y(a))\,da .
\]
Here \(r_p(A,B)=\ell_p(A/(A\cap B))\), \(S\) has coordinates \(I\),
and unary origins for the flag integral have signed value zero. The
limit increases and is bounded by \(r_p(n_p^I,o_p^I)\), by purity.
Put \(D=D_\varnothing\). For two generated spaces \(U,V\), set
\(W=U\cap V\), \(Z=U+V,\ a=\mu(U/W),\ b=\mu(V/W)\), and
\(I_p=\ell_p(L_pZ/(L_pU+L_pV))\).
\begin{proposition}[Retained costs]\label{prop:cm}
For generated spaces \(U,V\) and with \(0\log0=0\) one has
\[
 d_\nu(U)+d_\nu(V)+\sum_{p\notin\nu}\log p\,I_p
 \le d_\nu(Z)+d_\nu(W)+\psi(a,b),
\]
where \(2\psi=(a+b)\log(a+b)-a\log a-b\log b\).
For finite unary flags with generated steps and scores in \([-R,R]\),
the sum flag and its literal local deficits satisfy
\[
 D_\nu(y\boxtimes z)+\sum_{p\notin\nu}\log p\,\epsilon_p(y,z)
 \le D_\nu(y)+D_\nu(z)+\tfrac43R\log2.
\]
\end{proposition}
\begin{proof}
Apply the spectral inequality to \((uI,vI)\) on \(U\oplus V\) for
coprime positive \(u,v\). The kernel is \((v,-u)W\), of degree
\(d(W)-\mu W\log\sqrt{u^2+v^2}\). Composing the diagonal with
addition and subtracting its kernel index gives loss
\(\sum I_p\log p+a\log u+b\log v\), by B\'ezout. Optimize
\(u^2/(u^2+v^2)\to a/(a+b)\), including one-sided limits.
For a changed origin the local inequality for addition bounds the
change in the degree difference by the omitted index
\cite[\S8, change of origin]{P2}. It applies to the pair even
without the normalization needed for the integral on flags.

Round to mesh \(\delta=R/r\), \(r\) a power of two. Two chains admit
the down-set calculus: cell masses are the mixed first differences
of \(\mu(U_i\cap V_j)\). They are nonnegative by modularity.
Removing a maximal cell, its intersection with the remaining sum is
the sum of its two predecessors (use \(U_{i-1}+V_{j-1}\)).
Induction calculates joins and meets by union and intersection;
this also works on the two chains of marks. Reverse the second list
of \(n=2r\) levels and sort the two lists by the bitonic merge,
comparing opposite entries and recursing on each half. On a cell
the ones form a cyclic interval. At half-size \(h\) there are
\(\operatorname{dist}(j,2h\Z)\) disagreements for original interval
length \(j\); only one half can remain nonconstant. The costs at
\(h,h/2\) sum to at most \(h\), since \(x+\min(x,h-x)\le h\).
There are at most \(4n/3\) disagreements per cell. Each costs at
most half its mass times \(\log2\). The colength between propagated
and pure outputs increases at each comparator by exactly \(I_p\)
by the addition exact sequence. Its integrated final value is
\(\epsilon_p\), the gap between the marked sum step and its literal
join of pair intersections. Multiply by \(\delta\). For arbitrary
finite flags with generated steps the level expressions eventually agree off their finite
break sets under dyadic rounding. Bounded convergence and Fatou
give the assertion, including \(R=0\).
\end{proof}

At distinct node directions choose \(g_v\in SL_2(\Z)\) with entries
bounded by \(H_0\), and finite integer flags \(z_v\) of radii \(R_v\).
Set \(m_0=\sum R_v\). The sections of length \(e\) are
\[
 P_e=\bigcap_v\rho_e(g_v)\prod_{0\le j<e}z_v(R_v-j).
\]
Here column \(j\) of \(\rho_e(g)\) is the binary form
\(l_0^jl_1^{e-1-j}\) in the two rows of \(g\). At an off-node
\((a,b)\) the kernel of evaluation on \(P_e\) is
\((bX-aY)P_{e-1}\): divide in ascending coefficient order in each
chart, using the nonzero coefficient at its node. Thus evaluation
sizes are successive differences. Truncating the chart coefficients
writes the constraints \(cx\in U\). For \(T=[c,-I], X=\top_e\oplus U\),
the kernel is the graph on \(P_e\) and \(Y=TX\). Projection onto
\(P_e\) has integral inverse there and singular cut cost zero. Hence
\[
 \sum_{p\notin\nu}\log p\,\Lambda_p(T,X)
 \le {\cal S}_{\mu Y}(T)+d_\nu(P_e)+d_\nu(Y)-d_\nu(U).
\]
All positive singular values of \(T\) are at least one. The first term
is at most \(\frac12\log\det(I+cc^t)\), at most
\(m_0\log(1+e(2H_0)^{2(e-1)})\le8m_0^2\log(2H_0m_0)\) for
\(1\le e\le3m_0\) and \(2m_0\) rows. At a matching reduction
the increase in section dimension is exactly \(d_p(T,X;1)\):
subtract the first-band image dimension from the unchanged input
dimension. The full loss retains the deeper remainder. At a
coalescence there is no matching configuration.

The nine joint estimates applicable to these sections are stated in
Appendix~\ref{app:master}. They are a theorem with \(C=2000\)
for every admissible measured space and degree \cite[Thm.~8.16]{P2}.
In the original proof the selection of the measured space and then
its degree precedes the universally quantified rule, errors and scale.
The preparatory deduction takes arbitrary witnesses of just those
types; the residue passed to it is the reduction of that very space.
Substitution there (the shared site \texttt{M19687}), together with the
separate BMY-only existence-of-estimates site \texttt{M79333} (compare
Appendix~\ref{app:concordance}), gives the following arithmetic use of
our witnesses. It requires no
equality between choices of an existential witness.

\subsection{Two primes with different jobs}
Use a nonempty list of at most \(k\le m\) coordinates of depths
\(1,\ldots,n\) with positive maximum at most \(k\), weights
\(2/k\le\tau_l\le1\), the zero reference among the small points,
and the bounded rule words, depth-one marks and nonnegative gains of
\cite[project 02, \texttt{M56484}, \texttt{M64596}]{AAC}.
The comparison parameters have \(A\le m,\ 0<\varepsilon\le1,\ 
1/m\le N_0\le1\). Put \(P(m)=2^{2^{100000m+100000}}, Q=100m^3\).
For \(J_0\ge P(m)\), first choose the approximation size using the
two bounds \(2000\), then the finite menu between the squared
log scale and \(2J_0\), with \(100n\) times its cardinality bounded
by the cube of that scale. For \(M\ne0,\log^+|M|\le mJ_0\), choose
\(q\nmid M,\ q\le2J_0^{10}\). For \emph{each} admissible digit datum
\((y,e)\), with \(e_l\log q\le(\tau_l-1/k)J_0\),
\(P(m)(\log^+|y_l|-e_l\log q)\le J_0\), zero reference and zero
exponents on small points, require each rule weight to equal \(\tau_l\)
or to be zero with the corresponding \(y_l=0\). The positive
pairwise coprime marks avoid \(q\) and satisfy
\(2\log^+|y_l|\le(\tau_l-1/k)J_0\). The size, shift and avoidance lemmas
give \(p\nmid qM,\ \sigma\ge m,\ \sigma^3\le p\).
The residue flags approximate the full test list for \emph{all} lifts
\(q^{e_l}y'_l\equiv y_l\bmod p^n\). The choice of \(p\) may depend
on the datum.

Here is the gain that makes the rule possible. For the target and
comparison words \(U,V\), write \(R=\mu(U+V)-\mu V\). With positive
pairwise coprime \(m_i\) prime to \(q\) put \(\phi_i=g_iN_0\sigma\),
\(h_\ell=\sum_i\phi_i v_\ell(m_i)\) and
\(S_i=\sum_{\ell\mid m_i}\log\ell\,r_\ell(L_\ell U,
L_\ell V+o_\ell(\phi_i v_\ell m_i))\).
The clipped addition formula gives the identity
\[
 \sum_i(\phi_iR\log m_i-S_i)=I_{\ne q}-\Gamma,\quad
 \Gamma=\sum_{\ell\ne q}\log\ell\,[I_\ell-d_\ell(U,V;h_\ell)]\ge0.
\]
Here \(I_{\ne q}=\sum_{\ell\ne q}I_\ell\log\ell\), and \(d_\ell\)
clips the gap of the pair sum. For the upper bound compare the two
translated \(q\)-degrees at the join and meet. The hypotheses are
bounded admissible words, the coordinate ceilings on \(U\), and
containment in \(V\) of the intersection of \(U+V\) with the
weighted cutoff. The centred means cancel by modularity. Above the
cutoff the join contributes nothing more than \(V\); below it the
extra integral is bounded by the cutoff times \(R\). Transport of
the indicator flag through the shift costs its displacement, since
its centred norm is at most one. Replacing the reference flag twice
costs twice their distance. Proposition~\ref{prop:cm} at the reserve
prime now gives the comparison of \cite[project 02,
\texttt{M55206}, \texttt{M44029}, \texttt{M50632}]{AAC} with
\(\psi\) in place of its one additive 4. Writing \(\Psi_z,\Psi_0\)
for the two translated degree potentials, one obtains
\[
 \left(\sum_i g_i\log m_i/J_0-\gamma\right)N_0R
 \le\frac{\sum_i S_i-\Psi_z(U)-\Psi_0(V)}{\sigma J_0}
       +\frac1{1200m^6}-\frac{4-\psi+\Gamma}{\sigma J_0}.
\]
Indeed the old additive error after division is bounded by \(2/Q^2\).
One cannot charge the same prime separately to several moduli. This
saving is at the rule, with the old parameters; we use its weaker
published version downstream.

Work over \(\overline{\F}_p\) with Witt digits \(X_{lj}\),
\(0\le j<d_l\). For a coordinate weight vector \(\omega\), a monomial
has \(\omega\)-weight \(\sum a_{lj}\omega_l p^{j+1-d_l}\); write
\(B_{\omega,<c}\) (respectively \(B_{\omega,>c}\)) for the span of
monomials of \(\omega\)-weight strictly less than~\(c\) (respectively
strictly greater than~\(c\)). Translate by Witt addition, so Taylor
coefficients include carries. Three distinct weight vectors enter the
atoms: take as ambient space the dual \(A^\vee\) of
\(A=B_{\mathbf 1,<N}\) (strict weight \(<N\) with all coordinate
weights~\(1\)); the degree atom \(c(\omega,\gamma)\) annihilates
\(A\cap B_{\omega,<\gamma N}\); and the translated atom
\(t(z,T,\theta)\) uses the indicator weight \(\mathbf 1_T\) to
annihilate those polynomials in~\(A\) whose Witt-translate by~\(y_z\)
lies in \(B_{\mathbf 1_T,>\theta N}\). Write
\(\ell(S,K)=(\dim(S+K)-\dim K)/\dim(A^\vee)\).
For \(S=t(z,T,\theta)\), take \(K\) the join of \(c(\omega,\gamma)\) and
\(P_i\cap t(0,\{\varpi_i\},g_i+\theta)\), with \(P_i\) the specified
earlier words. For \(d_i=\log^+|y_{z,\varpi_i}|/J_0\) the rule is
\[
 (\sum_i d_i g_i-\gamma)\ell(S,K)\le
 \sum_i d_i g_i\bigl(\ell(S,P_i)+
              \ell(S,t(z,\{\varpi_i\},\theta))\bigr)+1/k .
\]
The shifted single-slot congruence bound and join/meet inequalities
propagate the measured estimate with error \(1/(1200m^6)\) per unit
size; choose a common good reduction for the list \emph{including its
intersections}. A separate rank theorem of AAC compares every bounded
word pair in the Gaussian residue at scale \(\sigma^2\) to a common
positive multiple of the normalized polynomial ranks at \(N=N_0\sigma\),
with additive error \(1/k\) times that multiple. In the original
contract the preparation at complexity \(k\) uses a monotone
computable \(F(k)\): \(A\le F(k),\ \varepsilon\le1,\
1/F(k)\le N_0\le1,\ F(k)\le\sigma,\ \sigma^3\le p\); the common
factor is at least \(1/F(k)\) for the digit system with uniform
finite labels. The two valid words have combined size at most \(k\).
Neither the Gaussian marginal nor the section
estimate proves this theorem.

\begin{theorem}[AAC simultaneous vanishing]\label{thm:witt}
In project 02, \texttt{M37779.w041746} has the following content.
For index sets of coordinates, equations and marks of cardinality
at most \(k\), \(0<n\le k,\ s\le k\), take \(J_0\ge B(k)\).
At an integer point \(z\), \(\log^+|z_l|\le\tau_lJ_0,\ \tau_l\le1/4\);
take integer equations \(\rho_i(z)=0\) and polynomials \(u_{jf}\),
\(j<s\), of total degree at most \(k\) with log-positive coefficient
sizes at most \(J_0/B(k)\). At each stage the \(u_{jf}(z)\) are
positive pairwise coprime, \(\log u_{jf}(z)\le J_0/4\), and the
integers \(0\le g_{jf}\le k\) satisfy
\(0\le\gamma_j,\ \gamma_j+1/k\le\sum_f g_{jf}\log u_{jf}(z)/J_0\).
For every \(M\ne0,\log^+|M|\le kJ_0\), some \(p>k,\ p\nmid M\)
makes every polynomial in \(\mathcal N_s\) vanish at the length-\(n\)
Witt coordinates of \(z\).

Here \(B_{\omega,c}\) denotes weight \(\le c\), \(E_\rho\) is the
image of the weight-\([1,k]\) equation-variable space under
substitution of the Witt lifts of the equations, and \(U_{jf}\) is
the \(g_{jf}\)-th power of the reduction of \(u_{jf}\) evaluated on
\(X_{l,0}^{p^{n-1}}\). Starting at \(\mathcal N_0=0\), set
\[
 \mathcal N_{j+1}=\mathcal N_j+
 \left(B_{\mathbf1,k}\cap B_{\tau,\gamma_j}\cap
 \bigcap_f(\langle U_{jf}\rangle+E_\rho+\mathcal N_j)B_{\mathbf1,k}\right).
\]
Products are linear spans of products. The computable \(B(k)\)
is the specific threshold in Appendix~\ref{app:concordance}.
\end{theorem}

\paragraph{Scalar-division decoding of finite Witt inputs.}
At any proposed odd prime, the length-\(n\) Witt evaluation row entering
Theorem~\ref{thm:witt} is itself a direct readout of the scalar-torus
division torsors constructed in Section~\ref{sec:scope} (contrasting
with the tame Euler digit of Section~\ref{sec:euler}, which discards
unramified principal units).

\begin{lemma}[Finite decoding of Witt inputs from scalar division]\label{lem:wittdecode}
Let \(p\) be an odd prime, \(n\ge 1\), and \(z\in\Z_p\). Record
\(t=\min(v_p(z),n)\) (taking \(t=n\) when \(z=0\)), and when \(t<n\)
record the angular residue \(u\bmod p\in\F_p^\times\) of \(u=p^{-t}z\)
together with the class of the torsor \([p^{n-t-1}]^{-1}(u)\) on the
oriented scalar torus \(T=\mathbb G_m\) (trivial when \(n-t-1=0\)).
Then these finite data and \(z\bmod p^n\) determine each other
compatibly with truncation. Consequently, at any proposed odd prime
\(p>k\) with \(p\nmid M\), with the finite \(B_{\mathbf 1,k}\)
truncation and cutoff membership data
\(B_{\omega,c}\cap B_{\mathbf 1,k}\) fixed (exact comparisons with
arbitrary real weight inputs being a separate issue), the polynomial
presentations together with these scalar-division data determine the
evaluation row at \(z\) on \(B_{\omega,c}\cap B_{\mathbf 1,k}\), the
Witt lifts, and \(\mathcal N_s\) in Theorem~\ref{thm:witt}, reducing
the vanishing check at~\(p\) to finite residue linear algebra. Form each
product span on its full finite monomial support, then impose the
intersection with \(B_{\mathbf 1,k}\) by setting the coefficients
outside it to zero.
\end{lemma}
\begin{proof}
For every \(r\ge 0\) and odd \(p\),
\[
 \Z_p^\times/(\Z_p^\times)^{p^r}
 \ \simeq\ (1+p\Z_p)/(1+p^{r+1}\Z_p):
\]
the Teichm\"uller subgroup is killed in the quotient, the \(p\)-adic
logarithm identifies the principal-unit quotient with
\(p\Z_p/p^{r+1}\Z_p\), and any \(p^r\)-th root of a unit is already a
unit. Setting \(r=n-t-1\) recovers the missing principal-unit factor
modulo \(p^{n-t}\); multiplying by the Teichm\"uller lift of
\(u\bmod p\) and by \(p^t\) recovers \(z\bmod p^n\) (on rational
integers, \(t\) is also the scalar defect of Section~\ref{sec:returns}
and \(u\bmod p\) is ordinary integral division and reduction). Passing
through the canonical isomorphism \(W_n(\F_p)=\Z/p^n\) recursively
subtracts the Teichm\"uller lift of the residue and divides by \(p\)
(at length two the second Witt component is \((z-z^p)/p\bmod p\)).
Neither datum can be omitted: at fixed \(t\), dropping angular
reduction identifies \(u\) with \(-u\), while reducing a positive
depth \(r\) by~\(1\) identifies \(1\) with \(1+p^r\). (At \(p=2\) one
uses ordinary reduction modulo \(2^n\) rather than the odd-prime
logarithm.)

At a proposed odd \(p>k\), \(p\nmid M\), the decoded Witt coordinates
give the evaluation row at \(z\) across the entire polynomial space;
monomial spans, intersections (imposing \(B_{\mathbf 1,k}\) by zeroing
coefficients outside it on each full finite product support), sums,
products of finite spanning lists, and testing whether the evaluation
row annihilates a spanning matrix of \(\mathcal N_s\) are finite
\(\F_p\)-linear algebra.
\end{proof}

Lemma~\ref{lem:wittdecode} shows that the \emph{test at a prime} in
Theorem~\ref{thm:witt} (and similarly the entrywise congruence test
\(X\equiv B\bmod p^j\) in the fixed-prime criterion of
Section~\ref{sec:tower}) is reversibly encoded by scalar division plus
elementary reduction data. However, reversible recoding of the test
inputs supplies neither the existence of a passing prime with the
required threshold and avoidance in Theorem~\ref{thm:witt} nor the
strict-size inequality in Section~\ref{sec:tower}; those remain the
substantive arithmetic theorems.
The final implication uses AAC's polynomial propagation and
multiplication bounds. Allocate part of the surplus \(1/k\) to
rounding and deleting negligible slots. If a first offending summand
evaluates nonzero, a product of copies does too. On the truncated
local Taylor algebra it is a unit (constant term nonzero, higher
terms nilpotent). Multiplying by the admitted auxiliary low-weight
space therefore contributes its entire dimension. AAC's monomial
count bounds the normalized obstruction below by
\((\theta_*(k,s)/2)^{(4k^2+2k+1)k}\) for a computable low-weight
fraction \(\theta_*(k,s)>0\); the propagated upper error ratio
\(E_{\rm prop}(k,s)/N_{\rm prec}(k)\) is strictly smaller (see
Appendix~\ref{app:concordance} for the exact Lean identifiers). One nonzero polynomial by itself would supply no fixed
fraction of a growing dimension.

Restriction of scalars is an additional implication: use \(d\)
conjugate copies, house weights \(\le1/5\), the threshold
\(Q'(1+\log|\operatorname{disc}F|)\le J_0\) of the enlarged
complexity, norm marks and \(d\) Witt maps whose product is the norm.
The earlier exit uses a tree of separable single-coordinate frame
changes and a common nonzero auxiliary polynomial; the reciprocal log
Jacobian transfers each frame to the root. The full exit additionally
uses a short covector to cut a distribution, the alternating bracket,
its involutive radical, first integrals, rank induction, specialization
and pole control. It supplies the tuple theorem below. A third,
one-dimensional specialization encodes a small radical in seven
equations: the auxiliary monomial in conjugates of two nonzero entries
cannot vanish away from their norms. For \(x\in F\setminus\{0,1\}\),
\([F:\Q]=d\), the AAC field \(abc\) estimate is
\[
 h(x)\le(1+1/(n+1))N^{(1)}(x)
   +\operatorname{tower}_2(9,2^{d+14}(n+2))(1+\log|\operatorname{disc}F|).
\]
Here \(N^{(1)}\) counts visits to \(0,1,\infty\) with weight
\(\log Nv/d\), and the tower iterates \(z\mapsto2^z\).
These are different exits from the same
vanishing assertion; the one-dimensional exit is not used to deduce
tuple motion.

\begin{figure}[ht]\centering
\begin{tikzpicture}[>=Stealth,font=\small,box/.style={draw=ink,rounded corners,
align=center,text width=4.2cm,inner sep=4pt}]
\node[box] (m) at (-2.55,0){Marked sections, residues\\and one degree};
\node[box] (r) at (2.55,0){AAC polynomial ranks\\and Witt propagation};
\node[box,fill=sea!7] (w) at (0,-1.5){One prime annihilates\\all of \(\mathcal N_s\) at the point};
\node[box] (j) at (-2.55,-3){Frame polynomial\\and elimination: \eqref{eq:switch}};
\node[box] (u) at (2.55,-3){Rank induction and descent:\\finite tuple motion};
\draw[->] (m)--(w);\draw[->] (r)--(w);\draw[->] (w)--(j);\draw[->] (w)--(u);
\end{tikzpicture}
\caption{Two exits after the common vanishing theorem and its
restriction-of-scalars implication. The return from the left exit
to full tuple motion needs the one-slot theorem.}\label{fig:vanishing}
\end{figure}

%% file: sections/motion.tex
\section{A quotient with one missing dimension}\label{sec:quotient}
Let \(X/\Q\) be integral affine of dimension \(s>0\) in specified
coordinates \(z_i\). On a smooth coordinate-basis open use the
columns \(C=d\log f\) of the triples \(z_i,1+z_i,1+1/z_i\) for
nonconstant coordinates, in ordinary coordinate differentials.
Exclude their zeros and poles. At infinity retain all columns; at
\(p\) retain precisely those whose \emph{arguments} are units. At
least one triple member supplies a nonzero multiple of each basis
differential. The eligible columns span a local lattice \(L_p\);
these are the localizations of one rational lattice \(L\). Define
\[
 M(C)=\max_{|I|=s}|\det C_I|,\quad
 V(C)=\log M(C)-\log\covol L,\quad H=1+\sum_i h(z_i).
\]
The heights in \(H\) are absolute logarithmic Weil heights. Set \(V=0\)
in rank zero. Under a surjection \(P\) transport eligibility: the
new lattice is \(PL\). Coordinate changes cancel from \(V\).

\begin{theorem}[Moving quotient criterion]\label{thm:q1}
For each rational \(\epsilon>0\) one can compute a nonempty open of
\(X\) and a constant such that for every rational point there and
every rational surjection \(P\) with one-dimensional kernel,
\begin{equation}\tag{Q1}\label{eq:q1}
 V(C)-V(PC)\le\epsilon H+C_\epsilon .
\end{equation}
This scheme is equivalent, with computable data, to the following
tuple assertion. For each \(G\) compute \(B(G)\). For every integer \(1\le m\le G\),
every number field \(F\) of degree \([F:\Q]\le G\), and every
\(y\in(F^\times)^m\) there are \(s'\le B(G)\)
rows \(u_a\in F^m\) annihilating the gradients of all vanishing
integer polynomials of complexity \(G\) at \(y\). Complexity \(G\)
means degree \(\le G\) and coefficient one-norm \(\le2^G\).
For each ordered selection of at most \(G\) slots its columns are
independent or its entries satisfy a nonzero relation of complexity
\(B(G)\). At every infinite place
\(|u_{al}/y_l|_v\le\exp(\sum h(y_i)/(G+1))\). For each \(p\) there
is one \(\rho_p\in\Q^{s'}\), \(p\rho_p\) integral at \(p\), such
that for every \(v\mid p,l\)
\[
 u_{al}/y_l-c_{vl}\rho_{p,a}\in O_v\quad(\text{all }a),\qquad
 c_{vl}\in O_v,\quad c_{vl}\in\mathfrak m_v\ \text{if } |y_l|_v=1 .
\]
The equivalence persists with the Euler and endomorphism requirements
below, or with only the rational unit-column part as input to Q1.
\end{theorem}

\paragraph{Measurement and uniformity.}
For a single evaluation clear \(C\) by \(d>0\). Where a column is
ineligible multiply it by enough powers of that prime to enter the
span of the eligible cleared columns (use any nonsingular eligible
minor). Elsewhere these multipliers are units. The resulting integral
\(T\) has lattice \(dL\); for any nonzero absolute maximal minor \(q\)
of \(T\), the adjugate gives \(q\Z^s\subset T\Z^m\). Hence
\[
 V(C)=\log M(C)+s\log d-\Lambda(T,\top),\qquad
 \Lambda(T,\top)=s\log q-\{h(G_{a/q})-h(G_e)\},
\]
using \eqref{eq:graph}. Repeat on \(PC\) with the same height.
This calculates the difference at a point, with no bound on its
variation over \(X\).

To prove the uniform estimate, first use the rational consequence of
the full arithmetic exit of Theorem~\ref{thm:witt},
\cite[project 02, \texttt{M48078.v940478}]{AAC}. On the simultaneous
graph of all functions and a transcendence basis \(t\), bound the
list height by \(A H\). Include equations for the coordinates with
nonzero separants and exclude their degeneracies. Choose \(G\) after
the graph so \(A/(G+1)\) is below any specified tolerance. Cut out
the finite set of nonzero polynomials of complexity \(B(G)\) on \(t\).
Select \(s\) rows independent on \(t\). The differentiated graph
equations force every other column. Denote the row matrix by \(U\).
Then \(UC\) has small real entries and \(UL\subseteq\Z^s\), since
\(p\)-integrality on unit arguments follows from strictness. On a
non-geometrically-integral piece rational points lie in the proper
intersections of conjugate components, which may be excluded.

For a primitive kernel generator \(w\in L\), extend \(w\) to a
basis of \(L\). Determinants in that basis give
\begin{equation}\label{eq:pivot}
 e^{V(PC)-V(C)}=\max_{|I|=s-1}|\det[w,C_I]|/M(C).
\end{equation}
In a maximizing frame at infinity, Cramer's rule bounds all column
entries by one. Replacing a pivot by \(w\) bounds its maximum entry
by the right side of \eqref{eq:pivot}. Some coordinate of \(Uw\)
is a nonzero integer; expanding in the pivot frame proves Q1 with
the common cut. For a primitive rank-\(j\) kernel use the
corresponding \(j\)-fold determinants. If at a finite set \(E\)
all arguments are allowed, Euler control gives at most one \(p\)
in every minor denominator, and none unless some order is nonzero
modulo \(p\). Cauchy--Binet gives the bound for all quotient ranks
with additional cost
\(\sum_{p\in E:\,\exists i,\;p\nmid v_p(f_i)}\log p\), for any
finite function list including basis triples. This argument uses
only one basis for all quotients.

\subsection{From quotient losses to actual orders}\label{sec:chunks}
Conversely in the maximizing frame every \((s-1)\)-cofactor is at
most one in absolute value: complete it with a pivot column.
Thus \eqref{eq:pivot} is at most \(\sqrt s\|w\|_2\).
The shortest vector of \(L\) has length at least
\(s^{-1/2}e^{-\delta H-C_\delta}\). Euclidean polar transference
\cite[Thm.~2.1]{Bana} gives \(\lambda_s(L^\vee)\lambda_1(L)\le s\).
There are \(s\) independent tangent rows integral on eligible
columns, with all real log evaluations at most \(s^2e^{\delta H+C_\delta}\).
They need not be a lattice basis.

Fix functions \(f_i\ne0\) on a smooth chart \(Y\), of total height
\(\le A H_Y\), where the fixed coordinates also have height \(O(H_Y)\).
Choose \(m_0\) with \(4A/m_0<\epsilon/2\). Simultaneously adjoin
all \(f_i^b/f_j^a\), \(|a|,|b|\le m_0\), and coordinates satisfying
\(f_i=\pm\prod_{l\le m_0}n_{il}/d_{il}\). At the given point use
positive integer factors distributing each prime exponent of the
reduced numerator and denominator as evenly as possible. Their total
log size for \(i\) is at most \(2h(f_i)\). These lifts have height
\(\le A'H_Y\) independently of how a tie is broken.

On each irreducible piece of the enlarged chart remove its image
downstairs if nondominant. On a dominating piece use its smooth open
with surjective projection differential and a coordinate basis.
Remove constant coordinates from the triple test. Apply Q1 at
\(\delta A'\le\epsilon/2\), and process \emph{every} discarded subset,
including the returned exceptional locus, on its closure in the
original coordinates, in lower dimension. Noetherian induction
terminates; the nondominating images remove only a proper closed
subset downstairs. Thus the chosen integer lifts, even if they
always lie in a first exception, are covered. Project the rows and
select a basis downstairs.

For a triple at \(z\) the unit \(1+z\) at positive order and the
unit \(1+1/z\) at negative order bound the pole of \(d\log z\)
by \(|v_p z|\). At order zero \(z\) itself is eligible. Constants
have zero derivative. Write \(\nu_i=v_p f_i,\ J_p=\max|\nu_i|\).
The factor identities now bound every log pole by
\(\lceil J_p/m_0\rceil\). At \(0<J_p\le m_0,\ p>m_0\), the unit
\(f_i^{\nu_j}/f_j^{\nu_i}\) makes
\(\nu_j d\log f_i-\nu_i d\log f_j\) integral, also when it is
constant on the piece. Some \(\nu_i\) is invertible modulo \(p\).
At \(J_p=0\) use zero digit. Erase the primes \(J_p>m_0\), the
small primes and any fixed omissions (include supports of constants)
by multiplying all rows by their factors \(p^{\lceil J_p/m_0\rceil}\).
The unbounded part costs at most
\(2\sum_p J_p\log p/m_0\le4\sum h(f_i)/m_0\).
The bounded-order fixed part costs a constant. We have obtained
one rational basis \(w_a\) with real log entries
\(\le\exp(\epsilon H_Y+C)\) and
\begin{equation}\label{eq:digits}
 p\,d\log f_i(w_a)\equiv c_{pa}v_p(f_i)\pmod{p\Z_p}
\end{equation}
for all \(i,p\), with integral entries at prescribed omissions.

\subsection{Lifting one rational digit through all conjugates}\label{sec:euler}
Fix \(1\le m\le G\) and \(d=[\Q(y):\Q]\le G\), and represent all
distinct conjugate ordered
tuples by their unordered point in \(\mathrm{Sym}^d((\mathbb P^1)^m)\).
On the nonzero finite distinct locus use coefficients of the product
of their normalized linear forms. Their height is \(O_G(1+\sum h(y_i))\).
Keep the ordered and label covers. Stratify the base over \(\Q\):
on each smooth piece resolve a projective compactification with strict
boundary. On each component upstairs require the finitely many bounded
relations and equalities of slots across rows either to hold identically
or never to hold. For every ordered subtuple, generic differential
dependence gives an algebraic relation by separability. Compute one by
elimination, multiply conjugates and clear denominators. Otherwise
shrink where its differentials are independent. Repetitions satisfy a
linear relation. The covers are finite on the interior, so all these
exclusions have smaller-dimensional images. Process them too.

Apply \eqref{eq:digits} simultaneously to the arguments of finite
log coframes on the strict pair, translating transverse coordinates
to units. The rational tangent basis lifts uniquely by the inverse
\'etale differential. Each value on a slot lies in its row field
by equivariance. It differentiates every bounded equation there;
independent differentials give independent columns. If an endomorphism
of \(F\) takes \(y_i\) to \(y_j\), the corresponding slot equality
on the cover gives the same equality on velocities.

For the size and local assertions use the root-chart argument of
OpenAI \cite[Lem.~10.1, Thm.~10.2]{Vojta}. Normalize in the finite
label algebra, extending the label maps by finite incidence over
the symmetric power. Adjoin \(d!\)-th roots of the boundary parameters
on each chart. Abhyankar's lemma kills the divisorial ramification;
purity gives an \'etale normalization over the regular root chart.
Log differentials pull back isomorphically in characteristic zero.
The slot dlogs are fixed regular log forms there. Finitely many
compact chart subsets over the complex points bound their coefficients
(bounds by real algebraic quantifier elimination); generating identities
on the projective charts clear one fixed denominator at omitted primes.
Spread out all charts and omit also the small primes through the degree
bound for the lifted traits. At a remaining prime the lifts are tame.
In an unramified enlargement, \(\pi^e=p,\ z=\pi^n u\), the transported
Euler value is
\begin{equation}\label{eq:euler}
 \Theta_v(z)=n/e+(\pi/e)(du/d\pi)/u \pmod {pO_v}.
\end{equation}
The operator \(\pi\,d/d\pi\) acts on the truncated residue ring
\(\kappa'[\pi]/(\pi^e)\); changing the root by an unramified root
of unity or extending tamely preserves the formula.

\paragraph{Scalar Kummer quotient and exact simultaneous rational-pole lattice.}
On the marked oriented torus \(T\hookrightarrow G\) of
Theorem~\ref{thm:periodfunctor}, taking the fibre of \([p]\) over a
function value \(z\in K^\times\) inside \(T\) (a change of preparation
from the torsion fibre over~\(1\)) gives a Kummer class in
\(H^1(K,\mu_p)=K^\times/K^{\times p}\) by Hilbert's Theorem~90. For any
finite extension \(K/\Q_p\) with ramification index \(e<p\) and
valuation ring \(O=O_K\), the operator \(\Theta=\Theta_v\) of
\eqref{eq:euler} induces a canonical functorial isomorphism
\begin{equation}\label{eq:kummerquot}
 K^\times/\bigl(K^{\times p}(1+pO)\bigr)
 \ \simeq\ \F_p+\mathfrak m_K/pO.
\end{equation}
Indeed, \(\Theta\) is invariant under unramified root-of-unity scaling
of \(\pi\) and respects tame extensions \(\pi=\zeta(\pi')^{e'/e}\), so
unramified Galois descent gives a homomorphism into \(O/pO\) killing
\(K^{\times p}(1+pO)\). Vanishing of the constant term forces
\(p\mid n\); removing a \(p\)-th power of a uniformizer leaves a unit
whose reduction modulo~\(p\) must be a residue-field constant because
\(1,\dots,e-1\) are units in \(\F_p\), and every Teichm\"uller constant
is a \(p\)-th power. Conversely, on the unit filtration level~\(j\)
(\(1\le j<e\)) maps onto \(\mathfrak m_K^j/\mathfrak m_K^{j+1}\) by
multiplication by \(j/e\) (descending before unramified extension), so
units fill the nilpotent part \(\mathfrak m_K/pO\) while a uniformizer
supplies \(\F_p\). Thus \eqref{eq:kummerquot} is the exact minimal
quotient of the Kummer torsor required for the Euler digit. (On the
degenerating torus in \eqref{eq:logcocycle}, a period of valuation \(n\)
yields \(n\,c(z_{12})\), reading only the valuation component of
\eqref{eq:kummerquot} over \(\Q_p\); by contrast, \eqref{eq:kummerquot}
can be nonzero at a ramified unit of valuation zero, while for \(p>2\)
the elements \(p\) and \(p(1+p)\) have distinct Kummer classes with the
same Euler digit.)

Now let \(W\subset F^m\) be any \(\Q\)-linear subspace of dimension
\(r>0\) in log-velocity coordinates, put \(L=W\cap O_F^m\), and fix a
finite-support list of simultaneous vectors \(\theta_p\in(O_F/p)^m\)
(the direct product of the digits at \(v\mid p\), zero at omissions,
scaled by \emph{one} rational residue in \(\F_p\) across all \(v\mid p\)
rather than separate scalars per place). Write \(O_{F,p}=O_F\otimes\Z_p\)
and define the maximal allowed simultaneous rational-pole lattice
\[
 \Gamma:=\bigl\{w\in W : pw\in O_{F,p}^m,\;
  pw\bmod p\in\F_p\theta_p\text{ for every }p\bigr\}.
\]
Call a prime \(p\) \emph{active} (for \(W\)) if
\(0\ne\theta_p\in\operatorname{im}(L/pL)\); saturation of \(L\) makes
the preimage \(\bar t_p\in L/pL\) unique, and for any lift \(t_p\in L\)
localization and CRT give
\begin{equation}\label{eq:gammalat}
 \Gamma=L+\sum_{p\text{ active}}\Z\,\frac{t_p}{p},\qquad
 \Gamma/L\;\simeq\;\bigoplus_{p\text{ active}}\F_p\theta_p.
\end{equation}
For an arbitrary subspace \(W\), the activation condition is essential;
when \(W\) is taken to be the actual simultaneous rational image of a
resolved stratum tangent (not merely the space cut out by the first
bounded equations), every nonzero retained slot digit is proved active
in Theorem~\ref{thm:a5equiv}.

Returning to the lifted root charts above, at a rational argument
\(\Theta_v\) is the actual order modulo~\(p\). By functoriality on
units and boundary monomials the same rational multiplier \(c_{pa}\)
works on all lifts. Descend using \(pO_{L_u}\cap F_v=pO_v\).
It works also after extension from the point field to the given
\(F\), omitting uniformly for the degree bound. At a unit the
Euler value belongs to \(\mathfrak m_v\), even for \(e>1\).
Take \(\rho_{p,a}=c_{pa}/p\), choose representatives of
\(\Theta_v(y_l)\) by approximation, and use zero digits at fixed
omissions after clearing denominators. No derivation of \(F/\Q\)
is involved.

Choose the tolerance on each piece to spend at most half the allowed
height-dependent real bound. For large height this absorbs all chart
constants. Below the resulting computable threshold the minimal
polynomial of an entry has degree \(\le G\) and one-norm
\(\le2^G\exp(Gh(y_l))\); zero velocities suffice. On a point stratum
use its fixed relations. Take maxima over finitely many strata,
sizes and degrees. resolution, normalization and elimination in
characteristic zero, or enumeration of charts with finite checkable
identities, give a computable \(B\). This completes both directions
of Theorem~\ref{thm:q1} without a tensor implication in the converse.

The small spanning list in \(\Gamma\) obtained above can be upgraded
effectively, with no sieve asymptotic, to an integral basis of the full
allowed lattice \(\Gamma\) in which \emph{every} basis row generates
all active prime digits simultaneously.

\begin{proposition}[Simultaneous primitive integral-basis upgrade]\label{prop:primbasis}
Let \(W\subset F^m\) have \(\dim_\Q W=r>0\), let \(L=W\cap O_F^m\),
and let \(\Gamma=L+\sum_{p\in A}\Z t_p/p\) be as in \eqref{eq:gammalat}
with \(k=|A|\) active primes. Equip \(W_\R\) with any real norm. If
\(\Gamma\) contains \(r\) linearly independent vectors of norm at most
\(B\), then \(\Gamma\) admits a \(\Z\)-basis \(b_1,\dots,b_r\) such
that \emph{every} row \(b_i\) generates the cyclic group \(\Gamma/L\)
simultaneously (realizing an \(\F_p^\times\)-multiple of \(\theta_p\)
at every \(p\in A\)) and satisfies
\[
 \|b_i\|\ \le\ 2^r(1+rJ)^2 B,\qquad J:=2\cdot 4^k.
\]
Consequently, whenever \(\sum_{p\in A}\log p\le C_0 H+C_1\) with
bounded \(r\), the additional log norm overhead is effectively at most
\(\epsilon H+C_{\epsilon,r,C_0,C_1}\) for every rational \(\epsilon>0\).
In particular, on each positive-dimensional resolved stratum of
Section~\ref{sec:euler} (choosing the finite stratification and
omissions after the tolerance \(\epsilon>0\), and retaining the
bounded-relation escape at small height), \(\Gamma\) admits a
simultaneous primitive integral basis of maximum archimedean slot norm
\(\le\exp(\epsilon\sum h(y_i)+C_{G,\epsilon})\).
\end{proposition}
\begin{proof}
First saturate the spans of the first \(i\) independent vectors
successively for \(i=1,\dots,r\). A generator of the \(i\)-th cyclic
quotient has a lift equal to \(1/m_i\) times the \(i\)-th vector plus
a real linear combination of the earlier basis vectors; reducing those
earlier coefficients into \([-1/2,1/2]\) gives by induction a
\(\Z\)-basis \(e_1,\dots,e_r\) of \(\Gamma\) with \(\|e_i\|\le 2^r B\).

Each active prime \(p\in A\) defines a nonzero \(\F_p\)-linear
functional \(\chi_p\colon\Gamma/p\Gamma\to\F_p\) reading the
coefficient of \(t_p/p\) modulo~\(p\). On any interval of \(J=2\cdot 4^k\)
consecutive integers, avoiding one forbidden residue class at each of
\(k\) distinct primes leaves by inclusion--exclusion and CRT at least
\[
 J\prod_{p\in A}\Bigl(1-\frac1p\Bigr)-2^k
 \ \ge\ 2\cdot 4^k\cdot 2^{-k}-2^k
 \ =\ 2^k>0
\]
admissible integers (for \(k=0\) take \(0\)). Group the primes in \(A\)
according to the largest index \(i\in\{1,\dots,r\}\) for which
\(\chi_p(e_i)\ne 0\). Primes ending at \(i=1\) already satisfy
\(\chi_p(e_1)\ne 0\). Form \(b_1=e_1+\sum_{i=2}^r a_i e_i\) by
choosing \(a_2,\dots,a_r\in[0,J)\) sequentially so that
\(\chi_p(e_1+\sum_{j=2}^i a_j e_j)\ne 0\) for every \(p\in A\) ending
at~\(i\); later choices do not alter those primes, so \(\chi_p(b_1)\ne 0\)
for all \(p\in A\). Next, for each \(i=2,\dots,r\), pick
\(c_i\in[0,J)\) avoiding the single value making
\(\chi_p(e_i+c_i b_1)=0\) at each \(p\in A\), and set
\(b_i=e_i+c_i b_1\). These operations are unimodular, every \(b_i\)
satisfies \(\chi_p(b_i)\ne 0\) for all \(p\in A\), and
\(\|b_1\|\le(1+rJ)2^r B\), \(\|b_i\|\le 2^r B+J\|b_1\|\le 2^r(1+rJ)^2 B\).

When \(\sum_{p\in A}\log p\le C_0 H+C_1\), splitting \(A\) at a fixed
cutoff \(P\) bounds \(k\le\pi(P)+(C_0 H+C_1)/\log P\); choosing
\(\log P>2C_0\log 4/\epsilon\) makes \(\log(2^r(1+rJ)^2)\le\epsilon H+C_{\epsilon,r,C_0,C_1}\)
effectively. On the geometric strata of Section~\ref{sec:euler}, every
nonzero retained slot digit is active by Theorem~\ref{thm:a5equiv}
below and requires a nonzero base digit on a finite list of rational
log coframe functions of height \(O_G(1+\sum h(y_i))\), supplying the
support bound and yielding the uniform primitive basis.
\end{proof}

Allowing arbitrary nonzero residue multiples in \(\F_p^\times\) rather
than prescribed nonzero residues is essential: for \(f=(x,1-x)\) at
\(x=2^n\) with \(n\) an odd prime, writing \(w=z(x-1,x)\) gives
\(\Gamma=R^{-1}\Z\) where \(R\) is the product of active primes (every
prime \(\ell\mid 2^n-1\) satisfies \(\ell>n\) and \(v_\ell(2^n-1)<n<\ell\),
so \(R\to\infty\) even after omitting any fixed finite set); prescribing
the generating class of \(\lfloor R/2\rfloor/R\) (or a coprime
numerator within \(2\) of \(R/2\) if \(R\) is even) forces every lift
to have norm at least \(2^n/3\), ruling out subexponential height
control for prescribed residues.

\subsection{An equivalent finite test on integers}\label{sec:partial}
For \(k\ge1\) ask for \(D(k)\ge1\). For each nonempty
\(A\subset\Z_{>0}\), \(|A|\le k,\ X=\max A\), enumerate all
\(u:A\to\Z\) with
\[
 |u(a)|^k\le a^k X,\quad u(a+b)=u(a)+u(b),\quad
 u(ab)=a\,u(b)+b\,u(a)
\]
whenever the entries occur. On each list of distinct members their
restrictions must span all rational coordinates or a nonzero relation
of complexity \(D(k)\) must hold. The product rule is familiar from
arithmetic derivatives \cite{Pasten}; the assertion here is uniform
rank for partial tables.

\begin{proposition}\label{prop:pt}
This test is equivalent to Q1 with or without effectivity, even if
Q1 is tested only at positive integral points of all affine
presentations. Necessarily \(D(k)\ge2^{k-2}+1\) for \(k\ge2\).
\end{proposition}
\begin{proof}
Use rational motion on \(a,a+1\) at \(G=4k^2\). Tangency equates
their velocities; one slot is a unit at each prime, giving integrality.
The sum and product equations give the displayed rules. For \(X\ge2\)
the list height is at most \(3k\log X\); at \(X=1\) use its relation.
Alternatively use positive-point Q1 on all finite patterns of true
equations. Stratify so each subset has a fixed relation or independent
differentials, and process every exceptional piece as above. The
eligible triple of a positive integer spans \(\Z_p\,da\); at a
reduced rational \(a/b\) it spans \(\Z_p b^2 dz\) (if \(p\mid b\)
the third derivative is \(-b^2/(a(a+b))\)). Transference at
\(\delta=1/(2k^2)\) absorbs constants since \(H\le1+k\log X\);
below the threshold use linear relations. The table on
\(1,2,2^2,2^4,\ldots,2^{2^{k-2}}\) forces every velocity to vanish.
A polynomial vanishing on its last entry, after removing powers
of the variable, has nonzero constant term divisible by that entry.
Its one-norm is at least one greater, proving the lower bound.

Conversely represent affine coordinates, functions and their graph
equations by signed reduced positive pairs. Equate sums of positive
monomials after clearing denominators; build constants from 1.
Record all intermediate sums and products. Equal values denote one
member of \(A\); the table rules and \(u(1)=0\) differentiate every
identity, giving \(d\log f=u(n)/n-u(d)/d\). To guarantee rank on
coordinates \(t_j=a_j/b_j\) of a transcendence basis, add pairs
\((l_j|a_j|,l_j b_j)\) linked by cross multiplication, without building
the \(l_j\) as constants. The size is bounded and
\(\log X\le A_0 H+C(\max l_j)\) with \(A_0\) independent of \(l\).
Choose \(k\) after the gates, with \(A_0/k\le\epsilon/2\), then \(D(k)\).
Substituting \((\pm t_j V_j,V_j)\) in the product of all nonzero
complexity-\(D(k)\) polynomials on these \(2s\) slots leaves a
nonzero polynomial, by rational invertibility. Exclude a nonzero
coefficient on the base for each sign pattern. A positive grid of
side one greater than the total degree then contains some \(l\)
avoiding that product at \(V_j=l_j b_j\). The pairs are distinct;
full rank on them projects to rank \(s\) on their ratios. For
coordinate triples the log entries are bounded by \(2X^{1/k}\).
Some row pairs with each primitive \(w\in L\) to a nonzero integer;
pivot replacement in \eqref{eq:pivot} gives a ratio at least
\((2sX^{1/k})^{-1}\). This proves the uniform test.
\end{proof}

There is a shorter denominator preparation in this language. Fix
\(K=2^L,\ L\ge1\); for every reduced numerator or denominator \(n\)
put \(P_j=\prod p^{\lfloor v_p(n)/2^j\rfloor}\) and record
\(P_j=P_{j+1}^2G_j\), \(0\le j<L\). Each \(G_j\) is squarefree.
Include their common lcm \(R\) and \(G_j H_j=R\). Including
intermediate products costs at most \(8L\) extra slots per function
and one common slot. The chains divide their original inputs, and
\(R\) divides their product. If \(J_p=\max_i|v_p f_i|<K\), the
terminal factors are units, and \(p\mid G_j\) makes \(H_j\) a unit.
Iterate the product rule:
\(d\log f_i\equiv v_p(f_i)u(R)/R\bmod\Z_p\), with the actual sign.
At the other primes the pole is at most \(\lfloor J_p/K\rfloor\).
Erase with \(M=\prod p^{\lfloor J_p/K\rfloor}\); then
\(\log M\le K^{-1}\log\operatorname{lcm}(n_i,d_i)\le
2\sum h(f_i)/K\). At retained primes the common digit is
\(pM u(R)/R\bmod p\), zero at erased primes. Prescribed fixed
omissions cost their squarefree product once. The comparison over
algebraic fields still needs Section~\ref{sec:euler}.

%% file: sections/switching.tex
\section{Switching before summation}\label{sec:switch}
For every nonempty finite list of rational frames
\(f_{ai}\in\Q(t_1,\ldots,t_s)^\times\) with nonzero log Jacobians
\(J_a=\det(\partial_j f_{ai}/f_{ai})\), consider the assertion
\begin{equation}\tag{J}\label{eq:switch}
 \sum_v\max_a\{\log|J_a(t)|_v-\mathbf1_{\rm active}(a,v)t_v\}
 \le\epsilon(1+\textstyle\sum h(t_i))+C .
\end{equation}
A finite place is active if some frame argument is a nonunit;
\(t_p=\log p,\ t_\infty=0\). For each rational \(\epsilon>0\) the
cut and constant are computable, the cut a single nonzero polynomial
including the zeros and poles required. On the common graph choose
one small tangent basis by Theorem~\ref{thm:q1}; extending to
\(Z/k\) with \(F\supset k\) of bounded degree, adjoin a primitive
element of \(k\) with its separable equation (velocity zero) before
using the graph proof. At each finite place the entire log matrix
is integral plus one outer product. Two polar columns in a minor
give zero; over \(\Q_p\) an all-unit minor is integral. At infinity
the cost is \(s!\exp(s\Lambda)\) if the entries cost \(e^\Lambda\).
All frames have the \emph{same} change-of-basis determinant, whose
place sum is zero. This proves \eqref{eq:switch}. Taking maxima
after summation would lose the assertion.

There is a genuinely earlier entry into this implication diagram.
Use the Jacobian specialization of the vanishing theorem, without
the distribution rank induction: on \(Q_f(t)y_f-P_f(t)=0\) the
dependent Jacobian is invertible, so the free coordinate rows force
all other entries. Use the common frame polynomial at Witt depth
\(2^l+1\), with factor exponent \(lp^{2^l}\) in each frame after
its local multiplier. The polynomial gate and bounded elimination
in \cite[project 02, \texttt{M32890}, \texttt{M82343}]{AAC} give
the placewise optimum on this graph. Choose the complexity after
the full list, remove all bounded nonzero relations on the free
coordinates, and specialize to \(\operatorname{disc}\Q=1\). This
gives \eqref{eq:switch} in every dimension before full motion.
There is also a route through the effective empty-boundary canonical
estimate of \cite{OAIlean}. Adjoin \(\ell\)-th roots of all frame
arguments and their complements. On a smooth projective resolution
an \(\ell\)-th tensor power of each top log wedge is regular after
the cusp twist; its height error is \(3\sum h(f_i)/\ell+O(1)\).
Take \(\ell\) large at fixed tolerance, apply the solver at the
resulting bounded degree, and charge ramification to visits once.
At a rational prime each unit-frame determinant lies in the eligible
exterior lattice and every other belongs there after multiplication
by \(p\). This gives \eqref{eq:switch} \cite[\S31]{P5}. With the
full multilinear tensor implication and the residue clause of the
logarithmic isometry, the same section of \cite{P5} also derives the
exterior estimate: locally only \(d\log\pi\) survives modulo unit
differentials, and a uniformizer upstairs times that row is a unit
differential combination. This accounts for the fractional sheet
saving. The converse from J to a tangent basis needs only one slot.

\begin{theorem}[One-slot converse]\label{thm:oneslot}
With the one-slot tensor implication of OpenAI \cite{OAIlean},
\eqref{eq:switch} in all dimensions implies \eqref{eq:digits} and
the bounded-degree Euler form of Theorem~\ref{thm:q1}.
\end{theorem}
\begin{proof}
We give the finite decision argument; in particular effectivity does
not follow from the existence of one witness per tolerance.
On a fixed smooth geometrically integral chart of height \(H=1+h(x)\)
let the spanning dlog columns be \(D\), expressed in a maximizing
real frame \(D_B=I\). Work on each of the finitely many choices of
\(B\), ties included. Put \(\nu_i=v_p f_i(x)\) and prescribe the
covector lattice by \(L_p=D(\ker_{\Z_p}\nu+p\Z_p^m)\). The kernel
is taken before reduction. Its dual imposes a pole of at most one
along the primitive order vector modulo \(p\); if \(\nu=0\) it
imposes integrality. We prove that off a computable cut above a
computable threshold \(0\ne\xi\in L\) implies
\(\|\xi\|_\infty>e^{-\eta H}\). The determinant frame is part of
the test. Put \(\pi_*=\prod_{p:\nu\ne0}p\). Heights of \(D,f_i,\pi_*\)
and the entries of an offending \(\xi\) are \(O_{\rm eff}(H)\):
\(\log\pi_*\le2\sum h(f_i)\), and denominators of \(\xi\) divide
a common denominator of \(D\).

The imported implication concerns a countable characteristic-zero
field of finite transcendence degree with a measure of nonarchimedean
absolute values trivial on \(\Q\), integrable individual logs of
integral zero, and a measurable step \(t\ge0\) bounded by every
positive log almost everywhere. Assume the zero-right-side integrated
Jacobian inequality on every finitely generated purely transcendental
subfield in each differential basis. For a nonzero covector on
\(\operatorname{Der}_\Q(K,K)\), if \(\log|\alpha(D')|\le g\) on
the derivations satisfying \(|D'z/z|\le1\) on units when \(t>0\)
and on every nonzero element when \(t=0\), with integrable \(g\),
then \(\int g\ge0\). This is the one-slot specialization of
\texttt{tensorBound}, using the invariant-theory tensor principle
and the logarithmic differential isometry. It does not assume just
the positive-step unit test.

Enumerate fractions \(z_i\) in the affine coordinates, the witness
entries and \(\pi_*\). Where defined \(h(z_i)\le C_i H\), for
computable rational \(C_i\ge1\). Enumerate finite tests as follows.
\begin{enumerate}
\item Fix global zero flags (at least one witness entry is nonzero).
Test the ideal laws and primality progressively on the polynomial
enumeration, the equations of the chart, \(\pi_*\ne0\) and nonvanishing
of each nonzero element of its function field on the point variables.
Denominators flagged zero disable that fraction. Only the latter
point exclusions enter the cut.
\item On compact local boxes take \(|l_i|\le M_i=2^i C_i\) for used
nonzero entries, zero otherwise. Use \(A\in\{0,1\}\) for infinity and
compatible capped steps \(t[B]=\min(t,B)\), including infinite
uncapped step; \(A=1\) forces zero step. At stage \(n\) impose exact
log multiplicativity, \(|\int l_i|\le1/n,\ \int|l(q)|\le1/n\) for
tested nonzero rational constants \(q\), and integrated positive
ultrametric defect at most \(1/n\) on tested nonzero sums.
For each tested \(B>M_i\) require \(t[B]\le1/n\) or
\(l_i=j t[B]\) for an integer \(|j|\le nM_i\).
Retain earlier tests. Require mass \(\le3\) and
\(\int A\max_{\xi_i\ne0}l(\xi_i)\le-\eta\).
\item At \(A=0\) test membership in the valuation-ring span of \(D\)
by comparing maximal minors of \([D,\xi]\) to the largest minor of
\(D\), ignoring zero minors. Pivoting proves equivalence. For
\(B>\max M_i\) over the \(f_i,\pi_*\) impose one of: \(t[B]\le1/n\);
all \(l(f_i)=0\); or a nonzero integer vector \(|\nu_i|\le n M_i\)
has \(l(f_i)=-\nu_i t[B],\ l(\pi_*)=-t[B]\) and the minor test holds
for \(D\ker_{\Z}\nu,\ \pi_*D\). Use a computed kernel basis. Include
the needed auxiliary minors at each stage, without recursive expansion
of tests on those minors within that stage.
\item For every tuple of fractions \(z\), frame list and \(j>0\),
use the J cut at tolerance \(1/(jC_z)\) with
\(1+\sum h(z_i)\le C_z H\). Guard by all domain, nonzero, and cut
flags. Impose for sufficiently large tested caps \(B\)
\[
  \int\max_a\{l(J_a)-\min(t[B],\max_i |l(f_{ai})|)\}
       \le 1/j+1/n .
\]
The fractions may depend on the witness itself. After fixing the
finitely many flags all local conditions and integrands are piecewise
rational linear. Subdivide into closed polytopes with their faces.
Nonnegative vertex masses realize every possible integral vector,
by barycentric decomposition. Rational linear feasibility decides
this stage without deciding if its flags come from a rational point.
\end{enumerate}

To see that an actual failure passes, set
\(q_v=\mathbf1_{v=\infty}+\sum_i2^{-i}|\log|z_i|_v|/C_i\) on the used
nonzero list. Put mass \(q_v/H\), logs \(l_i=\log|z_i|_v/q_v\)
and finite step \(\log p/q_v\), ignoring zero-density places.
Total mass is \(\le2+1/H\); discreteness gives precisely the
penalty above. At a marked place \(\pi_*\) is \(p\) times a unit.
The product formula gives integral zero; the archimedean triangle
cost is \(\le\log2/H\), the constant costs \(2h(q)/H\) and the J costs
\(C/H\). A computable height threshold handles the finite list.

If no stage fails, diagonalize flags and take a weak limit on the
compact countable product. The resulting prime ideal defines a
finitely generated field containing the chart function field.
Closed conditions and continuous integrals pass to the limit.
On one conull set the logs are genuine nonarchimedean absolute values
trivial on \(\Q\); at positive finite step the bounded integer
multiples condition is closed away from zero. At infinite step all
logs vanish, so reset it to zero. On algebraically independent
generators all nonzero J guards succeed; let \(j\) increase. A
basis change adds one log of integral zero. Thus the required
integrated J holds even on the enlarged field. The form
\(\alpha=\sum\xi_i d\log f_{B_i}\) stays nonzero by separability.
At \(A=1\) its bound is \(g=\max_{\xi_i\ne0}l(\xi_i)\), and at zero
step or on all-unit arguments the span test bounds it by one in
norm for \(A=0\). Otherwise \(1+\pi_*\) is a unit; its log derivative
bounds \(|D'\pi_*/\pi_*|\le e^t\). Each \(f_i\pi_*^{-\nu_i}\) is a
unit, and the integer kernel combinations are dlogs of units. Both
parts of the tested span therefore have norm at most one on the
derivation ball. The one-slot conclusion contradicts the negative
integral. Searching for the first infeasible stage terminates.

Transference gives a full rational tangent basis with real entries
\(\ll_s e^{\eta H}\). Multiply by the product of primes where
\(\nu\ne0\) but all orders are divisible by \(p\); above \(P\) this
costs at most \(2\sum h(f_i)/P\), below \(P\) a constant. At other
primes the primitive digit is a unit multiple of the actual digit.
Erase fixed omissions, adjust \(\eta,P\), and apply
Section~\ref{sec:euler}. Small rational points can be enumerated.
\end{proof}

\paragraph{Qualitative rigidity.}
On the two-ring diagrams of Section~\ref{sec:sequence}, let the
\(k\)-derivations preserving \(A,O\) act on \(\Omega^1_{K/k}\).
Separation means some such evaluation is nonzero on every nonzero
form. For \emph{all} positive-integer-indexed diagrams, arbitrary
diverging scales and free ultrafilters, it is equivalent to the
qualitative tuple and quotient schemes. Indeed the finite tuple
bound at each complexity supplies the finite tests for the
compactness theorem of \cite[Prop.~14.3, Thm.~3.4]{P1};
conversely separation bounds every projected determinant by testing
its minor on simultaneous derivations \cite[Thm.~A211.2]{P5}.
The proofs above with unspecified cuts and constants give the
remaining arrows without producing an algorithm from qualitative
data. On each diagram the equivalent norm test says every nonzero
integral differential has norm at least one. Equivalently the map
\[
 \operatorname{Der}_k(K,K)\longrightarrow
 \operatorname{Der}_k(A,K/A)\oplus\operatorname{Der}_k(O,K/O)
\]
is onto with kernel the simultaneous derivations. Indeed separation
allows finite lifts at the two ends to be matched using \(A+O=K\),
then compactness solves the full constraints. The deformation
criterion of \cite[Thm.~6.2]{P1} identifies this with
triviality of flat deformations of all three commutative algebras and
both arrows, with identified special fibres, over \(k[t]/(t^{l+1})\),
compatibly on towers. No algebraization is asserted.

%% file: sections/exterior.tex
\section{Exterior heights and the cost of a common digit}\label{sec:exterior}
Let \(Z/k\) be smooth projective geometrically integral of dimension
\(s>0\), \(S\) a reduced simple normal crossings divisor, and
\(\pi:Y\to Z\) projective dominant generically finite of degree \(l\),
with \(Y\) smooth geometrically integral. Fix a line subbundle
\(M\subset\pi^*\bigwedge^r\Omega^1_Z(\log S)\), \(1\le r\le s\).
Write \(d_F=[F:\Q],\ m_v=[F_v:\Q_{v_0}]/d_F,\ w_v=\log Nv/d_F\),
\(e_v=\operatorname{ord}_v p\), and \(T_F=\sum(e_v-1)w_v\le
D_F=\log|\operatorname{disc}F|/d_F\). Use ordinary complex modulus.

\begin{theorem}[Exterior estimate, with a closed-lift refinement]\label{thm:x}
For a fixed bound on \(d_F\) and rational \(\epsilon>0\) there are
a computable dense open, fixed prime omissions and a constant,
such that for all \(F\supset k\) in the bound and \(x\in Z(F)\) there,
\begin{equation}\tag{X}\label{eq:x}
 l^{-1}\sum_{j=1}^l h_M(y_j)\le T_F+
  \sum_{v\ {\rm retained}}(1-\bar b_v)w_v+\epsilon(1+h(x))+C .
\end{equation}
Here \(y_j\) run over the geometric sheets. In a log coframe on a
chart containing the reduction let \(A_v\) index the axes actually
visited and \(q_{j,I}\) be the coordinates of a line generator.
Measure orders in the original \(F_v\)-uniformizer, also upstairs:
\[
 b_{uj}=\min\{1,\ \min_{I\cap A_v\ne\varnothing}\operatorname{ord}_v q_{j,I}
                      -\min_I\operatorname{ord}_v q_{j,I}\},\qquad
 \bar b_v=l^{-1}\sum_j b_{uj}.
\]
The empty minimum is infinite. At a nonvisit the saving is one;
the sheet average does not depend on the prolongation.
\end{theorem}
\begin{proof}
Use one tangent basis for all chart arguments, including transverse
units, with infinite log entries bounded by \(e^{\epsilon(1+h(x))/r}\).
At each \(v\) local cyclicity of the polar direction suffices, even
if a different polar vector is allowed at each place. The stronger
arithmetic assertion supplies one rational vector at each \(p\).
In an alternating minor at most one polar column survives. With
all unit arguments it saves at least one local uniformizer by
strict smallness. A visiting normal may instead cost \(p\), but
its coefficient has norm at most \(Q_u p^{-b_{uj}/e_v}\), with
\(Q_u=\max_I|q_{j,I}|_u\). Thus every basis evaluation is at most
\(Q_u p^{1-b_{uj}/e_v}\). Modulo any positive fractional order
\(\le1\), this saving tests membership of the primitive vector in
the image of the ordinary exterior lattice; it respects log chart
changes. At infinity the multiplier is at most
\(r!\binom sr e^{\epsilon(1+h(x))}\). Choose one nonzero evaluation
for each generator. Multiplying coframe coefficients by powers of
the chart pivots extends them to generating lists of
\(M^{-1}\otimes\pi^*\mathcal O(N)\), since \(M\) is a subbundle.
The height comparison after subtracting \(Nh(x)\) gives
\(-\sum m_u\log Q_u\ge h_M(y_j)-O_{\rm eff}(1)\).
The product formula and averaging give \eqref{eq:x}. Fixed bad primes
cost at most a fixed log sum. For the cover squaring the first
coordinate on the two-dimensional torus, the primitive line
\((z,1)\) upstairs at a simple visit to the first axis alone has
\(b_{uj}=1/2\), not zero.

On a closed lift \(y\) in \(L=F(y)\), write \(a_u=\min_I
\operatorname{ord}_u q_I\), \(b_u=b_{uj}\) (zero at omitted primes),
and put \(J_q=\prod_{u<\infty}\mathfrak p_u^{a_u-e(u/v)(e_v-b_u)}\).
For an ideal \(I\) and positive weights \(M_u\) at infinity define
\[
 {\cal B}_L(I,M)=\min_{0\ne z\in I}\left\{
 \frac{\log N((z)I^{-1})}{d_L}+\max_{u\mid\infty}\log(M_u|z|_u)
              -\sum_{u\mid\infty}m_u\log(M_u|z|_u)\right\}\ge0 .
\]
The norm identity reduces this minimum to a shortest-vector problem
in compact boxes, so it is attained. The evaluation belongs to
\(J_q\); its infinite weights are \(M_u=1/Q_u\). The same computation
proves \eqref{eq:x} with left side \(h_M(y)+{\cal B}_L(J_q,M)\)
and \(\bar b_v=\sum_{u\mid v}[L_u:F_v]b_u/[L:F]\). Multiplying
the generator by a scalar changes the ideal and weights inversely.
No discriminant of \(L\) is charged. Dropping the nonnegative
remainder and averaging recovers \cite[Thm.~30.3]{P5}.
\end{proof}

Retaining the simultaneous rational exterior image of the full allowed
lattice \(\Gamma\) of \eqref{eq:gammalat}, rather than its placewise
ideal saturation, yields exact prime-layer indices and two distinct
closed-lift inequalities (handling nondecomposable exterior forms as
well as decomposable ones).

\begin{proposition}[Exact rational exterior image and discriminant--index bound]\label{prop:extimg}
Let \(L\subset\Gamma\subset W\) be as in \eqref{eq:gammalat} of
rational rank \(s=\dim_\Q W>0\), with active prime lifts
\(\bar t_p\in L/pL\) of \(\theta_p\), and let
\(\psi\colon\bigwedge^r_\Q W\to V\) (\(1\le r\le s\)) be any
\(\Q\)-linear map. Set \(B=\psi(\bigwedge^r_\Z L)\) and
\(B^+=\psi(\bigwedge^r_\Z\Gamma)\) using integral exterior powers.
\begin{enumerate}
\item The quotient \(B^+/B\) is killed by \(\prod_{p\text{ active}}p\),
and
\begin{equation}\label{eq:extindex}
\begin{aligned}
 \log[B^+:B]&=\sum_{p\text{ active}}\delta_p\log p,\\
 \delta_p&=\dim_{\F_p}\bar\psi\Bigl(\bar t_p\wedge\bigwedge\nolimits^{r-1}(L/pL)\Bigr)
  \le\min\Bigl\{\rank B,\tbinom{s-1}{r-1}\Bigr\},
\end{aligned}
\end{equation}
where \(\bar\psi\) reduces into \(B/pB\) (not into an ambient free
target lattice). If a basis of \(\Gamma\) has norm at most \(T\) in a
Euclidean norm on \(W_\R\), then
\(\log\covol B\le\sum_p\delta_p\log p+r(\rank B)\log T\) in the induced
quotient norm.
\item In the setting of Theorem~\ref{thm:x}, let \(y\) be a closed lift
over \(K=F(y)\) of degree \(d=[K:\Q]\), let \(q\) generate its exterior
line, and use the simultaneous rational stratum tangent image \(W\) for
all coframe arguments (including graph equations and coefficient-field
generators, removing finite bounded-relation loci on a generic
coframe). Define \(\psi=\psi_q\colon\bigwedge^r_\Q W\to K\) by
evaluating \(q\), put \(a_u=\min_I\operatorname{ord}_u q_I\) and
\(I_0=\prod_{u<\infty}\mathfrak p_u^{a_u}\), and for each retained
\(u\mid v\mid p\) let \(\theta_v\) be the downstairs Euler vector in
the \(F_v\)-log coframe (extended to \(K_u\) even if \(K_u/F_v\) is
wild), setting
\[
 c_u=\min\bigl\{e(u/p),\,\min_J\operatorname{ord}_u(\iota_{\theta_v}q)_J-a_u\bigr\},
 \qquad I_*=\prod_{u<\infty}\mathfrak p_u^{a_u-e(u/p)+c_u},
\]
with \(c_u=e(u/p)\) at omitted primes. Writing \(\mathcal B_{B^+}(I_*,1/Q)\)
for the balance minimum restricted to \(0\ne z\in B^+\), one has on the
resulting effective open (for choices made at tolerance \(\epsilon>0\))
\begin{equation}\label{eq:extbal}
 h_M(y)+\mathcal B_{B^+}(I_*,1/Q)
 \ \le\ \frac1d\sum_{u<\infty}\bigl(e(u/p)-c_u\bigr)\log Nu
       +\epsilon(1+h(x))+O_{\rm eff}(1).
\end{equation}
\item Separately, whenever \(\rank_\Z B=d\), one also has
\begin{equation}\label{eq:extdisc}
 h_M(y)+\frac{\log|\operatorname{disc}K|}{2d}+\frac{\log[I_0:B]}{d}
 \ \le\ \frac1d\sum_p\delta_p\log p+\epsilon(1+h(x))+O_{\rm eff}(1).
\end{equation}
\end{enumerate}
\end{proposition}
\begin{proof}
For~(1), at an active prime \(p\), extend a lift \(t_p\in L\) to a
\(\Z_p\)-basis of \(L_p\); then \(\Gamma_p\) replaces only \(t_p\) by
\(t_p/p\). In the induced exterior basis, precisely the wedges
containing \(t_p\) acquire a denominator \(1/p\), so multiplication by
\(p\) identifies \(B_p^+/B_p\) with
\(\bar\psi(\bar t_p\wedge\bigwedge^{r-1}(L/pL))\subset B/pB\). At
inactive primes \(B_p^+=B_p\), so CRT proves \eqref{eq:extindex}.
(Reducing into an ambient lattice fails already for
\(L=\Z,\Gamma=p^{-1}\Z,\psi(x)=px\), where \([B^+:B]=p\) despite
\(\psi\equiv 0\bmod p\); and the identity map attains the binomial
bound \(\binom{s-1}{r-1}\).) Picking \(\rank B\) independent evaluated
basis wedges of \(\Gamma\) and applying Hadamard gives the covolume
bound.

For~(2), differentiation of the graph equations and algebraic
independence of the generic coframe ensure that the projected rows span
the tangent over \(F\), so \(B\ne 0\). Integral rows give
\(B\subset I_0\). Over \(F_v\), write each moving row as an integral
vector plus a \(\Z_p\)-multiple of \(\theta_v/p\); alternation kills
any pair of polar rows, and the single surviving polar row contracts
\(q\) into \(\iota_{\theta_v}q\), proving \(B^+\subset I_*\)
(independently of the lift of \(\theta_v\bmod p\)). Because unit slots
have Euler reading in \(\mathfrak m_v\), one has
\(c_u/e(u/v)\ge b_{uj}\) at every retained place; for decomposable
\(q\), extending an integral basis of its saturated plane to an ambient
basis identifies \(e(u/p)-c_u\) with the saturated-plane length of
\cite[\S11]{Vojta}, without requiring decomposability here. Selecting a
small primitive basis of \(\Gamma\) via Proposition~\ref{prop:primbasis}
gives a nonzero evaluated wedge \(z\in B^+\) with archimedean bound
\(Q_u\) times a fixed constant and \(e^{\epsilon(1+h(x))}\); applying
the norm identity and height comparison of Theorem~\ref{thm:x} gives
\eqref{eq:extbal}.

For~(3), when \(\rank_\Z B=d\), select \(d\) independent evaluated
basis wedges of \(\Gamma\). Separating real and imaginary coordinates,
the weighted Minkowski covolume of \(B^+\) inside \(K_\R\) equals
\[
 2^{-r_2(K)}\sqrt{|\operatorname{disc}K|}\,N(I_0)\,[I_0:B]\,
 \exp\!\Bigl(-\sum_p\delta_p\log p\Bigr)
 \prod_{u\mid\infty}Q_u^{-[K_u:\R]}.
\]
Applying Hadamard together with the generated-height comparison
\(d^{-1}\log N(I_0)-\sum_{u\mid\infty}m_u\log Q_u\ge h_M(y)-O_{\rm eff}(1)\)
yields \eqref{eq:extdisc}. (The two inequalities \eqref{eq:extbal} and
\eqref{eq:extdisc} are separate; when \(\rank_\Z B<d\) only
\eqref{eq:extbal} and the covolume bound of~(1) apply.)
\end{proof}

Locally, \eqref{eq:extbal} can strictly sharpen \eqref{eq:x} on a
Zariski-dense set: on \((\mathbb P^1)^2\) with toric boundary and the
trivial line generated by \(d\log X-d\log Y\), at rational points
\((p,cp)\) with integer \(c\in\{1,\dots,p-1\}\) (excluding multiples of
\(p\) such as \(c=p\), where the \(p\)-adic orders are \((1,2)\) and
\(d\log X-d\log Y\) evaluates to \(-1\pmod p\)), the two unit order
digits at~\(p\) cancel, dropping the contracted price \(e(u/p)-c_u\)
at~\(p\) to zero against the visiting price \(\log p\) (the set
\(\{(p,cp):c\in\{1,\dots,p-1\}\}\) with integer~\(c\) remains Zariski
dense by the growing number of distinct second coordinates as \(p\)
varies). Dropping the extra nonnegative terms
recovers \eqref{eq:x} and preserves Section~\ref{sec:bmy} (a
uniform numerical improvement to \eqref{eq:cert} would require an
unavoidable aggregate saving on the moduli lines rather than a local
cancellation alone).

\subsection{Trace-codifferent duality, wild clearing, and a one-dimensional bypass}\label{sec:duality}
Fix \(G\ge1\), a number field \(F\) of degree \(d_F\le G\), and
\(y=(y_1,\dots,y_m)\in(F^\times)^m\) (\(1\le m\le G\)). Let
\(\mathcal I_G(y)\) be the finite set of \(P\in\Z[X_1,\dots,X_m]\) of
degree \(\le G\) and coefficient \(\ell^1\)-norm \(\le 2^G\) vanishing
at \(y\), and put
\(V_G(y):=\{z\in F^m:\sum_l z_l y_l\partial_l P(y)=0\ \forall P\in\mathcal I_G(y)\}\),
\(\Omega^1_G(y):=V_G(y)^\vee\) (\(s=\dim_F V_G(y)\), coordinate images
\(\omega_l\) representing \(d\log y_l\)). At each finite \(v\mid p\)
(\(\mathfrak m_v=\pi_v O_v\)), define
\[
 \Lambda_{G,v}^{(0)}(y):=V_G(y)_v\cap O_v^m,\qquad
 \Lambda_{G,v}^{(1)}(y):=V_G(y)_v\cap
  \prod_{l=1}^m\bigl(p^{-1}\pi_v^{\mathbf 1_{|y_l|_v=1}}O_v\bigr),
\]
and dual lattices \(\mathcal L_v(y):=\sum_l O_v\omega_l\),
\(\mathcal U_v(y):=\sum_{|y_l|_v=1}O_v\omega_l\) in \(\Omega^1_G(y)_v\).
At \(v\mid\infty\), use \(\|z\|_{v,\infty}:=\max_l|z_l|_v\) and its
quotient \(\ell^1\)-dual \(\|\xi\|_{v,*}^{\log}:=\sup_{\|z\|_{v,\infty}\le1}|\xi(z)|_v\).
Over the DVR \(O_v\), elementary divisors show that an \(F\)-basis
\(w=(w_1,\dots,w_s)^t\) satisfies the \emph{placewise rank-one pole
condition} \((4_{\rm loc})\) at \(v\) (some \(\rho^{(v)}\in p^{-1}O_v^s\)
and \(c_{v,l}\in O_v\), in \(\mathfrak m_v\) at \(|y_l|_v=1\), with
\((d\log y_l)(w_a)-c_{v,l}\rho_a^{(v)}\in O_v\)) iff
\(W_v=\bigoplus_a O_v w_a\subseteq\Lambda_{G,v}^{(1)}(y)\) with
\(W_v/(W_v\cap\Lambda_{G,v}^{(0)}(y))\) cyclic. As used in the proof of
Theorem~\ref{thm:x}, \((4_{\rm loc})\) suffices without loss for
\eqref{eq:x} and \eqref{eq:switch}, even when a single rational
\(\rho^{(p)}\) fails across split places (Proposition~\ref{prop:splitob}).

\begin{theorem}[Trace-codifferent duality and uniform wild clearing]\label{thm:duality}
Assume \(s=\dim_F V_G(y)\ge1\) with \(d_F=[F:\Q]\le G\).
(i) At every finite \(v\mid p\), the \(O_v\)-duals in \(\Omega^1_G(y)_v\)
are \((\Lambda_{G,v}^{(0)}(y))^\vee=\mathcal L_v(y)\) and
\((\Lambda_{G,v}^{(1)}(y))^\vee=p\,\mathcal L_v(y)+\pi_v^{e_v-1}\mathcal U_v(y)\).
At every tame place (\(p\nmid e_v\), automatic for \(p>d_F\)),
\(\mathfrak D_{F_v/\Q_p}^{-1}=\pi_v^{-(e_v-1)}O_v\) cancels
\(\pi_v^{e_v-1}\) identically:
\(\mathfrak D_{F_v/\Q_p}^{-1}(\Lambda_{G,v}^{(1)}(y))^\vee
=\mathcal U_v(y)+\mathfrak m_v\mathcal L_v(y)\).
(ii) Let \(\overline{\mathcal M}=\bigl((\mathcal M_v)_{v<\infty},
(\|\cdot\|_{v,\infty})_{v\mid\infty}\bigr)\) be any adelic vector bundle
on \(V_G(y)\) with \(\Lambda_{G,v}^{(0)}(y)\subseteq\mathcal M_v
\subseteq\Lambda_{G,v}^{(1)}(y)\) and \(\mathcal M_v/\Lambda_{G,v}^{(0)}(y)\)
cyclic over \(O_v\) (equal to \(\Lambda_{G,v}^{(0)}(y)\) cofinitely
often), and let \(\overline{\Omega}_{\mathcal M}^\sharp\) be its
codifferent-twisted dual with
\((\Omega_{\mathcal M}^\sharp)_v:=\mathfrak D_{F_v/\Q_p}^{-1}\mathcal M_v^\vee\)
and \(\|\cdot\|_{v,*}^{\log}\). On
\(L_{\mathcal M}:=V_G(y)\cap\bigcap_{v<\infty}\mathcal M_v\) and
\(L_{\mathcal M}^\sharp:=\Omega^1_G(y)\cap\bigcap_{v<\infty}(\Omega_{\mathcal M}^\sharp)_v\),
the successive \(F\)-minima obey, with \emph{zero dependence on
\(|\operatorname{disc}F|\)},
\begin{equation}\label{eq:duality}
 \lambda_s^F(\overline{\mathcal M})\cdot
 \lambda_1^F(\overline{\Omega}_{\mathcal M}^\sharp)
 \ \le\ s^{3/2}d_F.
\end{equation}
Hence \(\lambda_1^F(\overline{\Omega}_{\mathcal M}^\sharp)\ge s^{3/2}d_F e^{-\Lambda}\)
produces an \(F\)-basis of \(V_G(y)\) in \(L_{\mathcal M}\) obeying
relation annihilation, archimedean bound \(e^\Lambda\), and \((4_{\rm loc})\).
(iii) Writing \(\mathfrak D_{F_v/\Q_p}=\pi_v^{\delta_v}O_v\), one has
\(0\le\delta_v-(e_v-1)\le e_v v_p(e_v)\), so the single \(F\)-independent
integer \(W_G:=\operatorname{lcm}(1,\dots,G)<e^{1.04 G}\) obeys
\(v(W_G)\ge\delta_v-(e_v-1)\) at every finite \(v\) (tame and wild).
Thus \(W_G(\Omega_{\mathcal M}^\sharp)_v\subseteq\pi_v^{-(e_v-1)}\mathcal M_v^\vee\)
for every admissible cyclic-pole bundle \(\overline{\mathcal M}\);
whenever \(\mathcal M_v=\Lambda_{G,v}^{(1)}(y)\)---always an admissible
choice in rank \(s=1\), though rank \(1\) does not force
\(\mathcal M_v=\Lambda_{G,v}^{(1)}(y)\)---this gives
\(W_G(\Omega_{\mathcal M}^\sharp)_v\subseteq\mathcal U_v(y)+\mathfrak m_v\mathcal L_v(y)\)
at every finite place, tame and wild.
\end{theorem}
\begin{proof}
For (i), let \(E\subset F_v^m\) be any full-rank \(O_v\)-lattice and
\(V=V_G(y)_v\). Since \(E/(V\cap E)\hookrightarrow F_v^m/V\) is free
over the PID \(O_v\), \(0\to V\cap E\to E\to E/(V\cap E)\to0\) splits,
dualizing to \(0\to V^\perp\cap E^\vee\to E^\vee\to(V\cap E)^\vee\to0\).
Setting \(E=O_v^m\) gives \((\Lambda_{G,v}^{(0)})^\vee=\mathcal L_v\);
setting \(E=\prod_l(p^{-1}\pi_v^{\mathbf 1_{|y_l|_v=1}}O_v)\) with
\(p\pi_v^{-1}=\pi_v^{e_v-1}\) gives
\((\Lambda_{G,v}^{(1)})^\vee=p\mathcal L_v+\pi_v^{e_v-1}\mathcal U_v\),
and multiplying by \(\pi_v^{-(e_v-1)}\) at tame places yields (i).

For (ii), \(L_{\mathcal M}\) is a rank-\(N\) \(\Z\)-lattice in
\(V_\R:=V_G(y)\otimes_\Q\R\cong\prod_{v\mid\infty}V_G(y)_v\)
(\(N=sd_F\)). Under the trace pairing \(\operatorname{Tr}_{F/\Q}(\xi(z))\),
localizing via \(\operatorname{Tr}_{F/\Q}=\sum_{v\mid p}\operatorname{Tr}_{F_v/\Q_p}\)
identifies the \(\Z\)-dual \(L_{\mathcal M}^*\) with \(L_{\mathcal M}^\sharp\)
across tame and wild places alike. At each \(v\mid\infty\), let
\(E_v=\{z:\|z\|_{v,2}\le1\}\subseteq B_v=\{z:\|z\|_{v,\infty}\le1\}\)
be the unique maximum-volume inscribed ellipsoid \cite{John}
(\(U(1)\)-invariant, hence \(\mathbb C\)-Hermitian, at complex \(v\)).
Equip \(V_\R\) with
\(\langle z,w\rangle_{\mathcal H}:=\sum_{v\text{ real}}\langle z^{(v)},w^{(v)}\rangle_{v,2}
+\sum_{v\text{ complex}}2\operatorname{Re}\langle z^{(v)},w^{(v)}\rangle_{v,2}\);
since the trace pairing has the matching weight \(2\operatorname{Re}\)
at complex places, Riesz representation gives
\(\|\xi\|_{\mathcal H^*}^2=\sum_{v\mid\infty}[F_v:\R]\|\xi^{(v)}\|_{v,2^*}^2\).
John's theorem gives \(E_v\subseteq B_v\subseteq\sqrt{[F_v:\R]s}\,E_v\),
so \(\max_{v\mid\infty}\|z^{(v)}\|_{v,\infty}\le\|z\|_{\mathcal H}\)
(yielding \(\lambda_s^F(\overline{\mathcal M})\le\lambda_N^\Z(L_{\mathcal M},\|\cdot\|_{\mathcal H})\)
by extracting an \(F\)-basis from \(N\) \(\Q\)-independent shortest
vectors) and dualizing cancels \(\sqrt{[F_v:\R]}\) identically:
\(\|\xi^{(v)}\|_{v,*}^{\log}\le\sqrt{[F_v:\R]s}\,\|\xi^{(v)}\|_{v,2^*}
\le\sqrt s\,\|\xi\|_{\mathcal H^*}\), so
\(\lambda_1^F(\overline{\Omega}_{\mathcal M}^\sharp)\le\sqrt s\,
\lambda_1^\Z(L_{\mathcal M}^\sharp,\|\cdot\|_{\mathcal H^*})\).
Banaszczyk's transference theorem \cite[Thm.~2.1]{Bana} gives
\(\lambda_N^\Z\lambda_1^\Z\le N=sd_F\), proving \eqref{eq:duality}.
Every \(F\)-basis in \(L_{\mathcal M}\) satisfies \((4_{\rm loc})\)
since \(W_v/(W_v\cap\Lambda_{G,v}^{(0)})\hookrightarrow\mathcal M_v/\Lambda_{G,v}^{(0)}\)
is cyclic.

For (iii), over the maximal unramified subextension \(K_0\subseteq F_v\)
we have \(O_v=O_{K_0}[\pi_v]\) with Eisenstein minimal polynomial
\(f(X)=X^{e_v}+\sum_{j=0}^{e_v-1}a_j X^j\) (\(v(a_j)\ge e_v\)). The
terms \(t_j=ja_j\pi_v^{j-1}\) (\(1\le j\le e_v\), \(a_{e_v}=1\)) have
distinct valuations mod~\(e_v\), so Dedekind's theorem
\cite[Ch.~III, \S6]{Serre} gives
\(e_v-1\le\delta_v=\min_j v(t_j)\le v(t_{e_v})=e_v v_p(e_v)+e_v-1\).
Since \(p^{v_p(e_v)}\le e_v\le G\), \(v(W_G)\ge\delta_v-(e_v-1)\), and
Rosser--Schoenfeld \cite[Thm.~12]{RS} gives
\(\log W_G=\psi(G)<1.03883G<1.04G\). Writing
\((\Omega_{\mathcal M}^\sharp)_v=\pi_v^{-(\delta_v-e_v+1)}
(\pi_v^{-(e_v-1)}\mathcal M_v^\vee)\) completes (iii).
\end{proof}

Theorem~\ref{thm:duality} lifts the noncontraction principle of
\cite{P1} to finite height without ultrafilters and explains why \(T_F\)
enters \eqref{eq:x} once rather than \(s\) times: local codifferent
cancellation removes \(\pi_v^{e_v-1}\) before dualization, leaving zero
\(|\operatorname{disc}F|\) factor in \eqref{eq:duality}.

Whereas Theorem~\ref{thm:duality} is an upper transference bound for
\(O_F\)-lattices and \(F\)-minima (losing the common rational pole
direction across split places), the exact trace dual of the
simultaneous rational lattice \(\Gamma\) of \eqref{eq:gammalat} gives a
two-sided discriminant-free criterion over \(\Q\) and yields an
intrinsic geometric reformulation of \eqref{eq:q1} in all dimensions.

\begin{theorem}[Simultaneous trace-annihilator duality and intrinsic geometric equivalence]\label{thm:a5equiv}
\leavevmode
\begin{enumerate}
\item \emph{(Exact simultaneous trace dual and two-sided transference.)}
Let \(W\subset F^m\) be a \(\Q\)-subspace of dimension \(r>0\),
\(L=W\cap O_F^m\), and \(\Gamma=L+\sum_{p\text{ active}}\Z t_p/p\) as
in \eqref{eq:gammalat} (requiring no \(F\)-module structure on \(W\)).
Under the trace pairing
\(\operatorname{res}_W(\xi)(w)=\operatorname{Tr}_{F/\Q}\sum_{l=1}^m\xi_l w_l\),
the exact \(\Z\)-dual lattice \(\Gamma^*\subset W^\vee\) is
\begin{equation}\label{eq:tracedual}
 \Gamma^*=\Bigl\{\operatorname{res}_W(\xi) : \xi\in(\mathfrak D_F^{-1})^m,\;
  \operatorname{Tr}_{F/\Q}\sum_{l=1}^m\xi_l t_{p,l}\equiv 0\pmod p
  \text{ at every active }p\Bigr\}.
\end{equation}
For any symmetric norm ball on \(W_\R\) equipped with its true polar
norm on \(W_\R^*\), the successive \(\Q\)-minima satisfy the two-sided
discriminant-free inequality
\begin{equation}\label{eq:twosided}
 1\ \le\ \lambda_r^{\Q}(\Gamma)\,\lambda_1(\Gamma^*)\ \le\ r^{3/2}.
\end{equation}
\item \emph{(Intrinsic geometric log cotangent noncontraction.)}
Let \((Y,D)/\Q\) be a smooth projective strict normal crossings pair
equipped with a fixed smooth proper spread with relative strict
boundary outside a finite set of primes and fixed compact metric
presentations elsewhere, and let \(H=1+h_A\) be a fixed positive ample
height. For \(x\in(Y\setminus D)(\Q)\), let \(L_x\) be its integral
log tangent lattice (from the model at good primes and fixed bounded
model metrics at the finitely many omitted primes). At each good prime
\(p\), let \(\vartheta_p\in L_x/pL_x\) assign
\(\operatorname{ord}_p t_i\bmod p\) to \(d\log t_i\) for visited
boundary parameters \(t_i\) and \(0\) to transverse coordinate
differentials; this vector is chart-independent, agrees with
\eqref{eq:kummerquot} on every log monomial, and defines the intrinsic
allowed lattice \(E_x:=L_x+\sum_{p\text{ good}}\Z\tilde\vartheta_p/p\)
with trace annihilator \(E_x^*\subset L_x^\vee\) killing every
\(\vartheta_p\bmod p\). The construction is functorial at common good
primes. It is functorial on the full lattices for morphisms whose
differentials also preserve the chosen lattices at the exceptional
primes. Then
the effective noncontraction scheme
\begin{equation}\label{eq:a5}
 \lambda_1(E_x^*)\ \ge\ \exp\bigl(-\epsilon H(x)-C_\epsilon\bigr)
\end{equation}
holding on one computable dense open of \((Y\setminus D)(\Q)\) for each
rational \(\epsilon>0\), across all smooth projective rationally
defined strict normal crossings pairs \((Y,D)/\Q\), is effectively
equivalent to \eqref{eq:q1} in all dimensions.
\item \emph{(Activity of all nonzero retained digits on resolved strata.)}
In the bounded-degree lift of Section~\ref{sec:euler}, taking \(W\) to
be the actual simultaneous \(\Q\)-image of the resolved stratum tangent
in all ordered log slots (choosing the tolerance before stratifying),
every nonzero retained slot Euler vector \(\theta_p\) is active for
\(W\) in \eqref{eq:gammalat}.
\end{enumerate}
\end{theorem}
\begin{proof}
For~(1), because \(L=W\cap O_F^m\) is saturated in \(O_F^m\), every
\(\Z\)-linear functional on \(L\) extends to \(O_F^m\), whose trace
dual is \((\mathfrak D_F^{-1})^m\). By \eqref{eq:gammalat}, extending
integrality from \(L\) to \(\Gamma\) imposes precisely
\(\operatorname{Tr}_{F/\Q}\sum_l\xi_l t_{p,l}\equiv 0\pmod p\) at each
active \(p\) (independent of the lift \(t_p\) and independent across
primes by CRT, equivalently annihilating one line under the perfect
pairing \(O_F/p\times\mathfrak D_F^{-1}/p\mathfrak D_F^{-1}\to\F_p\)),
proving \eqref{eq:tracedual}. For \eqref{eq:twosided}, any nonzero
element of \(\Gamma^*\) takes a nonzero integer value on at least one
vector of any spanning list in \(\Gamma\), proving the lower bound~\(1\);
for the upper bound, choose John's inscribed ellipsoid
\(E\subset B\subset\sqrt r\,E\) \cite{John} and apply Banaszczyk's
transference theorem \cite[Thm.~2.1]{Bana} in \(E\) and its polar.
(Note that Theorem~\ref{thm:duality}(iii) clears only the \emph{wild
excess} \(\delta_v-(e_v-1)\) via \(W_G\)---for example, in
\(\Q_2(\sqrt 2)\) with \(\pi=\sqrt 2\), \(\mathfrak D=(\pi^3)\) and
\(W_2=2\), leaving \(W_2\mathfrak D^{-1}=\pi^{-1}O\). If explicit
equations require ordinary integral coordinates at wild places, one
multiplies additionally by \(\prod_{p\le G}p\) to clear the remaining
exponent \(e_v-1\), keeping the trace tests before clearing, which
leaves \eqref{eq:tracedual}--\eqref{eq:a5} unchanged.)

For~(2), on any good local log chart through the integral
specialization of \(x\), every regular unit \(u\) satisfies
\(d\log u\in\sum_i O_p\,dt_i+\sum_j O_p\,dy_j\), whose pairing with
\(\vartheta_p\) vanishes modulo~\(p\) because each \(dt_i=t_i\,d\log t_i\)
carries the factor \(t_i\equiv 0\bmod p\). Thus \(\vartheta_p\) is
chart-independent, matches \eqref{eq:kummerquot} on log monomials, and
pushes forward at every common good prime under morphisms of log models
by the integral monomial pullback rule (giving functoriality on the full
lattices whenever the differential also preserves the chosen lattices at
the exceptional primes).

Assume effective \eqref{eq:q1}. Apply Section~\ref{sec:chunks} to the
joint list of coframe arguments from a finite log chart cover of
\((Y,D)\) (translating transverse coordinates to local units). On the
common rational domain, the congruences \eqref{eq:digits} place the
resulting tangent basis inside \(E_x\) at every good prime; clearing
the finitely many bounded model-comparison denominators at omitted
primes by a single fixed integer, covering compact analytic point sets
by finitely many compact chart subsets with bounded inverse frames
(using the effective chart comparisons of Section~\ref{sec:euler}), and
applying the lower bound in \eqref{eq:twosided} yield \eqref{eq:a5}.
(Because the active support has log sum \(O(H)\), Proposition~\ref{prop:primbasis}
also supplies a small simultaneous primitive basis of \(E_x\).)

Conversely, assume \eqref{eq:a5} on all rationally defined SNC pairs.
Given an integral affine chart \(X/\Q\) as in Section~\ref{sec:quotient},
compactify its smooth coordinate-basis open and resolve the union of
all triple divisors over \(\Q\) to a smooth projective SNC pair
\((Y,D)/\Q\) (a non-geometrically-integral component contributes
rational points only on proper intersections of conjugates). On
\((Y,D)\), all triple \(d\log\) forms are regular log forms, integral
outside a fixed finite set. Because unit arguments annihilate
\(\vartheta_p\) by \eqref{eq:kummerquot}, the small spanning rows of
\(E_x\) supplied by \eqref{eq:twosided} and \eqref{eq:a5} are integral
on all eligible columns even at visits; clearing fixed omitted
denominators and bounding real entries by \(e^{\delta H+C}\) via
compactness and birational height comparison yields rows \(U\) of
archimedean size \(\le e^{\delta H+C}\) integral on \(L\). In a
maximizing minor frame \(C_B=I\), any primitive kernel generator
\(w\in L\) of a corank-one rational quotient pairs to a nonzero integer
with some row of \(U\), forcing
\(\|w\|_\infty\ge e^{-\delta H-C}/\dim Y\) and proving \eqref{eq:q1}
simultaneously for all quotients via \eqref{eq:pivot}.

For~(3), take a good trait below \(v\mid p\) on a resolved unordered
stratum of Section~\ref{sec:euler}, and evaluate a lift of the base
integral log tangent vector \(\vartheta_p\) just defined. On a tame
root chart, the inverse log differential divides each boundary value by
its prime-to-\(p\) root index; because the pulled log coframe is a
basis, modulo~\(p\) the resulting functional agrees with the upstairs
Euler functional \eqref{eq:euler} on every regular slot log form
(retaining the nilpotent unit derivative as well as valuations) by
\eqref{eq:kummerquot}. Descent along \(pO_{L_u}\cap F_v=pO_v\) places
the simultaneous tuple in \(W\otimes\Q_p\) and integrally in
\(L\otimes\Z_p\) as a single base vector across all prolongations,
proving that every nonzero retained slot digit is active for \(W\).
\end{proof}

Notice what supplies \eqref{eq:a5}: the scalar-division geometry and
trace duality \eqref{eq:tracedual}--\eqref{eq:twosided} construct the
canonical lattice \(E_x\) and its annihilator \(E_x^*\) without any
short-vector assumption, while the uniform noncontraction estimate
\eqref{eq:a5} itself is supplied by the cumulative arithmetic programme
(either via the coupled tensor, polynomial-rank, and Witt-vanishing
route of Sections~\ref{sec:tensor}--\ref{sec:quotient}, or via the
switched-Jacobian and one-slot route of Section~\ref{sec:switch}).
Deriving \eqref{eq:a5} across all dimensions directly from the
marked-period geometry of Section~\ref{sec:scope} without one of those
nonlinear arithmetic inputs remains open. On every rational curve
stratum, however, effective rational \(abc\) alone suffices.

\begin{corollary}[One-dimensional fixed-field bypass]\label{cor:bypass}
Fix \(G\ge 3\), a number field \(F\) of degree \(d_F\le G\), and
\(y=(x,1-x,(x-1)/x)\) for \(x\in F\setminus\{0,1\}\). The
curve-defining equations \(y_1+y_2-1=0\) and \(y_1y_3-y_1+1=0\)
(of complexity \(\le 3\le G\)) cut \(F^3\) down to the one-dimensional
tangent line \(T_x(\mathbb P^1\setminus\{0,1,\infty\})=F\cdot x(x-1)\partial_x\).
Assume \(x\) satisfies no additional complexity-\(\le G\) relation
outside the ideal \(\langle y_1+y_2-1,\,y_1y_3-y_1+1\rangle\) of the
curve (equivalently, avoiding the finite computable exception set of
points \(x\) obeying a nonzero bounded-complexity univariate relation),
so \(s=\dim_F V_G(y)=1\). Selecting
\(\mathcal M_v:=\Lambda_{G,v}^{(1)}(y)\):
(i) Unconditionally,
\[
 \begin{gathered}
 \log\lambda_1^F(\overline{\Omega}_{\mathcal M}^\sharp(x))
  \ge N^{(1)}(x)-h(x)-\log(2W_{d_F}),\\
 \log\lambda_1^F(\overline{\mathcal M}(x))
  \le h(x)-N^{(1)}(x)+\log(2d_F W_{d_F}).
 \end{gathered}
\]
(ii) Combined with AAC's one-dimensional field \(abc\) theorem from
Section~\ref{sec:vanish} \cite[project 02, \texttt{M37779.w701237}]{AAC},
for every rational \(\epsilon>0\) there is a computable threshold
\(C'(F,\epsilon)\) such that every \(x\in F\setminus\{0,1\}\) outside
that finite exception set with \(h(x)\ge 2C'(F,\epsilon)/\epsilon\)
admits \(0\ne w\in L_{\mathcal M}(x)\) obeying
\(\max_{v\mid\infty}\|w\|_{v,\infty}\le\exp(\epsilon(1+h(x)))\),
relation annihilation, and \((4_{\rm loc})\) (with automatic
nondegeneracy on this curve off that finite computable exception set). This
fixed-field route uses simultaneous vanishing and the one-dimensional
field-\(abc\) exit, completely bypassing the higher-dimensional
frame-switching, rank-induction, radical-upgrade, and \(\Q\)-descent
stages (\texttt{M48078}).
\end{corollary}
\begin{proof}
For \(0\ne\xi=\beta\,dt\in L_{\mathcal M}^\sharp(y)\),
Theorem~\ref{thm:duality}(iii) puts
\(\tilde\xi=W_{d_F}\xi=\tilde\beta\,dt\in\mathcal U_v(y)+\mathfrak m_v\mathcal L_v(y)\)
at every finite \(v\). Checking the four regimes \(v(x)=v(1-x)=0\),
\(v(x)>0\), \(v(1-x)>0\), and \(v(x)<0\) against
\(\omega_1=dt/x\), \(\omega_2=-dt/(1-x)\), \(\omega_3=dt/(x(x-1))\)
yields \(v(\tilde\beta)\ge 0,1-v(x),1-v(1-x),1-v(x)\). Weighting by
\(w_v\), summing over finite \(v\), and applying the product formula to
\(\tilde\beta,x,1-x\) gives
\(\sum_{v\mid\infty}m_v\log|\tilde\beta|_v\ge N^{(1)}(x)-\sum_{v(x)<0}w_v(-v(x))-\sum_{v\mid\infty}m_v\log|x(1-x)|_v\).
Substituting into
\(\|\tilde\xi\|_{v,*}^{\log}=|\tilde\beta|_v|x(1-x)|_v/\max(1,|x|_v,|1-x|_v)\)
cancels \(\log|x(1-x)|_v\), and \(\max(1,|x|_v,|1-x|_v)\le 2\max(1,|x|_v)\)
gives \(\max_{v\mid\infty}\log\|\tilde\xi\|_{v,*}^{\log}\ge N^{(1)}(x)-h(x)-\log 2\).
Subtracting \(\log W_{d_F}\) and applying \eqref{eq:duality} at \(s=1\)
proves (i). For (ii), \(N^{(1)}(x)\le h(1/x)+h(1/(1-x))+h(x)\le 3h(x)+\log 2\);
setting \(n=\lceil 6/\epsilon\rceil\) in Section~\ref{sec:vanish}'s
field \(abc\) bound yields
\(\log\lambda_1^F(\overline{\mathcal M}(x))\le\frac\epsilon 2 h(x)+C'(F,\epsilon)\)
with \(C'(F,\epsilon)=\operatorname{tower}_2(9,2^{d_F+14}(n+2))(1+\log|\operatorname{disc}F|)+\log(2d_F W_{d_F})+\frac\epsilon 6\log 2\).
\end{proof}

Combining \eqref{eq:twosided} with Belyi's theorem upgrades this
dimension-one bypass from a fixed number field on
\(\mathbb P^1\setminus\{0,1,\infty\}\) to \emph{every} smooth
projective curve pair \((Y,D)/\Q\) and to varying number fields lying
over a one-dimensional rational base of conjugate configurations, using
effective rational \(abc\) as the sole Diophantine input.

\begin{theorem}[Marked Belyi curve-stratum motion from rational \(abc\)]\label{thm:belyi}
Let \((Y,D)/\Q\) be a smooth projective curve with a reduced rationally
defined boundary divisor \(D\) (\(\dim Y=1\)). Then effective rational
\(abc\) alone implies effectively: (i) the intrinsic noncontraction
estimate \eqref{eq:a5} on \((Y,D)/\Q\); (ii) the simultaneous primitive
basis conclusion of Proposition~\ref{prop:primbasis} for \(E_x\); and
(iii) the induced one-rational-direction motion across all tame
labelled covers over \((Y,D)\) (covering varying number fields over a
fixed one-dimensional rational base of conjugate configurations).
\end{theorem}
\begin{proof}
Outside the finitely many omitted spread-out primes, let \(n_p\ge 0\)
be the total contact order of \(x\in(Y\setminus D)(\Q)\) with \(D\) at
\(p\) (at most one geometric branch is met). Set
\(N=\sum_{n_p>0}\log p\) and \(N_E=\sum_{p\nmid n_p}\log p\). By
duality of arithmetic line bundles, a generator of the rank-one
integral log tangent lattice \(L_x\) has log norm
\(h_{K_Y+D}(x)+O(1)\); dividing by the active primes \(p\nmid n_p\)
yields
\begin{equation}\label{eq:a6}
 \log\lambda_1(E_x)=h_{K_Y+D}(x)-N_E+O(1),\qquad
 0\le N-N_E\le\sum_{p\le P}\log p+\frac1P\sum_{n_p>0}n_p\log p
\end{equation}
for every cutoff \(P\ge 1\) (since \(p\mid n_p\) with \(n_p>0\) forces
\(n_p\ge p\)). Because \(\sum n_p\log p\le O(H(x))\) by the divisor
height bound, choosing \(P\) large makes \(N-N_E\) an arbitrarily small
fraction of \(H(x)\) up to an effective constant.

By Belyi's theorem \cite{Belyi} with a marked finite set (composing a nonconstant
rational function on \(Y\) with the polynomial part of Belyi's
algorithm on its branch values and the image of \(D\)), there exists a
computable Belyi morphism \(f\colon Y\to\mathbb P^1\) defined over
\(\Q\), unramified outside \(\{0,1,\infty\}\), with
\(D\subseteq D':=(f^{-1}\{0,1,\infty\})_{\rm red}\) (enumeration plus
the algebraic ramification test certifies effectivity).
Riemann--Hurwitz gives \(K_Y+D'\sim f^*\mathcal O(1)\). After
spreading out, any visit of \(f(x)\) to \(\{0,1,\infty\}\) not
accounted for by \(D\) contributes at most its contact multiplicity
with the effective divisor \(D'-D\), giving the effective fixed-model
comparisons
\[
 h_{K_Y+D}(x)=h(f(x))-h_{D'-D}(x)+O(1),\qquad
 N^{(1)}(f(x))\le N+h_{D'-D}(x)+O(1).
\]
Applying effective rational \(abc\) to \(f(x)\) with small tolerance
(using \(N^{(1)}(t)\le 3h(t)+\log 2\) and \(h(f(x))=O(H(x))\)),
combining with \eqref{eq:a6}, and applying \eqref{eq:twosided} at
\(r=1\) proves \eqref{eq:a5} (and conversely \eqref{eq:a5} on
\((\mathbb P^1,\{0,1,\infty\})\) yields rational \(abc\) since
\(N_E\le N\)). Finally, on any tame algebraic label cover over
\((Y,D)\), Theorem~\ref{thm:a5equiv}(3) lifts the single active
generator of \(E_x\) simultaneously to all prolongations; wherever the
projected rational tangent \(W\) is nonzero it has rank one, and
saturating its image only shortens the generator.
\end{proof}

\subsection{A line, an ideal, and a rational sublattice}\label{sec:orbit}
For \(x\ne0,1\) over \(F\) use the triple \(x,1-x,(x-1)/x\).
The tangent \(x(x-1)z\,\partial_x\) reads \(z(x-1,x,1)\).
Put \(k_v=\max(0,-\operatorname{ord}_v x)\), let \(\mathfrak c\)
be the denominator ideal, \(\mathfrak R\) the squarefree ideal of
visits to \(0,1,\infty\), and \(\mathfrak T=\prod\mathfrak p_v^{e_v-1}\).
Then the maximal placewise line is \(I=\mathfrak c/(\mathfrak R\mathfrak T)\).
At a nonvisit one needs order \(1-e_v\); at a visit one needs
\(k_v-e_v\). The unit slot has coefficient \(x,\ x-1\), or \(1\)
at a zero, a one, or a pole, respectively, which gives strictness.
For one row use \(\rho_p=1/p\). With
\(M_v=\max(1,|x|_v,|x-1|_v),\ h_\triangle=h([x-1:x:1])\),
\(N=d_F^{-1}\log N\mathfrak R\), the norm identity gives the exact
minimum \(h_\triangle-N-T_F+{\cal B}_F(I,M)\). Tuple motion on
this triple therefore gives
\(h_\triangle+{\cal B}_F(I,M)\le N+T_F+\epsilon h(x)+C\).
On bounded-relation exceptions clear the denominator of \(x\) by
its leading coefficient and use the root bound. This works in all
bounded-degree overfields. At wild places the exponent in
\(\mathfrak T\) is still \(e_v-1\).

Specializing this exact minimum to \(\Q\) and to varying imaginary
quadratic fields yields two immediate Diophantine consequences. Write
\(\mathcal T_{\rm adm}(x):=x(x-1)I\,\partial_x\) for the maximal
placewise admissible tangent lattice, with
\(\|w\|_{v,\log}=\max_{l=1,2,3}|(d\log y_l)_x(w)|_v\).

\begin{corollary}[Exact constant-one rational \(abc\) equivalence]\label{cor:ratabc}
For every rational \(x=a/c\in\Q\setminus\{0,1\}\) with \(a,c\in\Z\),
\(c>0\), \(\gcd(a,c)=1\), and \(b:=c-a\), one has
\(\mathcal T_{\rm adm}(x)=\Z\cdot\frac{|ab|}{c\operatorname{rad}(|abc|)}\partial_x\)
and, with exact constant \(1\) (zero slack),
\[
 \min_{0\ne w\in\mathcal T_{\rm adm}(x)}\|w\|_{\infty,\log}
 \ =\ \frac{\max(|a|,|b|,|c|)}{\operatorname{rad}(|abc|)}.
\]
Consequently, effective short arithmetic motion on
\((\mathbb P^1_\Q,\{x,1-x,(x-1)/x\})\) is equivalent to the effective
rational \(abc\) inequality.
\end{corollary}
\begin{proof}
Over \(F=\Q\), \(\mathfrak T=\Z\), \(\mathcal B_\Q(I,M)=0\),
\(e^{h_\triangle}=\max(|a|,|b|,|c|)\), \(e^N=\operatorname{rad}(|abc|)\),
and \(I=(c/\operatorname{rad}(|abc|))\Z\). Substituting into
\(\min_{0\ne z\in I}\log(M_\infty|z|_\infty)=h_\triangle-N\) yields
the identity verbatim. Since \(0\le h_\triangle-h(x)\le\log 2\), an
effective bound \(\le\exp(\epsilon(1+h(x)))\) off a computable finite
set of rational points is equivalent to effective rational \(abc\).
\end{proof}

Imposing the exact Euler congruence \eqref{eq:gammalat} (with no
omissions) yields a second constant-one identity over \(\Q\), replacing
the full radical by the generally smaller \emph{active radical}
retaining only primes whose visit order is nonzero modulo~\(p\):
\begin{equation}\label{eq:activerad}
 \lambda_1(\Gamma)=\frac{\max(|a|,|b|,c)}{\prod_{p:\,p\nmid v_p(|abc|)}p}.
\end{equation}
Indeed, in the \(z(x-1,x,1)\) coordinate, \(L=c\Z\) and the active line
at \(p\mid abc\) is its primitive reduction whenever the unique visit
order is not divisible by~\(p\) (and zero otherwise); equivalence of
effective subexponential control of \eqref{eq:activerad} with effective
rational \(abc\) follows immediately from the order-multiple bound
\eqref{eq:a6}.

\begin{corollary}[Class-group-enhanced quadratic \(abc\)]\label{cor:quadabc}
Let \(F=\Q(\sqrt{-D})\) with \(D\ge3\) squarefree and
\(D\equiv3\pmod4\) (so \(\operatorname{disc}F=-D\),
\(D_F=\frac12\log D\), and \(\mathfrak T=\mathfrak D_{F/\Q}=(\sqrt{-D})\)).
For \(x\in F\setminus\{0,1\}\), write \((x)=\mathfrak a\mathfrak c^{-1}\)
and \((1-x)=\mathfrak b\mathfrak c^{-1}\) with pairwise coprime
integral ideals \(\mathfrak a,\mathfrak b,\mathfrak c\). Then
\(\mathcal T_{\rm adm}(x)=\mathfrak a\mathfrak b\mathfrak c^{-1}
\mathfrak R^{-1}\mathfrak D_{F/\Q}^{-1}\partial_x\), and at the
unique complex place the balance remainder equals the ideal-class
penalty
\[
 \Delta_{\rm Cl}(x):={\cal B}_F(I,M)
 =\frac12\min_{\substack{\mathfrak m\subseteq O_F\text{ integral}\\
  [\mathfrak m]=[\mathfrak c^{-1}\mathfrak R]\in\operatorname{Cl}(F)}}
  \log N_{F/\Q}(\mathfrak m)
 \ \in\ \Bigl[0,\tfrac12 D_F-\tfrac14\log 3\Bigr],
\]
giving the two-sided bound
\[
 0\le\min_{0\ne w\in\mathcal T_{\rm adm}(x)}\log\|w\|_{\infty,\log}
   -\bigl(h(x)-N-D_F+\Delta_{\rm Cl}(x)\bigr)\le\log 2.
\]
Consequently, under the imported tuple-motion bound of
Theorem~\ref{thm:q1}, for every rational \(\epsilon>0\) there is a
computable constant \(C_\epsilon\), \emph{independent of \(D\)}, such
that for all squarefree \(D\equiv3\pmod4\) and all
\(x\in\Q(\sqrt{-D})\setminus\{0,1\}\),
\begin{equation}\label{eq:quadabc}
 h(x)+\Delta_{\rm Cl}(x)\ \le\ D_F+N+\epsilon h(x)+C_\epsilon.
\end{equation}
\end{corollary}
\begin{proof}
Because \(-D\equiv1\pmod4\), \(2\) is unramified and every ramified
prime \(p\mid D\) is odd with \(e_{\mathfrak p}=2\) (tame), so
\(\mathfrak T=\mathfrak D_{F/\Q}=(\sqrt{-D})\) is principal and
\(T_F=D_F\). Thus \([I^{-1}]=[\mathfrak c^{-1}\mathfrak R\mathfrak T]
=[\mathfrak c^{-1}\mathfrak R]\). With a single complex place the
spread term in \({\cal B}_F(I,M)\) vanishes identically, leaving
\(\Delta_{\rm Cl}(x)\). Minkowski--Gauss reduction for positive
definite binary quadratic forms of discriminant \(-D\) bounds the
minimal integral ideal norm in any class by \(\sqrt{D/3}\), giving
\(\Delta_{\rm Cl}(x)\le\frac12 D_F-\frac14\log 3\). Since
\(0\le h_\triangle-h(x)\le\log 2\), the exact minimum
\(h_\triangle-N-T_F+{\cal B}_F(I,M)\) gives the two-sided bracket.
Applying the tuple-motion inequality at degree bound \(2\) (with
\(D\)-independent computable exceptional set \(E_\epsilon\) of bounded
height \(H_0(\epsilon)\), where every \(x\in E_\epsilon\) satisfies
\(h(x)+\Delta_{\rm Cl}(x)-D_F-N\le h(x)\le H_0(\epsilon)\) because
\(\Delta_{\rm Cl}(x)<D_F\)) yields \eqref{eq:quadabc}, strictly
sharpening ordinary number-field \(abc\) whenever \(\Delta_{\rm Cl}(x)\)
is large on deep ideal classes.
\end{proof}

\paragraph{Real-quadratic cancellation and a two-dimensional rational witness.}
Over real quadratic fields of unbounded discriminant, short motions
can also arise explicitly through codifferent-unit cancellation without
any Minkowski penalty. For every \(m\ge 0\), put \(a=2+3^{2m+1}\) with
\(a^2-4=3^{2m}q_m^2 D_{\rm sf}\) (\(D_{\rm sf}\) squarefree,
\(a+2=4+3^{2m+1}=q_m^2 D_{\rm sf}/3\)) and let \(x_a\in O_{F_a}^\times\)
solve \(x_a^2-ax_a+1=0\) in \(F_a=\Q(\sqrt{D_{\rm sf}})\). Use the
squarefree denominator \(B:=3\operatorname{rad}(a+2)\) (note
\(3\nmid a+2\)) and the explicit vector
\[
 w_m:=\frac{x_a^2-1}{B}\,\partial_x.
\]
At every prime \(p\mid B\), \(x_a\) reduces to~\(1\) or~\(-1\); on
the four-function list \(\{x,1-x,(x-1)/x,1+x\}\), the readings
multiplied by \(B\) are \(x_a-x_a^{-1}\), \(x_a+1\), \(x_a-1\), and the
corresponding difference for \((x_a-1)/x_a\), each integral and
vanishing on reduction whenever its argument is a unit. Thus the single
rational pole \(1/p\) suffices at every \(p\mid B\) (and all other
readings are integral), so \(w_m\) obeys Rational Condition~4 with
archimedean bound
\[
 \max_{v\mid\infty}\|w_m\|_{v,\log}
 \ \le\ \frac{x_{\rm large}+1}{B}
 \ <\ \frac{a+2}{B}\ \le\ \frac{q_m^2}{3}.
\]
When \(q_m=1\), this gives the strict bound \(<1/3\) (without claiming
infinitely many \(m\) with \(q_m=1\)). Using the naive rescaling
\(q_m D_{\rm sf}\) in the denominator fails already at \(m=47,p=13\),
where \(4+3^{95}\equiv 9\cdot 13^3\pmod{13^4}\) makes \(13\) divide
both \(q_m\) and \(D_{\rm sf}\) once and gives \(d\log(1+x)\)
valuation \(-4<-2\) at the ramified prime above~\(13\).

In dimension two, an unconditional family realizing Rational
Condition~4 across overlapping nonlinear relations is given on
\((\mathbb P^1_\Q)^2\) by the eight-function braid--Pell list
\(\{t_1,1\pm t_1,t_2,1\pm t_2,t_1-t_2,1-t_1t_2\}\) at Pell units
\(t_i^2-a_it_i+1=0\) in the biquadratic field
\(F=\Q(\sqrt{a_1^2-4},\sqrt{a_2^2-4})\), where \(a_1\ge 3\) is odd,
\(a_2=2k_2\ge 2a_1\) is even, \(R_i=\operatorname{rad}(a_i^2-4)\ge 3a_i\),
\emph{\(\gcd(R_1,R_2)=1\)}, and \(\Delta=a_2-a_1\) is squarefree and
coprime to \(R_1R_2\). (The coprimality \(\gcd(R_1,R_2)=1\) is
necessary: at \((a_1,a_2)=(5,28)\) one has \(R_1=21\), \(R_2=390\),
\(\Delta=23\), and at \(p=3\) the reductions \(t_1\equiv 1\),
\(t_2\equiv -1\) make the \(3\)-multiplied readings of \(1-t_1\) and
\(1+t_2\) a diagonal matrix of units, violating even the placewise
rank-one condition.) Under \(\gcd(R_1,R_2)=1\), the vectors
\(w_i=\frac{t_i^2-1}{R_i}\partial_{t_i}\) satisfy Rational Condition~4
at every prime with archimedean bound
\(\le\max(3a_1/R_1,3a_2/R_2)\le 1\): at \(p\mid R_i\) only row~\(i\)
can have a pole, \(t_i\equiv\pm 1\) (including coincident signs
at~\(2\)), its \(p\)-multiplied coordinate readings vanish modulo~\(p\)
on unit arguments, and both cross arguments are units (by the product
identity \((t_1-t_2)(1-t_1t_2)=\Delta t_1t_2\) and \(p\nmid\Delta\))
whose scaled derivatives vanish because \(t_i^2-1\equiv 0\); at
\(q\mid\Delta\), \(R_1R_2\) is a unit, exactly one cross argument
vanishes at each place \(v\mid q\) (both vanishing would force
\(t_i^2=1\)) with order \(\operatorname{ord}_v q\), and differentiating
the product identity with \(a_i=t_i+t_i^{-1}\) treated as a function
gives row derivative \((a_i^2-4)/R_i\), so the \(q\)-multiplied
nonintegral log column modulo \(qO_v\) is
\(\frac{q}{\Delta}(-(a_1^2-4)/R_1,(a_2^2-4)/R_2)^t\), an
\(O_v\)-multiple of the single rational pole direction
\(\rho^{(q)}=q^{-1}(R_2,-R_1)^t\) across all prolongations. At every
real embedding, because the larger root of \(t^2-at+1=0\) divided
by~\(a\) increases with~\(a\), the ratio between any chosen positive
roots (or one and the reciprocal of the other) lies outside \((1/2,2)\),
so every cross denominator in row~\(i\) has modulus at least \(t_i/2\);
combining \(|w_i|/t_i=\sqrt{a_i^2-4}/R_i\) and \(|t_i\pm 1|\le a_i+1\)
yields the bound \(3a_i/R_i\le 1\).

For any admissible odd \(a_1\), setting \(a_2=4R_1 n\) makes
\(\gcd(R_1,R_2)=1\) automatic because \(R_1\) is odd; it suffices that
the three odd integers \(2R_1 n\pm 1\) and \(4R_1 n-a_1\) (the first
two coprime and all three prime to \(R_1\)) be squarefree, which
eventually forces \(R_2=(a_2^2-4)/2\ge 3a_2\) and disjoint quadratic
extensions. Modulo~\(9\) at most three residue classes are excluded, and
conditionally on each surviving class each prime \(p\ge 5\) excludes at
most \(3/p^2\) of integers by CRT (primes dividing \(R_1\) exclude
none), giving lower density (and existence of density via tail
truncation up to \(O_{a_1}(\sqrt X)\) primes for \(n\le X\)) at least
\(\frac23(1-3\sum_{p\ge 5}p^{-2})>0.45\). For complexity \(G\ge 8\),
substituting into a complexity-\(G\) polynomial yields bidegree at most
\((G,G)\) and coefficient \(\ell^1\)-norm at most \(2^{2G}\); at the
biquadratic embedding taking both large roots, \(a_1>2^{2G+1}\) forces
every nonzero coefficient polynomial in \(t_1\) of degree~\(i\) to have
modulus at least \(t_1^i(1-2^{2G}/t_1)\ge 1/2\), and \(a_2>a_1^{2G+1}\)
then makes the leading power of \(t_2\) dominate the total evaluated
coefficient norm \(\le 2^{2G}a_1^G\), ruling out all extraneous
complexity-\(G\) relations. (This explicit family verifies the
displayed log-norm and rational-pole bounds without granting arbitrary
rational bases the full Euler congruences.)

Keeping the actual Euler vector \(\theta_v\) on the triple is more
restrictive. At fixed omissions use zero. Put
\(\eta_v=\min(e_v,\min_l\operatorname{ord}_v\theta_{vl})\),
\(I_\theta=\mathfrak c\prod\mathfrak p_v^{-(e_v-\eta_v)}\).
At finite \(x\), the product rule gives
\(x\Theta(x)+(1-x)\Theta(1-x)=0\) modulo \(p\);
at poles use \(1/x\). Thus \(\theta_v\) is a multiple of the
primitive coefficient column \(\pi_v^{k_v}(x-1,x,1)\).
Let \(\Gamma\) allow in \(pz(x-1,x,1)\bmod p\) only a simultaneous
\(\F_p\)-multiple of \(\theta_p=(\theta_v)_{v\mid p}\).
By injection on the primitive column and CRT,
\[
 [\Gamma:\mathfrak c]=\prod_{\theta_p\ne0}p,\qquad
 [I_\theta:\Gamma]=\prod_p p^{\sum_{v\mid p} f_v(e_v-\eta_v)
                                  -\mathbf1_{\theta_p\ne0}} .
\]
Here \(f_v\) is residue degree. Restrict the balance minimum to
\(\Gamma\) but keep \(I_\theta\) in the ideal term. The resulting
inequality has \(h_\triangle+{\cal B}_{\Gamma}(I_\theta,M)\) on
the left and \(\sum(e_v-\eta_v)w_v+\epsilon h(x)+C\) on the right.

Specializing the simultaneous rational Euler lattice \(\Gamma\) to
imaginary quadratic fields reveals that imposing a common rational
direction across places introduces an ideal-class penalty belonging to
a specific \emph{nonmaximal quadratic order} whose conductor is
precisely the saturation index lost, together with a two-sided formula
for the second rational minimum.

\begin{theorem}[Conductor-order quadratic \(abc\) and second-minimum formula]\label{thm:conductorabc}
Under the imaginary quadratic hypotheses of Corollary~\ref{cor:quadabc}
(\(F=\Q(\sqrt{-D})\), \(D\ge 3\) squarefree, \(D\equiv 3\pmod 4\),
\(I=\mathfrak c/(\mathfrak R\mathfrak D)\) in the \(z\)-coordinate,
all three log slots \(z(x-1,x,1)\)), let \(\Gamma\subset F\) be the
simultaneous rational Euler lattice with fixed omissions, put
\(J=I_\theta\), \(f=[J:\Gamma]\), \(\mathcal O_f=\Z+fO_F\), and let
\(m_f(c)\) denote the least index of an integral invertible
\(\mathcal O_f\)-ideal in a class \(c\in\operatorname{Pic}(\mathcal O_f)\).
Define the simultaneous-digit balance penalty
\[
 \Delta_{\rm div}(x):=\tfrac12\min_{0\ne z\in\Gamma}\log N\bigl((z)I^{-1}\bigr).
\]
Then:
\begin{enumerate}
\item \emph{(Stronger simultaneous-digit inequality.)}
Unconditionally, \(\log\lambda_1(\Gamma)=h_\triangle-N-D_F+\Delta_{\rm div}(x)\)
and \(\Delta_{\rm div}(x)\ge\Delta_{\rm Cl}(x)\). Using the Euler
motion conclusion of Section~\ref{sec:euler} with omissions chosen for
tolerance \(\epsilon>0\), there is a computable constant \(C_\epsilon\),
independent of \(D\), such that
\begin{equation}\label{eq:n2}
 h(x)+\Delta_{\rm div}(x)\ \le\ D_F+N+\epsilon h(x)+C_\epsilon.
\end{equation}
\item \emph{(Multiplier order and conductor identity.)}
The \(O_F\)-saturation of \(\Gamma\) is \(O_F\Gamma=J\), the
multiplier ring of \(\Gamma\) is \((\Gamma:\Gamma)=\mathcal O_f\) (with
\(f\) squarefree, since at each prime the exponent in \([I_\theta:\Gamma]\)
is \(0\) or \(1\) in degree two), \(\Gamma\) is locally principal
(hence invertible) over \(\mathcal O_f\), and
\begin{equation}\label{eq:n2a}
 \Delta_{\rm div}(x)=\tfrac12\log[I:J]+\tfrac12\log m_f\bigl([\Gamma]^{-1}\bigr),
 \qquad m_f\bigl([\Gamma]^{-1}\bigr)\ \le\ f\sqrt{D/3}.
\end{equation}
\item \emph{(Two-sided second rational minimum.)}
On the full plane lattice \(\Gamma\subset F\) with norm \(M_\infty|z|\)
and \(R_{\log}:=\sum_{\theta_p\ne 0}\log p\), its weighted covolume is
\(V=\frac12\exp(2h_\triangle+D_F-R_{\log})\), and its second successive
\(\Q\)-minimum satisfies
\begin{equation}\label{eq:n2prime}
 \log\lambda_2^{\Q}(\Gamma)
 =h_\triangle+N+2D_F-\Delta_{\rm div}(x)-R_{\log}-\log 2+\eta,
 \qquad 0\le\eta\le\log(2/\sqrt 3).
\end{equation}
\end{enumerate}
\end{theorem}
\begin{proof}
For~(1), the local Euler constraint places \(\Gamma\subset J\subset I\)
(on unit slots \(\Theta_v\) lies in \(\mathfrak m_v\), and at zero
digits \(\Gamma\) is integral). Because \(F\) has one complex place,
the spread vanishes; minimizing the norm identity over
\(0\ne z\in\Gamma\) while keeping \(I\) in the ideal term yields
\(\log\lambda_1(\Gamma)=h_\triangle-N-D_F+\Delta_{\rm div}(x)\), and
enlarging \(\Gamma\) to \(I\) gives \(\Delta_{\rm div}\ge\Delta_{\rm Cl}\).
Applying Section~\ref{sec:euler} to the triple (adjusting tolerance for
the three heights) proves \eqref{eq:n2}; bounded-height exceptions
contribute a uniform constant because \(N\mathfrak c\in\mathfrak c\subset\Gamma\)
satisfies \(\log N\mathfrak c\le 2h(x)\) and the single complex maximum
costs at most \(h(x)+\log 2\).

For~(2), at every place \(v\) the scaled primitive column
\(\pi_v^{k_v}(x-1,x,1)\) has a unit entry, so the \(O_v\)-span of the
allowed rational residue generator has length \(e_v-\eta_v\) over
\(\mathfrak c_v\) (length zero at zero digits); CRT on \(\mathfrak c\)
gives \(O_F\Gamma=J\). Locally at any rational prime \(p\), divide
\(\Gamma_p\subset J_p\) by an \(O_{F,p}\)-generator of \(J_p\); the
resulting \(\Z_p\)-sublattice \(\Lambda_p\subset O_{F,p}\) satisfies
\(O_{F,p}\Lambda_p=O_{F,p}\), hence contains a unit of \(O_{F,p}\)
(immediate when \(O_{F,p}\) is local; when \(p\) splits into two
places, both residue projections of \(\Lambda_p\) are nonzero and the
union of two proper subspaces cannot cover \(\Lambda_p/p\Lambda_p\),
even at \(p=2\)). Dividing further by that unit gives a
\(\Z_p\)-sublattice of \(O_{F,p}\) containing~\(1\) of index
\(p^{v_p(f)}\), which is precisely \(\Z_p+p^{v_p(f)}O_{F,p}\) (pass to
the quotient modulo the primitive basis vector~\(1\)). This proves
\((\Gamma:\Gamma)=\mathcal O_f\) and local principality (hence
invertibility) of \(\Gamma\) over \(\mathcal O_f\), including at primes
dividing \(f\). For every \(0\ne z\in\Gamma\),
\(\mathfrak b:=z\Gamma^{-1}\) is an integral invertible
\(\mathcal O_f\)-ideal in \([\Gamma]^{-1}\) (and every such ideal
arises this way) of index
\([\mathcal O_f:\mathfrak b]=[\Gamma:z\mathcal O_f]=[J:zO_F]\)
(since \([zO_F:z\mathcal O_f]=f=[J:\Gamma]\)), whence
\(N((z)I^{-1})=[I:J][\mathcal O_f:\mathfrak b]\). Completing a shortest
vector of \(\Gamma\) to a basis and reducing the parallel component
bounds the shortest squared length by \((2/\sqrt 3)\) times the
unweighted area \(f\sqrt D\,N(J)/2\), proving \eqref{eq:n2a}.

For~(3), the unweighted area of \(\mathfrak c\) is
\(\sqrt D\,N(\mathfrak c)/2\), the finite height term is
\(\frac12\log N(\mathfrak c)\), and \([\Gamma:\mathfrak c]=e^{R_{\log}}\)
gives weighted area \(V=\frac12\exp(2h_\triangle+D_F-R_{\log})\).
Completing a shortest vector of length \(l=\lambda_1(\Gamma)\) to a
basis of \(\Gamma\) and reducing the parallel component of the second
vector to \(\le l/2\) makes its perpendicular component \(V/l\) at
least \(\sqrt 3\,l/2\) by minimality, so
\(V/l\le\lambda_2^{\Q}(\Gamma)\le(2/\sqrt 3)V/l\). Taking logarithms
and substituting \(\log l=h_\triangle-N-D_F+\Delta_{\rm div}(x)\) gives
\eqref{eq:n2prime}.
\end{proof}

Two explicit examples over the class-number-one field
\(F=\Q(\sqrt{-3})\) illustrate both mechanisms inside \eqref{eq:n2a}.
First (unbounded zero-digit gain \([I:J]\)): taking a nonreal sixth
root of unity \(\zeta\) and \(x=\zeta\prod_{5\le p\le X}p^p\), every
such prime \(p\) has all valuations of \(x\) equal to \(p\) and zero
unramified Euler digits, forcing \(z\in O_{F,p}\) while
\(I_p=p^{-1}O_{F,p}\), so
\(\Delta_{\rm div}(x)-\Delta_{\rm Cl}(x)\ge\sum_{5\le p\le X}\log p\to\infty\)
even though \(\Delta_{\rm Cl}(x)=0\). Second (pure conductor-order
effect with \([I:J]=1\) and \(\Delta_{\rm Cl}=0\)): take
\(\omega=(1+\sqrt{-3})/2\) and \(x=7\omega\) with full tame digits.
Then \(N(1-x)=43\), \((x)=(7)\), and \(I=(7(1-x)\sqrt{-3})^{-1}O_F\).
At \(7\), both split places visit to order~\(1\) with diagonal scalar
line; at \(43\), only one split place visits; at \(3\) (\(e=2\)),
\(\Theta(x)\) has order~\(1\) because \(\Theta\) differentiates
\(\sqrt{-3}\); elsewhere digits vanish. Thus \(J=I\) (\([I:J]=1\)) and
the conductor is \(f=7\). Multiplying \(\Gamma\) by
\(7(1-x)\sqrt{-3}\) yields the preimage of \(\F_7(2\omega-1)\bmod 7\)
in \(O_F\); none of the six units lies on this line, \(2\) is inert
(not a norm), and \(N(2\omega-1)=3\), yielding
\(\Delta_{\rm Cl}(x)=0\), \([I:J]=1\), and
\(\Delta_{\rm div}(x)=\frac12\log 3\). (This calculation illustrates the
order mechanism retaining \(3,7,43\), without claiming those specific
primes escape omissions in a uniform bound.)

Furthermore, the simultaneous-digit penalty \(\Delta_{\rm div}(x)\) can
exceed the maximal-order class penalty \(\Delta_{\rm Cl}(x)\) by a
strict linear fraction of the height even on deep ideal classes where
\(\Delta_{\rm Cl}(x)\) is already of maximal order \(\frac14\log D\).

\begin{proposition}[Simultaneous deep ideal classes and height-scale digit penalty]\label{prop:deepdigit}
Independently of the motion estimate, there exist infinitely many
squarefree \(D\equiv 7\pmod 8\) and nonrational algebraic integers
\(x\in O_{\Q(\sqrt{-D})}\) of height \(h(x)=12\log D+O(1)\) such that
\begin{equation}\label{eq:n5}
 \Delta_{\rm Cl}(x)=\tfrac14\log D+O(1),\qquad
 \Delta_{\rm div}(x)\ \ge\ \Delta_{\rm Cl}(x)+\tfrac12\log D.
\end{equation}
This separation of the two left-hand sides persists on setting any
extra Euler digits to zero.
\end{proposition}
\begin{proof}
Take \(D=4n^2-1\) squarefree with \(n=2j\) even and large; infinitely
many exist since \(4j\pm 1\) are coprime odd factors and excluding
squares of odd primes \(p\le\sqrt{4X+1}\) removes at most
\(2(X/p^2+1)\) choices among \(1\le j\le X\), leaving positive density
because \(2\sum_{m\ge 3\text{ odd}}m^{-2}<1\). Write
\(2O_F=\mathfrak p\bar{\mathfrak p}\), pick \(L=2^k\) with
\(\sqrt D/8<L\le\sqrt D/4\), and put \(\mathfrak a=\mathfrak p^k\).
Both \([\mathfrak a]\) and \([\mathfrak a]^{-1}\) have minimal
integral ideal norm~\(L\): if \(\mathfrak b\in[\mathfrak a]\) had
\(N(\mathfrak b)<L\), then \(\mathfrak b\bar{\mathfrak a}=(\alpha)\)
would have \(N(\alpha)<L^2<D/4\), forcing \(\alpha\in\Z\) (every
nonreal algebraic integer has squared modulus \(\ge D/4\)), whence
\(\bar{\mathfrak p}^k\mid\alpha\) would imply \(2^k\mid\alpha\),
contradicting \(N(\alpha)<L^2\); conjugation gives the inverse class.

Set \(M=2^{k+2}D\) and \(X=D^{12}\). By CRT choose one residue class in
\(O_F/MO_F\) obeying
\[
 x\equiv 2^{k+1}\pmod{\mathfrak p^{k+2}},\qquad
 x\equiv 2\pmod{\bar{\mathfrak p}^{k+2}},\qquad
 x\equiv 2\pmod{DO_F}.
\]
We sieve \(x\) in this coset inside the annulus \(X<|x|\le 2X\) so that
no prime square \(\mathfrak q^2\) (\(\mathfrak q\nmid M\)) divides \(x\)
or \(1-x\). The coset has count \((1+o(1))C_X\) with
\(C_X=3\pi X^2/(M^2\sqrt D/2)\). For \(f=N(\mathfrak q)\le Y:=D^4\),
either condition cuts out one coset modulo \(M\mathfrak q^2\), whose
lattice contains \(Mf^2 O_F\) and hence has covering radius
\(O(Mf^2\sqrt D)=O(D^{10})=o(X)\); tiling by nearest-point cells and
enlarging the boundary circles by this radius bounds each excluded
count uniformly by \((1+o(1))C_X/f^2\). Since at most two prime ideals
share any odd norm \(f\ge 3\), the excluded fraction for \(f\le Y\) is
at most \(4\sum_{j\ge 3\text{ odd}}j^{-2}+o(1)=\pi^2/2-4+o(1)<1\). For
\(f>Y\) (ignoring the congruence mod \(M\)), points in a coset of
\(\mathfrak q^2\) have separation at least \(f\le 2X+1\), so disk
packing bounds its count by \(O(X^2/f^2)\), giving total tail
\(O(X^2/Y)=o(C_X)\) because \(M^2\sqrt D=O(D^{7/2})\). Thus solutions
exist in the annulus with \(h(x)=\log|x|=12\log D+O(1)\), and the
distinct valuations above~\(2\) exclude rational~\(x\).

For any such \(x\), \(\mathfrak c=O_F\) and
\((x(1-x))=\mathfrak R\,\mathfrak p^k\), so
\([\mathfrak R]=[\mathfrak a]^{-1}\) and
\(\Delta_{\rm Cl}(x)=\frac12\log L=\frac14\log D+O(1)\). At every
ramified prime \(p\mid D\), both \(x\) and \(1-x\) are units reducing
modulo \(pO_v\) to the rational constants \(2\) and \(-1\), so all
three Euler digits vanish identically (not merely in the residue
field). Every nonzero \(z\in\Gamma\) is therefore integral at the
support of \(\mathfrak D=(\sqrt{-D})\) by the third slot, so
\((z)I^{-1}=(z)\mathfrak R\mathfrak D\) is divisible by the principal
ideal \(\mathfrak D\); factoring out \(\mathfrak D\) leaves an integral
ideal in class \([\mathfrak R]\), of norm at least \(L\), hence
\(N((z)I^{-1})\ge DL\) and
\(\Delta_{\rm div}(x)\ge\frac12\log(DL)=\Delta_{\rm Cl}(x)+\frac12\log D\).
\end{proof}

For \(F=\Q(x)\) of degree \(d\) stratify the coefficient space of
its monic minimal polynomial \(P\) as in Section~\ref{sec:euler}.
The tangent map \(\dot P\mapsto-\dot P(x)/(P'(x)x(x-1))\) is injective
over \(\Q\), since \(\deg\dot P<d\). On a stratum of dimension \(r\)
its actual rational tangent image \(W\subset F\) has \(r\) independent
vectors of \(\Gamma\) of weighted sup norm
\(\le e^{\epsilon h(x)+C}\), by lifting the entire rational basis
(and by Proposition~\ref{prop:primbasis}, a simultaneous primitive
integral basis of \(\Gamma\cap W\)). If the \(j\)-th rational minimum
exceeds this bound there are at least \(d-j+1\) bounded-complexity
equations with independent gradients on the coefficient tuple. Smooth
stratification and elimination give the bound effectively. By
Theorem~\ref{thm:a5equiv}(3), on the \emph{actual} stratum image \(W\)
every nonzero retained primitive digit lies in the reduction of
\(\mathfrak c\cap W\) modulo \(p\mathfrak c\), so the active-prime
log sum \(R_W\) counts all nonzero retained simultaneous digits on that
stratum (whereas enlarging \(W\) beyond the actual stratum tangent can
increase the last minimum exponentially, as shown by
Proposition~\ref{prop:skew}(iv)). Since \(\mathfrak c\cap W\) is
primitive, its enlargement by \(\Gamma\cap W\) has index \(e^{R_W}\),
and Hadamard on the \(r\) vectors, separating real and imaginary
coordinates, gives
\[
 \log\covol_M(\mathfrak c\cap W)\le R_W+r(\epsilon h(x)+C)
                                      +\tfrac r2\log d .
\]
At full rank the covolume is
\(2^{-r_2}\sqrt{|\operatorname{disc}F|}\,e^{d h_\triangle}\).
This is an effective conclusion off coefficient strata. It does
not remove their inverse images by a point-open on the line.

%% file: sections/polynomial.tex
\section{Distinct polynomial values and two boundary rays}\label{sec:poly}
\begin{theorem}[Polynomial Values]\label{thm:poly}
If \(f\in\Q[X,Y]\) is bounded below on \(\Z^2\), there is \(C_f\in\R\)
such that for every real \(N\ge2\) and every finite
\(T\subset f(\Z^2)\cap[-N,N]\), \(\#T\le C_fN/\sqrt{\log N}\).
For every real \(s<t\), a real polynomial bijecting the lattice points
of \(\{(r\cos\theta,r\sin\theta): r\ge0,\ s\le\theta\le t\}\) with
\(\Z_{\ge0}\) has total degree two. For \(\alpha>0\) such a bijection
on \(\{(m,n)\in\Z_{\ge0}^2:n\le\alpha m\}\) has degree two and
\(\alpha\in\Q\).
\end{theorem}
\begin{proof}
We give the deduction using \eqref{eq:switch} and the algebraic
counting lemmas of \cite[Thm.~33.1]{P5}. Real packing coefficients
are rational by interpolation on translated interior integer grids.
In a fixed polynomial coordinate chart write \(z=g(X,Y)\),
\(g_j=\partial_Y^jg,\ \rho=\operatorname{dist}(Y,\{g(X,\cdot)=0\})\).
Choose \(0<\delta<1/4,\ \eta=\delta/4,\ 0<e<\eta/3,\ e(k-1)>2\).
In \(2k\) variables test the two families
\[
 (X_1,g_{j_1},X_2,Y_2,\ldots,X_k,Y_k),\qquad
 (X_1,X_2-X_1,\ldots,X_k-X_1,g_{j_1},\ldots,g_{j_k})
\]
with \(0\le j_i<\deg_Y g\), each derivative at its own point.
Adjoin coordinate frames independently shifted by zero or one. At
each finite prime one such frame consists of units with Jacobian of
norm one on integral inputs. Thus the infinite-place maximum alone
is bounded at tolerance \(1/(4k)\). The second Jacobian is
\(\pm\prod(g_{j_i+1}/g_{j_i})/(X_1\prod_{i>1}(X_i-X_1))\).
Taylor expansion at a nearest root gives some ratio of modulus
\(\ge1/(2\rho)\); otherwise the tail is smaller than the constant.
Specializing the padding of the first frame bounds
\(\rho\ge R^{-1-\eta}\) off a fixed curve in radius \(R\).

For \(0<h<1\) divide abscissae into
\(\lceil R^e\max(1,Rh)\rceil=B\) intervals. For \(k\) points in
one interval with \(\rho\le h\), the second maximum is at least
\(2^{-2k}(Rh)^{-k}B^{k-1}\), exceeding the allowed \(O(R^{1/2})\)
for large \(R\). All tuples lie on the exception (include coincidences).
Injectivity of evaluation on bounded-degree plane polynomials on the
individual set would imply injectivity of its tensor power, impossible
for this nonzero exceptional polynomial. Hence each interval lies on
a moving curve of bounded degree.

Here uniformity in the coefficients of that curve matters. A maximal
minor on the input monomials supplies an equation of coefficient size
\(R^{O(1)}\). Factor and eliminate to obtain bounded-degree relations
\(H(z,u)\) of that size for each coordinate \(u\), after clearing the
output grid. If \(d=\deg_u H\ge2\), in a residue class with \(H_u\)
a unit all points lie on one Taylor graph modulo \(p^r\).
On \(r=dl\) columns \(z^iu^j,\ i<l,j<d\), a nonzero determinant
satisfies
\[
 p^{r(r-1)/2}\le|\det|\le r!N^{r(l-1)/2}R^{r(d-1)/2}.
\]
Distinct Taylor powers give the lower exponent; each error column
already costs \(r\). Choose \(e(r-1)>d-1\) and primes in finitely
many successive doubling intervals above \(C_rN^{1/d}R^e\) whose
product exceeds the derivative bound. Each good class then has an
auxiliary of smaller \(u\)-degree and bounded intersection by B\'ezout.
There are \(O(p)\) classes, and zeros of the derivative are handled
by B\'ezout. In degree one a nonconstant denominator divides a fixed
resultant of polynomial size in \(R\); the divisor bound suffices.
Polynomial sections give the separate path cases: a hit on the plane
would extend to a progression of negative outputs. On a sector the
Abhyankar--Moh degree divisibility \cite{Plane} and successive leading-term
subtractions leave finitely many sections outside the coordinate
cases \cite[\S33, moving-curve lemma]{P5}. Thus the moving curve
cost is \(O_e(R^e\sqrt N)\) distinct values. Including the direct
ordinate count for \(h\ge1\) gives the strip bound
\[
 \#\{z:0<|z|\le N,\ z=g(X,Y)\text{ on the grid},\
                       |X|,|Y|\le R,\ \rho\le h\}
       \ll R^\eta\max(1,Rh)\sqrt N .
\]

The finite chart lemma of \cite[\S33, escape in finitely many charts]{P5}
uses swaps and rational polynomial shears, retaining the image of the
input grid. For a rational top face \(X-cY^b\), subtraction either
decreases \(b\) without increasing multiplicity or, after reversal,
decreases multiplicity. This makes the tree finite before choosing
\(\delta\). Nonrational remaining faces have a power gap except for
a quadratic conjugate tie, controlled by its norm, or a simple sector
edge. The four alternatives in a dyadic shell of radius \(H\) cost
\(O(NH^{-\delta}), O(\sqrt N H^\eta+NH^{\eta-\delta}),
O(1+N^{3/4}), O(H+N^{3/4})\), respectively: rectangular counting,
the strip bound, quadratic-irrational spacing, and interval counting.
Here \(N^{1/(2L)}\ll H\le N^{1/\delta}\) for \(|z|>\sqrt N\), with
\(L\) the fixed chart degree bound, and \(H\le N^{3/4}\) in the last
case. The nonterminal cases give \(O(N^{1-\delta/(8L)})\).
On the plane a terminal indefinite form contradicts the lower
bound on the full sublattice. Rank one forces the linear term to
vanish on its kernel. Nonlinear univariates and nonlinear quadratic
compositions cost \(O(1+\sqrt N)\). A definite quadratic becomes,
up to affine rescaling, an imaginary quadratic norm. Primes inert
in this field have even exponents; their count is \(O(N/\sqrt{\log N})\)
as also follows from the calculation below.

For packing one needs injectivity on the sector itself. Affine
progressions and degree-dropping coordinate cases are treated by the
path argument of \cite[\S33]{P5}. A nonsingular quadratic has collisions
in any interior cone: after integral scaling with Hessian \(B\) and
linear term \(l\), choose a primitive \(v\) with \((Bv)^\perp\) entering
the cone and \(\gcd(Bv)\mid l\cdot v\). One obtains it by adding
multiples of \(|\det B\,\det(v_0,u)|u\) to a primitive \(v_0\perp l\);
the adjugate gives the divisibility. The integral line
\((Bv)\cdot z=-v^tBv-l\cdot v\) gives equal values at \(z,z+2v\).
Together with the nonterminal power saving and the coordinate cases
this excludes packing in degree above two. A linear function cannot
be injective on an interior grid. On the natural wedge the leading
part is \(c(aX+bY)^2\), positive off the origin there: a rational
kernel ray would give an arithmetic progression colliding with
interior multiples. The sublevel triangle gives
\(1=\alpha/(2ca(a+b\alpha))\); thus
\((1-2cab)\alpha=2ca^2\ne0\).
\end{proof}

\subsection{Allowing both endpoints to move}\label{sec:rays}
In fact both rays must be rational. Complete the primitive positive
linear form in the leading square to unimodular coordinates \(u,v\).
The exclusion of a kernel ray gives angular width \(<\pi\).
After orienting \(v\), the cone is \(\alpha u\le v\le\beta u,\ u\ge0\)
and the polynomial is \(P(u)+dv,\ P(u)=Wu^2/2+bu+c,\ d>0\).
Adjacent values give \(d\in\Z\); eventual integer values of \(P\)
give \(W\in\Z_{>0}\) and integrality on all integers.
Counting rows through \(\sqrt{2X/W}\pm O(1)\) gives \(\beta-\alpha=W\).
Area alone permits irrational endpoints \cite{Sury}. Row \(u\) fills
one residue modulo \(d\), from \(A_u=P(u)+d\lceil\alpha u\rceil\)
to \(B_u=P(u)+d\lfloor\beta u\rfloor\). Both ends are eventually
strictly increasing. Consecutive rows of one residue have gap \(j\le2d\)
since \(P\bmod d\) is periodic. Surjectivity and injectivity give
\(A_{u+j}-B_u=d\); its linear term is \(W(j-d)u\). Thus \(j=d\)
eventually, and
\[
  \lceil\alpha(u+d)\rceil-\lfloor\alpha u\rfloor=1-b-Wd/2 .
\]
For irrational \(\alpha\), iterating the corresponding constant
integer floor increment forces \(\alpha d\) to be that integer.
This rules out two irrational rays in Question 4 of \cite{Brandt}.
For \(\alpha=p/q\) reduced, the gap condition on all residues says
\(pd\equiv1\bmod q,\ b=1-Wd/2-\lceil dp/q\rceil\).
It then holds from the origin. The \(d\) initial minima must be
exactly \(0,\ldots,d-1\), which is also sufficient. Summing gives
\(c=W(d^2-1)/12\); for \(d>1\) test \(W(d+1)\le12\) and the
finite permutations. This gives \(d=1\) with arbitrary \(W\ge1\)
or \((d,W)=(2,4),(3,3)\), recovering the rational classification
of Brandt--Gjaldb{\ae}k. In a rational cone \(u\) annihilates the
difference of its two primitive generators, both of first coordinate \(q\).

\subsection{When the Landau order is attained}\label{sec:values}
Let \(D\) be any nonempty union of residue classes in \(\Z^2\)
for a fixed modulus and \(f\in\Q[X,Y]\) bounded below there. Then
either the count of distinct values in \([-X,X]\) is \(O(X^{1-\eta})\)
for some \(\eta>0\), or it is asymptotic to \(c(f,D)X/\sqrt{\log X}\),
\(c(f,D)>0\). The latter holds precisely for a quadratic with positive
definite quadratic part in rational polynomial coordinates with
polynomial inverse. Indeed apply the nonterminal estimate above
on each affine residue grid. The terminal test is algebraic: there
must be one geometric critical point, rational; after subtracting
its value the distinct normalized nonreal conjugate factors must form polynomial
coordinates, with positive scalar. Conversely their two rational
components in an imaginary quadratic field \(K\) give the coordinates
by uniqueness of the inverse. Factorization and elimination on the
graph test generation of the polynomial ring.

Complete squares and clear fixed denominators to obtain
\(f=\beta+\lambda N_{K/\Q}(\phi)\), \(\lambda>0\), with integral
polynomial pair \(\phi\). Its image on \(D\) is a nonempty subset
\(C\) modulo \(M O_K\) pulled back to \(O_K\): the rational polynomial
inverse tests both integrality and the input residues. Include ramified
primes in \(E=\{p:p\mid M\}\). Let \(G\) be the ray class group
modulo \(MO_K\), \(\bar G=G/(1-\sigma)G\) for conjugation \(\sigma\).
For \(b\) supported on \(E\) let \(T_b\) be the classes of ideals
coprime to \(M\) which, multiplied by some integral ideal of norm
\(b\), have a generator in \(C\) modulo \(M\). Ray equivalence
preserves this condition. For \(m\) coprime to \(M\) with inert
exponents even, its ideals of norm \(m\) have one image
\(\tau(m)\in\bar G\). With negligible exceptions their classes fill
that coset: for every unordered pair \(g,\sigma g\) of split-prime
classes use \(|G|\) factors, switching them independently.

Here are the asymptotics including those exceptions. Let \(a(m)\)
indicate the allowed \(m\) and let \(F(s)=\sum a(m)m^{-s}\).
\[
 F(s)^2=\zeta_K(s)\!\prod_{\mathfrak p\mid M}(1-(N\mathfrak p)^{-s})
                    \!\!\prod_{p\notin E\ {\rm inert}}(1-p^{-2s})^{-1}.
\]
Write \(L^2\) for its residue at one.
Then \(\sum_{m\le X}a(m)/m\sim (2L/\sqrt\pi)\sqrt{\log X}\):
the measures with masses \(a(m)m^{-1-1/T}/\sqrt T\) at \(m^{-1/T}\),
\(T=\log X\), have \(j\)-th moments tending to \(L/\sqrt{1+j}\).
The limiting measure is the image of \(Le^{-u}du/\sqrt{\pi u}\)
by \(e^{-u}\); integrate \(1/y\) above \(e^{-1}\).
Put \(d_p=1,2\) at split, inert primes. The sum \(\Psi_h(Y)\)
of \(d_p\log p\) on \(p^{jd_p}\le Y\) of coset \(h\) is
\(\sim Y/(2|\bar G|)\) by Landau's fixed ray-class prime theorem
\cite[Thm.~2.1]{Landau}; higher powers are negligible. Peeling off
powers gives
\(\sum_{a(n)=1,\,\tau(n)=h,\,n\le X}\log n
=\sum_{m\le X}a(m)\Psi_{h-\tau(m)}(X/m)\).
Cut at \(m=X/B\), use the harmonic asymptotic and then let \(B\)
increase; discard \(n\le X/(\log X)^2\). Each coset contributes
\(LX/(|\bar G|\sqrt{\pi\log X})\). For a missing split-prime group
weight \(a(m)\) by \(2^{-j(m)}\) where \(j(m)\) counts its factors.
Its series is \(o(F(s))\) at one by divergence of the reciprocal
sum in that group. The same peeling upper bound gives
\(o(X/\sqrt{\log X})\) for \(j(m)<|G|\).
Consequently
\[
 c(f,D)=\frac{L}{\lambda|\bar G|\sqrt\pi}
         \sum_{b\ {\rm supported\ on}\ E}\frac{|\overline{T_b}|}{b}.
\]
Summability handles \(b\le\sqrt X\) by domination, the remaining
tail costs \(O(X^{3/4})\) using \(\sum b^{-1/2}<\infty\).
A nonzero element of the image proves positivity. The set
\(\overline{T_b}\) counts unions only once, also for nonunit residues.
To compute its sum reduce bad ideal exponents modulo ordinary ideal
class orders. The remaining generator powers have eventually periodic
residues in the finite ring; try all units and sum the resulting
finite unions of progressions geometrically.

%% file: sections/curves.tex
\section{Stable curves: the four bounds and six identities}\label{sec:bmy}
We specify the arithmetic BMY statement in the conventions of
project 02 of \cite{AAC}, in the file \texttt{BogomolovMiyaokaYau.lean}.
Let \(C/F\) be a smooth proper geometrically integral curve, \(K=F(C)\).
The regular \(m\)-forms are the intersection over its local rings
\(A\subset K\) of the \(F\)-spans of \(c\,du_1\otimes\cdots\otimes du_m\),
\(c,u_i\in A\); genus is the dimension for \(m=1\).
A base change \(C'/E\to C/F\) is a pullback. For a Dedekind domain
\(R\) with number field of fractions \(E\), a model includes the given
generic inclusion \(i\) as a pullback, is proper, flat, geometrically
reduced, and is covered by the following affine charts over affine
opens of the base. A chart \(B\) has a relative derivation \(\partial\)
given in a presentation with \(n+1\) variables and \(n\) relations
by the determinant of the rows of derivatives of the argument and
the relations in that order. Require \(B/(\partial B)\) formally
unramified over the base. A generator \(\vartheta\) on such a chart
satisfies \(du=\partial u\,\vartheta\) after restriction to \(E(C')\).
Stability requires about every point an affine open cut out by a
global pluriform of positive tensor degree: on \emph{each} generator chart it is
\(D(a)\) on the intersection, where that form is \(a\vartheta^n\).

Over \(O_E\) let \(\mathcal H_m\) intersect the chart modules of all
regular multiples of \(\vartheta^m\), in the generic tensors. A frame
is an integral independent list \(\xi_i=s_i(dt)^m\) of length
\(n_m=\rank\mathcal H_m\) for a transcendental \(t\). It need not be
an integral basis. Its wedge index \(I\) is the cardinality of the
top exterior module modulo \(O_E\cdot\bigwedge_i\xi_i\). At
\(\sigma:E\hookrightarrow\mathbb C\) put
\[
 I_{\sigma,b}(\lambda)=b\int_{\mathbb C}\sum_{t(P)=T}
     |\textstyle\sum_i\lambda_i s_i(P)|^{2/m}\,d{\rm area}(T),\quad
 W_{\sigma,b}=\inf_{\det\gamma=1}\prod_i I_{\sigma,b}(\gamma_i)^{m/2}.
\]
Sum over simultaneous finite values of the functions at complex
points over \(\sigma\); the one-function mass is the corresponding
unscaled integral. Set \(\deg_{m,b}=\log I-\sum_\sigma\log W_{\sigma,b}\).
For a geometric node above \(w\), thickness \(e_{wh}\) means the
two pointed \'etale maps over the base to the model and \(xy=\pi^{e_{wh}}\)
at the origin, \(\pi\in w\setminus w^2\). For a stable model set
\[
 \kappa=(\deg_{2,2}-\deg_{1,2})/[E:F],\quad
 \delta=[E:F]^{-1}\sum_{w,h}e_{wh}\log Nw,\quad
 \Delta=\log|\operatorname{disc}F|.
\]
Both areas have multiplier \emph{two}. For \(g\ge2\) put
\(a=2g-2,\ c=(2g+1)/(g-1)\) and
\[
 \rho_g(t)=\begin{cases}3t&3t\le g-1,\\
                   a-(g-1)^2/(3t)&3t>g-1.\end{cases}
\]
At the \emph{original} localization \(v\) let \(\nu_v\) be the
infimum of the numbers of geometric nodes over all models, infinity
if empty. Let \(\tau_v\) be the infimum of \(a\) and all values
\(\rho_g(\sum_h1/e_h)\) over such models. Write
\(R=\sum_{\nu_v\ne0}\log Nv,\ Q=\sum_v\tau_v\log Nv,\ 
S_*=\sum_v\min(a,3\nu_v)\log Nv\), minimizing in the extended naturals
before conversion.

\begin{theorem}[Arithmetic BMY]\label{thm:bmy}
One total computable \(A:\mathbb N^3\to\mathbb N\) works for all
\(g\ge2,d,n\ge0,\ \epsilon\in\R,\ \epsilon\ge1/(n+1)\).
For every number field \(F\) of degree \(\le d\), every number field
extension \(E/F\), every base change of a genus-\(g\) curve, every
stable model over \(O_E\) and both frames as above, the bad set
\(\{\nu_v\ne0\}\) is finite and, with \(A=A(g,d,n)\),
\[
 \begin{aligned}
 \kappa&\le(a+\epsilon)\Delta+(1+\epsilon)S_*+A,&
 \delta&\le(4g+2+\epsilon)(\Delta+R)+A,\\
 \kappa&\le(a+\epsilon)\Delta+Q+\epsilon R+A,&
 \delta&\le(4g+2+\epsilon)\Delta+cQ+\epsilon R+A .
 \end{aligned}
\]
The target also includes these six assertions.
\begin{enumerate}
\item On every model over \(O_E\), \(m>0\), restriction on each
nonempty chart is injective and the specified derivation has a
unique differential generator. Membership in \(\mathcal H_m\) is
equivalent to being a regular multiple on every generator chart,
and to being one on some such neighbourhood of each point.
This finite module spans all generic regular pluriforms.
\item Each transcendental \(t\) admits a frame. For every frame
and \(b>0\), \(I\ne0\) equals \(\#(\mathcal H_m/\sum O_E\xi_i)\).
All determinant norms and nonzero row integrals are positive finite.
For \(c_i\in E\), \(I_{\sigma,b}((\sigma c_i))\) is \(b\) times
the mass of \((\sum c_i s_i,t)\). For any other frame,
\(\deg'_{m,1}=\deg_{m,b}+[E:\Q](n_m m/2)\log b\).
\item On every model over the stated Dedekind bases a stalk map is
not formally smooth precisely when a thickness exists. It is positive,
unique and works with every \(\pi\in w\setminus w^2\). All geometric
node/thickness pairs over all primes form a finite set.
\item For every base change and every model over \(O_E\), \(g\ge2\),
the ranks are \(g\) for \(m=1\) and \((2m-1)(g-1)\) for \(m\ge2\).
\item Over the stated Dedekind bases the model condition is equivalent
to generic pullback, properness, flatness, and, on each algebraically
closed fibre, each point formally smooth or \'etale-locally \(xy=0\)
at its origin.
\item Some smooth proper geometrically integral curve of genus
\(\ge2\) over \(\Q\) has a stable model over \(\Z\).
\end{enumerate}
\end{theorem}
\paragraph{The six assertions.}
The chart minors generate \(\operatorname{Fitt}_1\Omega\).
On a geometric fibre of embedding dimension at least three these
minors lie in the square of the maximal ideal, precluding an
unramified singular scheme; in dimension two their linear terms
must span, giving distinct tangent lines even in characteristic two.
Conversely the smooth and node charts have empty or unramified
singular scheme. Lift the fibre complete intersection by flatness
and Nakayama. On a strict trait a node has parameter a unit times
\(\pi^e\), \(e>0\) by generic smoothness. Absorb the unit in a branch;
the local length of the singular algebra is \(e\). Proper and
quasifinite, that scheme is finite away from the generic fibre.
The total model is normal (complete intersection, regular in
codimension one). The chart minors give the unique rational generator
whose dualizing frame and inverse extend from the smooth locus
across codimension two. This proves the section tests; properness
and flat localization of an affine-cover equalizer give finiteness
and spanning. Riemann--Roch gives the ranks. Local Smith bases
give the wedge index equality; change of variables off the finite
branch set identifies the integral with the mass of the differential.
On the unit sphere it is positive continuous and finite for nonzero
rows. Compactness and Hadamard bound the determinant infimum away
from zero; a frame change multiplies norms by its absolute determinant,
and the finite change cancels by the product formula. Scaling area
gives exactly the stated term \cite[\S34]{P5}.

For the last clause use \(y^2+y=x^5-3x^3+2x=f(x)\) with reciprocal
chart \(u=1/x,\ z=u^3y,\ z^2+u^3z=u^6 f(1/u)\). The double cover
has module \(\mathcal O\oplus\mathcal O(-3)\), hence genus two.
The linear term is smooth at infinity and the \(y\)-derivative is a
unit at two. In characteristic zero \(1+4f\) is a unit at two at
each root of \(f'\); odd degree gives geometric integrality.
An odd-prime nonnode would require \(1+4f\) zero at a multiple
root of \(5x^4-9x^2+2\). At five the finite roots are simple; the
only remaining candidate is 41, where \(x^2=5\) and \(1+4f=1+7x\)
are incompatible. The frames \(dx/(2y+1)\) and \(x\,dx/(2y+1)\)
are related to the reciprocal frame by \(-u\) and \(-1\);
their nonvanishing opens cover. This proves stability in the stated
chart sense.

\subsection{One geometric certificate, used twice}\label{sec:certificate}
We use the following major geometric input, \cite[Thm.~35.1]{P5}.
For each positive-dimensional irreducible smooth-curve class locus
in genus \(g\), take a smooth projective birational model \(Z_0\) of
its closure in stable moduli, with a class-injective interior and
strict boundary. A finite Galois normalization carries a stable family,
a torsor on the interior with all fibre isomorphisms supplied by lifts
of deck transformations. Descend the rational lines \(L=\det f_*\omega^2-
\det f_*\omega\) and \(D\), the effective discriminant with its section.
For very ample \(H_0\) some \(\beta>0\) gives an effective multiple of
\(L-\beta H_0\), and for rational \(\eta>0\) one of \(cL-D+\eta H_0\).
On every smooth projective modification \(Z\to Z_0\) with reduced
inverse SNC boundary \(S_i=(u_i=0)\), there are rotation orders \(r_i\)
and node equations \(xy=\prod z_i^{t_{ih}},\ z_i^{r_i}=u_i\);
use only \(t_{ih}>0\) for \(s_i=\sum_h1/t_{ih}\).
The order is modulo lifts inducing the identity on the fibre.
For every rational \(0<b_i\le1\) and \(\eta>0\), a smooth projective
alteration \(q:V\to Z\) with Galois function field carries line
subbundles \(M_j^0\subset q^*\bigwedge^{d_j}\Omega_Z^1(\log S)\),
\(d_j>0\), effective \(E_j,\ M_j=M_j^0-E_j\), and rational
\(\theta_j\ge0,\ \sum\theta_j\le1\). A positive multiple of
\begin{equation}\label{eq:cert}
 3\mathcal U+a\sum_j\theta_j M_j+\eta H_0-L,\qquad
 \mathcal U=\sum_i(s_i b_i^2/r_i)S_i
\end{equation}
has a nonzero section. On dense opens of each axis, \(P\mid S_i\)
of multiplicity \(e_P\) is either active for \(j\), with
\(\operatorname{ord}_P E_j=e_P b_i/r_i\), or inactive with zero
correction and every normal Pl\"ucker coefficient of the primitive
\(M_j^0\) of order \(\ge e_P/r_i\). The two assertions hold on
the same sheets and for the same lines. Opens work for finite lists.
All axis, family and section tests have number-field presentations.
Appendix~\ref{app:surface} explains the proof and the metric comparison
\cite[Prop.~34.4]{P5}; the inputs include stable moduli, the slope
inequality for fibred surfaces, a characteristic-zero Higgs
discriminant inequality and movable-curve duality.

\paragraph{Transfer and search.}
Here are the arithmetic deductions of \cite[Thm.~36.1]{P5}.
If any model exists over an original localization, stabilize there.
On the regular resolution each stable edge of thickness \(e\) becomes
a path of length \(e\). Additional blowups add leaves; a bivalent
rational path in a competing model cannot cross a stable vertex or
turn into an added branch. Each stable path has a distinct comparator
of no greater length, including loops. Thus the stable list attains
both infima. Otherwise \((\nu_v,\tau_v)=(\infty,a)\).
Spreading a smooth proper curve gives the finite bad set.

Fix the class-injective open over \(k_0\) before cutting: uniqueness
places the parameter over \(Fk_0\) for every twist. In all arithmetic
calls enlarge only by a fixed definition field \(k\). Away from its
fixed ramification set the extension is unramified, and
\(T_{Fk}\le D_F+O_k(1)\). The stable field is used for the
comparison of determinants and nodes, not in this estimate.
At a retained single-axis visit of order \(n_v\) admitting an
original model, inertia rotates a root of the parameter by the
\(n_v\)-th rotation power. Stable uniqueness extends the generic
isomorphism; descent forces identity on the special fibre.
Exhaustion of the isomorphisms and the axis test imply
\(r_i\mid n_v\), and \(e_h=k_vt_{ih}\) with \(k_v=n_v/r_i\).
There are \(e_P f_P\) sheets over \(P\) by the local power chart.
Thus the active fraction \(\alpha_{ij}=\sum_{\rm active}e_P f_P/l\)
is exactly the one in the trace of \(E_j\); every inactive sheet
earns a whole uniformizer in \eqref{eq:x}.

Let \(H=1+h_{H_0}\), and \(R_i=\int_i1\) for the log-norm mass of
retained single-axis visits with an original model, including smooth
visits. Choose \(h_i=h_{S_i}/r_i+C'_i\) with
\(\int_i k_v\le h_i\le C_iH\), and let \(R_*\) count no-model visits.
Before testing the point use all \(b_i=1/J,\ldots,1\) with
\(\sum_i(a+6s_i)C_i/J\le\eta\). To control the missed loci, blow up
boundary pair intersections in order of their total multiplicity up
to a fixed cutoff. This preserves \(K+S\); remaining multiple-axis
visits cost at most \(\eta H+O(1)\) by their original order.
Principalize the complement of the good single-axis opens. Its
missed mass is bounded by \(\Phi_W-\Phi_P+O(1)\), \(\Phi=h_{K+S}\):
an ordinary transverse parameter vanishing on the image supplies a
factor in the log differential determinant. On a common resolution
of all conjugate graphs push down the average of the \(E_j\). The
trace on the selected strict transforms loses at most the decrease
in their sum of heights, up to a bounded constant.

Preconstruct both continuations: restart outside if \(\Phi_W-\Phi_P>
\eta H\); otherwise continue inside on the same axes if their height
sum decreases by \(>\eta H\); else accept. The identity-cover top
estimate bounds \(\Phi\) uniformly above by
\((M_1+R_0+1)H+O(1)\) when \(D_F\le M_1H\); the initial comparison
suffices otherwise. Starting lower bound \(-K_0H-O(1)\) and selected
upper \(C_P H+O(1)\) give caps \(1+\lceil2(M_1+R_0+K_0+3)/\eta\rceil\)
and \(1+\lceil(C_P+2)/\eta\rceil\), respectively. Take a common
additive error only after this finite tree is built. For large \(H\)
progress exceeds \(\eta H/2\); the inner sums stay above \(-H\).
Thus an accepted trial exists. Its misses, trace loss and exterior
error give
\[
 h_{\rm av}(M_j)\le D_F+R_*+\sum_i\alpha_{ij}(R_i-b_i h_i)
                         +5\eta H+O(1).
\]
For \(h\ge\int k,\ R'=\int1,\ k\ge1\) choose
\(b=\min(R'/h,a/(6s))\) (zero if \(h=0\), ignore the second term
if \(s=0\)). Then for \emph{all} \(0\le\alpha\le1\),
\[
 a\alpha(R'-bh)+3s b^2h\le\int\rho_g(s/k).
\]
Indeed \(a-\rho_g(t)=\max_{0\le x\le1}(ax-3tx^2)\) and
\((\int x)^2\le h\int x^2/k\); \(b\) optimizes on \([0,R'/h]\).
Rounding to the grid costs \(\le\eta H\) even if it changes
\(\alpha\). Sum using \eqref{eq:cert}, paying \(D_F\) only once
before multiplying by \(a\). This gives
\(h_L\le aD_F+Q/d_F+(5a+2)\eta H+C_2\). Since
\(\beta H-C_1\le h_L,\ \max(\kappa,\delta/c)/d_F\le h_L+\eta H+C_1\),
take \(r=1/(c(n+1)),\ m'=5a+3,\ 
\eta\le\min(1,\beta/(2m'),r\beta/(2am'))\). Absorption and
multiplication by the \emph{original} degree give
\[
 \max(\kappa,\delta/c)\le(a+r)\Delta+Q+rR+d_F C_* .
\]
One may take \(A=\lceil cd C_*\rceil\), zero for \(g<2\) or \(d=0\).
Use \(ca=4g+2,\ Q\le S_*,\ R\le S_*,\ Q\le aR\) to obtain all four signs.

For computability enumerate \emph{complete finite lists} of models,
maps, group tables, axis and archimedean charts, powers with sections,
subbundle minors, and both trial subtrees with their final opens.
Test initial uniqueness, deck and isomorphism exhaustion, final
coverage of every smooth pencil table or specified singleton class.
Use algebraically closed field elimination on point conditions,
ideal membership on scheme and divisor identities (including traces,
rotation identity and nonidentity, singular orders and the log
Jacobian support). Use real closed field tests on analytic charts
as in Appendix~\ref{app:surface}. Keep the nonzero denominators for
spreading. No predicate asks whether a desired height inequality
holds. Complete lists exist by noetherian induction on the remaining
coarse images: any dominant family covers an open after the finite
exclusions, and singletons include all twists. Dovetail whole lists;
a partial candidate may have no completion.

\subsection{A gain for higher-dimensional class loci}\label{sec:moduli}
Let \(m>0\) be the class dimension, \(N=m+2\). On the geometric
generic curve the ambient extension has kernel \(V\otimes\mathcal O\),
\(\dim V=m\), and quotient \(\omega\). The class map
\(V^\vee\to H^1(\omega^{-1})\) is injective: a killed tangent
lifts to a trivial first-order deformation, hence is killed by
the coarse class differential, generically injective in characteristic
zero. A proper nonempty invariant prefix contains the scalar line
and maps onto \(\omega(-J)\). Its kernel in \(V\otimes\mathcal O\)
has rank \(r\), degree \(-n\), and is saturated. Its generated
dual has at most \(r+n\) sections by comparison with \(r\) generically
independent sections. At least \(m-r-n\) constant functionals
annihilate the kernel. Their pushouts split on \(\omega(-J)\);
the divisor sequence bounds the restriction kernel by \(\deg J\).
Thus the tail has degree \(n+\deg J\ge m-r=\rank(\mathrm{tail})\).
If \(N\ge a\), descending slopes with last slope \(\ge1\) and total
degree \(a\) exclude a nontrivial filtration.

Define
\[
 (x_N,z_N)=\begin{cases}
 ((a+3-N)/(3a),\,1/3-N(N-3)/(3a^2)),&3\le N\le a,\\
 (1/N,1/N),&N\ge a,
 \end{cases}
\]
Set \(B_N=2/(1-z_N),\ A_N=aB_N x_N\).
Then \((3,a)\) in \eqref{eq:cert} can be replaced by \((B_N,A_N)\).
Indeed for normalized generic slopes \(\lambda_i\) with multiplicities
\(R_i\), use \(e_i=\lambda_i\) except \(e_1=\lambda_2\) for \(R_1=2\).
In the nontrivial case every slope is at least \(1/a\). The first three
entries sum to at least \(3e_1\) and contribute at least \(3e_1^2\)
to the quadratic subtraction (use \(2\lambda_1 e_1\) at rank two).
Thus \(e_1\le x_N,\ 2e_1-3e_1^2-(N-3)/a^2\le z_N\).
In the single-factor case use \(e_1=z=1/N\). Summation of the
prefix inequalities in Appendix~\ref{app:surface}, with weights
\((e_i-e_{i+1})/x_N\), proves the replacement on the same sheets.
The constants decrease with \(N\); at a cutoff \(N_0\le N\) rescale
the weights by \(A_N/A_{N_0}\) before enlarging the coefficient.

For \(1\le m_0\le3g-3\) use \(A'=A_{m_0+2},B'=B_{m_0+2}\).
Replace \(a,\rho_g(t)\) in the local infimum by \(A'\) and
\(\rho'(t)=\min_{0\le x\le1}\{A'(1-x)+B'tx^2\}\), obtaining
\(\tau'_v,Q'\). On the complement of finitely many computable
families of classes of dimension \(<m_0\),
\[
 \max(\kappa,\delta/c)\le(A'+r)\Delta+Q'+rR+C(g,d,n,m_0).
\]
Indeed optimize now at \(\min(R_i/h_i,A'/(2B's_i))\) and use the
same tree, enlarging the initial field-height cutoff when \(A'<a\).
The list search accepts lower-dimensional class images by elimination.
At \(m_0=1\) include singleton comparisons. In genus two the triples
\((A',B',\rho'(1))\) are \((2,3,5/3),(4/3,8/3,7/6),(1,5/2,9/10)\).
Only the last applies on the full-dimensional open.

At \(m_0=1\) the singleton comparisons remove the exception altogether.
On the full-dimensional open the coefficients are
\(A'= (4g-4)/(3g-2)\), \(B'=2(3g-1)/(3g-2)\).
For \(N\ge a\) the single-factor surface inequality is directly
\(L_C\le B_N U_C+A_N\deg_C A_{\rm ad}\) for the adapted coframe
bundle. For \(m=1\) the unstable ranks are \(2,1\); writing
\(2x+y=1\) the interpolation gives \(2y-2xy-y^2=y\), and coefficients
\(2/(1-y),2ay/(1-y)\) on these two terms. In the semistable curve
case take \(y=1/3\). Use these actual coefficients
even when the canonical height is negative. With \(\Psi=A'-\rho'\)
for the actual pair, take \(b_i=\min(1,A'/(2B's_i))\); movable-curve
duality and the ample perturbation give an effective multiple of
\(A'(K_Z+S)-\sum\Psi(s_i)S_i/r_i+\eta H_0-L\).
Separate shallow crossings once, principalize the failed single-axis
loci once. Their mass is paid by \(\Phi_W-\Phi_Z+O(1)\); the top
exterior estimate upstairs therefore removes it from the available
contacts downstairs. At model visits \(k\Psi(s_i)\ge\Psi(s_i/k)\)
by restricting the maximum to \([0,1/k]\). This proves the same
transfer using only the top exterior arithmetic estimate on the
identity cover in genus two and three, where every positive \(m\)
is one or satisfies \(m+2\ge a\). Intermediate ranks in general
still use the adapted multisection.

\paragraph{Further consequences and their range.}
For fixed tuple length, bounded absolute degree and \(\alpha>0\),
top exterior comparison on the identity cover gives off a computable
cut \(\sum h([u_i:u_i-1:1])\le(1+\alpha)(T_F+R_F(u))+C\), where
each visit is counted once. For elliptic tuples the sum of weighted
minimal discriminant orders and embedding means of \(\log^+|j|\)
is \(\le(6+1/(n+1))(D_F+N_*)+C\), with one count per bad place
and one additional count per additive curve there, including at 2,3.
Use the cut on invariants and the local elliptic estimates of
\cite[\S32]{P5} and \cite{Silverman}; for a single curve or \(abc\) triple the finite
cut is removable. With the additional packing argument of
\cite[\S37]{P5}, for a fixed number field, smooth projective
geometrically integral \(Z\) of positive dimension, strict boundary
\(S\) and ample \(H\), on a nonempty open the sum over \(h_{H,F}(x)\le T\)
of \(\exp(h_{K_Z+S,F}(x)-N_S(x))\) is \(O_{\epsilon,U}(e^{\epsilon T})\).
These heights and visits are relative to \(F\). The proof selects a
generic tuple of velocities from a list of large total weight and
packs its integral representatives in the log tangent lattice enlarged
by the Euler digit. Its determinant cancels the archimedean packing
volume; a pointwise height inequality alone gives no bound on the sum.
For closed points of degree \(n\) there is a different, qualitative
whole-orbit estimate \cite[Cor.~E.5]{P1}: on a permutation-invariant
open of the ordered conjugate tuple the corresponding total price is
\(\sum_{p:\,\theta_p\ne0}\log p-\frac{\dim Z}{2}\log|\operatorname{disc}F|\)
at the retained primes, where \(F=\Q(x)\). One rational digit pays
once at \(p\); full rational tangent rank supplies the discriminant
factor in the covolume. On the twice-punctured line \(x=p^{1/n}\)
at \(p\nmid n\) gives price \((1-(n-1)/2)\log p+O_n(1)\).
For \(n>3\) these points defeat a point-open replacement; their
conjugates have equal \(n\)-th powers. For varying
\(K\subset F,\ [F:K]\le d\), the additional relative Jacobian and
exterior theorem \cite[Thm.~A115.3]{P5} gives, at the same dimension
cutoff, \(\max(\kappa,\delta/c)/d_F\le(A'+\epsilon)(D_F-D_K)+
\sum_{\nu_v\ne0}(\tau'_v+\epsilon)w_v+C_u d_K^u(1+D_K)\)
for every \(u>0\). Unramified extension off fixed primes preserves
the local optimization, and the relative error absorbs fixed
constants. The weighted, whole-orbit and varying-base assertions
here are qualitative.

%% file: sections/reflective.tex
\section{Reflective Mathematics: what the joint record determines}\label{sec:rm}
Fix a class of sources \(\mathcal S\), a preparation for each question,
and the record \(R(s)=(R_i(s))_i\) of answers on \emph{one} \(s\).
Does this record determine a specified \(Q(s)\)? Equivalently,
\[
 R(s)=R(s')\ \Longrightarrow\ Q(s)=Q(s').
\]
Indeed define the decoding map on attained records by any antecedent;
this implication is precisely its well-definedness. Every enlargement
determining both answers maps onto \((R,Q)(\mathcal S)\) by composing
its decoders. This is a minimality statement for information, prior
to choosing instruments or pricing queries. This use of source,
realization and observation is the mathematical principle of
Reflective Mathematics developed within Shadow Theory in
\cite[\S1.3, p.~6]{Shadow}; see also \cite{Readout,Completion,Minimal,Internal}.

The integral image tests give both outcomes of this criterion. On
the generated class, equal graph comparisons imply equality of every
named literal image length: an unequal pair has a separating rational
cut. With a fixed absolute height error \(\tau\) per reading, \(n\)
external copies measure the original length to \(2\tau/(n\log p)\).
This is stability for the calibrated difference. Replacing one
factor's maximizing table by another's need not correspond to any
joint record: each individual maximum can be 6 when the joint maximum
is only 6, as in Section~\ref{sec:direct}. The common spectator is
therefore part of that proof. For saturated triples the change from
unframed determinants to fixed-frame shears in Section~\ref{sec:inverse}
really enlarges the observation: the integral shear parameter \(b\bmod
m\) was previously invisible up to more than the two allowed signs.
Likewise the factor coordinates in Section~\ref{sec:chunks} were
chosen after observing the point, so one had to prove a statement
on their exceptional strata as well as their generic fibres.

\subsection{Readout losses across the paper}\label{sec:readout-losses}
The same fibre criterion \(R(s)=R(s')\Rightarrow Q(s)=Q(s')\) organizes
six structural readout losses uncovered in this paper, showing in each
case how a coarsened observation obscures structure present in the
underlying source:
\begin{enumerate}
\item \emph{Unsigned cube to signed square (\(\ell^1\to\ell^2\)).}
Theorem~\ref{thm:flat} takes only an entrywise \(\ell^\infty\) input on
the minimal flat. Dropping signs in an unsigned contraction hits the
cross-polytope ceiling \(B_1(A)\) of Proposition~\ref{prop:readout},
which neither whitening nor tensor-power amplification can shrink to
\(B_2(A)\). Restoring signed masks recovers the half-entropy \(\ell^2\)
bound directly from the same flat, and Theorem~\ref{thm:twoleg} shows
that \(q=2\) is the exact sharpness boundary.
\item \emph{Two-leg flattenings and product-metric shadows to
multi-leg arrays.} Every proper bipartition flattening of the balanced
arrays of Section~\ref{sec:arrays} is invariant under independent
per-column word permutations, erasing the distinction between identical,
commuting split, and XOR triples, while finite parity tensors exhibit
an exact factor-two first-order ratio between three-leg and maximum
flattened two-leg losses (with strict separation at every finite
price; Theorem~\ref{thm:blindness} and Proposition~\ref{prop:tsym} in
Appendix~\ref{app:obstructions}). Likewise, product-metric tensor-power
shadows fail unary quotient-slope calibration at the sharp order
\(\frac1{12}n^{2/3}\log n+O(n^{2/3})\) in the power on the XOR triple
(Theorem~\ref{thm:prodshadow}).
\item \emph{Full witness to the forgetful measured system.} Passing
from the coupled witness of Section~\ref{sec:tower} to the bare
measured axioms of Section~\ref{sec:scope} retains the full-entropy
inequality only as an axiom when the construction is forgotten
(Section~\ref{sec:scope} proves it for the constructed reduct),
decouples distinct primes across expressly single-prime abstract tiers
(Proposition~\ref{prop:decouple}), and leaves both incidence patterns
(Section~\ref{sec:incidence}) and marked period extensions
(Section~\ref{sec:scope}) undetermined.
\item \emph{Embedded return images to a marked source line.} Taking
the chain of embedded Frobenius return lattices \(L_k=A_p^k D_p\)
inside \(D_p\) forgets the incoming basis up to the stabilizer
\(\bigcap_{k\ge 0}\operatorname{Stab}_{GL(D_p)}(L_k)\) (and even with
fixed pure and quotient ends leaves the shear ambiguity \(v+A_0 P\));
retaining the image of a single marked source line restores the ground
Frobenius matrix uniquely (Section~\ref{sec:pencil}).
\item \emph{Simultaneous rational Euler lattice to \(O_F\)-saturated
ideal.} Saturating the simultaneous rational pole lattice \(\Gamma\)
over \(O_F\) discards the common rational direction across places; in
imaginary quadratic degree two, the lost index is precisely the
conductor \(f=[J:\Gamma]\) of its multiplier order
\(\mathcal O_f=\Z+fO_F\), adding a genuine order-class penalty above
the maximal-order class group (Section~\ref{sec:orbit}).
\item \emph{Stabilized core vs.\ pre-limit matched ternary probes, and
fixed-depth vs.\ all-depth arcs.} Forgetting the pre-limit tensor
experiment is not repaired by attaching functors of the same stabilized
core (Theorem~\ref{thm:fibre} in Appendix~\ref{app:witness}): matched
ternary comparisons are complete (Theorem~\ref{thm:matched}), whereas
whether the stabilized core forces them remains open. Independently,
for integral coefficient lifts, every prescribed finite nilpotence
depth \(N\) leaves continuum many transverse multiplicities invisible,
separated at depth \(N+1\) and reconstructed by all-depth extendible
arcs (Theorem~\ref{thm:arcs}).
\end{enumerate}
In every case the obstruction belongs to the reduced record rather
than to the parent arithmetic geometry. In the first five settings and
for all-depth arcs in the sixth, restoring the lost
correlation---signs at the boundary, multi-leg placement, a marked
source line, rational Euler coupling, or unbounded arc depth---actually
separates fibres that the coarser readout collapsed; in the stabilized
core vs.\ pre-limit ternary case, the matched ternary record determines
the coupled law (Theorem~\ref{thm:matched}), while whether two
distinct coupled laws can share the same stabilized core record
remains open (Theorem~\ref{thm:fibre}). Together these results justify
working with equivalence classes and compatible enhancements rather
than presuming a unique underlying ring.

\subsection{Domains with identical specializations}\label{sec:incidence}
Even adjoining a fraction field and completions need not identify
incidence. By \cite[Thm.~G, Cor.~28.2]{P5}, for every downward closed
family \(\mathcal K\) of finite sets of primes containing the empty
set and all singletons there is a countable normal domain \(D_{\mathcal K}\)
in one field. They have the same named arithmetic evaluations,
finite simultaneous evaluation images, growth tests, and primary
completions (\(\Z_p[[X,Y]]\) for odd \(p\), \(\Z_2[[X,Y,Z]]\)
at two). In every case
\[
 e_n(T_m)=m^n,\qquad\Phi_b T_m=T_m^b,\qquad e_n\Phi_b=e_{bn},
 \qquad\Phi_p x\equiv x^p\bmod p .
\]
Nevertheless the \(T_p,\ p\in S\), have a common zero exactly for
\(S\in\mathcal K\).

Here is the algebraic choice permitting the variation. For each
forbidden \(S\) adjoin the last coefficient in a B\'ezout relation
\(\sum_{p\in S}T_p^h z_{S,p,h}=1\), including all its power translates.
The independent coefficients have been chosen in the local evaluation
charts so the last quotient is integral there. In each rational chart
inverting one \(T_p\) per imposed equation eliminates a different
coefficient; these charts cover and are normal. Inverting all those
variables identifies their field with the original free fraction field.
Intersect the union with the common integral charts. Integrality in
the field implies membership first in the rational normal ring and
then in every local normal chart. For an allowed \(U\) set \(T_p=0\)
on \(U\) and 1 otherwise; every imposed relation can be solved at an
index outside \(U\). A forbidden set is excluded by its own relation.
The interpolation and completion arguments of \cite[Thm.~G]{P5} keep
the old reports fixed during this operation. A singleton cannot be
forbidden: \(T_p x=m\ne0\) with integral \(x\) would imply \(p^n\mid m\)
at every evaluation. The rationalized product blowup has one component
per nonempty face on the named primes; the specialized centres are
disjoint. The enlarged record is exactly the product of the attained
law family with this freely chosen pattern. This is a counterpair on
actual domains; it says nothing about nonuniqueness of a tensor law
from the stronger observations of Section~\ref{sec:laws}.

\begin{theorem}[Cost of determining even the count]\label{thm:iq}
On \(m\) named primes, one noiseless query asks whether one named set
has a common zero. The optimal worst-case deterministic adaptive
query count for the number of components, or for their entire pattern,
is \(2^m-1-m\) for \(m\le3\), and
\(\binom m{\lfloor m/2\rfloor}+\binom m{\lfloor m/2\rfloor+1}\)
for \(m\ge4\). A fixed menu always needs \(2^m-1-m\).
\end{theorem}
\begin{proof}
On the history accepting precisely sets of size at most
\(h=\lfloor m/2\rfloor\), one may delete any single \(h\)-set or
adjoin any one \((h+1)\)-set. For \(m\ge4\) singletons stay fixed,
the count changes, and each rival is realized above with the same
old reports. Thus every such query is required even to count. At
three use \(h=2\); smaller cases follow directly. For a fixed menu
each nonsingleton is necessary by comparing all smaller sets with
and without that set.

For the upper bound use the symmetric-chain argument of Korobkov
and Hansel \cite{Hansel}. Order chains so each consecutive triple
has an intermediate point between its ends on an earlier chain.
From an old chain \(x_0<\cdots<x_l\), output first
\(x_0^1<\cdots<x_{l-1}^1\) when nonempty, then
\(x_0^0<\cdots<x_l^0<x_l^1\), the bit denoting the new element.
This partitions symmetrically starting from the empty ground set.
Layer triples inherit an earlier intermediate point; the crossing
triple uses \(x_{l-1}^1\). Once earlier chains are known, at most two
successive entries remain undecided: an earlier intermediate forces
the lower end if accepted and the upper if rejected. Ask those
questions. Each chain costs at most its number of entries in the
two middle layers. The exhaustive menu gives the sharper small
cases. Without any new queries the extreme counts also give an
optimal worst absolute error \((2^m-1-m)/2\) for real-valued estimates.
\end{proof}

Even after fixing the entire prime-incidence pattern \(\mathcal K\),
the intermediate integral sources between the minimal and maximal rings
\(D_-=D_{\min}\) and \(D_+=D_{\max}\) of \cite[Thm.~G]{P5} inside
their common fraction field \(L=\operatorname{Frac}D_-\) (writing
\(B_\pm=D_\pm[1/\Z_{\ne 0}]\) and \(H=\prod_p A_p\) for the common
local charts) remain hugely nonunique. The next theorem strengthens
the incidence obstruction using probes distinct from the face queries
priced in Theorem~\ref{thm:iq} (leaving Theorem~\ref{thm:iq} unchanged).

\begin{theorem}[Continuum normal lifts, finite-depth invisibility, and all-depth arc reconstruction]\label{thm:arcs}
In the common field of \cite[Thm.~G]{P5}, consider normal power-stable
intermediate sources \(D\) between \(D_-\) and \(D_+\) retaining the
Frobenius congruences, finite evaluation images, and marked primary
completions, with arrows preserving all integer evaluations \(e_n\)
(which are precisely inclusions inside \(D_+\)).
\begin{enumerate}
\item \emph{(Initial/terminal dichotomy and blowup-direction inverse.)}
For any prescribed incidence pattern \(\mathcal K\), the fibre of
normal intermediate sources has an initial object if and only if
\(\mathcal K\) contains all finite prime sets (namely \(D_-\)), and a
terminal object if and only if \(\mathcal K\) consists only of the
empty set and singletons (namely \(D_+\)); whenever \(\mathcal K\) has
a face of size at least~\(2\), the fibre contains continuum many
pairwise incompatible sources. Across the entire normal interval, the
countable family of two-generator blowup probes asking whether the
direction \([T_m:a]=[0:1]\) is absent on the blowup of \((T_m,a)\)
(\(0\ne a\in D_-\), \(m\ge 1\)) detects \(a/T_m\in D\) and gives a
fully faithful order embedding (including arrows).
\item \emph{(Continuum lifts invisible at any fixed nilpotence depth \(N\).)}
Restrict to chart-saturated prime-boundary sources
\(D=B\cap\prod_p A_p\) with \(B\subset B_+\) normal, power-stable, and
every \(T_p\) prime in \(B\). For any pattern \(\mathcal K\) with a
nonface and every integer \(N\ge 1\), there exist continuum many
mutually inequivalent sources in this class that preserve the same
pattern \(\mathcal K\), all original arithmetic evaluations, primary
completions, named component counts, and full order homotheties on
every element of \(L\) at every named component, and whose relative
rational functors of points on \emph{all} local Artin \(\Q\)-algebras
\(R\) with maximal ideal satisfying \(\mathfrak m^N=0\) are naturally
isomorphic (compatibly with local maps and all powers \(\Phi_b\)).
\item \emph{(Depth \(N+1\) separation and all-depth arc reconstruction.)}
Infinitesimal depth \(N+1\) separates the family of~(2). Across the
entire prime-boundary class, fix
\(\Omega=\overline{\Q(s_1,s_2,\ldots)}\) and define \(J(B)\) to be the
countable set of triples \((p,n,a)\) (\(a\in B_-\), \(n\ge 1\)) for
which there exists a ring homomorphism \(B_-\to\Omega[t]/t^n\),
extendible to \(B\), sending \(T_p\mapsto t\), every other prime
variable to a unit, and \(a\) to a nonzero element. Then
\[
 D\subset D'\quad\Longleftrightarrow\quad J(B')\subset J(B),
\]
so the record of extendible truncated arcs of every depth on the fixed
free base \(B_-\) reconstructs all sources of the prime-boundary class
and all their evaluation-preserving arrows.
\end{enumerate}
\end{theorem}
\begin{proof}
First observe that for \emph{any} normal power-stable rational
intermediate algebra \(B_-\subset B\subset B_+\), setting
\(D=B\cap H\) inside \(\prod_p A_p[1/p]\) yields an admissible normal
power-stable integral source: normality holds in \(B\) and in each
normal chart \(A_p\); \((\Phi_p x-x^p)/p\in B\cap H=D\);
\(D\cap pA_p=pD\); and finite evaluation images, signs, and growth are
squeezed by \(D_\pm\). For primary completions, the auxiliary
interpolation variables of \cite[Thm.~G]{P5} were constructed for
\emph{all} elements of \(D_+\), so every \(x\in D\) with \(p\mid e_1x\)
already admits a solution \(\bar x=\bar w_p\bar c+\sum\bar b_i\bar c_i\)
modulo \(pD\) using elements of \(D_-\); successive lifting makes the
completed power-series map surjective onto the primary chart, where it
agrees with the invertible coordinate substitution of \cite[Thm.~G]{P5}.
Arrows between intermediate sources are inclusions inside \(D_+\)
because integer evaluations separate elements of \(D_+\).

For~(1), write \(q=q(S)\) for the eliminated index of each nonface
\(S\) and \(w_{S,h}=(1-\sum_{p\in S-\{q\}}T_p^h z_{S,p,h})/T_q^h\).
For any choice of nonempty sets \(E_S\subset\Z_{\ge 1}\) closed under
multiples, adjoining \(\{w_{S,h}:h\in E_S\}\) to \(B_-\) gives a
normal power-stable algebra of pattern \(\mathcal K\) (covered by
polynomial charts inverting one \(T_p\) per equation; specializing
\(T_q=0\), other \(T_p=1\), and omitted independent coefficients to
zero shows any omitted \(w_{S,h}\) is absent). Taking
\(E_S=\{h\ge N\}\) simultaneously and intersecting over all \(N\ge 1\)
forces any pole in \(T_q\) to vanish (test one prime \(T_q\) at a time
after inverting all other \(T_p\), eliminating all high equations at
units while low variables remain free), so the intersection is \(B_-\)
and \(D_-\) has all faces; hence no initial object exists when a
nonface is present, whereas \(D_-\) is initial for the all-faces
pattern. Dually, if \(S\in\mathcal K\) has \(|S|\ge 2\), choose
countably many free auxiliary shift orbits \(v_{i,h}=\Phi_h v_{i,1}\)
and for each binary sequence \(\epsilon\) adjoin
\((v_{i,h}-\epsilon_i)w_{S,h}\) (\(i,h\ge 1\)) to the standard
algebra \(B_{\mathcal K}\) and normalize in \(L\). Specializing
\(v_{i,h}=\epsilon_i\) maps into the nonface algebra and preserves all
allowed points by lying over; two sequences differing at~\(i\) cannot
have a common upper bound because subtracting their generators places
\(w_{S,1}\) in the ring and excludes \(S\). Thus there are continuum
many pairwise incompatible lifts and no terminal object unless
\(\mathcal K\) has only singletons (where \(D_+\) is terminal). On any
normal intermediate \(D\), the \(a\)-chart of the blowup of \((T_m,a)\)
is \(D[t]\) with \(t=T_m/a\in L\); direction \([0:1]\) is absent iff
\(1\in tD[t]\), equivalently \(1/t=a/T_m\) is integral over \(D\),
which by normality is \(a/T_m\in D\). Since clearing prime-variable
denominators puts every element of \(D_+\) in the form \(a/T_m\)
(\(a\in D_-\)), the absent directions determine \(D\) and all
inclusions.

For~(2), work in the free rational algebra \(B_-\) with independent
coefficients \(z_{S,p,j}\) (\(p\in S-\{q\}\)), and write
\(e_j=1-\sum_{p\in S-\{q\}}T_p^j z_{S,p,j}\) in each nonface block
\(S\). Fix \(N\ge 1\) and choose two distinct prime shift indices
\(A,B_0>N+1\). For each nonface \(S\) independently choose
\(d_S\in\{N,N+1\}\) and adjoin to \(B_-\) at all shifts \(h\ge 1\)
the elements
\[
 W_{S,h}:=\frac{2e_{Ah}-e_{B_0 h}}{T_q^{d_S h}},
\]
then intersect with \(H\). Because \(A,B_0>d_S\), every \(W_{S,h}\)
lies in \(D_+\) by the original relations at shifts \(Ah,B_0 h\). The
constant~\(1\) excludes forbidden zeros; allowed points specialize from
the standard nonface algebra \(B_{\mathcal K}\supset B\). If \(T_q\) is
inverted we eliminate \(W_{S,h}\); otherwise we invert some
\(T_r\) (\(r\in S-\{q\}\)) and solve over \(\Q\) for \(z_{S,r,Ah}\)
using the equation \(T_q^{d_S h}W_{S,h}=2e_{Ah}-e_{B_0 h}\), strictly
decreasing the \(A\)-adic order of the remaining index \(B_0 h\) so the
recursion terminates at every finite stage. These polynomial
localization charts cover (since the \(T_i\), \(i\in S\), generate the
unit ideal), proving normality and showing that the written equations
form a presentation (after localizing all prime variables and passing
through finite stages). Modulo a single \(T_p\), every surviving
\(T_i\) (\(i\ne p\)) is regular on these polynomial charts and
inverting them all leaves a nonzero polynomial/Laurent domain, proving
that every \(T_p\) is prime in \(B\). At a blowup component with
allowed vanishing set \(U\), for \(q\in U\) the residue field carries
free coordinates \(W_{S,h}\), \(z_{S,p,j}\) (\(p\ne r,q\)), and
\(e_j\) for \(A\nmid j\); under \(\Phi_b\) with \(b=A^k b'\)
(\(A\nmid b'\)), \(e_j\) maps to \(2^{-k}e_{B_0^k b'j}\), distinct
free coordinates times nonzero constants, so the residue map is
injective and every valuation in \(L\) scales by~\(b\).

Now let \(R\) be any local Artin \(\Q\)-algebra with \(\mathfrak m^N=0\).
Fix a base homomorphism \(B_-\to R\). In any block \(S\) where \(T_q\)
maps to a unit of \(R\), the images of all \(W_{S,h}\) are uniquely
forced by division, so resetting them by the formula for the alternate
exponent \(d'_S\in\{N,N+1\}\) gives a canonical bijection; where
\(T_q\in\mathfrak m\), both \(T_q^{Nh}\) and \(T_q^{(N+1)h}\) vanish
identically in \(R\), so the equations on the free variables are
identical and keeping every \(W_{S,h}\) unchanged matches the lifts.
These identifications commute with local homomorphisms and with all
powers \(\Phi_b\) (since unit status is preserved by positive powers
and \(\Phi_b W_{S,h}=W_{S,bh}\)), giving natural isomorphisms of the
entire relative rational functors on all depth-\(N\) local Artin rings.

For~(3), in block \(S\) of the family above, \(W_{S,1}\) remains a
free variable modulo \(T_q\) after inverting the other prime variables,
so \(\nu_q(2e_A-e_{B_0})=d_S\in\{N,N+1\}\), which is detected at
depth \(N+1\) (and gives continuum many inequivalent sources because
one nonface has infinitely many finite supersets). Finally, let
\(D=B\cap H\) be \emph{any} source in the prime-boundary class. Because
every nonzero element of \(B_+\) has nonnegative growth rate after
clearing a constant denominator, the exponent \(\nu_p(a)\) of
divisibility of \(0\ne a\in B\) by \(T_p\) is bounded above by
\(\ell(a)/\log p\). Primeness of \(T_p\) therefore makes the
localization \(B_{(T_p)}\) a discrete valuation ring (even though \(B\)
need not be noetherian), with quotient
\(B_{(T_p)}/(T_p^n)\cong k[t]/t^n\) where \(k=\operatorname{Frac}(B/T_p)\)
and \(t=T_p\): lift a transcendence basis of \(k/\Q\) arbitrarily
(inverting denominators whose reductions are units) and lift every
separable algebraic element uniquely across the nilpotent ideal by
Newton's method to obtain a coefficient field inside
\(B_{(T_p)}/(T_p^n)\). Embedding the countable field \(k\) into
\(\Omega\) yields one extendible arc \(B\to\Omega[t]/t^n\) sending
\(T_p\mapsto t\), all other \(T_\ell\) to units (distinct prime
variables do not divide one another in \(B_+\)), and every \(a\in B_-\)
to a nonzero element precisely when \(\nu_p(a)<n\). Thus \(J(B)\)
recovers \(\nu_p(a)\) for every \(p\) and \(a\in B_-\). Conversely,
successive division using primeness yields
\[
 B=\{a/T_m : a\in B_-,\;\nu_p(a)\ge v_p(m)\text{ for every prime }p\},
\]
so \(J(B')\subset J(B)\iff \nu'_p\ge\nu_p\text{ on }B_-\iff B\subset B'\iff D\subset D'\).
\end{proof}

\section{The marked period comparison and its present boundary}\label{sec:scope}
What does the construction give on forgetting its witness? In the
public measured definition of ULAM.AI \cite[Def.~5.3]{Ulam}, the extra
condition is dimension invariance under Frobenius on the coefficients
of an algebraically closed residue field. For a matrix with entries
in one finite extension this automorphism is a common change of basis
on the restriction of scalars, preserving the repeated source.
Completion preserves its dimension. For the other conditions use
the rational and residue labelled field systems, generated density,
disjoint product and normalized copies of Section~\ref{sec:language}.
The lattice scaling is \(\tau_{-s}\) on full lattices and \(\tau_s\)
on comparison spaces. The floor, both tails and compatible truncations
give the specified domain and local metric; the ordered insertion
inequality supplies its full-entropy bound. This proves the forgetful
comparison \cite[Prop.~40.1]{P5}. It supplies no reverse functor.
Scholze's discussion \cite{Scholze} distinguishes the released proof
from the definition that motivated it. Nor does a Witt formula alone
identify these objects with jet spaces or prisms \cite{Jets,Prisms}.

The genus-two example \(y^2+y=x^5-3x^3+2x\) used for the last
clause of Theorem~\ref{thm:bmy} is also a concrete test
for a different geometric construction. Let \(W_\infty\) be its
point at infinity, \(J=\operatorname{Jac}C\) with its based theta
polarization \(\lambda\), and \(y_*=\lambda([(1,0)-W_\infty])\).
Use \(a\in\Z\) for the \emph{extension power}, \(P_{\rm disc}\)
for an affine point in a disc experiment, and keep \(W_\infty\)
for the base point. A change of \(P_{\rm disc}\) is not multiplication
of the extension class by \(a\). On the specific period base with
log primes \(\Sigma=\{43,223\}\), \cite[Def.~A130.1, Thm.~A130.2]{P5} constructs
\[
 0\longrightarrow\mathcal P_J\longrightarrow\mathcal N_a
                  \longrightarrow\mathcal T\longrightarrow0
 \qquad(\text{ranks }4,5,1).
\]
At both log primes the curve has one split thickness-one node and
trivial component group. Extend the marked point in the identity
component of the N\'eron model. The exponential kernel supplies the
Betti lattice, divisions supply its arithmetic comparisons, and the
generic arithmetic middle lattice is dual to the full Tate lattice
of the extension by \(\mathbb G_m\) for \(a y_*\). The outgoing
lattice is the dual Lie lattice. Patching its crystalline overlaps,
logarithmically at \(\Sigma\), gives two unit and three simple
modification factors, determinant \(\mathcal T^3\) and index \(n^3\)
on the integer chart. Ordinary crystalline coefficients cannot
replace the log ones there with these generic representations.
At \(a=0\) the axis frame splits. At \(a\ne0\) the local rational
Tate extensions are nonsplit, the integral comparison endomorphisms
are \(\Z\), and the Betti lattice with arithmetic comparison and
torus orientation recovers the polarized surface and its mark in the
specified class. With fixed ends and zero splitting the normalized
additive families in that comparison category are indexed by the
integer; distinguishing the powers uses the nontorsion reference.

\begin{figure}[ht]\centering
\begin{tikzpicture}[>=Stealth,font=\small,align=center]
\node (a) at (0,0){\(a y_*\) on the\\polarized Jacobian};
\node (t) at (4.1,1){Betti exponential kernel\\and integral divisions};
\node (l) at (4.1,-1){dual Lie lattice; crystals\\logarithmic at \(43,223\)};
\node (n) at (9,0){\(\mathcal P_J\longrightarrow\mathcal N_a
  \longrightarrow\mathcal T\)\\index \(n^3\) on \(Z_n\)};
\draw[->] (a)--(t);\draw[->] (a)--(l);
\draw[->] (t)--(n);\draw[->] (l)--(n);
\end{tikzpicture}
\caption{The marked comparison on its period base.
Theorem~\ref{thm:periodfunctor} derives both legs and their arithmetic
overlap patching functorially from the rational curve equations and
ordinary prismatic Dieudonn\'e theory, while the five-coordinate
congruence circuit of Section~\ref{sec:returns} realizes the resulting
embedded return lattices given the Frobenius transports.}\label{fig:period}
\end{figure}

\subsection{Functorial construction of the four comparisons on split thickness-one families}\label{sec:periodfunctor}
The period construction on a single curve can be upgraded to a
functorial derivation of all four comparisons --- division, Betti,
outgoing/divided-power, and log-crystalline --- without taking Betti,
Galois, or semistable comparison maps as inputs. The key new step is
an ordinary Dieudonn\'e evaluation on roots of a log-unit ratio of
lifts (Lemma~\ref{lem:rootdescent}), which produces the logarithmic
transition cocycle at split thickness-one nodes directly from
flat descent. First we show how the point-derived subclass of marked
curves arises functorially from framed tricanonical subspaces (while
Theorem~\ref{thm:periodfunctor} retains arbitrary integral dual
Jacobian marks \(y\in X(\Z)\) in full generality), and we record the
universal obstruction against choosing a nonzero mark without an extra
point.

\begin{proposition}[Framed tricanonical subjects and universal mark freedom]\label{prop:framedsubj}
Work over characteristic zero.
\begin{enumerate}
\item For a smooth genus-two curve \(C\) with \(V=H^0(3K_C)\), retain
the framed quadric kernel
\[
 I_2=\ker\bigl(\operatorname{Sym}^2 V\longrightarrow H^0(6K_C)\bigr)
\]
together with the evaluation lines in \(V^\vee\) of a Weierstrass point
\(W\) and a second point \(P\) (observable as framed subjects by
neutral column-membership tests or by the calibrated shear experiment
of Section~\ref{sec:inverse} on saturated lattices). The groupoid of
attained framed records modulo projectivities is equivalent to the
groupoid of tricanonically presented pointed genus-two curves
\((C,W,P)\). Translating degree-one effective divisors by \(W\) fixes
the principal Jacobian polarization, and nonzero frames of the
normalized mixed theta line at \(a\lambda[P-W]\) supply the oriented
scalar action (dual frames reversing the orientation).
\item On the universal characteristic-zero moduli of smooth genus-two
curves equipped with a Weierstrass section \(W\) and \(r\) ordered
additional points \(P_1,\dots,P_r\), every algebraic base-change
natural Jacobian section has the form
\(\sum_{i=1}^r a_i[P_i-W]\) with fixed integers \(a_i\in\Z\). In
particular, at \(r=0\) there is no universal nonzero choice; at \(r=1\)
a primitive rule still leaves a sign; and on an unframed split torus,
inversion acts freely on orientations with no commuting canonical
section.
\end{enumerate}
\end{proposition}
\begin{proof}
For~(1), over a splitting field the hyperelliptic double cover has
structure algebra \(\mathcal O\oplus\mathcal O(-3)\) on \(\mathbb P^1\)
with \(K_C\) the pullback of \(\mathcal O(1)\). The four cubics and the
covering variable \(z\) give the five coordinates of \(V\); their
symmetric squares span the seven sextics and four cubics times \(z\),
dimension \(11\) out of \(15\). The four independent quadrics in
\(I_2\) are the three Hankel minors cutting out the cone over the
twisted cubic together with \(z^2=F_6\) expressing the branch sextic in
the cubics. Solving the minors on the two end charts recovers the
double cover scheme-theoretically, while \(z^2=F_6\) excludes the
vertex; field descent gives scheme equality over the base field. Every
curve automorphism extends via the complete linear system \(|3K_C|\),
and any projectivity fixing \(C\) pointwise is scalar because an
irreducible spanning curve cannot lie in a finite union of proper
eigenspaces. Marked evaluation lines transport functorially, giving the
groupoid equivalence and the framed theta-line construction.

For~(2), work over the generic pointed curve with \(W\) and vary
\(P_1,\dots,P_r\). By Weil extension to an abelian variety, the rule
extends to a morphism \(C^r\to J\); subtracting its value at \(W^r\)
and applying the Albanese universal property of a product of pointed
curves splits it into a constant in \(J\) plus \(r\) geometric
endomorphisms of \(J\). The generic quintic with independent roots
dominates this moduli problem and has Galois group \(S_5\), so Zarhin's
theorem \cite[Thm.~2.1]{Zarhin} forces \(\operatorname{End}_{\bar K}(J)=\Z\).
The constant at \(W^r\) is fixed by the hyperelliptic involution, hence
\(2\)-torsion; representing \(2\)-torsion classes by their unique even
subsets of the five finite branch points leaves no nonempty
\(S_5\)-invariant class, so the constant vanishes. Irreducibility and
separatedness extend the identity globally, and varying one point at a
time gives independence of the \(a_i\).
\end{proof}

\begin{theorem}[Functorial marked-period comparison]\label{thm:periodfunctor}
Consider smooth pointed genus-two curves over \(\Q\) with good
reduction outside irreducible one-node fibres, each split of thickness
one at an odd prime, on a proper regular semistable model. Set
\(A=J\), let \(X=\mathcal A^{t,0}\) be the identity component of the
dual N\'eron model, and fix an integral mark \(ay\) with
\(y\in X(\Z)\) and \(a\in\Z\) together with an oriented \(\mathbb G_m\).
From the supplied rational curve equations, polarization, mark, test
fields, ground traits with standard uniformizer \(p\), bounded prism
tests, and strict log base \(1\mapsto p\) at the nodal primes (summarized
in the table below), one derives --- without inputting Betti, Galois,
or semistable comparison maps --- the contravariant sequence
\[
 0\longrightarrow\mathcal P_A\longrightarrow\mathcal N_a
  \longrightarrow\mathcal T\longrightarrow 0
 \qquad(\text{ranks }4,5,1)
\]
carrying all four compatible comparison isomorphisms:
(i) finite \'etale division Hopf algebras with transition maps,
continuous geometric fibre action, and the integral dual Tate system;
(ii) integral Betti local system, complex conjugation,
Betti--division isomorphism, and Betti--de Rham integration
isomorphism without meromorphic continuation;
(iii) filtered outgoing, divided-power (PD), and invariant-Witt
isomorphisms at good primes; and
(iv) log-crystalline comparisons at every nodal prime, where on
each prism with local divisor \(j\) the middle linearized Frobenius has
local type \((0,0,1,1,1)\) (two unit blocks and three \(j\) blocks).
On integer charts the return index is \(n^3\). At \(a=0\) the sequence
splits canonically; whenever \(ay\) is nontorsion, the rational
sequence is nonsplit even locally on \(G_{\Q_\ell}\) at every
coefficient prime \(\ell\). All overlaps are compatible, and the
construction is functorial on varying arithmetic fibres and relative in
the mark over \(X\) (formally completed at each prime): it respects
maps of marked extensions, restrictions of test rings and fields, and
pullback of the parameter (meaning pullback of models and log charts
without renormalizing a ramified uniformizer), and locally works in
smooth families of good abelian schemes or with a split rank-one
Raynaud presentation over a fixed log trait.
\end{theorem}

\begin{center}\small
\begin{tabular}{@{}L{.44\linewidth}L{.51\linewidth}@{}}
\toprule Supplied data & Derived output\\\midrule
Rational equations of the pointed curve, theta polarization, dual point \(y\), integer \(a\), oriented \(\mathbb G_m\) &
Rigidified extension, finite division Hopf algebras with transitions, continuous geometric fibre action, integral dual Tate system\\
Complex and arithmetic test fields with structure maps &
Integral Betti local system, conjugation, Betti--division and Betti--de Rham integration isomorphisms\\
Ground traits, uniformizer \(p\), bounded prism tests, strict log base \(1\mapsto p\) at nodal primes &
Unit-period \(p\)-divisible groups, Frobenius modules, log descent cocycle, filtered outgoing, PD and invariant-Witt isomorphisms\\
Integral images, inverse images, prime preparations, finitely presented coefficient algebras and limits &
Integral congruence circuit for each embedded return lattice \(A_p^k D_p\), recovering its position as well as its index \(n^3\)\\
\bottomrule
\end{tabular}
\end{center}

Before assembling the global proof, we isolate the prismatic
root-descent lemma that constructs the logarithmic transition cocycle
from ordinary Ansch\"utz--Le Bras Dieudonn\'e theory \cite{ALB}. For a
\(p\)-divisible group \(H\), write
\[
 M(H)=v^*\mathcal{E}\mathrm{xt}^1_{\rm qsyn}(H,\mathcal O^{\rm pris}),
 \qquad \mathbf 1=M(\Q_p/\Z_p),
 \qquad \mathcal T=M(\mu_{p^\infty}),
\]
whose ground crystalline Frobenii are \(1\) and \(p\), respectively.

\begin{lemma}[Prismatic root-descent lemma]\label{lem:rootdescent}
On a bounded prism \((B,I)\) receiving the Breuil--Kisin chart \(u\),
let \(z\in B^\times\) satisfy \(\delta z=0\) and \(z\equiv 1\bmod I\).
Then there is a natural homomorphism
\[
 c_B(z)\colon\mathcal T_B\longrightarrow\mathbf 1_B,
 \qquad \varphi^*c_B(z)\equiv 0\bmod I,
\]
sending products in \(z\) to sums in \(c_B(z)\). On a Witt chart for
\(z=[\epsilon]\), \(c_B(z)\) evaluates on the compatible roots of unity
\(((\epsilon^{1/p^r})^\sharp)_r\).
\end{lemma}
\begin{proof}
Adjoin \(z_0=z\), \(z_{r+1}^p=z_r\), \(\delta z_r=0\) and complete at
\((p,I)\). Each successive monic free extension preserves the Cartier
divisor and the bound on \(p\)-torsion modulo \(I\), and the
\(\delta\)-relations are consistent by the product rule, so this is a
completely faithfully flat prism extension. Modulo \(I\), the elements
\(\bar z_r\) define a homomorphism \(\alpha\colon\Q_p/\Z_p\to\mu_{p^\infty}\),
yielding \(M(\alpha)\) by pullback of the universal map from
\[
 R=\Z_p[\Q_p/\Z_p]^\wedge_p
  =\Z_p[x_r:r\ge 0]^\wedge_p/(x_0-1,\,x_{r+1}^p-x_r)
\]
(with completed relations, sending \(x_r\mapsto\bar z_r\)). As the
derived \(p\)-completion of a filtered union of flat monic complete
intersections, \(R\) is \(p\)-flat quasi-syntomic; pulling back from
\(R\) therefore handles arbitrary bounded test prisms even when \(B/I\)
is not quasi-syntomic.

On the double overlap of this cover, two root systems differ by units
\(w_r\) obeying the same relations \(w_0=1\), \(w_{r+1}^p=w_r\),
\(\delta w_r=0\) in the prism itself. Equip \(R\) with the Frobenius
lift \(x_r\mapsto x_r^p\). The lifted difference system factors through
the prism \((R[[u]],(u-p))\) via \(x_r\mapsto w_r\) and the given
chart \(u\); let \(f\colon\mathcal T\to\mathbf 1\) be the universal
map on \((R[[u]],(u-p))\). At \(u=0\) the parameter is \(R\to R/p\).
The identity PD comparison for \(R\to R\) (Step~2 below, applied via
\cite[Lem.~4.3.3 (published Lem.~4.45)]{ALB} and \cite[Ch.~IV]{Messing}) sees the
Frobenius-twisted parameter \(x_r^p\), which represents \(p\alpha\),
and therefore computes \(p f(0)\). On dual Lie modules of universal
vector extensions, the lifted character over \(R\) vanishes because
its source is purely \(\mathrm{Fil}^1\) while its target has
\(\mathrm{Fil}^1=0\) (so \(\operatorname{Lie}E(\alpha)=0\)). Hence
\(p f(0)=0\), which implies \(f(0)=0\) by \(p\)-flatness of \(R\).
Inductively, if \(f\in u^m R[[u]]\) for some \(m\ge 1\), then Frobenius
compatibility yields
\[
 f F_{\mathcal T}=F_{\mathbf 1}\varphi^*f\in u^{pm}R[[u]].
\]
Here \(F_{\mathcal T}\) is a unit times \(u-p\), which is a
non-zero-divisor modulo \(u^{pm}\) by \(p\)-flatness of \(R\). Thus
\(f\in u^{pm}R[[u]]\), and iterating forces \(f=0\).

This proves faithfully flat descent of \(c_B(z)\). Comparing on common
root towers establishes additivity in products and base change; the
same Frobenius relation gives \(\varphi^*c_B(z)\equiv 0\bmod I\). On
\(A_{\inf}\), taking actual Teichm\"uller roots \(([\epsilon^{1/p^r}])_r\)
and applying the geometric Witt evaluation of Step~2 gives the stated
evaluation on \(((\epsilon^{1/p^r})^\sharp)_r\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:periodfunctor}]
We construct the four comparisons in four steps.

\emph{Step 1: Rigidified extension, division covers, Betti lattice, and
integration.}
Form the normalized Poincar\'e line \(P\) via the rigidified Picard
functor and set \(G=P(-,ay)^\times\) with the first biextension law
(equivalently, pull back the mixed theta line by the polarization
identification), using Picard representability, biduality, the theorem
of the cube, and the N\'eron mapping and biextension prolongation
theorems \cite[Expos\'es VIII--IX]{SGA7I}. At every nodal prime the
dual graph has a single loop with pairing \((1)\), so the component
group vanishes and rational marks extend to \(X(\Z)\). Let \(E_A\) be
the bundle of normalized frames of \(P(x,-)\) on the first
neighbourhood \(X_1\) of zero in \(X\), where frame differences are
\(1+\eta\) with \(\eta\in\omega_X\), and put
\[
 G^\natural=G\times_A E_A,\qquad
 D=(\operatorname{Lie}G^\natural)^\vee,\qquad
 \mathrm{Fil}^1 D=\omega_G,
\]
using identity models integrally (the vector part uses the unit
Poincar\'e bundle \(P\) even at \(a=0\)). Smoothness gives the dual
tangent sequence with quotient generated by \(d\log\) and filtered
ranks \(2,3,1\).

At level \(m\), imposing \([m]x=0\) and \([m]_1 l=1\) on a frame \(l\)
over \(x\) (via the axis trivialization) constructs the Hopf algebra
of \(G[m]\), finite \'etale of degree \(m^5\) in characteristic zero
and a \(\mu_m\)-torsor over \(A[m]\). Geometric algebra maps out of
this Hopf algebra with postcomposition on values and transitions
\([m'/m]\) (\(m\mid m'\)) define the continuous fibre action before
taking the inverse limit and integral dual (equivalently via a finite
splitting algebra and primitive idempotents at each level, with no
choice of matrices for an absolute Galois group).

Over \(\mathbb C\), let \(L=\pi_1(G(\mathbb C),1)\) be the abelian
group of based homotopy classes of loops in \(G(\mathbb C)\)
(constructible from the real polynomial equations by semialgebraic
triangulation and cellular \(H_1\)). Because the complex Lie group
exponential is a covering map, compact \(A(\mathbb C)\) has full
rank-four kernel, and the torus fibration yields
\(0\to 2\pi i\Z\to L\to L_A\to 0\) since \(\pi_2(A)=0\). Lifting each
loop through \([m]\) starting at \(1\) and taking its endpoint yields
the covering isomorphism
\[
 L/mL\xrightarrow{\;\sim\;} G[m](\mathbb C),
\]
sending the positive torus loop to \(\exp(2\pi i/m)\). Uniqueness of
path lifting gives all divisibility, transport, and complex
conjugation squares, and dualizing yields the Betti restriction and
profinite comparison.

To construct Betti--de Rham integration without inputting a period
matrix or meromorphic continuation, lift loops in \(G(\mathbb C)\) to
closed loops in \(G^\natural(\mathbb C)\) (the vector fibres are
contractible) and integrate invariant differentials, obtaining
\(D_{\mathbb C}\to L_{\mathbb C}^\vee\). A differential with zero
periods integrates to a holomorphic additive character killing
\(\mathbb C^\times\), hence factoring through \(E_A\). Its restriction
\(\xi\) to the vector kernel trivializes the pushout of \(E_A\) by
\(\xi\) as a holomorphic additive torsor, whose class is up to sign
\(d_0(X\to\operatorname{Pic}^0 A)(\xi)\) (obtained by differentiating
transition functions of \(P\) on the second first neighbourhood). By
biduality, the Picard tangent formula, and GAGA (identifying coherent
\(H^1\)'s), this differential is an isomorphism, forcing \(\xi=0\);
compactness then kills the remaining character on \(A(\mathbb C)\).
Since both spaces have rank five, integration is an isomorphism and
evaluates \(d\log\) on the axis to \(2\pi i\).

\emph{Step 2: Ordinary prismatic Dieudonn\'e operation at good primes.}
For a \(p\)-divisible group \(H\), evaluate the contravariant
Ansch\"utz--Le Bras functor
\(M(H)=v^*\mathcal{E}\mathrm{xt}^1_{\rm qsyn}(H,\mathcal O^{\rm pris})\)
on the quasi-regular semiperfectoid basis via the initial prism of the
quotient ring \cite[\S7]{Prisms}, with Frobenius acting on coefficients
and homomorphisms acting by pullback of extensions (presented concretely
by additive torsors over \(H[p^r]\) with associative symmetric sum,
unit, and coherent restriction isomorphisms, modulo isomorphism and
sheafification). Base change, exactness, finite projectivity, height
one, crystalline evaluation, and geometric Tate evaluation are given by
\cite[\S\S4.1--4.3, 4.6--4.7, 5.4]{ALB}, fixing four functorial
comparison maps.
(a) \emph{PD / crystalline evaluation:} For a \(p\)-flat complete
\(\delta\)-ring \(S\) with quasi-syntomic PD quotient \(Q\), the map
\(h\colon Q\to S/p\), \(\bar s\mapsto\varphi(s)\bmod p\) (well-defined
by \(z^p=p!\gamma_p(z)\) on the PD kernel), combined with crystalline
specialization \cite[Lem.~4.3.3 (published Lem.~4.45)]{ALB} and the universal vector
extension theorem \cite[Ch.~IV]{Messing}, \cite[\S\S3.3, 5.3]{BBM},
\cite[\S3.2]{BM} at identity thickenings modulo \(p^b\) and inverse
limit, gives natural isomorphisms
\[
 M(H)_{S,p,x_h}\otimes Q
  \longrightarrow \mathbb D^*(H_x)(S)\otimes Q
  \longrightarrow (\operatorname{Lie}E(H_x))^\vee
\]
(dual to the covariant Lie functor, with torus form \(d\log\),
preserving \(\omega_H\)).
(b) \emph{Transversal outgoing evaluation:} For an oriented
transversal prism \((B,j)\) with \(p\)-flat quasi-syntomic \(R=B/j\),
adjoining \(j_{i+1}=j_i^p/p\) (\(j_0=j\)) constructs the completed PD
envelope \(P_B\) preserving \(p\)-flatness, with unit
\(\varphi(j)/p=\delta j+j^p/p\); composing \(B\xrightarrow{\varphi}P_B\)
with the PD evaluation for \(P_B\to R\) yields
\(\varphi^*M_B\otimes R\simeq(\operatorname{Lie}E(H_R))^\vee\).
(c) \emph{Bounded tests and crystalline overlap:} On an arbitrary
bounded test, pull this arrow back from the free \((p,j)\)-completed
\(\delta\)-prism on \(j\) with \(\delta j\) inverted and lifts of
smooth coordinates (with the given \'etale coordinate extension); two
choices compare by adjoining a free invertible multiplier for \(j\) and
free variables for coordinate-lift differences divided by \(j\)
(\'etale maps lift uniquely), giving independence and naturality. On a
crystalline record, lifting smooth coordinates to \(S\) (the PD kernel
is nil modulo \(p\)) reduces to the free \(p\)-completed lift \(V\)
with identity quotient; mapping \(j\mapsto p\) from the free
transversal prism extends on PD envelopes by canonical powers of \(p\),
so the outgoing arrow is the \(h\)-pullback of the PD arrow without
requiring a Frobenius lift on \(Q\).
(d) \emph{Geometric Witt evaluation:} Any \(v\in T_p H\) extends
levelwise over \(\mathcal O_C\) to \(\Q_p/\Z_p\to H\); contravariant
Ext evaluation gives the isomorphism
\(M(H)_{W(C^\flat)}\xrightarrow{\sim}\operatorname{Hom}(T_p H,W(C^\flat))\)
of \cite[Prop.~5.4.2--3]{ALB}, with invariant scalars \(\Z_p\) and
inverse comparison obeying \(F\varphi(P)=P\).

To verify the local block type, note that on \(\Z_p[[u]]\) with
\(j=u-p\) and \(\varphi(u)=u^p\), height one makes \(\det F\) a unit
times \(j^b\). At \(u=0\), perfect-field Dieudonn\'e theory gives
\(b=d=\dim H\) and residual rank \(h-d\) (\(h=\operatorname{ht}H\)).
Removing a unit \((h-d)\times(h-d)\) minor and localizing at \((j)\)
shows the complementary block vanishes modulo \(j\), hence already
before localization since \(B/j\) is a domain; dividing by \(j\) leaves
an invertible block. The same argument holds on small smooth framed
bases with integral special fibre (\(\varphi T_i=T_i^p\)), which cover
by \cite[Ex.~2.6(1)]{BSF} and \cite[Prop.~3.3.8]{ALB}, and descends by
the Fitting ideals of the cokernel over \(B/j\).

Furthermore, the outgoing kernel equals \(\omega_H\): embedding the
framed quotient into \(\mathcal O_C\) at the generic special-fibre
valuation and lifting to \(A_{\inf}\) by compatible roots, every
\(v\in T_p H\) annihilates the reduced kernel and evaluates on Lie
modules via \(d\log\) of its dual character in
\(\omega_{H^D}\subset\operatorname{Lie}E(H)\) by the universal-cover
pushout \cite[Rem.~4.2.7 (published Rem.~4.41)]{ALB}, \cite[\S\S3.2, 4.3]{SW}. These images
span over \(C\) by \cite[Prop.~4.3.6]{SW}, making the annihilator
\(\omega_H\) of dimension \(d\); since both integral submodules are
direct summands, equality descends by injection into \(C\).

At good primes, set \(H=G[p^\infty]\) (the frame equation is fppf
surjective over abelian torsion by extracting roots, including at
\(p=2\)). Modulo \(p^b\), sending compatible divisions in \(A\) to
\([p^r]\tilde x_r\in E_A\) (\(r\ge b\)) is uniquely determined in
\(E_A\) (equality in \(E_A\), not merely modulo the vector subgroup,
since \([p^r]\) kills the vector-kernel ambiguity in the lift
\(\tilde x_r\)); on a Tate vector this is the differential of its dual
character (ratio \([p^r]_1/[p^r]_2\) of the first and second frame
multiplications on \(X_1\), where \(p^r X_1=0\)), agreeing with the
universal-cover pushout. Since \(H^D=G[p^\infty]^D\) differs from \(A[p^\infty]^D\)
only by an \'etale quotient, the vector kernel is unchanged, so
pullback identifies the outgoing and PD targets with
\(D=(\operatorname{Lie}G^\natural)^\vee\).

\emph{Step 3: Nodal Raynaud uniformization and the log-crystalline
cocycle.}
At an odd split thickness-one nodal prime \(p\), apply Raynaud
uniformization with dual descent \cite[Expos\'e IX, \S7]{SGA7I},
\cite[Ch.~II--III]{FC}, \cite[Cor.~4.11--12]{BL}. From the completed
identity model form the Raynaud extension \(U\) of a good elliptic
curve \(B_0\) by \(T_0=\mathbb G_m\) and the period kernel of
\(U_K^{\rm an}\to A_K^{\rm an}\); orienting the loop fixes its
generator \(q\) of valuation \(1\), and we set \(c'=\pi q\). Dual
descent yields \(U'=P_{B_0}(c',-)^\times\), and on every nilpotent
reduction of the completed identity models the rigidified biextension
pulls back from \(B_0\times B_0^t\)
\cite[Expos\'e~IX, (7.2.3)--(7.2.6), Prop.~7.5; Expos\'e~VIII, Cor.~3.5 and Rem.~3.6]{SGA7I}. The mark thus has
coordinates \((b,s)\) in \(U'\), and translation by \(q\) multiplies
frames by \(s\) at zero and hence everywhere by the extension law.
The cover, full period, and unit period are therefore
\[
 V=U\times_{B_0}\bigl(P_{B_0}(-,b)^{\otimes a}\bigr)^\times,\qquad
 Q=(q,s^a),\qquad Q^0=Q/\iota_0(p),
\]
where \(\iota_0\) inserts the first, degenerating torus \(T_0\) with
unit second frame (so no second valuation is inserted on the extra
marked torus).
For \(N=p^r\), define in additive notation
\[
 H^0[N]=\{(v,n):Nv=nQ^0\}/\langle(Q^0,N)\rangle,
\]
with inclusions \((v,n)\mapsto(v,pn)\). Each residue of \(n\) is a
finite flat \(V[N]\)-torsor and fppf division gives divisibility,
producing a \(p\)-divisible group \(H^0\) of height \(5\) and
dimension \(3\) (forgetting the marked torus yields the pure group with
kernel \(\mu_{p^\infty}\)). Write \(M^0=M(H^0)\), let
\(i\colon\mathbf 1\to M^0\) come from the period quotient, and let
\(d_0\colon M^0\to\mathcal T\) come from \(T_0\), so \(d_0 i=0\).

On the strict log Breuil--Kisin cover \cite[\S5.0, esp.~5.0.16]{DL},
take \(M^0\) locally and descend finite projectives by faithful
flatness. On a double chart let \(z_{12}\) be the log-unit ratio of the
second to the first log lift of the base generator (a unit in the log
structure even at \(u=0\), never ring division by \(u_1\)); strictness
on the quotient and \(\delta_{\log}=0\) give \(z_{12}\equiv 1\bmod I\)
and \(\delta z_{12}=0\). Applying Lemma~\ref{lem:rootdescent}, define
the transition from chart \(1\) to chart \(2\) by
\begin{equation}\label{eq:logcocycle}
 R_{12}=1+i\,c(z_{12})\,d_0.
\end{equation}
Because \(d_0 i=0\), products of two correction terms vanish, and
Lemma~\ref{lem:rootdescent} supplies the cocycle law
\(R_{23}R_{12}=R_{13}\), Frobenius compatibility, and
\(R_{12}^{-1}=R_{21}\). Reversing the loop negates both period and
torus signs; forgetting the marked torus respects \eqref{eq:logcocycle};
at \(a=0\) the second torus splits off canonically; and the local
type \((0,0,1,1,1)\) descends by flatness from Step~2.

For the \emph{Witt square and sign}, choose compatible roots
\(r_{j,N}^N=p\) on lift \(j\) and define
\(f_j\colon H^0[N]\to G[N]\) by \(f_j(v,n)=(v\,\iota_0(r_{j,N}^{\,n}),n)\),
which respects the period relation and identifies full divisions with
\(G[N]\) via the analytic quotient. Then \(f_2=f_1\circ\tau_{12}\) with
\(\tau_{12}(v,n)=(v\,\iota_0((r_{2,N}/r_{1,N})^n),n)\). For
\(u_j=[p_j^\flat]\), the untilts of the roots of \(u_2/u_1\) are
precisely \(r_{2,N}/r_{1,N}\), so the Witt clause of
Lemma~\ref{lem:rootdescent} gives \(f_2^*=R_{12}f_1^*\) on duals ---
matching the Galois descent of Step~1 (including changes of roots and
field extensions) and fixing the sign in \eqref{eq:logcocycle}.

For the \emph{outgoing and zero squares}, Lemma~\ref{lem:rootdescent}
gives \(\varphi^*R_{12}\equiv 1\bmod I\), so the ordinary filtered
outgoing comparison descends without a choice. On the specified zero
log chart (\(u\mapsto 0\) with its specified log generator), use the
ordinary PD arrow for \(H^0\); its outgoing reduction is the
\(h\)-pullback by Step~2 (a uniformizer-dependent identification
through \(Q^0\), not a morphism identifying \(1\mapsto p\) with
\(1\mapsto 0\)).

\emph{Integral comparison at the node.} We prove, relatively in the
mark, that
\[
 \bigl((\operatorname{Lie}E(H^0))^\vee,\omega_{H^0}\bigr)
       \simeq (D,\omega_G)
\]
over the completed parameter, compatibly with the pure and oriented
toric ends. Here \(E\) on a divisible group denotes the
\emph{covariant} universal vector extension. We first construct the
map before dualizing. Work on any reduction \(S\) of the parameter over
\(S_l=\operatorname{Spec}(\mathcal O/p^l)\) (so \(p^l=0\) on \(S\)),
with \(N=p^r\), \(r\ge l\). Suppress pullbacks to \(S\); all extensions
below are of commutative fppf sheaves. Write \(H=H^0\),
\(H_V=V[p^\infty]\), \(\pi_V\colon V\to B_0\),
\(\pi'\colon U'\to B_0^t\), and \(P_0=P_{B_0}\). Write a locally free
module also for its additive group.

The input concerning the completion is an identity of \emph{rigidified
biextensions on each reduction}, not just of their generic fibres.
Indeed, for the complete trait,
\cite[Expos\'e~IX, (7.2.3)--(7.2.6) and Prop.~7.5]{SGA7I}, applied to
\(A,A^t\) and their Poincar\'e correspondence, identify the reduced
identity models with the reductions of \(U,U'\) and the reduced
correspondence with \((\pi,\pi')^*P_0\), taking the induced perfect
duality on the abelian quotients; see also
\cite[Expos\'e~VIII, Cor.~3.5 and Rem.~3.6]{SGA7I}. In particular \(G\)
reduces to \(V\), and \(X_1\) to the first neighbourhood \(U'_1\) of
zero in \(U'\). This last neighbourhood is in the dual \emph{group}
variable, not at the moving mark.

Put \(W=\omega_{U'}\) and \(j=(\pi')^*\colon\omega_{B_0^t}\to W\). Let
\(F_a\) be the extension of \(V\) by \(W\) whose fibre at \(v\)
consists of normalized frames of \(P_0(\pi_V v,\pi'(-))\) on \(U'_1\).
Thus \(F_a=G^\natural_S\) canonically. With \(E_{B_0}\) the unit frame
extension as in Step~1, we have
\[
 j_*\bigl(V\times_{B_0}E_{B_0}\bigr)\ \xrightarrow{\;\sim\;}\ F_a,\qquad
 [(v,\sigma),\eta]\longmapsto
       \bigl(v,(\pi'_1)^*\sigma\,(1+\eta)\bigr),\tag{*}
\]
where \(\pi'_1\colon U'_1\to(B_0^t)_1\) is induced by \(\pi'\), and
\(j_*\) denotes pushout of the vector kernel. Indeed changing \(\sigma\)
by \(1+\alpha\) changes the pulled-back frame by \(1+j\alpha\),
absorbed by replacing \(\eta\) by \(\eta-j\alpha\). Every frame is
locally of the displayed form by taking the ratio with any pulled-back
frame. The first law makes this an isomorphism of extensions, identity
on \(V\) and \(W\). In particular the quotient
\(W/j\omega_{B_0^t}=\omega_{\ker\pi'}\) has \emph{not} been discarded.

To compute the vector kernel on the other side, put
\[
 C_N=H[N]/(\mu_N)^2
    =\{(x,n):Nx=nc'\}/\langle(c',N)\rangle.
\]
Surjectivity follows by lifting \(x\) to \(V\) and correcting its
multiple by taking roots in the two tori fppf locally. For
\(u'=(b',s')\in U'[N]\) and any local frame \(w\) at \((x,b')\), use
the character
\[
 \chi_N((x,n),u')=\frac{[N]_1 w}{([n]_1 s')\,[N]_2 w}.\tag{**}
\]
Here \([n]_1 s'\) is the frame at \((nc',b')\), and \([N]_2 w\) is a
scalar by the axis rigidification. Rescaling \(w\) cancels. On
replacing \((x,n)\) by \((x+c',n+N)\) use \(w +_1 s'\); the factors
\([N]_1 s'\) cancel and \([N]_2 s'=1\). The two laws give bilinearity,
hence values in \(\mu_N\). The induced map \(U'[N]\to C_N^D\) is an
isomorphism: on the kernel \(\mu_N\) it gives
\(s'\mapsto(n\mapsto(s')^{-n})\); on the quotient it gives the perfect
pairing \(B_0^t[N]\to B_0[N]^D\) in the convention \([N]_1/[N]_2\)
\cite[Expos\'e~VIII, \S3.2 and Prop.~3.3.1]{SGA7I}. This is finite flat
Cartier duality, including in residue characteristic~\(p\). Composition
of the two laws gives compatibility with levels: at \(N'=dN\) pair
\((x,dn)\) with \(u'\in U'[N']\) by using \([d]_2 w\) at level~\(N\)
against \([d]u'\).

Consequently \(U'[N]\subset H[N]^D\) has \'etale quotient
\((\Z/N)^2\). The first neighbourhood at the identity of \(H[N]^D\) is
therefore that of \(U'[N]\), which is \(U'_1\) since the differential
of \([N]\) is zero on \(S\). This identifies \(\omega_{H^D}\) with \(W\)
integrally. Write \(\alpha_H\colon H[N]\to W\) for
\(t\mapsto d\log\operatorname{ev}_t\), the differential at the identity
of evaluation on the Cartier dual. For \(t\in H_V[N]\), formula~(**)
at \(n=0\) gives
\[
 \alpha_H(t)=j\,\alpha_{B_0}(\pi_V t),\qquad
 \alpha_{B_0}(x)=d_2\log([N]_1 w/[N]_2 w)|_0.
\]

We spell out the extension map. By
\cite[Ch.~IV, \S1, Prop.~1.10, Rem.~1.11, Lem.~1.13, Cor.~1.14, Prop.~1.15]{Messing},
\(E(H)\) is the pushout of
\(0\to H[N]\to H\xrightarrow{[N]}H\to 0\) along \(\alpha_H\). In fact
multiplication by \(N\) kills every vector coefficient \(M\), whereas
\(H\) is \(N\)-divisible. Thus \(\operatorname{Hom}(H,M)=0\) and the
boundary identifies \(\operatorname{Hom}(H[N],M)\) with
\(\operatorname{Ext}^1(H,M)\); the former is represented on modules by
\(\omega_{H[N]^D}\) via evaluation on square-zero characters. Use the
convention \([t,0]=[0,\alpha_H(t)]\). The inclusion \(H_V\hookrightarrow H\)
induces an isomorphism
\[
 \frac{H_V\oplus W}{\{(t,-\alpha_H(t)):t\in H_V[N]\}}
  \ \xrightarrow{\;\sim\;}\ H_V\times_H E(H).\tag{***}
\]
Explicitly this sends \([v,\eta]\) to \((Nv,[v,\eta]_H)\). It induces
the identity on the kernel \(W\) and on the base \(H_V\): every element
of the latter is locally \(Nv\) with \(v\in H_V\), and the kernel
relation is exactly the displayed one. Thus it is an isomorphism of
extensions, without assuming that the full inverse image of \(H_V\)
under \([N]\) in \(H\) equals \(H_V\).

From the left of~(***) to \(F_a|_{H_V}\) the required morphism is
\[
 \Psi_V\colon H_V\times_H E(H)\ \xrightarrow{\;\sim\;}\ F_a|_{H_V},\qquad
 [v,\eta]\longmapsto
       \bigl(Nv,(\pi'_1)^*([N]_1\sigma_v)\,(1+\eta)\bigr),\tag{****}
\]
where \(\sigma_v\) is any normalized frame at \(\pi_V v\) on
\((B_0^t)_1\). Its multiple is independent of the choice since
\(N\omega_{B_0^t}=0\). If \(v=t\in H_V[N]\), \([N]_2\sigma_t\) is the
unit frame: the normalized section into the extension in the second
variable takes the first neighbourhood into the first neighbourhood of
its identity, killed by \([N]\). Hence
\([N]_1\sigma_t=1+\alpha_{B_0}(\pi_V t)\) by~(**). Using the first
law to choose the frame at \(v+t\) proves that~(****) respects the
relation in~(***), with the indicated sign. The same law proves
additivity. This is an isomorphism on every reduction \(S\) over
\(S_l=\operatorname{Spec}(\mathcal O/p^l)\): given \((v_0,\tau)\),
choose \(Nv=v_0\) in \(H_V\) locally and read \(1+\eta\) as the ratio
of \(\tau\) to the displayed frame. Changing the division changes the
representative by exactly the relation in~(***), so this inverse
descends.

Equivalently, \(H_V^D\) contains \(B_0^t[p^\infty]\) with \'etale
quotient, so its vector module is \(\omega_{B_0^t}\). The same
calculation omitting \(j\) identifies \(E(H_V)\) with
\((V\times_{B_0}E_{B_0})|_{H_V}\). On Messing representatives the map
from \(j_*E(H_V)\) to \(H_V\times_H E(H)\) is
\[
 [[v,\gamma],\eta]\longmapsto [v,j\gamma+\eta].
\]
It is well-defined by the character differential above and is the
identity on the pushed-out kernel and on \(H_V\). Under~(****) it
is precisely~(*) on this subgroup.

Finally \(H/H_V=\Q_p/\Z_p\) is \'etale. On any nilpotent thickening a
section reducing to zero has zero image in this quotient, levelwise;
hence the identity formal groups of \(H_V\times_H E(H)\) and \(E(H)\)
agree. Also every tangent to \(V\) belongs to \(V[N]\) since \(N=0\) on
\(S\). Thus \(F_a|_{H_V}\hookrightarrow F_a\) induces equality on
tangents. Combining the maps gives the comparison of integral exact rows
\[
\begin{array}{ccccccccc}
0&\to&W&\to&\operatorname{Lie}E(H)&\to&\operatorname{Lie}H&\to&0\\
 &&\Vert&&\downarrow\scriptstyle\Psi&&\downarrow\scriptstyle\sim\\
0&\to&W&\to&\operatorname{Lie}G^\natural_S&\to&\operatorname{Lie}V&\to&0.
\end{array}
\]
The upper row is \cite[Ch.~IV, \S1, (1.20)--(1.22)]{Messing}; the right
arrow is induced by \(\operatorname{Lie}H_V=\operatorname{Lie}H\) and
\(\operatorname{Lie}H_V=\operatorname{Lie}V\). Both outer arrows are
integral isomorphisms, hence so is \(\Psi\), with no finite-index
ambiguity. The map out of the target of Step~2 is
\((\Psi^{-1})^\vee\colon((\operatorname{Lie}E(H^0))^\vee,\omega_{H^0})\xrightarrow{\sim}(D,\omega_G)\);
it identifies the annihilators of \(W\), namely \(\omega_H\) and
\(\omega_G\). Forgetting the marked frame gives the same formulas with
\(V\) replaced by \(U\) and leaves \(W\) unchanged. On the marked
\(\mu_{p^\infty}\), use the axis frame at zero in~(****); the map
is the identity on the marked torus tangent. Thus the contravariant pure
inclusion and the oriented quotient \(d\log\) are the specified ones.

The constructions commute with pullback of the mark, including
nonreduced and nilpotent base changes: the unit biextension, character
differential, and frame ratios pull back, and the auxiliary choices
cancel. Replacing \(N\) by \(dN\) sends \([v,\eta]_{dN}\) to
\([dv,\eta]_N\), consistently with~(****) by composition of the
first law. The comparisons and their inverses therefore pass compatibly
through every reduction and to the completed parameter. This proves the
integral comparison over the completed base; the \'etale argument was
applied to the restriction of \emph{the entire} \(E(H^0)\) (preserving
the full rank-two vector kernel \(W=\omega_{U'}\)), not to \(E(H_V)\)
in its place (which would lose \(\omega_{T'_0}\)).

\emph{Step 4: Functoriality, index, and Kummer nonsplitting.}
Every construction above is natural: maps of marked extensions act on
frame equations, division covers, and Raynaud period and torus lattices
compatibly with valuation (in rank one with unit pairing the two
induced multipliers coincide, intertwining \eqref{eq:logcocycle}), and
pullback in the mark preserves \(Q^0\) and both axis maps. For a change
of power \(a\mapsto da\), the marked frame is raised to its \(d\)-th
power, the vector kernel \(W\) is unchanged and the marked torus
differential is multiplication by~\(d\) (only a change of comparison is
asserted to be an isomorphism; the power map itself need not be
invertible). For compatible maps of the Raynaud presentations, the
vector map is pullback of invariant differentials by the reverse map on
the dual Raynaud groups, as is seen by substituting in~(**) and~(****). At each
prime \(p\) with \(k=v_p(n)>0\), transporting \(F\) to \(A_p\) on
\(D_p\) via the PD arrow and \((\Psi^{-1})^\vee\) gives
\(\det(A_p^k)\in p^{3k}\Z_p^\times\)
from local type \((0,0,1,1,1)\), so intersecting over \(p\mid n\)
yields return index \(\prod p^{3k}=n^3\). Finally, dividing \(ay\) by
\(m\) splits the frame equation over that cover by the two biextension
laws, and shifting a division by \(h\in A^t[m]\) alters the splitting
by the Weil character of \(h\) (up to fixed pairing sign), so the
extension class is the Kummer class up to that sign. Over \(\Q_\ell\),
an open subgroup of \(A^t(\Q_\ell)\) is a finite-rank \(\Z_\ell\)-lattice
of finite index by compactness and the formal logarithm; hence Kummer
exactness detects any nontorsion mark \(ay\) even after
rationalization, because vanishing would make some \(\ell\)-power
multiple infinitely \(\ell\)-divisible in \(A^t(\Q_\ell)\).
\end{proof}

The nonlogarithmic module and ground comparison of Step~2 admit an explicit
equation-level specification on ground traits---requiring neither an
abstract crystal as input nor a chosen comparison isomorphism---by
forming a literal kernel over initial prism rings and solving a
first-order Tate interpolation system (without replacing the classical
comparison existence theorems or claiming relative field-point
interpolation over nonreduced bases).

\begin{proposition}[Division-kernel formula, ground descent, and first-order Tate interpolation]\label{prop:divinterp}
Let \(H\) be the underlying nonlogarithmic \(p\)-divisible group of
height \(5\) and dimension \(3\) used in Steps~2--3 of
Theorem~\ref{thm:periodfunctor} (\(G[p^\infty]\) at a good prime, or
\(H^0\) for \([\Z\to V]\) with unit period \(Q^0=(q,s^a)/\iota_0(p)\)
at a split thickness-one node; no slope-ordinarity assumption is made).
\begin{enumerate}
\item \emph{(Division-kernel formula on qrsp bases.)} For any
quasi-regular semiperfectoid (qrsp) base \(R\), let
\(C_1=(\operatorname{colim}_{j,[p]^*}\mathcal O(H[p^j]))^\wedge_p\)
and \(C_2=C_1\widehat\otimes_R C_1\). Both \(C_1\) and \(C_2\) are
qrsp, and with coefficient Frobenius and initial prism ring \(\Delta\),
\begin{equation}\label{eq:divker}
 M(H)_R=\ker\Bigl\{\Delta(C_1)\xrightarrow{\;m^*-\pi_1^*-\pi_2^*\;}\Delta(C_2)\Bigr\}.
\end{equation}
\item \emph{(Ground-trait descent.)} Putting
\(R_*=\Z_p[p^{1/p^\infty}]^\wedge\) and \(R_j=R_*^{\widehat\otimes_{\Z_p} j}\)
(\(j=1,2,3\)), all \(R_j\) are qrsp; base-changing \eqref{eq:divker}
from \(\Delta(R_*)\) along the completely faithfully flat root tower of
any Breuil--Kisin lift \(u\) and taking the equalizer on the double
with the triple cocycle descends \(M(H)\) to every bounded prism over
the ground trait (using the completed simplicial-polynomial,
regular-prismatic-envelope calculus of
\cite[Prop.~3.13, Consts.~4.17--18, Lem.~7.7, Prop.~7.10]{Prisms} with
cosimplicial limit taken before simplicial realization).
\item \emph{(First-order Tate interpolation on the ground trait.)}
Set \(M_0=M(H)_{\F_p}\), \(V_H=\operatorname{Lie}E(H)\),
\(A=A_{\inf}(\mathcal O_{\mathbb C_p})\), and \(S=A/(\xi^2)\) where
\(\xi\) generates \(\ker\theta\), using \(A_{\rm cris}\to S\) with
square-zero divided powers. For each \(v\in T_p H(\mathcal O_{\mathbb C_p})\),
let \(b_v(m)\in S\) be the reduction to \(S\) of \(m\in M_0\) evaluated
via \(h\colon\mathcal O_{\mathbb C_p}\to A_{\rm cris}/p\)
(\(\theta(x)\mapsto\varphi(x)\bmod p\)), and let \(s_v\in V_H\otimes S\)
be the lift-independent Lie vector obtained by lifting \(v\) to the
universal cover over \(S/p^j\), applying the universal-cover section of
\cite[(3.2.1), Lems.~3.2.1--2]{SW}, subtracting a linear vector lift,
reading the square-zero tangent, adding back the lifted vector, and
passing to the limit. Normalizing the constant-group dual generator to
the positive vector coordinate (or applying a common minus sign for the
negative convention), the linear system over \(\Z_p\)
\begin{equation}\label{eq:tateinterp}
 \lambda_m(s_v)=b_v(m)\qquad(\text{all }v\in T_p H(\mathcal O_{\mathbb C_p})),
 \qquad \lambda_m\in V_H^\vee,
\end{equation}
specifies the integral isomorphism
\(M_0\xrightarrow{\sim} V_H^\vee\xrightarrow{(\Psi^{-1})^\vee} D_p\)
uniquely, using Step~2 of Theorem~\ref{thm:periodfunctor} at a good
prime and the integral comparison at the end of Step~3 at a node (with
\(\Psi\) denoting the corresponding good-prime Lie comparison as well).
\end{enumerate}
\end{proposition}
\begin{proof}
For~(1), the levels \(H[p^j]\) and their squares are finite syntomic
with flat transitions, so their completed cotangent complexes inherit
Tor amplitude \([-1,0]\) and bounded \(p\)-torsion. Modulo~\(p\),
\([p]\) factors through relative Frobenius over semiperfect \(R/p\), so
Frobenius is surjective on \(C_1/p\); lifting compatible roots by
limits of powers from a perfectoid polynomial cover of a perfectoid
ring surjecting onto \(R\) yields surjectivity modulo~\(p\) and hence
by completeness, proving \(C_1,C_2\) are qrsp. Since \(C_1\) and
\(C_2\) represent compatible division systems and their square on the
quasi-syntomic site, Yoneda identifies \eqref{eq:divker} with additive
maps into \(\mathcal O^{\rm pris}\); \cite[Lems.~4.1.4, 4.2.6, 4.6.5--9]{ALB}
identify this kernel with \(M(H)_R\) and supply base change, finite
projectivity, height one, and Cartier duality.

For~(2), \(R_*\) is integral perfectoid and \(R_2,R_3\) are qrsp by the
same cover argument. Over any bounded prism \((B,I)\) with
Breuil--Kisin lift \(u\mapsto v\) (\(v\equiv p\bmod I,\ \delta v=0\)),
adjoining compatible \(\delta\)-constant \(p\)-power roots of \(v\) and
completing gives a completely faithfully flat cover whose quotient
receives \(R_*\) (with its tensor square and cube receiving
\(R_2,R_3\)); faithful flat descent for finite projectives
\cite[\S3]{Prisms} agrees with the nonlogarithmic crystal of Step~2
(and at nodal primes uses \(R_{12}=1+i\,c(z_{12})\,d_0\) on the
double). To reach an arbitrary bounded prism over the ground trait, pass
locally to a cover equipped with such a Breuil--Kisin chart by
\cite[Lem.~4.1.8]{DL} (with \cite[Prop.~5.0.16]{DL} for the logarithmic
version), then apply the preceding faithfully flat descent argument.
(Note that
these operations use completed colimits, tensor products, and complexes;
a purely additive internal category of positive linear formulas cannot
support unital ring multiplication on a nonzero internal object, since
separate additivity of multiplication forces its two axis restrictions
to vanish, and if multiplication is also a morphism from the biproduct,
those restrictions determine it, forcing zero.)

For~(3), we separate existence from uniqueness. For existence, apply
\cite[Lem.~4.3.3 (published Lem.~4.45)]{ALB} and the Lie comparison of
Step~2 of Theorem~\ref{thm:periodfunctor} at the identity, followed at
a node by the integral comparison \((\Psi^{-1})^\vee\) at the end of
Step~3. To verify \eqref{eq:tateinterp}, put \(\mathbf L=\Q_p/\Z_p\),
\(S_j=S/p^j\), \(R_j=\mathcal O_{\mathbb C_p}/p^j\), and
\(I_j=\ker(S_j\to R_j)\). These are square-zero PD thickenings with
higher divided powers zero; the map \(A_{\rm cris}\to S\) is used on
the crystalline side only. A compatible vector
\(v\in T_p H(\mathcal O_{\mathbb C_p})\) gives
\(v\colon\mathbf L\to H\) over \(\mathcal O_{\mathbb C_p}\). On the
prismatic side of the collar, its pullback uses \(h\) and evaluates
\(m\in M_0\) at the corresponding compatible divisions by
\eqref{eq:divker}. On the crystalline side, let
\(g_j\colon\mathbb G_a\to E(H_{S_j})\) be the restriction to the vector
subgroup of the crystalline morphism induced by \(v\bmod p^j\) on
\(E(\mathbf L)\). By the character differential, its reduction is the
linear vector map with coefficient
\(\alpha(v)\in\omega_{H^D}\otimes\mathcal O_{\mathbb C_p}\) reduced
modulo~\(p^j\). Choose a \emph{single} coherent lift
\(\tilde\alpha\in\omega_{H^D}\otimes S\) across all \(j\), possible by
freeness over the ground trait, and subtract the vector map
\(T\mapsto T\tilde\alpha\) at every level. The difference reduces to
the identity, hence on the universal coordinate~\(T\) is a polynomial
in \(V_H\otimes I_j[T]\) with zero constant term by the square-zero
tangent description, and these polynomials are compatible across~\(j\).
The coefficient of \(T^{k-1}U\) in the addition identity kills
\(k\cdot c_k\) for each degree \(k>1\). The inverse limit of the
coefficient modules is \(V_H\otimes\ker(S\to\mathcal O_{\mathbb C_p})\),
which is \(p\)-torsion-free because \(S\) has two graded pieces
isomorphic to \(\mathcal O_{\mathbb C_p}\); hence all higher
coefficients \(c_k\) (\(k>1\)) vanish in the limit, including at
\(p=2\). The derivative at zero applied to~\(1\) is therefore the
vector obtained by subtracting the lift at~\(1\), taking the residual
tangent, and adding the lift back (a different lift cancels). By
\cite[Prop.~3.1.3(ii), (3.2.1), Lems.~3.2.1--2]{SW}, \(g_j(1)\) is
precisely the universal-cover section of the lifted compatible
divisions: the section at~\(1\) of \(\widetilde{\mathbf L}\) gives the
unit vector in the positive convention. This identifies the derivative
with \(s_v\), and naturality of the two collar maps yields
\(\lambda_m(s_v)=b_v(m)\).

For uniqueness, write
\(B_H,B_{H^D}\) for the evaluation matrices of \(b_v\) on Tate bases of
\(H\) and \(H^D\). Cartier duality
\cite[Prop.~4.6.9 (published Prop.~4.73)]{ALB} yields
\(B_H U B_{H^D}^t=\eta W\) over \(S\), where \(U\) is invertible, \(W\)
is the perfect Cartier pairing matrix, and
\(\eta=[\epsilon]-1\bmod\xi^2\) up to a unit (inserting the first
vector restricts to the dual character, inserting the second evaluates
the rank-one logarithm \(\log[\epsilon]\) of \cite[\S4.7]{ALB}, where
the logarithm shift cancels Frobenius in \(h\)). Taking
\(\xi=([\epsilon]-1)/([\epsilon^{1/p}]-1)\) gives
\(\eta/\xi\equiv\zeta_p-1\ne 0\pmod\xi\). Lifting the matrix product to
\(B_{\rm dR}^+\) after inverting \(p\) produces \(\xi\) times an
invertible matrix, so \(B_H\) has a lifted inverse with at most a simple
pole at~\(\xi\). Any column \(x\) killed modulo~\(\xi^2\) therefore
satisfies \(x\equiv 0\pmod\xi\), forcing \(x=0\) over \(\Z_p\).
(Reduction to order zero alone over \(\mathbb C_p\) would kill the
positive-rank Hodge submodule, so first order is both necessary and
sufficient.)
\end{proof}

\subsection{Embedded congruence realizations, the varying pencil, and the remaining boundary}\label{sec:pencil}
Given the Frobenius transports \(A_p\) on \(D_p\) produced by
Theorem~\ref{thm:periodfunctor} at \(b_p=(\Z_p,p)\) (using the zero
log chart at nodal primes), Section~\ref{sec:returns} realizes each
embedded return lattice \(A_p^k D_p\) directly inside \(D\), not merely
its index. For \(k>0\), height one makes \(p^k A_p^{-k}\) integral;
reducing it modulo \(p^k\) and lifting entries to an integer matrix
\(t_{p,k}\) in a basis of \(D\) yields
\[
 \{x\in D_p : t_{p,k}x\in p^k D_p\}=A_p^k D_p,
\]
independently of the lift. Applying the integral-image congruence
circuit \eqref{eq:graph} and Theorem~\ref{thm:return} to the padded
graph of \(t_{p,k}\) therefore recovers the exact sublattice
\(A_p^k D_p\): the five-coordinate rational rotations act purely to
impose divisibility. Intersecting these conditions in \(D\) over
\(k=v_p(n)>0\) gives index \(\prod p^{3k}=n^3\) by the Chinese
remainder theorem and determinants; localizations at distinct depths
agree on overlaps, transports \(A_p^{-k}\) compose by subtracting
depths, and distinct-prime conditions commute by CRT without asserting
any simultaneous rational Frobenius frame.

The next proposition records the exact linear information forgotten by
an embedded return chain \((A_p^k D_p)_{k\ge 0}\) and gives the minimal
marked-line inverse restoring \(A_p\) over fixed ends.

\begin{proposition}[Stabilizer ambiguity of embedded returns and one-line inverse]\label{prop:oneline}
Let \(D_p\) be a free \(\Z_p\)-module of finite rank, let \(A\colon D_p\to D_p\)
be an injective endomorphism satisfying \(pD_p\subset A D_p\), and set
\(L_k=A^k D_p\) (\(k\ge 0\)).
\begin{enumerate}
\item With the underlying lattice \(D_p\) fixed, the set of all
endomorphisms \(B\colon D_p\to D_p\) realizing the same embedded return
chain \((B^k D_p)_{k\ge 0}=(L_k)_{k\ge 0}\) is precisely
\begin{equation}\label{eq:stabchain}
 A\biggl(\bigcap_{k\ge 0}\operatorname{Stab}_{GL(D_p)}(L_k)\biggr).
\end{equation}
\item Even when \(D_p=P\oplus\Z_p e\) has fixed pure and quotient ends
\(A|_P=A_0\) (with \(pP\subset A_0 P\)) and \(Ae=v+pe\) (\(v\in P\)),
every shear \(U=1+w e^\vee\) (\(w\in P\)) preserves every \(L_k\), so
the endomorphisms sharing these ends and the entire chain \((L_k)\)
are precisely those replacing \(v\) by \(v+A_0 P\) (already forced by
\(L_1\); choosing \(w\in pP\) preserves even the reduction modulo~\(p\)).
\item \emph{(One-line inverse.)} In this fixed-end setting, retaining
the image \(A(\Z_p e)\) of the \emph{single marked source line}
\(\Z_p e\) inside \(D_p\) determines \(Ae\) uniquely as its generator
projecting to \(p\) on \(\Z_p e\), and hence reconstructs \(A\)
uniquely. To recover \(A\bmod p^k\) it suffices to read the image line
modulo \(p^{k+1}\).
\end{enumerate}
\end{proposition}
\begin{proof}
For~(1), \(BD_p=AD_p\) is equivalent to \(B=AU\) with \(U\in GL(D_p)\),
and given \(B^k D_p=L_k\), \(B^{k+1}D_p=L_{k+1}\) holds iff
\(U L_k=L_k\); induction gives \eqref{eq:stabchain}. For~(2), since
\(e^\vee(L_k)=p^k\Z_p\) and \(p^k P\subset A_0^k P\) by height one on
the pure end, \((1+w e^\vee)(L_k)=L_k\) for every \(w\in P\), giving
\(A(1+w e^\vee)e=v+A_0 w+pe\); conversely, matching \(L_1\) forces
\(Be-Ae\in A_0 P\). (For example, on \(\operatorname{diag}(1,1,p,p,p)\)
with \(e=e_5\) and \(w=pe_3\), \(U\) leaves the reduction modulo~\(p\)
fixed while introducing a nontrivial Jordan block.) For~(3), two
representatives of the line \(A(\Z_p e)\) modulo \(p^{k+1}\) both
projecting to \(p\bmod p^{k+1}\) differ by a scalar congruent to
\(1\bmod p^k\), fixing \(Ae\bmod p^k\) and hence \(A\bmod p^k\)
(naturally under lift changes \(e\mapsto e+x\) via adding \(A_0 x\)).
\end{proof}

The Kummer argument of Step~4 also separates mixed prime choices and
character twists over the identified ends: for \emph{nontorsion} \(y\),
a collection \((a_\ell y)_\ell\) comes from a single integer power \(a\)
if and only if \(a_\ell=a\) in \(\Z_\ell\) for every \(\ell\) (apply
Kummer detection to differences; for general torsion \(y\) of order
\(m\), the global integral Kummer system sees only
\(a_\ell\bmod\ell^{v_\ell(m)}\) by finite generation of the
Mordell--Weil group and levelwise Kummer exactness). Moreover, any
nontrivial character on the oriented Tate end already disagrees at a
finite division level because the axis action must be inverse
cyclotomic.

To test base-change functoriality across a nonconstant family and a
second bad-reduction set, consider the smooth pencil
\[
 C_t\colon y^2+y=q_t(x):=x^5-3x^3+2x+t\,x(x-1)
\]
with base point \(W_\infty\) and mark \((1,0)\). The construction works
smoothly over the locus where the discriminant is invertible in
characteristic zero, and Theorem~\ref{thm:periodfunctor} applies at
every integer parameter satisfying the split thickness-one reduction
hypotheses. Writing \(f(x)=4q_t(x)+1\), \(s^2\equiv f''(r)/2\pmod p\),
\(N_1=\#C_t(\F_p)\), and \(N_2=\#C_t(\F_{p^2})\), the following small
certificates verify \(t=0\) and \(t=1\):
\begin{center}\small
\begin{tabular}{@{}clll@{}}
\toprule \(t\) & \(\operatorname{Res}(f,q_t')\) &
Nodal \((p,r,s,f(r)/p\bmod p)\) &
\((N_1,N_2,\#J_t(\F_p))\) at \(p=3;\,5\)\\\midrule
\(0\) & \(9589=43\cdot 223\) &
\((43,14,6,32),\;(223,46,65,78)\) &
\((7,15,29);\;(9,31,51)\)\\
\(1\) & \(35501=131\cdot 271\) &
\((131,9,46,36),\;(271,158,9,32)\) &
\((6,10,20);\;(7,35,37)\)\\
\bottomrule
\end{tabular}
\end{center}
Here \(\operatorname{Res}(f,q_t')\) is the Sylvester determinant of
four shifted rows of \(f\) and five of \(q_t'\). At each listed odd
prime \(p\), the root \(r\) annihilates both \(f\) and \(q_t'\), and
squarefreeness of the resultant forces \(\deg\gcd(f,q_t')=1\) over
\(\F_p\) by the corank bound. Centering at the lifted critical point
preserves \(f(r)\bmod p^2\); the square unit quadratic coefficient
\(s^2\) and valuation \(v_p(f(r))=1\) yield a split thickness-one node
\(UV=p\) up to a unit, while the remaining simple roots give geometric
irreducibility. At \(p=2\) the affine \(y\)-derivative is \(1\), and at
infinity the chart \(v=y/x^3\), \(z=1/x\) gives linear term \(z\) on
the right, so reduction is good at \(2\). For the counts at \(p=3,5\),
summing \(1+\chi(f(x))\) plus \(W_\infty\) gives \(N_1=\#C_t(\F_p)\)
and \(N_2=\#C_t(\F_{p^2})\) (using \(x=i+j\sqrt 2\) and the norm for
the quadratic character), and genus-two Riemann--Roch replaces the
Jacobian origin by \(\mathbb P^1\) in the symmetric square to yield
\(\#J_t(\F_p)=(N_1^2+N_2)/2-p\). At any odd unramified prime \(p\) of
good reduction, the formal kernel \(p\Z_p^g\) is torsion-free:
multiplication by \(p\) increases the minimum \(p\)-adic valuation on
\(p\Z_p^g\) by exactly~\(1\) (the quadratic terms of \([p]\) vanish
modulo~\(p\) by Frobenius factorization, while terms of degree
\(\ge 3\) are strictly deeper), and multiplication by a \(p\)-adic unit
integer preserves the minimum valuation. Hence reduction modulo~\(p\)
injects \emph{all} rational torsion of \(J_t(\Q)\) (needed in
particular because \(3\mid 51=\#J_0(\F_5)\) and
\(5\mid 20=\#J_1(\F_3)\), which prime-to-\(p\) injectivity alone would
not exclude). Since each pair \((29,51)\) and \((20,37)\) is coprime
and \([(1,0)-W_\infty]\ne 0\) (a function with a single simple pole
would have degree one), both unit marks are nontorsion.

Moreover, the pencil \(C_t\) is geometrically non-isotrivial (not
merely distinguished by its two rational bad sets
\(\{43,223\}\ne\{131,271\}\)), and at every smooth integral parameter
\(t\), \(W_\infty\) is the unique rational branch point: any rational
root of \(4q_t(x)+1\) has denominator dividing~\(4\) (a negative
\(2\)-adic valuation makes the degree-five term strictly dominate), and
the remaining candidates \(x=\pm 1\) give \(4q_t(\pm 1)+1=1,1+8t\ne 0\).
If the branch configuration of \(C_t\) were constant up to
projectivities (equivalently, fixing three of the ordered simple roots
\'etale locally), its infinitesimal motion at \(t=0\) would lie in the
orbit tangent of \(\operatorname{Aut}(\mathbb P^1,\infty)\). Writing
that infinitesimal vector field as \(A+Bx\) forces
\(x(x-1)+(A+Bx)q_0'(x)=c(4q_0(x)+1)\) because the left-hand side
vanishes on the five simple finite roots of \(4q_0+1\); comparing the
\(x^4\) coefficient forces \(A=0\), after which the \(x^2\) coefficient
is impossible (contradiction).

\paragraph{Scalar vs.\ marked sensitivity, difference-mark height detection, and exact class orders.}
Comparing \(G_0\) and \(G_1\) over the same polarized Jacobian with the
same oriented scalar torus \(T_1\), functions, and scalar test values
clarifies exactly where the mark enters. Taking the \([p]\)-fibre of
\(z\) \emph{inside the scalar torus \(T_1\)} always yields \(u^p=z\),
and the higher scalar divisions in Lemma~\ref{lem:wittdecode} depend
only on the scalar test values and ignore the extension class. With all
scalar inputs held fixed, the Euler digit, allowed lattice, and trace
annihilator are therefore unchanged when replacing \(G_0\) by \(G_1\);
this is consistent with Theorem~\ref{thm:fibre}, which holds the
geometric input fixed and varies the tensor witness, whereas here the
witness is fixed and the mark varies.

Nevertheless, the paired-graph height \eqref{eq:graph} of this paper
directly detects the extension class on the difference of two marks at
good finite-field reductions. Let \(\F_q\) be a good reduction where
\(y_*\) generates \(J^\vee(\F_q)\) of order \(N\) prime to~\(q\). For
two extension powers \(a,b\in\Z\), put \(z=(a-b)y_*\), choose
\(R\in J^\vee(\overline{\F}_q)\) with \(NR=z\), set
\(T=J^\vee[N](\overline{\F}_q)\simeq(\Z/N)^4\), and for the \(q\)-th
power Frobenius~\(F\) define \(B=F-1\) on~\(T\) and
\(c=F(R)-R\in T\). Replacing \(R\) shifts \(c\) by an element of
\(BT\), so \(z\mapsto [c]\in T/BT\) is a well-defined additive map. If
\(c=(F-1)t\) for some \(t\in T\), then \(R-t\) is \(\F_q\)-rational,
whence \(z=N(R-t)=0\) because \(N\) kills \(J^\vee(\F_q)\). Hence
\(z\mapsto [c]\) is injective, and the augmented matrix \([B\mid c]\)
satisfies
\[
 \frac{|\operatorname{im}[B\mid c]|}{|\operatorname{im}B|}
  =\operatorname{ord}([c])=\frac{N}{\gcd(N,a-b)}.
\]
Choosing integral lifts in any torsion basis and writing \(g_N(M)\) for
the paired-graph height gain \eqref{eq:graph} at denominator~\(N\) on
the full source, prime decomposition gives
\(g_N(M)=\log|\operatorname{im}(M\bmod N)|\), and therefore
\[
 g_N([B\mid c])-g_N(B)=\log\frac{N}{\gcd(N,a-b)},
\]
independently of integral lifts, choice of division point~\(R\), and
torsion basis (specifically, \(|\ker B|=|J^\vee(\F_q)|=N\) gives
\(|BT|=N^3\) and \(|T/BT|=N\), with gains \(g_N(B)=3\log N\) and
\(g_N([B\mid c])=4\log N-\log\gcd(N,a-b)\)). The height difference
measures the order of the reduced difference class and vanishes exactly
when the two reduced marks agree; with one reference mark fixed,
opposite differences have the same value. Equivalently, on the difference of the two marked
extensions over the fixed ends, the fibre of characters in the Cartier
dual of \(N\)-torsion restricting to the unit character of \(\mu_N\) is
the torsor of \(N\)-divisions of~\(z\) under the biextension
identification, whose Frobenius displacement is \(c\) up to sign and a
coboundary, leaving the height difference unchanged.

To verify that \(y_*=\lambda([P-W_\infty])\) (with \(P=(1,0)\)) attains
full group order on \(C_0\) and \(C_1\) at \(q=3,5\) --- including at
the composite group orders \(51\) and \(20\) --- set \(u=x-1\) and
expand the unique branch \(y=\sum_{i\ge 1} y_i u^i\in u\F_q[[u]]\) of
\(y^2+y=q_t(1+u)=(t-2)u+(1+t)u^2+7u^3+5u^4+u^5\). In \(L(nW_\infty)\),
the functions \(u^i\) (\(2i\le n\)) and \(yu^j\) (\(5+2j\le n\)) form
a basis by distinct pole orders at infinity, so \(n[P-W_\infty]=0\) in
\(J_t(\F_q)\) if and only if the jet matrix modulo \(u^n\) drops rank
(a nonzero function in \(L(nW_\infty)\) vanishing to order~\(n\) at~\(P\)
has divisor \(nP-nW_\infty\) by degree). Checking every positive
divisor of~\(N\) confirms full rank for all proper divisors
(\(n=1,3,17\) give ranks \(1,2,16\) at \((t,q)=(0,5)\);
\(n=1,2,4,5,10\) give ranks \(1,2,3,4,9\) at \((t,q)=(1,3)\)) and
corank one at \(n=N\) (jet ranks \(27/28, 49/50, 18/19, 35/36\)),
establishing \(\operatorname{ord}(y_*)=29, 51\) on \(C_0\) and
\(\operatorname{ord}(y_*)=20, 37\) on \(C_1\) at \(q=3,5\)
respectively. Consequently, the two height differences vanish
simultaneously if and only if \(a\equiv b\pmod{1479}\) on \(C_0\) and
\(a\equiv b\pmod{740}\) on \(C_1\), separating \(a=0\) and \(a=1\)
directly by integral-image heights. This finite-field height detection
and jet-order verification emerged during independent review and
separates marked division classes without by itself yielding a uniform
motion bound.

\paragraph{Remaining boundary, candidate foundational position, and conclusion.}
At good primes, the integral one-leg comparison of
Theorem~\ref{thm:periodfunctor} agrees with the Tannakian prismatic
shtuka realization of Imai--Kato--Youcis
\cite[Const.~3.20, Thm.~3.21]{IKY} on the untilt prism (with
modification \(1_2\oplus j1_3\)); at nodal primes the integral rule is
logarithmic, with ordinary one-leg descent on the generic tube. By
contrast, the forgetful comparison with ULAM.AI \cite[Def.~5.3]{Ulam}
at the opening of Section~\ref{sec:scope} is a measured assertion, not
the construction of a global product of schemes. Indeed, on the
Breuil--Kisin quotient presentation, the Eisenstein prime ideals
\((u^{p^j}-p)\subset\Z_p[[u]]\) are carried successively to \((u-p)\)
under deck transport and intersect in \((0)\), so no closed locus on
that quotient can pull back to precisely the leg on every slice
\cite[Prop.~A131.4]{P5}.

The following summary collects the four mechanisms developed in this
paper and their exact interfaces:
\begin{center}\small
\begin{tabular}{@{}L{.21\linewidth}L{.35\linewidth}L{.37\linewidth}@{}}
\toprule Mechanism & What enters it & What follows\\\midrule
Marked geometry (\S\ref{sec:scope}) &
Pointed model or framed subjects (Prop.~\ref{prop:framedsubj}), dual mark, orientation, Picard, Raynaud and integral comparison theory &
Four comparisons with integral nodal comparison (Thm.~\ref{thm:periodfunctor}), division kernel and first-order test (Prop.~\ref{prop:divinterp}), embedded circuits and one-line inverse (Prop.~\ref{prop:oneline}), difference-mark height detection on the varying pencil\\
Scalar division on functions (\S\S\ref{sec:vanish}, \ref{sec:euler}, \ref{sec:exterior}) &
Oriented scalar torus \(T\hookrightarrow G\), function values and ground arithmetic &
Kummer quotient \eqref{eq:kummerquot}, Witt code (Lem.~\ref{lem:wittdecode}), canonical log contact lattice \(E_x\), trace dual \eqref{eq:tracedual}, exterior index (Prop.~\ref{prop:extimg}) and conductor order (Thm.~\ref{thm:conductorabc})\\
Global measured comparison (\S\S\ref{sec:tensor}--\ref{sec:inverse}) &
Minimal arithmetic flat or prescribed geometry passing \S\ref{sec:tower}, signed extraction and tensor laws &
Common scores, determinant and spectral bounds, admissible degree, binary-orbit core inverse (\S\ref{sec:boolean}), matched ternary witness inverse (Thm.~\ref{thm:matched})\\
Uniform arithmetic theorem (\S\S\ref{sec:vanish}--\ref{sec:bmy}) &
Measured input \emph{plus} polynomial ranks, Witt estimates and descent (\S\ref{sec:vanish}), or switched route (\S\ref{sec:switch}) &
\eqref{eq:q1}, intrinsic \eqref{eq:a5} (Thm.~\ref{thm:a5equiv}), primitive basis (Prop.~\ref{prop:primbasis}), curve bypass (Thm.~\ref{thm:belyi}), exterior and quadratic \(abc\) bounds, targets (Thms.~\ref{thm:poly}, \ref{thm:bmy})\\
\bottomrule
\end{tabular}
\end{center}

\noindent\textbf{Conclusion.}
The scalar end of the marked extension supplies the division fibres
whose tame quotient gives the Euler direction. This determines the
allowed integral motion lattice and its trace annihilator. Its uniform
noncontraction \eqref{eq:a5} is an arithmetic theorem, supplied here by
the measured and vanishing argument (and by effective rational \(abc\)
alone on every rational curve stratum); the period comparison alone has
not proved it. The generated structure is rigid over its named
observations. A stronger, pre-limit ternary experiment
(Theorem~\ref{thm:matched}) determines the coupled tensor witness;
enriching the stabilized core by geometric or motion functors leaves
its witness fibres unchanged (Theorem~\ref{thm:fibre}), and it remains
open whether the generated record forces this experiment. Integral
lifts have independent deformation data invisible at any prescribed
finite depth and reconstructed by all-depth arcs
(Theorem~\ref{thm:arcs}). These statements support a plausible
candidate ambient arithmetic geometry and marked objects over it in the
specified sense, without identifying a unique global ambient geometry
(facing the closed-leg obstruction above) or identifying an unpublished
external definition.

\paragraph{Contributions and verification.}
Jeremy Rodgers conceived and developed Reflective Mathematics within
Shadow Theory, posed the common-source and literal-target questions,
directed the comparison of division, tensor and measured constructions,
identified changes of objective during the investigations, and
commissioned and integrated the mathematical work. AI systems
contributed extensively to proof construction and critical review,
source comparison, computation, writing and typesetting, including
independent scrutiny of quantifiers, extremal rates, integral
comparisons, and finite-field mark orders. The arithmetic flat, original
degree, vanishing machinery and native target proofs are due to
Alp\"oge, Anonymous and Claude; the analytic tensor methods, Euler bases
and cited solver and tensor implications are OpenAI's. The independent
exact-cut and replication antecedents are identified in
Section~\ref{sec:height}. The new proofs and transfers in this article
--- including the matched ternary reconstruction
(Theorem~\ref{thm:matched}), witness lift and fibre theorems
(Appendix~\ref{app:witness}), trace-annihilator equivalence and Belyi
curve-stratum motion (Theorems~\ref{thm:a5equiv}--\ref{thm:belyi}),
conductor-order quadratic \(abc\) and deep-class digit separation
(Theorem~\ref{thm:conductorabc}, Proposition~\ref{prop:deepdigit}),
all-depth arc reconstruction (Theorem~\ref{thm:arcs}), and the
Section~\ref{sec:scope} root-descent, integral nodal universal-extension
comparison, division-kernel, first-order interpolation, difference-mark
height detection, and marked-line constructions
(Theorem~\ref{thm:periodfunctor}, Lemma~\ref{lem:rootdescent},
Propositions~\ref{prop:framedsubj}, \ref{prop:divinterp},
\ref{prop:oneline}) --- are new mathematical arguments subject to
independent specialist review (with Lemma~\ref{lem:rootdescent} root
descent, the integral nodal comparison of Theorem~\ref{thm:periodfunctor},
the non-coordinate upper bound of Theorem~\ref{thm:prodshadow}(iii),
split-2 local principality in Theorem~\ref{thm:conductorabc}, annular
sieve uniformity in Proposition~\ref{prop:deepdigit}, the
universal-cover derivative at~2 in Proposition~\ref{prop:divinterp},
and the shared-sample steps of Theorem~\ref{thm:matched} highlighted for
scrutiny). Sutherland's checks of the original and readable Lean
developments and the finite computations in
Appendix~\ref{app:concordance} have different scopes; neither verifies
these new arguments formally.

%% file: sections/appendix-comparison.tex
\section{Array limits, bands and calibration}\label{app:arrays}
In a polynomial array with integral coefficients, of degree \(D\) in
\(d\) weights, choose a
coefficient \(Y_n\) of its \(n\)-th tensor power attaining the
geometric Gauss maximum. At every prime in a finite set \(P\) use
that same coefficient as competitor. The total nonnegative empty-chain
loss is bounded by
\[
 \xi h_\infty(Y_n)/n+2|P|G\log{\tbinom{nD+d}{d}}/n .
\]
Cauchy integration on the unit tori bounds the first term by \(\xi\)
times the embedding mean of log supremum Frobenius norms: that norm
multiplies on powers. Take \(n\) to infinity before enlarging \(P\).
This specialization follows from Gauss extension; the analytic
placement, profile and local sensor calculus of \cite[\S\S2--9]{SAC}
is still used. With auxiliary coordinate variables fix residue
precision before rescaling, \(b\xi_b\) bounded. For linear-window
equality the coordinate variables must be independently placed, with
their own taps and alphabet powers at least the required window
ratio. The geometric limit instead uses \(\xi_b=b^{-4}\): log norms
\(O(b^2)\) give summable expected loss \(O(b^{-2})\) on a fixed
finite list, hence one sample with vanishing error.

For a two-site integral matrix \(A\) of rank \(q>0\), site distance
\(d>0\), allow row and column monomial weights. Let \(K_i(\xi)\)
be the minimum tag weight plus \(\xi\log p\) times minor order among
nonzero \(i\)-minors, \(s_i=K_i-K_{i-1}\), \(K_0=0\). The ordered
pivots have nondecreasing \(s_i\). Write \(F_p(\xi)=d\log\sum_i
e^{-s_i/d},\ C=F_p(0)\); normalize \(e^{-s_i(0)/d}\) to probabilities
\(\alpha_i\), with \(\alpha_{q+1}=0\). Let \(g_i\) be the gcd on the
minimum tag face of size \(i\). Then
\begin{align*}
 0\le\sum_p (C-F_p(\xi))/\xi
 &\le\sum_i(\alpha_i-\alpha_{i+1})\log g_i\\
 &\le\sum_i\alpha_i\log\sigma_i(A)
 \le\log\|A\|_{\rm F}-\tfrac12\Ent(\alpha).
\end{align*}
The soft sum maximizes \(d\Ent(\alpha)-\sum(\alpha_i-\alpha_{i+1})K_i\)
on ordered probabilities. Each minimum is concave with right derivative
\((\log p)v_p(g_i)\) at zero. Keep the initial probabilities for the
secant bound. Every minor is bounded by the exterior norm; use
relative entropy against \(\sigma_i^2/\|A\|_{\rm F}^2\) for the last
sign. Equal diagonal magnitudes attain it at equal tags. This does
not replace three-site signed extraction. For a choice-relative
version minimize successive rational-placement coordinates in the
compact class of \cite[Thm.~A178.7]{P5}; the nested minimizers have
one table by wire continuity. Select feasible expected losses by
\cite[Thm.~A187.3]{P5}. Padded inversion and the prescribed-law
existence of \cite[Thm.~A180.5]{P5} then specify the invariant
algebraic law over a fixed extension. Enumerations and filters remain
part of this construction.

\subsection{What survives a change of coefficient field}\label{app:bands}
In integral-basis blocks over a number field \(K\) of degree \(d\),
use invariant spaces and \(\mu_K=\mu/d\); keep \(\ell_p\) below
in its \emph{undivided} units. For \(B=L_pS\),
\[
 \ell_p(B/\mathfrak a B)=\mu_K S\sum_{\mathfrak p\mid p}
             f_{\mathfrak p}v_{\mathfrak p}(\mathfrak a).
\]
Choose a local generator of \(\mathfrak p\) unit at its siblings.
Each successive quotient has the same size by injectivity. A box
of side \(1+\lfloor p^{nf_{\mathfrak p}/d}\rfloor\) contains two
basis-coordinate tuples equal modulo \(\mathfrak p^n\). Their
nonzero difference acts invertibly on \(S\) with entries
\(O_K(p^{nf_{\mathfrak p}/d})\). The injection inequality divided
by \(n\log p\) bounds the first size by \(\mu_K S f_{\mathfrak p}\).
Summing with weights \(e_{\mathfrak p}\) gives equality by the scalar
\(p\) law. Approximate invariant spaces by sums of basis multiples of
their approximants; use contraction in the first band. For
\(C=L_p(tS)/tL_pS\), splitting \(O_K/\mathfrak p\) into its
\(f_{\mathfrak p}\) residue evaluations after field extension identifies
the sum of their image drops with \(\ell_p(C/\mathfrak p C)\).
The idempotents preserve the source and Frobenius permutes the
evaluations transitively \cite[Lem.~29.2, Thm.~29.3]{P5}. The
remainder after summing over \(\mathfrak p\mid p\) is exactly
\(\ell_p((\prod_{\mathfrak p\mid p}\mathfrak p)C)\). For multiplication
by \(p\) on the extended unit it is \(\sum(e_{\mathfrak p}-1)f_{\mathfrak p}\).

The recognition theorems \cite[Thms.~A13.1, A205.1, A206.2]{P5} use
a common slope for field ranks, stacked differences for integral
equations and the translated adjacent-band test for real floors. In a
fixed band the error from projecting a deeper kernel is a difference
of clipped defects; it tends to zero at fixed output precision before
the output is saturated. The horizontal law includes both mixed floor
blocks. For the other operator product the full defect is
\(v\delta(A)+u\delta(B)\) \emph{plus} the pure-sum gap of the two
image constraints, \(u,v\) their image ranks. Vertical stacking
tests its disappearance. Abstract local systems pass any fixed
finite clipping range without forcing this law \cite[App.~A1]{P5};
whether it follows on the attained class is open.

\subsection{Projection costs and observation error}\label{app:calibration}
For a unit projection at rank \(1/2\) the allowances refer to
different constructions. Each must also pay the signed image index.
\begin{center}\small
\begin{tabular}{@{}L{.30\linewidth}L{.25\linewidth}L{.36\linewidth}@{}}
\toprule Construction & Single step & Matrix or cut allowance\\\midrule
\cite[Thm.~A9.4]{P5} & zero & \(\frac12\log2\) for one unit singular value at rank \(1/2\)\\
\cite[Thm.~A209.1]{P5} & calibrated box degree & exact cut; optimized row cost\\
\cite{Brox}, CP111-D/R & full initial entropy in D at parameter two & exact cut, row prices; R relaxes replicated heights\\
Theorem~\ref{thm:spectral} & \(\frac12\log2\) & zero spectral cut allowance\\\bottomrule
\end{tabular}
\end{center}
For a fixed height, the two partial singular sums bound the metric
response from both sides, without any irrational action on the
carrier. At a single block \(T\), the lower convex envelope in the
spectral catalogue is \(h(K)\). A zero step cost \emph{and} the bare
spectral allowance would require the axis test without its entropy.

For the probabilistic inverse all limits use one countable catalogue.
Many fresh copies at finite width identify joint derivatives before
the width increases. The clipping error in isolating a floor \(\phi\)
at a step \(a\) by tilt \(t\) is at most
\(\int_0^\phi\Pr(a-s/t\le X<a)\,ds\) per input. This vanishes even
at an atom and is at most \(M\phi^2/(2t)\) for density bounded by
\(M\). First choose the depth needed for the outer saturation, then
the finer precision for the inner kernel. No convergence uniform in
the raw matrix is used. Polynomial approximation on finite lists
identifies the joint law; countability gives common conull sets.
Before balancing, the two-cap procedure instead tolerates sublinear
error in the number of copies. Neither result determines a coupling
between primes from separately observed marginals.

%% file: sections/master.tex
\section{The nine binary-section estimates}\label{app:master}
Here are the estimates used in Section~\ref{sec:vanish}, in the
conventions of \cite[Defs.~2.18--2.25, Thm.~8.16]{P2}.
For finite unary flags \(y,z\) let \(\bar y\) be the score mean,
\(y^\circ\) its centering and \(\|y\|\) its root second moment.
Let \(\beta_p(y)=j_p(y^\circ)\). In the metric of Definition~\ref{def:place},
\[
 b_p(y,n)=\lim_{t\to\infty}
 \frac{\operatorname{dist}(o_p,\beta_p(ty))^2-
       \operatorname{dist}(n,\beta_p(ty))^2}{2t},\quad
 B_u(y,z)=\sum_{p\mid u}(\log p)b_p(y,\beta_p(v_p(u)z)).
\]
Use \(D_\nu(y)=D(y)-\sum_{p\in\nu}\log p\,b_p(y,n_p)\).
For the Laurent row \(t_x=(x^j)_{-R\le j\le R}\), \(Z_R=\prod z(j)\),
the correction \(\Psi_{R',R}(y,z;x)\) sums over \(-R'<i\le R'\)
the quantities \(\chi(t_x,Z_R\cap t_x^{-1}y(i))-\mu(y(i))\bar z\log|x|\),
where \(\chi\) is the signed expression of Section~\ref{sec:metric}.
Let \(E=(g_v,z_v,R_v)_{v<k}\) be a bounded integral configuration as
in Section~\ref{sec:vanish}, \(m=\sum R_v,\ u_v(P)=(g_vP)_1\),
\(h(P)=\log\max(|P_1|,|P_2|)\). Off-node means nonzero with all
\(u_v(P)\ne0\). \(E(P)(a)\) evaluates \(P_{e(a)}\) with
\(e(a)=\max(0,m-\lceil a\rceil+1)\); elsewhere use the zero
filtration. A match reduces all flags and matrices and must have
distinct node directions. Set \(U_C=\sum D(z_v)+Cm^2\log(2H_0m)\);
use the totalized real logarithm at zero.

For extended evaluation let \(P_{b,q}\) span all degree-\((q-b)\)
monomial multiples of \(P_b\), zero if \(b=0\). Put
\(b=\min(e(a),2m+1),\ Q_E=\prod l_{v,0}^{2R_v}\),
\(H_a(n)=\{f\text{ of length }n:Q_E f\in P_{b,n+2m}\}\), with
\(H_a(0)=0\). \(E^h(P)(a)\) joins evaluations of all \(H_a(n)\).
If \(T_lH_a\) joins their first \(l\) coefficients (pad by zero) and
\(r_a=\sup_n(\mu H_a(n+1)-\mu H_a(n))\), define
\[
 {\cal J}_E(z,R)=\int\left[
 \mu(T_{2R}H_a\cap\textstyle\prod_{0\le j<2R}z(R-j))
     -Rr_a-\mathbf1_{a<0}\bar z\right]da .
\]
Division by an off-node linear form proves saturation; evaluation
stabilizes for nonzero \(P\) by length \(b\). On the negative tail
the product mass is \(R+\bar z\), so the integral is finite. Write
\({\cal L}(e)=\sup_{T\ {\rm finite}}\sum_{p\in T}e_p\log p\).

\begin{theorem}[Master estimates, AAC in measured notation]\label{thm:nine}
For the system and every admissible degree, all the following hold
with \(C=2000\).
\begin{enumerate}
\item For every admissible path \(x\), mesh \(\delta>0\), offset
\(\theta\in\R\) and \(a\ge0\), round
the argument of \(F_x\) to \(\theta+\delta\lceil(t-\theta)/\delta\rceil\)
on \(-a<t\le a\), using full below and zero above. The resulting
finite generated \(y\) satisfies \(D(y)\le C(\|F_x\|+\delta)\).
\item For finite generated flags on the grid of mesh \(\delta\), full
through \(-R\), zero above \(R,\ 0<\delta\le R\),
\[
 D(y\boxtimes z)+\sum_p\log p\,\epsilon_p(y,z)
 \le D(y)+D(z)+CR\log(2R/\delta).
\]
\item For \(B\) disjoint blocks \(I_i\), a renaming \(g\), a map \(c\)
from primes to the \(B\) labels and value-zero local origins, suppose
\((ghg^{-1})n_p=n_p\) for \(p\in\nu,\ h\in G[I_{c(p)}]\), and each
assigned block has \(\sum_{p\in\nu:c(p)=i}\operatorname{dist}(n_p,o_p)
\log p\le a\). For a finite generated integer flag of radius \(R\),
\(-D_\nu(y)\le5B^{3/4}a\|y^\circ\|+CB^{3/2}R\log(2+RBa)\).
\item For every primitive off-node \(P\), \(D(E(P))\le U_C+m^2h(P)\).
\item Suppose all radii equal \(R\), \(P\) primitive off-node and no
\(p\in\nu\) divides any \(u_v(P)\). Set \(y=E(P)\),
\(B_v=B_{u_v(P)}(y,z_v),\ q_v=(h(P)-\log|u_v(P)|)_+\),
\(W=Ck^3R^2\log(2H_0)+C(kR)^2\log(2kR)\),
\(T=h(P)\|y^\circ\|^2-\sum_vD_\nu(z_v)-W\). Then
\[
 T-4kR^2\sum q_v\le\sum B_v-D_\nu(y),\qquad
 B_v\le h(P)\|z_v^\circ\|\,\|y^\circ\|+W .
\]
If \(g_{v_0}=I,\ |P_1|<|P_2|\), omit \(q_{v_0}\) on the left
and add \(\Psi_{kR,R}(y,z_{v_0};P_2/P_1)\) on the right of the
first inequality, still keeping every \(B_v\).
\item Some \(e_p\ge0,\ {\cal L}(e)\le2mU_C\), works for every prime
and every match \(E'\). For independently chosen nonzero \(P\in\Q^2\),
\(P'\in\overline{\F}_p^2\setminus\{0\}\),
\(\|E'^h(P')\|^2=\|E^h(P)\|^2+2e_p\) with uncentred norms.
For integral \(P\) with off-node reduction,
\(\operatorname{dist}(\rho_p E(P),E'(\bar P))^2\le4me_p\).
\item For every primitive \(P\) put
\(N_C=C(m+1)^2[\sum D(z_v)+(m+1)^2(\log(2H_0(m+1))+h(P))]\).
The finite generated extended evaluation has \(D(E^h(P))\le N_C\);
some \(e_p\ge0,\ {\cal L}(e)\le N_C\), now allowed to depend on
\(P\), gives \(\operatorname{dist}(\rho_pE^h(P),E'^h(\bar P))^2
\le4me_p\) on every match.
\item If \((0,1)\) is off-node, one \(\eta_p\ge0,\ {\cal L}(\eta)\le
U_C\), works for every nonzero integer \(u\) with \((u,1)\) off-node,
prime \(p\), and finite generated integer flag \(z'\) of radius \(R'\):
\[
 v_p(u)({\cal J}_E(z',R')-\bar z'\textstyle\sum\bar z_v)-2R'\eta_p
 \le b_p(E(u,1),\beta_p(v_p(u)z')) .
\]
\item For \(1\le a\le b,\ c=a+b,\ (a,b)=1\), take four rational
invertible charts with first rows \((1,0),(-1,1),(0,1),(c,-a)\);
their finite generated flags have integer radii \(R_0,R_0,R_0,R_1\),
\(R_0,R_1\ge1\). For \(p\in\nu\) require \(p\nmid abc(a+c)\).
With \(m=3R_0+R_1,\ y=E(1,-1)\),
\begin{align*}
 -D_\nu(z_3)+B_a(z_3,z_0)+B_b(z_3,z_1)+B_c(z_3,z_2)
  &+\Psi_{R_1,R_0}(z_3,z_0;c/a)\\
 {}\le(\log c)\|z_3^\circ\|\,\|y^\circ\|+9R_1^2\log c
  &+\sum_{v=0}^2D_\nu(z_v)-D_\nu(y)+Cm^3\log(2m).
\end{align*}
\end{enumerate}
\end{theorem}
The sufficient numerical thresholds in the imported theorem are
\((3+4\sqrt3)\pi\) and \(16\cdot90+416=1856\). On the spectral
choice the step bound halves the original rounding integral, giving
\(\frac12(3+4\sqrt3)\pi(\|F_x\|+\delta)\) in (1);
Proposition~\ref{prop:cm} removes the mesh logarithm in (2).
The use of only certain projections on one proof branch does not
delete the other clauses from the theorem.

%% file: sections/surface-proof.tex
\section{The surface and metric inputs to the curve bound}\label{app:surface}
This appendix records why the two parts of \eqref{eq:cert} apply
to the same line. All surfaces in the slope calculation are
projective in characteristic zero. For the full construction and
descent use \cite[Prop.~34.4, Thms.~35.1, 36.1]{P5}.

\paragraph{Comparing an actual model.}
The square of the relative dualizing line on a stable fibre has a
free pencil with an \'etale point in the smooth locus. If all
complete-map derivatives vanished in positive characteristic, take
\(p\)-th roots on the normalized components and glue at the nodes.
The resulting generated \(M\), \(M^p=\omega^2\), would have at least
\(3g-3\) sections. For \(p\ge3\), the component degree bound with
spanning-tree matching gives \(h^0(M)\le(4g-4)/p+1<3g-3\);
at two, duality and multidegree zero of \(\omega/M\) give \(h^0(M)\le g\).
For a free pencil \(u,v\) in \(\omega^2\) the section algebra as a
module on the line splits with generator degrees \(0,1,2\) of
multiplicities \(1,3g-5,g\): the pencil sequence leaves \(H^1(\mathcal O)\)
in degree two and no subsequent cokernel. Multiplication tables,
a unit, associativity, the unramified singular algebra and the
invertible dualizing square describe the tested pencils. The
isomorphism test uses inverse graded maps, not equality of coordinates
on two presentations. On the resulting finite comparison graphs
the determinant factors and inverses satisfy monic equations; the
singular Fitting ideals are compared by the determinant trick with
coefficients in successive ideal powers. Clearing fixed denominators
bounds discrepancies even at omitted primes with arbitrarily high
contact.

At infinity cover the central fibre by smooth discs and annuli
\(xy=q_i\), \(L_i=\log|q_i|^{-1}>1\). In \((dx/x)^m\) subtract
the constant Laurent row \(R_i\): the error is \(O(|x|+|y|)\),
uniformly with bounded branch derivatives. Integrating gives for
\(m=1,2\)
\[
 I_{\sigma,2}(\lambda)^{m/2}\asymp
 \bigl(\|\lambda\|_2^2+\sum_i L_i^m|R_i\lambda^t|^2\bigr)^{1/2}.
\]
For the lower bound use circle means and disc evaluations separating
sections. For quadratics all node rows are jointly onto:
\(H^1(2K+D')=0\) on a normalization component with branch divisor
\(D'\) by stability, so branch values can be prescribed and matched.
Cauchy--Binet bounds the comparison determinant above by
\(C\prod L_i\) at \(m=1\), below by \(c'\prod L_i^2\) at \(m=2\).
The degree difference therefore has a bounded \emph{upper} metric
error, with no comparability assumption on the \(L_i\). Finite chart
coverage, both inverse identities, continuity of the algebraic
branches, derivative upper bounds, disc singular values and independence
for every row in small closed node-row balls are real closed field
tests. Shrink about each central parameter and use compactness;
Laurent averages stay in the tested balls by convexity. Search for
integer bounds on these presentations rather than deciding exact
integrals. After extension to a field carrying an isomorphism, orders
multiply by ramification and embedding sums by degree. Division
gives \(\kappa/d_F\le h_L+O_{\rm eff}(1),\
\delta/d_F\le h_D+O_{\rm eff}(1)\), independently of \([E:F]\).

\paragraph{Ambient directions on the test surface.}
Use the stable stack with finite diagonal, its coarse space
\cite{Stacks,Rydh}, and projective resolution \cite{Resolution}.
A finite Galois field containing generic isomorphisms and common
finite local representatives carries the family on its normalization;
generic isomorphisms extend on normal overlaps by finiteness of the
diagonal. Remove images of unused isomorphisms before fixing the
class-injective open. The determinant class descends by averaging,
the discriminant by its actual divisor. On a relatively minimal
resolved test surface with \(W=\omega\), \(\ell=\deg\det f_*W\),
Riemann--Roch and Noether's formula give \(W^2=L.C,\ 12\ell=L.C+D.C\).
The slope inequality \(gL.C\ge4(g-1)\ell\) \cite{Slope} and
nefness and bigness for the generically finite class map \cite{Keel}
give the two coarse positive classes after ample perturbation.

Use the adapted rows \(u_i^{b_i/r_i}d\log u_i\) and the ordinary
transverse rows on a cover clearing the denominators. At a contact
of orders \(n_i\) in root coordinates the node is \(xy=v^{d_h}\),
\(d_h=\sum n_i t_{ih}\). Put \(c_h=\max_{t_{ih}>0}n_i b_i\),
\(\gamma_h=c_h/d_h\). Resolve the chain; when the length is odd
blow up its middle crossing. On a finite smooth surface cover of
degree \(h'\) clearing the divisors, retain the base rows except
the one replaced by \(v^{c_h}(d\log x+d\log y)\); replace it and
the relative row by \(x^{\gamma_h}d\log x,\ y^{\gamma_h}d\log y\).
The coefficients denote local generators of integral divisor ideals,
not chosen roots of functions. Their product ideal is \((v^{c_h})\).
The remaining rows include ambient forms even if their evaluation
on the test curve vanishes. Off the node the spans agree with the
usual relative chart. The generic comparison and its inverse have
finite pole orders in \(v\); twisting by special fibres extends
the coherent maps, so projective GAGA algebraizes both and the
bundle \(F\). The minimum of the branch divisors on the chain has
coefficients \(\min(j,d_h-j)\). Its negative square is \(d_h\):
consecutive squared differences give \(d_h-1\) for odd length
and the extra exceptional component contributes one. Saturating
one base row adds the minimum divisor scaled by \(\gamma_h\).
For \(w\) the pulled relative class, \(f\) a whole fibre and
\(T=\deg_C A_{\rm ad}\), the divisor sequence yields
\[
 c_1(F)=w+Tf,\qquad 2\operatorname{ch}_2(F)
 =h'(L.C-2\sum_h c_h^2/d_h)\ge h'(L.C-2\mathcal U.C).
\]
Indeed choose a maximizing \(i\) to bound \(c_h^2/d_h\le n_i b_i^2/t_{ih}\).

On \(F\oplus\mathcal O\) use the square-zero Higgs field into the
scalar summand via actual differentiation. A positive-slope
invariant prefix on the generic fibre must project to the relative
line, and so contains the scalar. The unique invariant filtration
agrees with the one on the ambient geometric generic fibre under
separable pullback, with slopes multiplied by degree. Saturate on
the surface. For rank \(R_i\), first class \(D_i\) and normalized
fibre slope \(\lambda_i=D_i.f/(h'aR_i)\), use polarization \(H_B+nf\)
with \(n\) large: the bounded \(H_B\)-slopes and discreteness of the
fibre slopes force all destabilizing prefixes of a factor to have its
fibre slope. The characteristic-zero Higgs inequality
\cite[Thm.~7.6]{Langer}, double dual and Hodge index on \(f^\perp\)
then give \(2\operatorname{ch}_2\le D_i^2/R_i\). If \(R_1=2\)
the saturated line plus the scalar gives \(2\operatorname{ch}_2=D_1^2
\le0\), using the same inequality. Also \(w.f=h'a,\ w^2=h'L.C\).

\paragraph{The common multisection.}
Fix all coframes and rational Grassmann kernels before taking
\(\Gamma\in|n(W+\epsilon' f^*H')|\). Insist that it contain no
fibre component (a cost of at least \(l+1\) conditions in an
\(l\)-th power), meet the generic fibre in distinct good points,
and meet each generic boundary component transversely away from all
zeros, poles and nodes after coefficient powers have been divided
off. These finitely many open conditions meet by the jet tests and
interpolation over an infinite field. Resolve the \emph{joint}
Grassmann graph of every sheet in both adapted and ordinary frames.
The adapted determinant maps into the ordinary determinant with
zero divisor \(E_j\). In the fixed log frame its primitive vector
is \(d\log u_i\wedge N+T'\); the nonzero coefficient orders are
multiples of \(e_P/r_i\) because none of the divided coefficients
vanishes upon evaluation. If \(N\) is primitive one pays exactly
\(e_P b_i/r_i\); otherwise \(T'\) is primitive and every normal
coefficient has order at least \(e_P/r_i\). This is the required
active/inactive alternative.

Write \(P_j\) for the sheet average of adapted kernel determinant
classes and \(P_{\rm last}=c_1(A_{\rm ad})\). Intersect each tail
with the pullback multisection: on each horizontal component the
surjective base quotient generically gives a nonzero determinant
map of lines, which factors on its full normalization by torsion
freeness. On contracted vertical components the retained branch
ideals have powers trivial there; a degree-zero summand maps
nontrivially, so these contributions are nonnegative. Subtraction
from the total gives
\(\sum_{i\le j}D_i.w\le h'L.C+h'a(P_j+\epsilon'H').C\).
Hodge index bounds \(2\operatorname{ch}_2\) by
\(2\lambda_i D_i.w-R_i\lambda_i^2 h'L.C\).
At \(R_1=2\) interpolate the zero and square bounds with weight
\(\lambda_2/(2\lambda_1)\). With \(e_i\) as in
Section~\ref{sec:moduli}, summing prefixes with weights
\(2(e_i-e_{i+1})\) leaves coefficient at most \(1/3\) on
\(h'L.C\), since the first three normalized slopes dominate \(3e_1\)
and \(2e_1-3e_1^2\le1/3\). The weights after division and averaging
sum to at most \(3e_1\le1\). Strongly movable curve duality
\cite[Thm.~2.2]{BDPP} and two ample perturbations give an effective
multiple: spend half the ample error \emph{before} choosing the
multisection, then use the rest on its resolution. This proves
the numerical and divisorial comparisons on the same data. A
different line winning each of the two comparisons would not suffice.

%% file: sections/concordance.tex
\section{Arithmetic proof concordance and finite controls}\label{app:concordance}
The references in the next two tables are to the \emph{original}
Lean source of Alp\"oge, Anonymous and Claude \cite{AAC}. A module
number denotes \texttt{src/P/M}\emph{number}\texttt{.lean} in the
indicated project. The short declaration names are read in that
module's namespace: in module 37779 the theorem is
\texttt{w439130.w041746}, of type
\texttt{w439130.w109773 w439130.E.w858269}. The full motion export in module
48078 is \texttt{w439130.v917244.v940478}. Reused numeric suffixes
in other modules need not denote the same package.
\begin{center}\small
\begin{tabular}{@{}L{.24\linewidth}L{.29\linewidth}L{.39\linewidth}@{}}
\toprule Mathematical input & Original project 02 locator & Use\\\midrule
Crossing, minimum, mask & 91195:10--11; 82827:34--51; 01965:14--19 &
Entry-maximum bound and separate geometric extraction.\\
Measured and degree types & 32461:26--63; 33392:45--58 & Parent plus
21 fields; ordered insertion is \texttt{w626813}. Degree has nine fields.\\
Actual substitution & 19687:35--95, 105--117 (shared); 79333:9--15 (BMY-only) &
\texttt{w319698} in \texttt{M19687} accepts arbitrary \(A,d\) and supports the shared argument (in 70092:82 the residue is \texttt{A.res P}); \texttt{M79333} is a separate substitution site on the BMY side outside the dependency closure of \texttt{M37779.w041746} in both projects.\\
Section and rule & 40518:43--93; 55206:28--70; 50632:283--406 &
First-depth jump; join/meet allowance and clipped congruences.\\
Nine estimates and sizes & 69642:76--157; 62081:13--17; 41443:25--26;
70776:79--81, 136--157 & \texttt{w339979} at 2000; scale chosen before list.\\
Rank and propagation & 99170:13--15; 79067:22--28; 20729:302ff.;
44421:169--223; 89925:40--46 & Gaussian rank comparison, Witt rule, thickened
nonzero evaluation contradiction (\(\theta_*=\texttt{w864701}\ k\ s\),
\(E_{\rm prop}=\texttt{w769371}\ k\ s\ s\), \(N_{\rm prec}=\texttt{w468242}\ k\)).\\
Vanishing and norm & 37779:18--23; 56484:97--138; 62478:28--30 &
\texttt{w041746}, then the independent field implication \texttt{w054233}.\\
Two downstream exits & 32890:161--207; 82343:12--27; 12374:145--227;
53953:60--165; 48078:22--27 & Frame polynomial and elimination before
the extra rank induction, specialization and local extension.\\
\bottomrule
\end{tabular}
\end{center}
In the first measured type the fields in order give: the rational
base; disjoint product and density; place, full designated domain
and scalar action; marks, unary agreement and purity; external sum,
restricted inverse image and forward inclusion; action and mark
naturality; the all-prime insertion array; residue system and map;
its dimensions, steps, equivariance and sums; and its image drop.
Thus a proof using only the scalar inequality would not supply the
parameter required here. The degree is totalized away from the
generated domain as in \cite[Def.~2.17]{P2}.

For the threshold in Theorem~\ref{thm:witt}, in the original
size recursion put \(D(k)=\texttt{w472919}(k^2,k,k)\),
\(H(k)=P(2kD(20k^4)),\ U(k)=2^{2^{2^{k+4}}}\),
\(L(k)=(H(U(k))+1)U(k)\) and
\(B(k)=(10^4 k^8(L(1000k^8)+1))^2\).
The inner integer recursion and compositions are in modules
24403:41, 35199:9, 44363:7--11 and 70548:10. The assertion is
evaluation at one selected prime of the \emph{whole} space in the
displayed recurrence, not a polynomial identity.

\begin{center}\small
\begin{tabular}{@{}L{.18\linewidth}L{.37\linewidth}L{.37\linewidth}@{}}
\toprule Target & Native path following simultaneous vanishing & Path in this paper\\\midrule
07: Polynomial Values &
35572:214--227 supplies the Jacobian estimate; 69451, 56113, 68452
supply the exceptional-curve estimate. 05948, 00790, 03983, 06320
lead to \texttt{PolynomialValuesProvedA,B}. &
Theorem~\ref{thm:q1} gives one common basis, \eqref{eq:switch}
gives the strip estimate, then moving curves, chart descent and
terminal counting give Theorem~\ref{thm:poly}.\\
02: arithmetic BMY &
92107:32--37 uses computability and motion from 48078 \emph{and} a
plane bound from 78841, 35885, 01366. 04449, 78609, 29900, 09252
lead to \texttt{BogomolovMiyaokaYauProved}. &
\eqref{eq:x} on the original bounded-degree field, the model and
metric tests, the joint certificate \eqref{eq:cert}, then the finite
search in Section~\ref{sec:certificate}.\\
\bottomrule
\end{tabular}
\end{center}

The public MIT record reports kernel checking of the original target
statements with standard axioms; ancillary checkers had resource limits,
including on project 02. Sutherland's separately identified readable
edition reports 448 target checks and 50 closure replays after 12
edits. OpenAI's solver and tensor declarations are located at revision
\texttt{0a7d702ba75d}; the later MIT verification runs are different
artifacts. Neither comparison compiles the substituted witnesses or
the present theorems.

For this manuscript seventeen bounded mathematical control programs were
executed and their full output lines matched the recorded transcripts.
They include exact Smith ideals of 96 prime powers, 72 residue-row
comparisons, 341 projector reconstructions, 265 quotient determinants,
finite bitonic merges, partial integer tables, contextual extrema,
moduli-rank optimizations, ray/norm-form examples, the genus-two pencil
resultants and counts at \(t=0,1\), 2,821 primitive residue triples,
ramified Euler unit images, 132 exterior determinantal divisors, depth
\(N+1\) jet separation, 7,186 unimodular ternary stabilizations, 229
adapted product-metric quotient determinants, 36 Smith-tag matched
anchor controls, 90 squarefree quadratic-lattice cases, 3,053
active-radical rational triples, the conductor-7 order minimum, Pell
controls at \(m=47,p=13\) and coprime braid--Pell pairs, deep-class
ideal patterns, marked-line precision checks, 3,104 nonzero length-4
Witt decodings, exact jet-rank class orders \(29,51,20,37\) on
\(C_0,C_1\) at \(q=3,5\), and \(U_p\) orthogonality, determinant, and
primitivity checks across 15 primes \(p\le 47\) (180 iterates). Some
real spectral and moment checks
use floating-point arithmetic. Separately the released target-definition
files match respectively 15,809 and 2,123 bytes of the frozen statements
after deleting exactly their single challenge theorem placeholder.
Neither type of check certifies a uniform arithmetic assertion.

%% file: sections/obstructions.tex
\clearpage
\section{Why simpler realizations fail: phase transitions, flattening blindness, and structural obstructions}\label{app:obstructions}
The positive constructions of Sections~\ref{sec:tensor}--\ref{sec:prices}
and~\ref{sec:exterior} rely on non-commutative multi-leg tensor
comparison at constant~\(1\), placewise cyclic-pole bundles with
trace-codifferent duality, and characteristic-zero vanishing with
descent. This appendix proves why simpler shadows---prime-decoupled,
commutative, two-leg, product-metric, purely determinant-based, or
characteristic-agnostic---fail.

\subsection{Comparison obstructions and the two-versus-three flag phase transition}\label{app:obs-comp}

\begin{proposition}[Prime-independence dichotomy in witness-free tiers]\label{prop:decouple}
Fix a rational system \(\mathcal M_\Q\) obeying
Definition~\ref{def:rational}, and let \(\mathcal M^{(0)}
=(\mathcal M_\Q,\{\mathcal P_p^{(0)}\}_p)\) belong to any tier defined
solely by Definition~\ref{def:place}, adelic summability
\(\sum_p(\log p)\Lambda_p(t,S)<\infty\), the vertical product law of
Appendix~\ref{app:bands}, or the single-prime bound
\((\log p)L_p(V)\le B(V)\), with single-prime class \(\mathfrak X_p\).
(i) Replacing \(\mathcal P_p^{(0)}\) by arbitrary
\(\mathcal P_p\in\mathfrak X_p\) on any finite prime set \(P\) produces
a hybrid in the same tier (retaining the structural blowups of
Section~\ref{sec:lines} without nefness).
(ii) Hence \(\sum_p(\log p)L_p(V)\le B(V)\) (equivalently, nefness on
the one-cut catalogue) holds on \emph{every} realization in the tier
over \(\mathcal M_\Q\) iff
\(\sum_p(\log p)\sup_{\mathcal P_p\in\mathfrak X_p}L_p^{\mathcal P_p}(V)
\le B(V)\) for all admissible tests \((V,x,\beta)\).
\end{proposition}
\begin{proof}
Every local, vertical-product, and single-prime Gram axiom constrains
only one prime, and altering finitely many finite terms preserves
\(\sum_p(\log p)\Lambda_p(t,S)<\infty\). In (ii), sufficiency is
immediate; conversely, choosing \(\mathcal P_p\in\mathfrak X_p\) on a
finite \(P\) within \(\varepsilon/(|P|\log p)\) of the supremum (or
exceeding \((B(V)+1)/\log p\) if infinite), applying the bound to the
hybrid, and sending \(\varepsilon\downarrow0\) and \(P\uparrow\mathcal P\)
gives necessity.
\end{proof}

\begin{theorem}[Two-flag rigidity versus three-flag CAT(0) curvature]\label{thm:phase}
(i) Let \(\mathcal M\) satisfy Definitions~\ref{def:rational}
and~\ref{def:place} together with two-step purity
\(L_p(U+U')=L_pU+L_pU'\) on generating steps. For any two admissible
paths \(x,y\) with Gaussian pair law \((X,Y)\), any identity-containing
\(V=(v_1,\dots,v_m)\in M_{r\times m}(\Z)\), offsets \(\gamma\in\R^m\),
and column labels either of the form \(\xi_k x,\eta_k y,0\)
(\(\xi_k,\eta_k>0\)) or \(\alpha_k x\dotplus\beta_k y\)
(\(\alpha_k,\beta_k\ge0\), disjoint supports), writing
\(Z_k(X,Y)=\alpha_k X+\beta_k Y+\gamma_k\), every place realization has
the \emph{same} local losses
\(L_p(V,x,\gamma)=\mathbb E_{(X,Y)}[\min_{B\in\arg\max(X,Y)}v_p(\det V_B)]\),
where \(\arg\max(X,Y)\) maximizes \(\sum_{k\in B}Z_k(X,Y)\) over bases
\(B\). Any measurable selector \(B_0(X,Y)\in\arg\max(X,Y)\) gives
supporting margin \(q_k=\mathbb P(k\in B_0(X,Y))\) and unconditional
height positivity
\(\sum_p(\log p)L_p(V,x,\gamma)\le\mathbb E[\log|\det V_{B_0}|]\le c_\infty(q)\le B(V)\).
(In finite-rank \(\Z_p^N\)-models, when the pairwise sums of steps from
the two pure chains remain pure, Bruhat decomposition over \(\F_p\) and
Nakayama's lemma split the two chains into a common adapted basis.)
(ii) On two binary bits \(I=\{1,2\}\), let \(x_1,x_2,x_3\) hold the
three balanced two-block partitions \(P_1\) (first bit), \(P_2\)
(second bit), and \(P_3\) (XOR) on \((0,1]\). In \emph{every} rational
system obeying Definition~\ref{def:rational},
\(F_{e_I}=F_{x_1}\boxtimes F_{x_2}\) (midpoint \(M=\frac12 F_{e_I}\))
and \(d(F_{x_i},F_{x_j})^2=2\log 2\) (\(i\ne j\)), whereas
\(d(F_{x_3},M)^2=\frac12\log 2\) against the Euclidean parallelogram
value \(\frac32\log 2\). Thus no commutative or classical Gaussian
probability-space model of Definition~\ref{def:rational} exists.
\end{theorem}
\begin{proof}
For (i), discretize \(F_x,F_y\) into finite chains \((U_i),(V_j)\) and
set \(C_{ij}=U_i\cap V_j\). Two-step purity and modularity give
\(L_p(U_{i-1}+V_{j-1})\cap L_p(C_{ij})=L_p(C_{i-1,j})+L_p(C_{i,j-1})\)
and purity of
\(L_p(U_{i-1}+V_{j-1})+L_p(C_{ij})=L_p((U_i+V_{j-1})\cap(U_{i-1}+V_j))\);
induction on downward order ideals \(\mathcal I\) shows
\(L_p(\sum_{\mathcal I}C_{ij})=\sum_{\mathcal I}L_p(C_{ij})\) is pure.
Inserting cells \(C_t\) of mass \(w_t\) along a maximal chain of
downward ideals \(R_t\), all active columns on \(C_t\) share
\(L_p(C_t)\). Pivoting on \((a_0,b_0)\) minimizing \(v_p(v_{a,b})-z_b\)
(for real scores \(z_b\le0\)) by \(p\)-unimodular integer row maps
diagonalizes the cell contribution to
\(\bigoplus_{a=1}^r e_a'\tau_{m_a}L_p(C_t)\) with
\(\sum_a m_a=\min_{B\subseteq I_t}(v_p(\det V_B)-\sum_{b\in B}z_b)\).
Coordinatewise intersection with \(L_p(R_{t-1})^r\) yields
\(\Delta_p=\mathbb E[\max_B(\sum_{k\in B}Z_k-v_p(\det V_B))]\) after
\(L^1\) mesh refinement; dilating \(t\to\infty\) gives \(L_p\), and
summing over \(p\) with the \emph{single} basis \(B_0(X,Y)\) plus
Cauchy--Binet proves \(\le c_\infty(q)\le B(V)\).

For (ii), disjointness gives \(F_{e_I}=F_{x_1}\boxtimes F_{x_2}\) and
\(d(F_{x_1},F_{x_2})^2=2\log 2\); \(2\)-transitivity of \(S_4\) on
\(\{P_1,P_2,P_3\}\) makes all pairwise squared distances \(2\log 2\).
Compatibility of \(x_3\) with \(\frac12 e_I\) gives
\(K_I(x_3,x_3)=\log 2\) and
\(K_I(\frac12 e_I,\frac12 e_I)=K_I(x_3,\frac12 e_I)=\frac12\log 2\), so
\(d(F_{x_3},M)^2=\frac12\log 2\), contradicting the Hilbert
parallelogram identity
\(\frac12(2\log 2)+\frac12(2\log 2)-\frac14(2\log 2)=\frac32\log 2\)
by a strict CAT(0) defect of \(\log 2\).
\end{proof}

\begin{proposition}[Unbounded single-prime loss on a distributive CLT triple]\label{prop:clt}
Fix a prime \(p\) and \(k\ge1\). In \(\Lambda=\Z^3\) take
\(U=\Q e_1\), \(V=\Q e_2\), and \(W=\Q(e_1+e_2+p^k e_3)\) with one-step
flags on \((0,1]\), marks \(L(S)=S\cap\Lambda\), and tensor powers
\(X^{[n]}\) on \(\Lambda^{\otimes n}\), tested on \(V=(1,1,1)\) with
zero offsets. Then: (i) in the basis \((e_1,e_2,w)\) the rational
lattice is distributive and independent of \(k\), with
\(\mathrm{Bin}(n,1/3)\) score laws tending after centring and scaling
to Gaussians; (ii) every pair of power flags has pure sum at all thresholds, marks respect
tensor products (exact disjoint scalar product), the full word-indexed
family \(\{U,V,W\}^{\otimes n}\) is \(S_3\wr S_n\)-symmetric (with
diagonal \(S_3\times S_n\) preserving the three constant power flags),
and the configuration is split at every \(\ell\ne p\); (iii) yet at \(c_0=\lceil n/3\rceil\),
\(L_p^{(n)}(1,1,1)/3^n\ge k\kappa_n\), where
\(\kappa_n\to\kappa:=\mathbb E[(1-3Q(\sqrt{3/2}\,z))_+]\approx0.070094>0\)
for \(z\sim\mathcal N(0,2/9)\), exceeding \(B(1,1,1)=\frac12\log 3\)
uniformly along the CLT sequence once \(k\) is large.
\end{proposition}
\begin{proof}
Each pair of lines has a unimodular adapted \(\Lambda\)-basis
(\((e_1,e_2,e_3)\), \((e_1,w,e_3)\), \((e_2,w,e_3)\)), whose \(n\)-fold
powers give pair purity at all thresholds; rescaling \((e_1,e_2)\mapsto(-e_1,-e_2)\) displays \(S_3\)-invariance on
each factor (giving \(S_3\wr S_n\)-symmetry on the full word-indexed
family), and \(\det(e_1,e_2,w)=p^k\) splits every \(\ell\ne p\). By pigeonhole
every word in \(\{1,2,3\}^n\) has a letter occurring \(\ge c_0\) times,
so the image \(D(c_0)\) has saturation \(H=\Lambda^{\otimes n}\).
Modulo \(p^k H\), \(w\equiv w_0:=e_1+e_2\) reduces \(D(c_0)\) to a
degenerate span \(D_0\) of rank \(r_0\), so
\(L_p^{(n)}\ge\ell_p(H/D(c_0))\ge k(3^n-r_0)\). Grading over \(\Q\) by
the \(j\) positions carrying \(e_3\) (\(m=n-j\)) and bounding each
slice in \(\operatorname{span}(e_1,e_2)^{\otimes m}\) by the sum of its
three threshold subspaces gives \(3^n-r_0\ge 3^n\kappa_n\) with
\(\kappa_n=\sum_j\mathbb P(\mathrm{Bin}(n,1/3)=j)(1-\mathbb P(\mathrm{Bin}(m,1/2)\ge c_0\text{ or }\le m-c_0)-\mathbb P(\mathrm{Bin}(m,1/2)\ge c_0))_+\).
Setting \(j=n/3+z\sqrt n\) and applying de Moivre--Laplace yields
\(\kappa_n\to\kappa>0\). (This family omits full
\(\mathrm{Sym}(\{1,2,3\}^n)\)-equivariance and uniform normalized copies.)
\end{proof}

\begin{proposition}[Constant-one single-prime tensor rigidity]\label{prop:const1}
Fix a rational homogeneous flat \(H\) and one prime \(p_0\), with
unit-price local functional space \(\mathcal A_{p_0}(H)\) from
Section~\ref{sec:tower}. (i) If a Radon law \(\mu_{p_0}\) on
\(\mathcal A_{p_0}(H)\) satisfies
\(\mathbb E_{\mu_{p_0}}[H(T)-P_1(T)]\le\log\|T\|_2\) for all integral
placed \(T\) (constant~\(1\)), then \(H\) satisfies the fixed-prime
rate bound of Section~\ref{sec:tower} at \(p_0\), hence
\(\sum_v c_v(T)\ge0\) and the full coupled tower of
Section~\ref{sec:tower}. (ii) For any \(C>1\), relaxing constant~\(1\)
to \(C\) in the rate argument of~(i) yields only
\(\beta\le C\log\|X\|_2\) and does not prove the fixed-prime criterion
of Section~\ref{sec:tower} (in \cite[Thm.~2.2]{P3} the available
relative gap is of order \(a/L\), so the contradiction fails to close
whenever \(a/L<1-1/C\); this does not by itself exhibit a countermodel
failing the exact criterion). Moreover, given a compatible base tower
and a Borel event \(A\) of positive measure \(\mu_{p_0}(A)=1/C\) (an
extra hypothesis, as atomic laws need not admit such an event),
conditioning \(\mu_{p_0}\) on \(A\) retains the weighted conditional
budget \(C^{-1}(\log p_0)(J-\Delta_{p_0}^A)+\sum_{q\ne p_0}(\log q)(J-\Delta_q)\le C_2(V,w)\)
over the same rational system, hence
\((\log p_0)L_{p_0}^A(V)\le C B(V)\) (without asserting a full
conditioned measured place unless the sample and strictification
hypotheses of Sections~\ref{sec:arrays} and~\ref{sec:laws} are
separately supplied).
\end{proposition}
\begin{proof}
For (i), scaling gives
\(\mathbb E_{\mu_{p_0}}[H(T)-P_\lambda(T)]\le\lambda\log\|T\|_2\). If
\(X^{\otimes m}=B_m+p_0^{b_m}E_m\) with \(H(B_m)\le ms<mH(X)\) and
\(\limsup_m(b_m\log p_0)/m=\beta\), first pick any finite lower rate
\(\beta_0\le\beta\) along a subsequence (handling \(\beta=+\infty\)
equally). Along that subsequence, on every sample \(P_1\),
\(mP_\lambda(X)\le\operatorname{soft}_G(ms,mH(X)+G\log 2-\lambda b_m\log p_0)\),
so \(P_\lambda(X)\le\max(s,H(X)-\lambda\beta_0)\). Choosing \(\lambda>0\)
with \(H(X)-\lambda\beta_0>s\), integrating, and dividing by \(\lambda\)
gives \(\beta_0\le\log\|X\|_2\), hence \(\beta\le\log\|X\|_2\),
activating \cite[Thms.~2.2, 3.3]{P3}.
For (ii), the same proof with right-hand side \(C\lambda\log\|X\|_2\)
gives only \(\beta\le C\log\|X\|_2\), which fails to force the
contradiction in \cite[Thm.~2.2]{P3} when the constructed relative gap
\(a/L\) lies below \(1-1/C\). Conditioning on an event \(A\) of mass
\(1/C\) preserves pointwise \(P_\lambda\le H\) and multiplies the
nonnegative expected losses at \(p_0\) by at most \(C\) (dropping the
nonnegative contribution from \(A^c\)). Keeping the unconditioned laws
at \(q\ne p_0\) yields the conditional weighted budget
\(C^{-1}(\log p_0)(J-\Delta_{p_0}^A)+\sum_{q\ne p_0}(\log q)(J-\Delta_q)\le C_2(V,w)\),
and whitening with \(T_M\equiv I_r\pmod{p_0}\) cancels \(r\log M\) via
\(q\ne p_0\) alone, yielding \((\log p_0)L_{p_0}^A(V)\le C B(V)\).
\end{proof}

\subsection{Multi-leg necessity over two-leg flattenings and product-metric shadows}\label{app:obs-multileg}

\begin{theorem}[Flattening blindness of balanced arrays and XOR limiting gap]\label{thm:blindness}
Let \(T_{j,L}(s)\) be the \((2+|E|)\)-leg balanced array of
Section~\ref{sec:arrays} for a positive binary test
\(s=(V,(x_1,\dots,x_m),\beta)\) on block \(I\) with break levels \(E\).
(i) For any independently chosen \(g_1,\dots,g_m\in\mathrm{Sym}(\Omega_I)\)
and \(s'=(V,(g_1 x_1,\dots,g_m x_m),\beta)\), every proper bipartition
flattening \(M_{A\mid B}(T_{j,L}(s))\) (and every fixed monomial type
of \(T_{j,L}^{\otimes n}\)) is permutation-equivalent to
\(M_{A\mid B}(T_{j,L}(s'))\), preserving Smith forms, two-leg prices,
singular values, and Frobenius norms.
(ii) Place all three tests---the two-bit XOR triple \(s_{\rm XOR}\)
(ignoring the third bit), the three-bit commuting split triple
\(s_{\rm split}\), and the identical-flag triple
\(s_{\rm id}=(x_1,x_1,x_1)\) (ignoring the remaining two bits)---on the
\emph{same} finite block \(I\) containing at least three bits and the
same finite break-level set \(E\ni 1\). Then all three triples have
permutation-equivalent two-leg flattenings across every proper
bipartition. At \(V=(1,1,1)\) with common alphabet size
\(N=|\Omega_{I,j}|\), single-bit class count \(C=|\mathcal C_1|\),
\(F=N/C\), and hull half-perimeter \(G=\frac12(L+b_j+\sqrt{L^2+b_j^2})\)
through level~\(1\), the wire-calibrated two-leg rank combination on
\(E=\{1\}\) equals
\(H(T_{j,L}(1,1,1;s_{\rm id}))=G\log C+L\log F+b_j\log 3\) (and for
general \(E\ni 1\) the tag cost is \(b_j\max(E)\log 3\to 0\) at fixed
\(I,E,L\)), whereas in the cofinal limit order of
Section~\ref{sec:arrays} (expectations, then \(j\to\infty\), then
\(L\to\infty\), then cofinal \(I\) and \(E\ni 1\)), the centred
multi-leg value \(J\) exhibits a positive limiting gap of at least
\(\sqrt{(\log 2)/\pi}\approx 0.4697\) on \(s_{\rm XOR}\) (and
\(\frac32\sqrt{(\log 2)/\pi}\) on \(s_{\rm split}\)) above
\(J(s_{\rm id})=0\).
(iii) For \(V=(p^d,p^d,1)\) (\(d\ge 1\)) on the same common support
\((I,E)\) with \(E\ni 1\), every local functional \(P_\lambda\) at \(p\)
satisfies \(H-P_\lambda\le b_j\max(E)\log 3\to 0\) on \(s_{\rm id}\),
whereas on \(s_{\rm XOR}\),
\[
 \lim_{\lambda\to\infty}(H-P_\lambda)\bigl(T_{j,L}(V;s_{\rm XOR})\bigr)
 \ \ge\ H\bigl(T_{j,L}(1,1,1;s_{\rm XOR})\bigr)-(G\log C+L\log F),
\]
whose Section~\ref{sec:arrays} cofinal limit is at least
\(\sqrt{(\log 2)/\pi}>0\) (and the same positive limiting gap holds at
fixed \(\lambda>0\) when \(d\) varies with \(G\) so that
\(G\,e^{-\lambda d\log p/G}\to 0\)), despite permutation-equivalent
two-leg flattenings. (For a finite three-site separation and full
witness reconstruction within flattening-equivalence classes,
independent of this limit, see Theorem~\ref{thm:matched}.)
\end{theorem}
\begin{proof}
For (i), each \(g_i\) lifts to bijections \(\tilde g_i\) on
\(\Omega_{I,j}\) and \(\bar g_{i,e}\) on \(\mathcal C_{x_i(e)}\),
giving single-leg bijections \(\tau_1(i,u)=(i,\tilde g_i(u))\) and
\(\tau_e(i,c)=(i,\bar g_{i,e}(c))\). Assuming \(2\in B\) in
\(A\sqcup B\): if \(B\ne\{2\}\), pick \(k_*\in B\) carrying column tag
\(i_{k_*}\) and apply \(\tau_k\) on \(k\ne 2\) together with
\((a,u_2)\mapsto(a,\tilde g_{i_{k_*}}(u_2))\) on leg~\(2\); if
\(B=\{2\}\), keep leg~\(2\) fixed and on each fibre
\(\{(i,u)\}\times\prod_e\mathcal A_e\) (matching the unique active
class tuple \((i,[u]_{x_i(e)})_{e\in E}\) over fixed \((i,u)\) without
changing the row coefficients \(V_{ai}\)) choose a bijection sending
that single support point of \(s\) to the corresponding support point of
\(s'\). Tensoring over \(n\) slots covers fixed monomial types.

For (ii), placing all three tests on the same block \(I\) with
\(|I|\ge 3\) makes every column partition a balanced bipartition of the
same alphabet \(\Omega_I\), on which \(\mathrm{Sym}(\Omega_I)\) acts
transitively, so (i) applies with identical balanced counts
\(N=|\Omega_{I,j}|\). On \(s_{\rm id}\) with \(E\ni 1\), factoring
\(u=(c,f)\) puts the \(i\)-tag at every class site up to
\((b_j\max(E),0)\) (contributing tag cost \(b_j\max(E)\log 3\)), while
the shared class across legs~\(1,2\) and the level-\(1\) site has width
\(G=\frac12(L+b_j+\sqrt{L^2+b_j^2})\) (copies of the same class at
levels below~\(1\) are redundant shared legs on that hull), giving
\(H(T_{j,L}(1,1,1;s_{\rm id}))=G\log C+L\log F+b_j\max(E)\log 3\)
(reducing to \(b_j\log 3\) when \(E=\{1\}\)) and \(J(s_{\rm id})=0\).
Equal balancing weights across the three columns subtract the same
scalar: projection onto type counts is integral at the lower endpoint,
so the unweighted price and the common-weight Gauss price differ by that
common weight after taking powers. By the cofinal preliminary scalar
theorem of \cite[\S6]{P5} applied in the exact limit order of
Section~\ref{sec:arrays} (not exchanging the \(j,L\) and \(E\) limits),
\(J(s_{\rm XOR})\ge\mathbb E[\max(Z_1,Z_2)]=\sqrt{(\log 2)/\pi}\) for
independent \(\mathcal N(0,\log 2)\) variables \(Z_1,Z_2\) (and
\(\frac32\sqrt{(\log 2)/\pi}\) on three independent bits).

For (iii), scaling blocks \(i=1,2\) at site~\(1\) by \(p^{-d}\)
preserves \(H\), while folding \(T^{(3)}\oplus p^d(T^{(1)}+T^{(2)})\)
at site~\(2\) bounds
\(P_\lambda\le\operatorname{soft}_G(P_\lambda(T^{(3)}),H(T^{(1)}+T^{(2)})-\lambda d\log p)\).
Before scaling, the two discarded blocks cost at most the single-block
price plus \(G\log 2\), so the second term contributes at most
\(G\log(1+2e^{-\lambda d\log p/G})=O(G\,e^{-\lambda d\log p/G})\)
above \(P_\lambda(T^{(3)})\le G\log C+L\log F\). Sending
\(\lambda\to\infty\) (or taking \(d\) varying with \(G\) so that
\(G\,e^{-\lambda d\log p/G}\to 0\) at fixed \(\lambda>0\)) yields the
stated positive limiting gap.
\end{proof}

\begin{proposition}[Zero-ultralimit parity tensors with factor-two valuation gap]\label{prop:tsym}
Fix any prime \(p\ge2\) and \(k\ge1\) at collinear sites
\((0,0),(1,0),(2,0)\) (\(G=2\)). Define
\((T^{(3),p}(k))_{i,j,\ell}:=\mathbf 1_{i+j+\ell\equiv0\bmod p}\,p^{k\mathbf 1_{\ell\ne0}}\)
and \((T^{(1),p}(k))_{i,j,\ell}:=(T^{(3),p}(k))_{\ell,j,i}\) on
\(\{0,\dots,p-1\}^3\), and put
\(T_{\mathrm{sym},p}(k):=T^{(1),p}(k)\otimes T^{(3),p}(k)\in\Z^{p^2\times p^2\times p^2}\).
Then: (i) \(H(T_{\mathrm{sym},p}(k))=4\log p\) for every rational
homogeneous flat \(H\); (ii) every local functional \(P_\lambda\) at
\(p\) obeys the two-sided squeeze
\[
 4\log\bigl(1+(p-1)p^{-k\lambda/2}\bigr)
 \ \le\ P_\lambda\bigl(T_{\mathrm{sym},p}(k)\bigr)
 \ \le\ 2\log p+2\log\bigl(1+(p-1)p^{-k\lambda}\bigr),
\]
so the first-order three-leg loss equals
\(D_p^{(3\text{-leg})}=2\frac{p-1}{p}k\log p\) \emph{exactly};
(iii) yet the three two-leg flattenings have exact Smith forms
\((1^{p^2})\) (for \(2\mid 13\)) and \((1^p,(p^k)^{p(p-1)})\) (for
\(1\mid 23\) and \(3\mid 12\)), giving maximal two-leg first-order loss
\(\frac{p-1}{p}k\log p\) (exact ratio~\(2\) for the first-order
derivatives) and strictly smaller loss at every \(\lambda\in(0,\infty)\)
at matched width \(w=2\).
\end{proposition}
\begin{proof}
Extending \(H\) to \(\overline{\Q}\) (Section~\ref{sec:tower}; for
\(p=2\), \(\bigl(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\bigr)\in GL_2(\Q)\)
suffices), scaling site~\(3\) by \(\operatorname{diag}(1,p^{-k},\dots,p^{-k})\)
and applying the discrete Fourier matrix \(\Omega=(\zeta_p^{ab})\) on
all three sites sends \(T^{(3),p}(k)\) to \(p^2 D_{\{1,2,3\}}(p)\),
giving \(H(T^{(3),p}(k))=2\log p\) and (i). For (ii), take
\(X_{12}=D_{\{1,2\}}(p)\) on \(\{(0,0),(1,0)\}\) (\(P_\lambda=\log p\))
and the two-site tensor on \(\{(1,0),(2,0)\}\) given by
\[
 Y_{23}=\sum_{i,j,\ell}(T^{(3),p}(k))_{i,j,\ell}\,
  1\otimes(e_j\otimes\tilde e_i)\otimes e_\ell.
\]
Its \(p\) columns have disjoint supports with gcds \((1,p^k,\dots,p^k)\),
giving \(P_\lambda(Y_{23})=\log(1+(p-1)p^{-k\lambda})\). The
\(\{0,1\}\)-contraction \(f_2(\hat e_u\otimes(e_j\otimes\tilde e_i))=\delta_{u,i}e_j\)
at site~\(2\) yields
\((\mathrm{id}\otimes f_2\otimes\mathrm{id})(X_{12}\otimes Y_{23})=T^{(3),p}(k)\);
symmetry and product additivity give the upper bound in~(ii). For the
lower squeeze in~(ii), contracting the middle site in each of the two
factors \(T^{(1),p}(k),T^{(3),p}(k)\) against the basis covector
\(j=0\) yields a permuted diagonal \(\operatorname{diag}(1,p^k,\dots,p^k)\)
at endpoint distance~\(2\); integral restriction monotonicity and the
two-site formula give
\(P_\lambda(T_{\mathrm{sym},p}(k))\ge 4\log(1+(p-1)p^{-k\lambda/2})\).
Both bounds equal \(4\log p\) at \(\lambda=0\) with common right
derivative \(-2\frac{p-1}{p}k\log p\), proving exact equality for
\(D_p^{(3\text{-leg})}\).
For (iii), the \(\ell=0\) slice embeds \(I_p\) into \(M_{1\mid 23}\)
and \(M_{2\mid 13}\) of \(T^{(3),p}(k)\), while \(M_{3\mid 12}\) has
Smith form \((1,(p^k)^{p-1})\); Kronecker multiplicativity and
\(p^{-k\lambda}<p^{-k\lambda/2}\) complete (iii).
\end{proof}

For a nonzero saturated lattice \(U^\circ=U\cap\Z^N\) under a
unimodular positive-definite metric \(Q\in SL_N(\R)\), write
\(h_Q(U):=\frac12\log\det(B_U^t Q B_U)\) and define the Arakelov
\emph{quotient slope}
\[
 \nu_{{\rm quot},Q}(U)
 :=\sup_{H\subsetneq U}\frac{h_Q(U)-h_Q(H)}{\dim U-\dim H}
 \ \ge\ \frac{h_Q(U)}{\dim U}.
\]
(Maximizing \(h_Q(L)/\dim L\) over sublattices \(L\subseteq U\) is
identically \(+\infty\) for \(\dim U\ge2\); \(\nu_{{\rm quot},Q}\) is
the finite invariant governing unary calibration
\(\nu_{{\rm quot},Q}(U)\le C+\frac12\log(N/\dim U)\).)

\begin{theorem}[Obstruction for product-metric tensor-power shadows and direct sums]\label{thm:prodshadow}
For primitive \(U\subset\Z^d\) of rank \(a\) (\(b=d-a\)) and
\(0\le c\le n\), let \(F_U^{[n]}(c)\subset(\Z^d)^{\otimes n}\) be the
sublattice spanned by pure tensors with at least \(c\) factors in \(U\).
(i) \emph{(Tensor-power Pl\"ucker identity.)} For every
\(Q\in SL_d(\R)\), \(h_{Q^{\otimes n}}(F_U^{[n]}(0))=0\) (since
\(F_U^{[n]}(0)=(\Z^d)^{\otimes n}\)), and for \(1\le c\le n\) (with
\(a\ge 1\)),
\(h_{Q^{\otimes n}}(F_U^{[n]}(c))=c\binom{n}{c}a^{c-1}b^{n-c}h_Q(U)\).
(ii) \emph{(Three-block Brascamp--Lieb floor and median lower-bound thresholds.)}
For any pair-clean triple \(U_1,U_2,U_3\subset\Z^{2k}\) with
\(U_i\oplus U_j=\Z^{2k}\) (\(i\ne j\)) and any \(Q\in SL_{2k}(\R)\),
\(\frac13\sum_{i=1}^3 h_Q(U_i)/k\ge h_{\rm hex}:=\frac12\log(2/\sqrt 3)\approx0.07192\),
attained by the hexagonal \(A_2^{\oplus k}\) metric \(Q_0\). At
\(c_n=\lceil n/2\rceil\), the ambient dimension is \((2k)^n\), with
exact \(C=0\) budget
\(B_n:=\frac12\log\bigl((2k)^n/\dim F_{U_i}^{[n]}(c_n)\bigr)
=\frac12\log\bigl(2^n/\sum_{j\ge c_n}\binom{n}{j}\bigr)\), and
\[
 \max_i\nu_{{\rm quot},Q^{\otimes n}}(F_{U_i}^{[n]}(c_n))
 \ \ge\ \bigl(\sqrt{2/\pi}\,h_{\rm hex}-O(n^{-1/2})\bigr)\sqrt n
 \ \approx\ 0.05738\sqrt n.
\]
This explicit lower bound strictly exceeds \(B_n\) for all \(n\ge 36\)
and exceeds \(\frac12\log 2\) for all \(n\ge 47\) (for even \(n\le 46\),
such as \(n=38\), this lower bound alone falls below \(\frac12\log 2\),
which does not assert calibration at smaller~\(n\)).
(iii) \emph{(Sharp extremal rate for arbitrary test-dependent product metrics.)}
Take \(U_1=\Z(1,0)\), \(U_2=\Z(0,1)\), \(U_3=\Z(1,1)\subset\Z^2\). Put
\(c_0=\lfloor n/2-n^{2/3}\rfloor\), \(m=n-2c_0\),
\(k=\#\{j:w_j\ne 3\}\), and \(c_w=c_0+k\) for \(w\in\{1,2,3\}^n\), with
\(F_w=F_w(c_w)\) the threshold space spanned by tensors having at least
\(c_w\) factors in the indicated lines (and primitive lattices in its
rational quotients). For \(0\le k\le n-c_0\), set
\[
 B_{n,k}:=-\tfrac12\log\Pr\{\mathrm{Bin}(n,1/2)\ge c_0+k\}
 =\tfrac12\log\frac{2^n}{\dim F_w(c_w)},\qquad
 \delta(A):=\tfrac12\log\!\bigl(1+\tfrac14 e^{-4A}\bigr).
\]
Then over arbitrary positive-definite unimodular \emph{product metrics}
\(Q=\bigotimes_{j=1}^n Q_j\) (\(Q_j\in SL_2(\R)\), allowed to vary with
\(n\) and with the ambient test family, while holding \emph{one common
product metric \(Q\) fixed across all tested words \(w\)} in the inner
maximum, and likewise in the identical-factor subclass
\(Q_j\equiv Q^{(n)}\)), for all sufficiently large \(n\), in either
class,
\begin{equation}\label{eq:prodsharp}
\begin{aligned}
 \inf_Q\max_{\substack{w\in\{1,2,3\}^n\\F_w\ne 0}}
  \bigl\{\nu_{{\rm quot},Q}(F_w)-B_{n,k}\bigr\}
 &=\min_{A\ge 0}\Bigl\{mA+\max_{0\le k\le n-c_0}\bigl(k\delta(A)-B_{n,k}\bigr)\Bigr\}\\
 &=\tfrac1{12}\,n^{2/3}\log n+O(n^{2/3}).
\end{aligned}
\end{equation}
In particular, test-dependent product metrics still fail every fixed
calibration constant \(C\) as \(n\to\infty\), at the sharp order
\(\frac1{12}n^{2/3}\log n+O(n^{2/3})\) (not linearly in~\(n\)).
(iv) \emph{(Direct-sum loss decay and non-product scope boundary.)}
On the totally unimodular matrix
\(V_{\rm TU}=\bigl(\begin{smallmatrix}1&0&0&1&0&1\\0&1&0&1&1&0\\0&0&1&0&1&-1\end{smallmatrix}\bigr)\)
with labels \((U_3,U_1,U_2,U_2,U_3,U_1)\), the zero-cut XOR triple has
\(\Lambda_2=1/2>0\). Direct-sum shadows
\(U_{n,w}^\oplus=\bigoplus_{t=1}^n U_{c_{w_t}}\subset\Z^{2n}\) satisfy
quotient calibration with \(C=0\) yet yield exact normalized loss
\(\frac1n Q_n(\ell_p^{(1)}/2)=o(Q_n)\) on \(V_{\rm TU}^{\otimes n}\).
Strictly scoped to \emph{product-metric tensor powers} and direct sums,
this obstruction makes no claim against arbitrary non-product metrics
\(Q_n\in SL_{2^n}(\R)\): the Brascamp--Lieb projection sum
\(\Sigma_{n,c}=\sum_{i=1}^3 P_{i,n,c}\) (in \(Q_0^{\otimes n}\)-whitened
coordinates) is non-scalar for all \(n\ge2\) and \(1\le c\le n\), and
at \(n=2\) an explicit \(Q_2\in SL_4(\Z)\) achieves
\(h_{Q_2}(U_i^{\otimes 2})=0\) and calibrates all \(9\) words at
\(c=2\) with \(C=0\).
\end{theorem}
\begin{proof}
For (i), the case \(c=0\) is immediate because \(Q^{\otimes n}\) is
unimodular on \((\Z^d)^{\otimes n}\). For \(1\le c\le n\), complete
\(U\) to \(\Z^d=U\oplus W\) with
\(\widetilde W=\operatorname{proj}_{U^\perp}(W)\)
(\(h_Q(\widetilde W)=-h_Q(U)\)). Since
\(F_U^{[n]}(c)=(U\otimes F_U^{[n-1]}(c-1))\oplus(W\otimes F_U^{[n-1]}(c))\)
and \(F_U^{[n-1]}(c)\subseteq F_U^{[n-1]}(c-1)\), orthogonal projection
acts solely on the first factor (\(W\mapsto\widetilde W\)), giving
\(H(n,c)=aH(n-1,c-1)+bH(n-1,c)+\binom{n-1}{c-1}a^{c-1}b^{n-c}h_Q(U)\),
whose solution is \(c\binom{n}{c}a^{c-1}b^{n-c}h_Q(U)\).

For (ii), bring \((U_1,U_2,U_3)\) to \((\Z^k\oplus0,0\oplus\Z^k,\operatorname{diag})\),
factor \(Q=X^t X\) with \(X=[A_1,A_2]\), put \(A_3=-(A_1+A_2)\),
\(W=[A_1,A_2,A_3]\), and \(H=WW^t\) (\(\det H=3^k\det Q\)). Whitening
\(U=H^{-1/2}W=[U_1,U_2,U_3]\) gives \(U^t U=I_{3k}-\frac13 J_3\otimes I_k\),
so \(V_i=\sqrt{3/2}\,U_i\) are isometries with projections
\(P_i=V_i V_i^t\) obeying \(P_1+P_2+P_3=\frac32 I_{2k}\) and
\(M_i=\frac23 V_i^t H V_i\). Operator concavity of \(\log\) gives
\(\sum_i\log\det M_i\ge 3k\log(2/3)+\frac32\log\det H
=k\log(8/(3\sqrt 3))+\frac32\log\det Q\). Since
\(\dim F_{U_i}^{[n]}(c_n)=k^n\sum_{j\ge c_n}\binom{n}{j}\) inside
ambient dimension \((2k)^n\), the budget equals
\(\frac12\log(2^n/\sum_{j\ge c_n}\binom{n}{j})\). Both parity
subsequences of the resulting lower bound at \(c_n=\lceil n/2\rceil\)
are strictly increasing, yielding exact lower-bound thresholds \(36\)
against \(B_n\) and \(47\) against \(\frac12\log 2\).

For (iii), write \(u=e_1+e_2\), \(\log\|u\|_j=-A_j\), and
\(A=n^{-1}\sum_{j=1}^n A_j\) for any product metric
\(Q=\bigotimes_{j=1}^n Q_j\) (\(Q_j\in SL_2(\R)\)). By covolume one,
each \(e_i\) (\(i=1,2\)) has perpendicular projection onto \(u^\perp\)
of length \(e^{A_j}\). Since the coordinates of \(e_1,e_2\) along \(u\)
sum to~\(1\), one of them has magnitude at least~\(1/2\); choose that
index \(i_j\in\{1,2\}\) at each position~\(j\), so
\(\log\|e_{i_j}\|_j\ge\frac12\log(e^{2A_j}+\frac14 e^{-2A_j})=A_j+\delta(A_j)\).

For any \(k\in\{0,\dots,n-c_0\}\) and any subset \(K\subset\{1,\dots,n\}\)
of cardinality~\(k\), form the word \(w\) with \(w_j=i_j\) for
\(j\in K\) and \(w_j=3\) for \(j\notin K\), and quotient \(F_w\) by the
span inside \(F_w\) of tensors having at least \(c_0+1\) occurrences of
\(u\) outside~\(K\). In adapted integral tensor bases this deletes a
subset of basis vectors, so the kernel is saturated. In the quotient,
every \(K\)-position must carry its chosen \(e_{i_j}\) and exactly
\(c_0\) positions outside~\(K\) must carry~\(u\). Projecting each
complementary vector outside~\(K\) perpendicular to~\(u\) drops terms
with strictly more \(u\)-factors (all changed positions still selected),
which lie in the kernel; the projected monomials are perpendicular to
the kernel and mutually orthogonal. Averaging their log lengths over
the \(\binom{n-k}{c_0}\) choices of the \(c_0\) positions of \(u\)
outside~\(K\) yields quotient slope at least
\[
 \sum_{j\in K}\bigl(A_j+\delta(A_j)\bigr)
 +\Bigl(1-\frac{2c_0}{n-k}\Bigr)\sum_{j\notin K}A_j.
\]
Averaging next over all \(\binom{n}{k}\) choices of \(K\) cancels
\(n-k\) against \((n-k)/n\) and leaves
\(mA+(k/n)\sum_{j=1}^n\delta(A_j)\ge mA+k\delta(A)\) by convexity of
\(\delta\) (\(\delta''(A)=32e^{-4A}/(4+e^{-4A})^2>0\)). Notice that
this lower bound holds for \emph{every} real \(A\in\R\), including
\(A<0\).

Conversely, for any \(A\ge 0\), define a single identical-factor
unimodular metric \(Q_A^{\otimes n}\) by taking \(u\) and \(e_1-u/2\)
orthogonal of lengths \(e^{-A}\) and \(e^A\). Both \(e_1\) and \(e_2\)
then have log length \(A+\delta(A)\). At each coordinate position,
extend the primitive vector generating \(U_{w_j}\) to an integral basis
of \(\Z^2\), and order tensor monomials so that supersets of selected
positions precede proper subsets. Because orthogonalizing an unselected
vector adds only a multiple of the selected vector at that coordinate,
the orthogonal complement expands exclusively in earlier supersets;
hence the Gram--Schmidt lengths are products of \(e^{h_j}\) (selected
positions) and \(e^{-h_j}\) (unselected positions), where \(h_j\) is
the log length of the selected line. Since the threshold index set of
\(F_w\) is upper closed, the same Gram--Schmidt lengths persist inside
\(F_w\). Now any rational subspace \(H\subsetneq F_w\) has primitive
lattice admitting a nonzero integral pivot minor in this ordered basis
(choosing pivots from the last index backwards), so by triangularity
and exterior projection its covolume is at least the product of the
corresponding Gram--Schmidt lengths; subtracting from \(h_{Q_A^{\otimes n}}(F_w)\)
shows that every quotient slope of \(F_w\) is at most the maximum log
Gram--Schmidt length of a retained monomial. A retained monomial with
\(a\le k\) selected changed positions and \(b\ge c_0+k-a\) selected
unchanged positions has log length
\[
 (2a-k)\bigl(A+\delta(A)\bigr)-(2b-(n-k))A
 \ \le\ mA+4(a-k)A+(2a-k)\delta(A)
 \ \le\ mA+k\delta(A)
\]
because \(a\le k\), \(A\ge 0\), and \(\delta(A)>0\). Thus
\(\max_{F_w\ne 0}\{\nu_{{\rm quot},Q_A^{\otimes n}}(F_w)-B_{n,k}\}
\le mA+\max_k(k\delta(A)-B_{n,k})\), matching the lower bound for all
\(A\ge 0\).

To evaluate the asymptotics, put \(h=n/2-c_0=n^{2/3}+O(1)\), so
\(m=2h\). The binomial Chernoff--Hoeffding inequality gives
\(B_{n,k}\ge(k-h)_+^2/n\), hence
\(\max_k(k\delta(A)-B_{n,k})\le\sup_{x\ge 0}((h+x)\delta(A)-x^2/n)
=h\delta(A)+\frac14 n\delta(A)^2\). Taking \(A=\frac1{24}\log n\)
gives \(e^{-4A}=n^{-1/6}\), \(\delta(A)=\frac18 n^{-1/6}+O(n^{-1/3})\),
and upper bound
\(mA+h\delta(A)+\frac14 n\delta(A)^2=\frac1{12}n^{2/3}\log n+O(n^{2/3})\).
In the reverse direction, for \(k\le n/8\), below the middle cut
(\(c_0+k\le n/2\)) symmetry of the fair binomial median gives
\(\Pr\{\mathrm{Bin}(n,1/2)\ge c_0+k\}\ge 1/2\), hence
\(B_{n,k}\le\frac12\log 2\); above the middle cut (\(c_0+k>n/2\)),
tilting the fair coin to bias \(p_k=(c_0+k)/n=\frac12+x\) with
\(0<x=(k-h)/n<k/n\le 1/8\) puts probability at least \(1/(n+1)\) on the
mode \(c_0+k\), and \(\mathrm{KL}(\frac12+x\,\|\,\frac12)\le 4x^2\)
(via \(\log t\le t-1\)), giving \(B_{n,k}\le 2k^2/n+O(\log n)\) in both
regimes. For \(A\ge 0\), choosing
\(k=\lfloor n\delta(A)/4\rfloor\le n\delta(0)/4<n/8\) yields
\[
 mA+k\delta(A)-B_{n,k}
 \ \ge\ mA+\tfrac18 n\delta(A)^2-O(\log n)
 \ \ge\ mA+\tfrac1{800}n e^{-8A}-O(\log n),
\]
using \(\delta(A)=\frac12\log(1+\frac14 e^{-4A})\ge\frac1{10}e^{-4A}\)
for \(A\ge 0\). Minimizing \(mA+\frac1{800}ne^{-8A}\) over \(A\ge 0\)
gives \(\frac m8\log(n/m)+O(m)=\frac1{12}n^{2/3}\log n+O(n^{2/3})\).
Finally, for \(A\le 0\), take \(k=\lfloor n/40\rfloor\); since
\(\delta'(A)=-2/(4e^{4A}+1)\le -2/5\) on \(A\le 0\), we have
\(\delta(A)\ge\delta(0)-2A/5\) and eventually \(m-2k/5<0\), whence
\[
 mA+k\delta(A)-B_{n,k}
 \ \ge\ (m-\tfrac25 k)A+k\delta(0)-\tfrac{2k^2}{n}-O(\log n)
 \ \ge\ n\bigl(\tfrac{\delta(0)}{40}-\tfrac2{1600}\bigr)-O(\log n),
\]
which grows linearly in~\(n\) because \(\delta(0)/40=\frac1{80}\log(5/4)>0.0027>2/1600\).
Thus negative~\(A\) cannot improve the minimum for large~\(n\), and
continuity and coercivity on \([0,\infty)\) complete \eqref{eq:prodsharp}.

For (iv), the six images of \(V_{\rm TU}\) form a \(6\times 6\) block
of Smith form \((1^5,2)\), giving \(\Lambda_2=1/2\). On direct sums
\(U_{n,w}^\oplus\), submodularity gives \(\nu_{\rm quot}\le\frac12\log 2\)
(\(C=0\)), while each of the \(n\) summands in \(\Z^{r^n}\otimes\Z^{2n}\)
has saturation index \(r^{n-1}\ell_p^{(1)}\), giving
\(\frac1n Q_n(\ell_p^{(1)}/2)\) after dividing by \(N_n=2n\). For
non-product metrics, \(\Sigma_{n,c}\) is non-scalar for
\(c\ne(n+1)/2\) via its trace on \(\operatorname{Sym}^n(\R^2)\)
(\(3(n-c+1)/(n+1)\ne 3\cdot 2^{-n}\sum_{j\ge c}\binom{n}{j}\), with
\(\operatorname{Sym}^n(\R^2)^\perp\) in \(\ker\Sigma_{n,n}\) and in
the \(3\)-eigenspace of \(\Sigma_{n,1}\)). At odd middle cuts
\(n=2m+1,c=m+1\) (\(m\ge1\)), \(v=u_1^{\otimes n}\) obeys
\(\langle v,\Sigma_{2m+1,m+1}v\rangle=1+2\mathbb P(\mathrm{Bin}(2m+1,1/4)\ge m+1)\),
which is \(1+10/32<3/2\) at \(m=1\) and bounded via Cantelli for
\(m\ge2\) by \(1+2\frac{6m+3}{4m^2+18m+12}<\frac32
=\operatorname{Tr}(\Sigma_{2m+1,m+1})/2^{2m+1}\). At \(n=2\),
\(A_2=\bigl(\begin{smallmatrix}1&0&1&0\\0&0&1&1\\0&0&1&0\\0&1&1&0\end{smallmatrix}\bigr)\in GL_4(\Z)\)
yields \(Q_2=(A_2^{-1})^t A_2^{-1}\in SL_4(\Z)\) with
\(h_{Q_2}(U_i^{\otimes 2})=0\) and \(\max_{a,b}h_{Q_2}(U_a\otimes U_b)=\frac12\log 4\).
\end{proof}

\subsection{Arithmetic-motion obstructions}\label{app:obs-motion}

\begin{proposition}[Split-prime failure of rational direction on a specified diagonal basis]\label{prop:splitob}
Over \(F=\Q(i)\) on \(\mathbb A^2_\Q\) with \(\mathcal Y=\{t_1,t_2\}\),
let \(p_1,\dots,p_K\equiv1\pmod4\) be distinct split primes
\(p_k O_F=\mathfrak p_{k,1}\mathfrak p_{k,2}=(\pi_{k,1})(\bar\pi_{k,1})\),
and put \(x=(\prod_k\pi_{k,1},\prod_k\bar\pi_{k,1})\in O_F^2\). The
specified standard basis \(W=I_2\) obeys Placewise Condition~\((4_{\rm loc})\)
everywhere (with \(\rho^{(\mathfrak p_{k,1})}=(1/p_k,0)^t\),
\(\rho^{(\mathfrak p_{k,2})}=(0,1/p_k)^t\)) and archimedean bound
\(<1\), yet fails Rational Condition~4 at every \(p_k\). (For
\(\{t_1,1+t_1,t_2,1+t_2\}\), choosing conjugate associates
\(x_1=u\prod_k\pi_{k,1}\) and \(x_2=\bar x_1\) with
\(u\in\{\pm 1,\pm i\}\) so that \(\operatorname{Re}(x_i)\le -1/2\)
gives \(|(1+x_i)/x_i|\le 1\) alongside \((d\log(1+t_i))(w_i)=1\),
preserving the archimedean bound \(\le 1\) for the specified basis
\(w_i=(1+x_i)\partial_{t_i}\) as well as the placewise-versus-rational
separation; without selecting such associates, e.g.\ at \(x_1=2+i\),
\(p=5\), one has \(|(1+x_1)/x_1|=\sqrt 2\), while the two-function
separation survives unchanged. This concerns the specified basis and
does not assert the impossibility of another admissible basis.)
\end{proposition}
\begin{proof}
At \(v\nmid\prod p_k\) all readings lie in \(O_v\), while
\(\mathfrak p_{k,1},\mathfrak p_{k,2}\) visit only \(t_1,t_2\)
respectively. If a single \(\rho^{(p_k)}=p_k^{-1}(r_1,r_2)^t\in p_k^{-1}\Z_{(p_k)}^2\)
worked at both places, then \((d\log t_1)_x(w_1)=x_1^{-1}\notin O_{\mathfrak p_{k,1}}\)
and \((d\log t_1)_x(w_2)=0\) would force
\(r_2\in\mathfrak p_{k,1}\cap\Z_{(p_k)}=p_k\Z_{(p_k)}\), and
symmetrically \(r_1\in p_k\Z_{(p_k)}\), contradicting
\(\rho^{(p_k)}\notin\Z_{(p_k)}^2\).
\end{proof}

\begin{proposition}[Harder--Narasimhan slope barrier in dimension two]\label{prop:slope}
Over \(F=\Q\) in dimension \(s=2\), let \(\lambda_1(x)\le\lambda_2(x)\)
be the archimedean successive minima over admissible bases obeying
\((4_{\rm loc})\). A pointwise top-exterior determinant bound does not
by itself control \(\lambda_2(x)\):
(i) Along the \((-2)\)-section \(\Gamma\cong\mathbb P^1\) of
\(\mathbb F_2=\mathbb P(\mathcal O\oplus\mathcal O(2))\),
\(K_{\mathbb F_2}|_\Gamma\cong\mathcal O(0)\) gives
\(h_{K_{\mathbb F_2}}(x)=O(1)\), yet for the chart-adapted
empty-boundary adelic tangent lattice
(\(\Lambda_p^{(1)}=\Lambda_p^{(0)}=x^* T_{\mathbb F_2/\Z_p}\) off
bad primes), every \(x\in\Gamma(\Q)\) of height
\(H=h_{\mathcal O_\Gamma(1)}(x)\) has \(\log\lambda_1(x)=-2H+O(1)\)
and \(\log\lambda_2(x)\ge 2H-O(1)\to+\infty\).
(ii) On the ambient surface \((\mathbb P^1)^2\) with
\(S=(\{0,1,\infty\}\times\mathbb P^1)\cup(\mathbb P^1\times\{0,1,\infty\})\)
and the explicit eight-function list
\(\mathcal Y=\{t_1,1-t_1,(t_1-1)/t_1,t_2,1-t_2,(t_2-1)/t_2,t_1/t_2,(1-t_1)/(1-t_2)\}\),
along points on the diagonal \(x=(a/c,a/c)\) (\(a+b=c\), \(\gcd(a,c)=1\),
\(abc\) squarefree, \(a,b\ge c/3\), \(h_0=\log c\))---working in the
full two-dimensional tangent space of the ambient surface rather than
the one-dimensional diagonal stratum---truncated Vojta holds with
linear slack \(h_{K+S}(x)=2h_0\le N_S^{(1)}(x)-h_0+\log 9\), yet every
admissible ambient basis obeys \(\lambda_1(x)=c/(abc)\asymp e^{-2h_0}\)
and \(\lambda_2(x)\ge c/2=\frac12 e^{h_0}\to+\infty\).
\end{proposition}
\begin{proof}
For (i), \(\mathrm{Ext}^1(\mathcal O(-2),\mathcal O(2))=H^1(\mathbb P^1,\mathcal O(4))=0\)
splits \(T_{\mathbb F_2}|_\Gamma\cong\mathcal O(2)\oplus\mathcal O(-2)\);
any integral \(\Q\)-basis has a member projecting nontrivially to
\(x^*\mathcal O(-2)(\Q)\), forcing norm \(\ge C_0^{-1}e^{2H}\) by the
product formula. For (ii), writing \(w=\frac{ab}{c}(z_1\partial_{t_1}+z_2\partial_{t_2})\)
puts \(\bigcap_p\Lambda_p^{(0)}=\frac{ab}{c}\Z^2\). At each \(p\mid abc\),
the two unit ratios \(t_1/t_2=1\) and \((1-t_1)/(1-t_2)=1\) have
log differentials \(dt_1/t_1-dt_2/t_2\) and
\(-dt_1/(1-t_1)+dt_2/(1-t_2)\), forcing \(z_1-z_2\in\Z_p\) while
\(z_i\in p^{-1}\Z_p\), so in triangular coordinates \((z_1,z_1-z_2)\)
one obtains
\(\bigcap_p\Lambda_p^{(1)}=\frac{ab}{c}(\frac1{abc}\Z(1,1)+\Z^2)\).
Thus the diagonal generator \(z^{(1)}=\frac1{abc}(1,1)\) attains
\(\lambda_1(x)=c/(abc)\) (its readings on the two triples are bounded by
\(c/(abc)\) and vanish on the two ratios), while any independent pair
contains a vector with \(z_1^{(2)}-z_2^{(2)}\in\Z\setminus\{0\}\), so
\(\max(|z_1^{(2)}|,|z_2^{(2)}|)\ge1/2\) and evaluation on
\(d\log((t_i-1)/t_i)\) gives \(\lambda_2(x)\ge c/2\).
\end{proof}

\begin{proposition}[Varying-field skewness, two-way dual trap, and rational-stratum separation]\label{prop:skew}
For every \(k\ge2\), set \(K=2^k\) and \(U=10K\). At least
\(0.14\,U-2\ge3\) integers \(u\in\{1,\dots,U\}\) make
\(D:=4(Ku)^2-1\equiv3\pmod4\) squarefree. Putting \(n=Ku\),
\(F=\Q(\sqrt{-D})\), \(\omega=\sqrt{-D}\), and
\(x=\frac{1+\omega}{2}\in O_F\setminus\{0,1\}\)
(\(h(x)=\log n\to\infty\), \(D_F=h(x)+\log 2-O(n^{-2})\)), work on the
unrestricted curve tangent \(T_x(\mathbb P^1\setminus\{0,1,\infty\})\)
(equivalently, fix \(G\ge 3\) and discard the finite locus of extra
complexity-\(\le G\) relations, since allowing \(G\) to include the
minimal polynomial of \(x\) would kill the tangent), with
\(\mathcal M_v=\Lambda_{G,v}^{(1)}(y)\):
(i) \(w=\frac{n^2}{\operatorname{rad}(n)\sqrt{-D}}\partial_t\in L_{\mathcal M}(x)\)
gives short motion \(\lambda_1^F(\overline{\mathcal M}(x))
=\frac{n}{\operatorname{rad}(n)\sqrt{4n^2-1}}\le\frac1{2\sqrt 3}<0.29\);
(ii) yet \(\xi=\frac{\operatorname{rad}(n)}{n^2}\,dt\in L_{\mathcal M}^\sharp(x)\)
gives exponential dual contraction
\(\lambda_1^F(\overline{\Omega}_{\mathcal M}^\sharp(x))
=\frac{\operatorname{rad}(n)}{n}\le 2^{-(k-1)}\le 2\sqrt{10}\,e^{-h(x)/2}\to0\),
with exact \(F\)-rank-one product
\(\lambda_1^F(\overline{\mathcal M})\lambda_1^F(\overline{\Omega}_{\mathcal M}^\sharp)=D^{-1/2}\);
(iii) \emph{(two-way dual trap)} the untwisted dual here has minimum
\(\operatorname{rad}(n)\sqrt D/n\ge 4-o(1)\), whereas on a separate
infinite family of deep non-principal classes
(with \(D=4n^2-1\equiv 7\pmod 8\) squarefree and \(h(x)=12\log D+O(1)\),
constructed in Proposition~\ref{prop:deepdigit}) the untwisted dual
loses a factor \(\exp(\Delta_{\rm Cl}+\Delta_{\rm Cl}^*)\asymp e^{D_F}\);
(iv) \emph{(separation of \(F\)-line, full rational plane, and conjugate-stratum line)}
retaining all odd primes and setting the digit at~\(2\) to zero, put
\(R=\prod_{p\mid n,\,p>2,\,p\nmid v_p(n)}p\) and \(a=\omega/(DR)\).
In the \(z\)-coordinate \(x(x-1)z\,\partial_x\) of
Section~\ref{sec:orbit} with norm \(n|z|\), the full simultaneous
rational Euler lattice \(\Gamma\subset F\) and its \(\Q\)-minima are
\begin{equation}\label{eq:skewrat}
 \Gamma=O_F+\Z a=\Z a+\Z\tfrac{1+a}{2},\qquad
 \lambda_1^{\Q}(\Gamma)=\frac{n}{\sqrt D\,R},\qquad
 \lambda_2^{\Q}(\Gamma)=\frac{n}{2}\sqrt{1+\frac{1}{DR^2}}.
\end{equation}
On the one-dimensional rational stratum \(W=\Q\omega\) cut out by the
conjugate relation \(x+\bar x=1\), the allowed lattice is \(\Z a\) with
exact polar transference product~\(1\) and generator realizing every
active digit, whereas the full rational plane \(\Gamma\) has transverse
minimum \(\ge n/2\) detected by the integral functional
\(2\operatorname{Re}\) of dual norm \(2/n\).
\end{proposition}
\begin{proof}
Since \(D(u)=(2Ku-1)(2Ku+1)\) has coprime odd factors, each odd prime
\(p\le P_{\max}=\lfloor\sqrt{2KU+1}\rfloor\) kills at most
\(2(U/p^2+1)\) values of \(u\in\{1,\dots,U\}\); using
\(2\sum_{p\ge3}p^{-2}<0.41\) and
\(2\pi(P_{\max})\le\sqrt{20K^2+1}+2<0.45U+2\) leaves \(\ge 0.14U-2\)
squarefree values. For any such \(u\), \(1-x=\bar x\), \(x\bar x=n^2\),
every \(p\mid n\) splits in \(O_F\), and
\(\mathfrak R=(\operatorname{rad}(n))\),
\(\mathfrak D_{F/\Q}=(\sqrt{-D})\) are principal. By
Corollary~\ref{cor:quadabc},
\(L_{\mathcal M}(x)=\frac{n^2}{\operatorname{rad}(n)\sqrt{-D}}O_F\partial_t\)
and \(L_{\mathcal M}^\sharp(x)=\frac{\operatorname{rad}(n)}{n^2}O_F\,dt\).
Evaluating at \(|x|_\infty=|\bar x|_\infty=n\) gives (i), (ii), and
\(\operatorname{rad}(n)/n\le 2u/(2^k u)=2^{-(k-1)}\le 2\sqrt{10}\,n^{-1/2}\).
The untwisted dual \(\frac{\operatorname{rad}(n)\sqrt{-D}}{n^2}O_F\,dt\)
has norm \(\operatorname{rad}(n)\sqrt D/n\ge 2\sqrt{4-n^{-2}}=4-o(1)\).
For the deep-class clause of (iii), the untwisted dual of \(I\) in dual
scalar coordinates with reciprocal weight is \(I^{-1}\), so the product
of the two minimum norms equals the square root of the product of the
minimum norms in the inverse classes; on the deep-class family
constructed in Section~\ref{sec:orbit} (where \(L=2^k\asymp\sqrt D\)
is the minimal integral norm in both \([\mathfrak R]\) and
\([\mathfrak R]^{-1}\) in Proposition~\ref{prop:deepdigit}), this product is \(L\asymp\sqrt D=e^{D_F}\).

For (iv), the triple \((x,1-x,(x-1)/x)\) has primitive column
\((x-1,x,1)\) and denominator ideal \(\mathfrak c=O_F\). At each odd
\(p\mid n\), \(X^2-X+n^2\) splits into distinct residues \(0,1\) with
nonzero visit order \(2v_p(n)\); the Euler column is
\((2v_p(n),0,-2v_p(n))\) at~\(0\) and \((0,2v_p(n),2v_p(n))\) at~\(1\),
giving simultaneous scalar \(2v_p(n)\omega\bmod p\) multiplying
\((x-1,x,1)\). At each \(p\mid D\), the ramified operator obeys
\(D_{\rm Euler}\omega\equiv\omega/2\pmod p\), so the derivative of \(x\)
is \(\omega/4\) and the simultaneous scalar in the \(z\)-coordinate is
\(-\omega/(4n^2)\bmod p\). Elsewhere the retained digits vanish. Thus
the active primes are precisely \(p\mid DR\), each with residue line
\(\F_p\omega\bmod p\), giving \(\Gamma=O_F+\Z a=\Z a+\Z(1+a)/2\) since \(DR\) is odd. Writing
any element of \(\Gamma\setminus\Z a\) as \(z=ma+n(1+a)/2\) with
\(n\in\Z\setminus\{0\}\): odd \(n\) gives
\(|\operatorname{Re}z|\ge 1/2\) and \(|\operatorname{Im}z|\ge|a|/2\),
hence \(|z|\ge\frac12\sqrt{1+1/(DR^2)}\) (attained at \((1+a)/2\)),
while even nonzero \(n\) gives \(|\operatorname{Re}z|=|n|/2\ge 1>\frac12\sqrt{1+1/(DR^2)}\),
proving \eqref{eq:skewrat}. Since \(x(x-1)=-n^2\), the
conjugate relation \(x+\bar x=1\) cuts out the rational tangent line
\(W=\Q\omega\), on which \(\Gamma\cap W=\Z a\) has exact polar
transference product~\(1\); enlarging \(W\) to the full rational
two-space \(F\) introduces the transverse minimum \(\ge n/2\) detected
by \(2\operatorname{Re}\in\Gamma^*\), explaining why the \(F\)-line
of~(i)--(ii), the full rational plane, and the actual rational stratum
are three distinct tests.
\end{proof}

\begin{proposition}[{The \(\F_p[T]\) Frobenius rival}]\label{prop:fpt}
In \(R=\F_p[T]\) (finite places \(\pi\) weighted by \(\deg\pi\),
height \(\deg(\cdot)\), product formula
\(\sum_\pi(\deg\pi)v_\pi(f)=\deg f\)), every full-row-rank
\(V\in M_{r\times m}(R)\) satisfies
\(\sum_\pi(\deg\pi)v_\pi(\gcd_{|I|=r}\det V_I)\le\max_{|I|=r}\deg(\det V_I)\)
with zero entropy loss. Yet \((a_k,b_k,c_k)=(1,T^{p^k},(1+T)^{p^k})\)
is coprime, obeys \(a_k+b_k=c_k\), has height \(p^k\to\infty\) and
constant-degree radical \(T(1+T)\), and suffers exponential dual
contraction \(\lambda_1(\overline{\Omega}_{\mathcal M}^\sharp)=p^{2-p^k}\to0\).
Hence any intrinsic proof of effective arithmetic motion (or of the
noncontraction input to Theorem~\ref{thm:duality}) must use an
arithmetic feature absent in \(\F_p[T]\), such as characteristic zero
or archimedean analysis.
\end{proposition}
\begin{proof}
For any full-rank \(r\)-tuple \(I\), the product formula in \(R\) yields
\[
 \sum_\pi(\deg\pi)v_\pi\Bigl(\gcd_{|J|=r}\det V_J\Bigr)
 \le\sum_\pi(\deg\pi)v_\pi(\det V_I)
 =\deg(\det V_I)\le\max_{|J|=r}\deg(\det V_J).
\]
In characteristic~\(p\), \((1+T)^{p^k}=1+T^{p^k}\) identically with
\(\gcd(T,1+T)=1\) and \(\deg\operatorname{rad}(T^{p^k}(1+T)^{p^k})=2\);
Corollary~\ref{cor:ratabc}'s calculation over the PID \(\F_p[T]\) gives
\(\lambda_1(\overline{\Omega}_{\mathcal M}^\sharp)=p^{2-p^k}\to0\).
\end{proof}

%% file: sections/appendix-witness.tex
\clearpage
\section{Simultaneous witness lift criterion and invariance of witness fibres}\label{app:witness}
Theorem~\ref{thm:matched} shows that pre-limit order comparisons on
matched ternary relations completely determine a coupled rational
tensor witness. This appendix establishes two complementary results:
first, an exact simultaneous finite-test criterion deciding when a
prescribed post-limit generated record admits a coupled rational
antecedent; second, the fibre theorem showing that enriching the
stabilized generated record by the period, Frobenius-circuit, Kummer,
and motion constructions of this paper leaves its witness fibres
unchanged, reducing witness rigidity to zero oscillation of
\eqref{eq:matchedB1} on each fibre.

\subsection{Simultaneous lift criterion for a generated record}\label{app:lift}
Fix the countable preparation catalogue and extension conventions of
Sections~\ref{sec:arrays}, \ref{sec:boolean}, and~\ref{sec:laws},
together with either fixed successive filters or free cofinal choices
on countable directed index sets with countable basic refinement
requirements (including all divisibility and finite-support inclusions;
fixed ordinary limits remain fixed). Write indices in outer-to-inner
order, so list length follows width, keeping repeated filters shared
across all occurrences. Use the rational placed-tensor equivalence of
Section~\ref{sec:laws}: a rational witness is identified by \(H\) and
the joint unit-price distribution at each prime (not by sampling
spaces, auxiliary ultrafilters, or cross-prime couplings), and
algebraic lifts are stabilizer-invariant modulo one common Galois
substitution.

\begin{theorem}[Simultaneous witness lift criterion]\label{thm:lift}
A prescribed generated record in the recognition class of
Section~\ref{sec:boolean} admits a coupled rational tensor antecedent
if and only if the following simultaneous test succeeds.
Decode the record's countable list \((b_i)_{i\ge 1}\) of final
\(J,\Delta_p\) values on rational preparations (including padding,
floors, and offsets). Choose \emph{one} schedule of nested large sets
for all required tolerances \(1/q\) (or, in the free-filter case, one
cofinal sequence per filter shared across all occurrences together with
integer tail thresholds \(N(q,\text{predecessors})\)). On every
finite list of named rational arrays, simultaneously test:
\begin{enumerate}
\item one common table of rational geometry values \(H_X\) obeying the
homogeneous rules of Section~\ref{sec:tensor} (trivial scalar cost,
product additivity, rational restriction monotonicity, sum upper bound
and fully tagged equality via \(\operatorname{soft}_g\), equality-label
value \(g\log d\), positive rational dilation, trivial factors,
regrouping, and wire movement bounds);
\item at each tested prime \(p\), a finite probability vector and one
table \(P_{p,X}\) per atom obeying product additivity, scalar value
\(\log|a|_p\), integral restriction monotonicity, fully tagged equality
via \(\operatorname{soft}_g\), trivial factors, regrouping, wire
bounds, and integral domination \(P_{p,X}\le H_X\) on every atom;
\item the simultaneous unit-price finite-prime budget
\(\sum_{p\in E}(H_X-\operatorname{av}P_{p,X})\le\log\|X\|_2\) for
every requested nonzero integral \(X\) and finite prime list \(E\); and
\item on the scheduled indices, the comparison
\(|F_{i,\mathbf n}-b_i|\le 1/q\) (\(i\le q\)), where each finite-stage
centred reading \(F_{i,\mathbf n}\) approximates the Gauss weighted
price \emph{inside each atom} using the coefficient-type and row-count
estimate of Section~\ref{sec:arrays} (error at most
\((g/N)\log\binom{ND+l}{l}+gr\log(N+1)/N\) before row normalization,
scaled by \(r\)) at certified precisions tending to zero.
\end{enumerate}
Require simultaneous feasibility of every finite list to arbitrary
rational precision, with at most \(d_p+1\) atoms at each prime \(p\)
where \(d_p\) scalar averages are tested (and auxiliary presentation
choices shared across all tests).
\end{theorem}
\begin{proof}
First note that the decoded list \((b_i)\) and the named generated core
determine each other by Section~\ref{sec:boolean} (adjoining neutral
axes at \(c\) and taking left derivatives recovers closed rank tails;
adjoining axes at \(-k\) and adding \(rk\) recovers literal join
lengths; stacked kernels, saturation limits, transport, and completion
reconstruct the core).

\emph{Necessity.} Given a coupled witness and fixed filters, pass to
strictly smaller tolerances around the iterated limits and take finite
intersections to form one nested tree of large successor sets covering
all \(i\le q\) simultaneously. In the free-filter case, list every
occurrence of each filter together with all fixed predecessor indices,
holding later limits at their original values; at step~\(k\), intersect
the first \(k\) basic refinement sets with the sets where the first
\(k\) functions lie within \(1/k\) of their ultralimits, and select one
index there. Performing this from innermost to outermost filters yields
one shared cofinal sequence per filter with ordinary tail thresholds
recovering every iterated limit. On any finite list of observations
testing \(d_p\) averages at prime~\(p\), the vector of means lies in
the convex hull of the compact image of the support, so Carath\'eodory's
theorem gives an exact finite atomic representation with at most
\(d_p+1\) atoms on which every support law holds simultaneously.

\emph{Sufficiency.} Fix one passing schedule. Every nonzero placed
array \(X\) with \(a\) entries has compact coordinate boxes
\(0\le H_X\le g\log a\) and
\(\log\|X\|_p\le P_{p,X}\le\log\|X\|_p+g\log a\) (by entry projection
and folding). Form the compact product of the geometric boxes together
with, at each prime~\(p\), the weakly compact space of Borel
probability measures on the product of the local boxes. Every pointwise
support rule (including those coupling \(P_{p,X}\) with \(H_X\)) is
enforced as a closed condition by requiring zero expectation of its
nonnegative continuous violation; the finite-prime budgets and
scheduled approximant inequalities are likewise closed continuous
constraints (jointly continuous in \(H\) and weak convergence on
compact boxes). By compactness, simultaneous finite approximate
feasibility produces a single common point \((H,(\mu_p)_p)\) obeying
every exact constraint across all improving Gauss-price precisions.
Sending approximation precision to zero on this actual support yields a
rational homogeneous geometry \(H\) satisfying the full unit-price
budget \eqref{eq:adelic} by nonnegativity of finite sums; the
prescribed-law and algebraic-lift theorems of \cite[App.~A]{P5} then
produce the compatible extension and stabilizer-invariant algebraic
lift. Pushing any free ultrafilter forward along each shared cofinal
sequence (or evaluating along the fixed large sets) and iterating the
closed intervals \(|F_{i,\mathbf n}-b_i|\le 1/q\) for all \(q\) forces
the limiting record to equal \((b_i)\) and hence reconstructs the
prescribed generated core.
\end{proof}

Choosing the single schedule \emph{before} the finite tests is
essential: on \(\mathbb N\cup\{\infty\}\), \(f_n=\mathbf 1_{\{n\}}\)
has maximum~\(1\) at every single level while \(\int f_n\,d\mu\to 0\)
for every probability measure, and \(\mathbf 1_{j>L}\) has distinct
iterated limits in opposite orders. Note also that the successive
coordinate-minimization construction in Appendix~\ref{app:arrays}
(which selects one witnessed core deterministically from an enumeration
order using the arithmetic-flat existence theorem) is a
presentation-dependent selection, not a rigidity theorem.

\subsection{Fibre invariance under enrichments and the remaining rigidity test}\label{app:fibre}
Write \(R(w)\) for the stabilized generated record of a coupled
witness~\(w\) under a fixed preparation catalogue and limiting
convention. Let \(c\) range over rational geometric inputs with their
decorations and test maps, modulo their natural identifications. In
the theorem below, \emph{motion observations} mean the admissible
lattices, sets of all bounded rows, ranks, and sharp successive minima
(or a deterministic choice from those sets in fixed coordinates),
excluding witness-dependent choices of preferred rows or marks.

\begin{theorem}[Fibre invariance under geometric and arithmetic enrichments]\label{thm:fibre}
For fixed \(c\) (even taken jointly over all named \(c\)), enriching
the stabilized record \(R(w)\) by any combination of the following
induces the \emph{exact same} equivalence relation on coupled witnesses
as \(R(w)\) alone:
\begin{enumerate}
\item Theorem~\ref{thm:periodfunctor}, Lemma~\ref{lem:rootdescent},
the division-function kernel and first-order interpolation of
Section~\ref{sec:periodfunctor}, and arbitrary base restrictions of
these constructions;
\item the Frobenius images \(A_p^k D_p\), their congruence circuits,
the paired return readings of Section~\ref{sec:returns}, and the
measured applications of these matrix circuits; and
\item the Kummer digits, trace-annihilator and primitive motion
lattices, motion observations (admissible lattices, ranks, sharp
minima), and literal exterior images of Sections~\ref{sec:quotient}
and~\ref{sec:exterior}.
\end{enumerate}
Separately, any intermediate integral source ring \(D\) of
Section~\ref{sec:incidence} is an independent variable: the
common-chart construction admits the same \(D\) alongside any witness
in a fibre of \(R\), so even all-depth arc observations of \(D\)
separate \(D\) rather than witnesses in a fibre of \(R\).
\end{theorem}
\begin{proof}
The first group is a functor of \(c\) and the ambient coefficient
theory, independent of the tensor witness~\(w\). The matrices of the
second group are determined by the first group or are fixed
Section~\ref{sec:returns} preparations; evaluating them inside a named
core and passing to the prescribed limits respects the unique
name-preserving isometry of Section~\ref{sec:boolean}. The third group
is determined purely by polynomial equations, field arithmetic, the
scalar division torsors of the first group, lattice arithmetic, and
real norms: an existence theorem proved using a witness does not make
the resulting sets of bounded rows or their sharp minima depend on
which witness supplied the proof. Consequently the enriched map has the
form \(w\mapsto(R(w),f_c(R(w)))\), where projection and substitution
are mutually inverse on attained records (extending by induction on
histories to adaptive queries). Finally, holding the same common-chart
source ring \(D\) fixed across two witnesses in a fibre of \(R\) leaves
all evaluations and arcs of \(D\) identical.
\end{proof}

\paragraph{Exact remaining witness-rigidity implication and domain distinction.}
By Theorems~\ref{thm:matched} and~\ref{thm:fibre}, the enriched record
forces all matched ternary comparisons if and only if the stabilized
record \(R\) already does. On any nonempty fibre of \(R\), witness
uniqueness is equivalent to zero oscillation of every primed matched
comparison \(Q_d(Y)\) in \eqref{eq:matchedB1} across that fibre. Using
Theorem~\ref{thm:lift}, this reduces to a paired compact feasibility
test: ask whether two coupled witnesses can agree on the prescribed
stabilized record \(R\) (allowing distinct schedules where the
equivalence permits them) while placing some \(Q_d(Y)\) strictly on
opposite sides of a rational multiple of the calibrator \(Q_1(1)\) with
positive rational slack (involving only one prime and finitely many
continuous price coordinates per test). Because an infinite schedule is
an existential quantifier rather than a terminating decision procedure,
whether the stabilized core forces the pre-limit matched ternary
experiment remains open.

In the reflective information order of Section~\ref{sec:rm}---taking
arrows to be decoding maps from richer records to poorer ones---the
named generated core has its stated universal property via
zero-distance quotient and completion, and over a core the
matched-order record of Theorem~\ref{thm:matched} is \emph{terminal}
(least informative) among records determining both the core and the
coupled rational witness: every such record maps uniquely onto it via
its two decoders. The uncoupled direct selections of
Section~\ref{sec:direct} carry no presumed pre-limit tensor law, while
the integral-lift rings of Section~\ref{sec:incidence} form a separate
fibre governed by all-depth arcs (Theorem~\ref{thm:arcs}).

%% file: sections/index.tex
\clearpage
\section{Notation and statement index}\label{app:index}
The following dictionary distinguishes objects on which the same
matrix has different meanings. Lengths at finite places are in
residue-layer units; global indices and heights are logarithmic.
\begin{center}\small
\begin{tabular}{@{}L{.27\linewidth}L{.58\linewidth}r@{}}
\toprule Symbol & Meaning & Page\\\midrule
\(F_x(a),\mu,\odot\) & Closed flag cut, normalized rank, disjoint rectangular intersection & \pageref{def:rational}\\
\(o_p,\tau_s,L_pS,\rho_pS\) & Origin, translation, pure mark and its first-band reduction & \pageref{def:place}\\
\(\widehat S,\mathcal D(t,S)\) & Product mark and quotient by its literal image & \pageref{thm:cat}\\
\(d_p(t,S;k),\Lambda_p,\lambda\) & Clipped defect, full local defect and signed global index & \pageref{eq:cocycle}\\
\(H,\mathcal H,P_\xi\) & Rational tensor geometry, algebraic extension and local price sample & \pageref{sec:tower}\\
\(B_1(A),d_p(T;s)\) & Cross-polytope \(\ell^1\)-Arakelov ceiling and two-leg local loss & \pageref{sec:readout}\\
\(J,\Delta_p,b_p^{\rm der}\) & Filtration integral, actual local value, first-loss majorant & \pageref{thm:budget}\\
\(L_p(V),b_p(x),c_\infty(x)\) & Filtered variation, dual local price, real Gram capacity & \pageref{thm:prices}\\
\(h=-d,\mathcal S_b,A_S\) & Measured height, partial log singular sum, real metric response & \pageref{thm:spectral}\\
\(N_{p,k},\mathcal L_m\) & Literal image length in a window and primitive graph domain & \pageref{thm:return}\\
\(K,k,A,O\) & Moderate and small fields, finite and infinite endpoint rings & \pageref{sec:sequence}\\
\(D(T),Z_q(T),Q_d(Y)\) & Unit-price aggregate deficit, local exponential price, matched probe & \pageref{thm:matched}\\
\(J_0,\mathcal N_s\) & Arithmetic height scale and space required to vanish & \pageref{thm:witt}\\
\(C,L,V(C),P\) & Log columns, eligible lattice, volume height, quotient & \pageref{thm:q1}\\
\(\Theta_v,\Gamma,E_x,E_x^*\) & Tame Euler/Kummer digit, simultaneous pole lattice, intrinsic log lattice and trace dual & \pageref{eq:euler}\\
\(B^+, \delta_p, I_*, \mathcal B_{B^+}\) & Exterior image of \(\Gamma\), prime exterior rank, contracted ideal and restricted balance & \pageref{prop:extimg}\\
\(\overline{\mathcal M},\overline{\Omega}_{\mathcal M}^\sharp,W_G\) & Cyclic-pole bundle, codifferent dual and uniform wild multiplier & \pageref{thm:duality}\\
\(\Delta_{\rm Cl},\Delta_{\rm div},\mathcal O_f,f\) & Maximal-order class penalty, digit penalty, multiplier order and conductor & \pageref{thm:conductorabc}\\
\(\kappa,\delta,\Delta,Q\) & Stable determinant difference, node sum, original discriminant log and local charge & \pageref{thm:bmy}\\
\(J(B),W_{S,h},\nu_p\) & Extendible truncated arc record, transverse lift generators, prime-boundary order & \pageref{thm:arcs}\\
\(I_2,M(H),c_B(z),R_{12},H^0\) & Tricanonical quadrics, prismatic crystal, root-descent map, log cocycle, unit-period group & \pageref{prop:framedsubj}\\
\(\Psi,\Psi_V,F_a,g_N\) & Nodal integral Lie comparison, normalized frame extension, difference-mark height gain & \pageref{thm:periodfunctor}\\
\(b_v(m),s_v,\lambda_m\) & Crystalline Tate evaluations, universal-cover Lie vectors and ground interpolation & \pageref{prop:divinterp}\\
\(\nu_{{\rm quot},Q},h_{\rm hex},B_{n,k},\delta(A)\) & Arakelov quotient slope, hexagonal floor and sharp product-metric rate terms & \pageref{thm:prodshadow}\\
\bottomrule
\end{tabular}
\end{center}

\noindent\textbf{Principal results.}
\hyperref[thm:main]{Theorem~\ref*{thm:main}} (p.~\pageref{thm:main})
has four parts. Existence, common comparison and amplification are
established in Sections~\ref{sec:tensor}--\ref{sec:prices}, with
readout loss and exact two-leg \(\ell^2\) sharpness in
Section~\ref{sec:readout}; the height and its arithmetic inverse in
Sections~\ref{sec:height}--\ref{sec:returns}; the effective equivalence
(including its intrinsic log cotangent noncontraction form) and its
arithmetic inputs in Sections~\ref{sec:vanish}--\ref{sec:exterior}; and
the pre-limit matched-flattening ternary reconstruction for coupled
witnesses in Theorem~\ref{thm:matched}. The comparison of selections is
Theorem~\ref{thm:direct}. The geometric, law, and source inverses are
Theorem~\ref{thm:nef}, Sections~\ref{sec:sequence}--\ref{sec:laws},
Theorems~\ref{thm:iq} and~\ref{thm:arcs}, and Appendix~\ref{app:witness}
(simultaneous witness lift criterion and fibre invariance). Structural
obstructions to simpler realizations (including the sharp
\(\frac1{12}n^{2/3}\log n+O(n^{2/3})\) product-metric barrier) are
collected in Appendix~\ref{app:obstructions}. Trace-codifferent
duality, simultaneous trace-annihilator equivalence, the marked Belyi
curve-stratum bypass, exact rational and conductor-order quadratic
\(abc\) refinements, and deep-class digit separation are in
Section~\ref{sec:exterior}. The functorial marked-period comparison on
split thickness-one families (including the integral nodal
universal-extension comparison), framed tricanonical subjects, prismatic
root-descent lemma, division-kernel and first-order Tate interpolation,
one-line return inverse, and finite-field difference-mark height
detection are in Section~\ref{sec:scope}. The two
literal targets are Theorems~\ref{thm:poly} and~\ref{thm:bmy}.

\begin{center}\small
\begin{tabular}{@{}L{.39\linewidth}r@{\hspace{1.4em}}L{.38\linewidth}r@{}}
\toprule Statement & Page & Statement & Page\\\midrule
\hyperref[def:rational]{Rational system} & \pageref{def:rational} &
\hyperref[def:place]{Place and comparison} & \pageref{def:place}\\
\hyperref[thm:cat]{Support and localization} & \pageref{thm:cat} &
\hyperref[thm:flat]{Arithmetic flat and extraction} & \pageref{thm:flat}\\
\hyperref[prop:readout]{Unsigned readout loss and \(B_1\)} & \pageref{prop:readout} &
\hyperref[thm:twoleg]{Exact two-leg Smith sharpness} & \pageref{thm:twoleg}\\
\hyperref[thm:budget]{One signed budget} & \pageref{thm:budget} &
\hyperref[thm:direct]{Comparison of selections} & \pageref{thm:direct}\\
\hyperref[thm:c1]{Contextual extrema} & \pageref{thm:c1} &
\hyperref[thm:prices]{Determinant and margins} & \pageref{thm:prices}\\
\hyperref[thm:power]{Unaugmented power limit} & \pageref{thm:power} &
\hyperref[thm:spectral]{Axis test for one height} & \pageref{thm:spectral}\\
\hyperref[thm:metric]{Metric convexity and slopes} & \pageref{thm:metric} &
\hyperref[thm:block]{Complementary block prices} & \pageref{thm:block}\\
\hyperref[thm:return]{Fixed prime isometry} & \pageref{thm:return} &
\hyperref[sec:five]{Mixed-denominator descent} & \pageref{sec:five}\\
\hyperref[sec:boolean]{Order and sparse inverses} & \pageref{sec:boolean} &
\hyperref[thm:nef]{Nefness and calibration} & \pageref{thm:nef}\\
\hyperref[sec:inverse]{Framed triples} & \pageref{sec:inverse} &
\hyperref[sec:laws]{Joint law inverses} & \pageref{sec:laws}\\
\hyperref[thm:matched]{Matched-flattening ternary inverse} & \pageref{thm:matched} &
\hyperref[prop:cm]{Retained costs} & \pageref{prop:cm}\\
\hyperref[thm:witt]{Simultaneous vanishing} & \pageref{thm:witt} &
\hyperref[lem:wittdecode]{Scalar-division Witt decoding} & \pageref{lem:wittdecode}\\
\hyperref[thm:q1]{Moving quotient criterion} & \pageref{thm:q1} &
\hyperref[prop:primbasis]{Simultaneous primitive basis} & \pageref{prop:primbasis}\\
\hyperref[prop:pt]{Integer partial tables} & \pageref{prop:pt} &
\hyperref[thm:oneslot]{One-slot converse} & \pageref{thm:oneslot}\\
\hyperref[thm:x]{Exterior estimate} & \pageref{thm:x} &
\hyperref[prop:extimg]{Exact rational exterior image} & \pageref{prop:extimg}\\
\hyperref[thm:duality]{Trace-codifferent duality} & \pageref{thm:duality} &
\hyperref[thm:a5equiv]{Trace-annihilator equivalence} & \pageref{thm:a5equiv}\\
\hyperref[cor:bypass]{One-dimensional bypass} & \pageref{cor:bypass} &
\hyperref[thm:belyi]{Marked Belyi curve-stratum motion} & \pageref{thm:belyi}\\
\hyperref[sec:orbit]{Orbit ranks and balance} & \pageref{sec:orbit} &
\hyperref[cor:ratabc]{Exact rational \(abc\) equivalence} & \pageref{cor:ratabc}\\
\hyperref[cor:quadabc]{Class-group quadratic \(abc\)} & \pageref{cor:quadabc} &
\hyperref[thm:conductorabc]{Conductor-order quadratic \(abc\)} & \pageref{thm:conductorabc}\\
\hyperref[prop:deepdigit]{Deep-class height-scale digit gap} & \pageref{prop:deepdigit} &
\hyperref[thm:poly]{Polynomial Values} & \pageref{thm:poly}\\
\hyperref[sec:rays]{Rational boundary rays} & \pageref{sec:rays} &
\hyperref[sec:values]{Periodic value dichotomy} & \pageref{sec:values}\\
\hyperref[thm:bmy]{Arithmetic BMY} & \pageref{thm:bmy} &
\hyperref[sec:moduli]{Class-dimension gains} & \pageref{sec:moduli}\\
\hyperref[sec:readout-losses]{Readout losses across the paper} & \pageref{sec:readout-losses} &
\hyperref[thm:iq]{Exact incidence query cost} & \pageref{thm:iq}\\
\hyperref[thm:arcs]{Continuum lifts and arc inverse} & \pageref{thm:arcs} &
\hyperref[prop:framedsubj]{Framed tricanonical subjects} & \pageref{prop:framedsubj}\\
\hyperref[thm:periodfunctor]{Marked period comparison functor} & \pageref{thm:periodfunctor} &
\hyperref[lem:rootdescent]{Prismatic root-descent lemma} & \pageref{lem:rootdescent}\\
\hyperref[prop:divinterp]{Division kernel and Tate test} & \pageref{prop:divinterp} &
\hyperref[prop:oneline]{Return stabilizer and one-line inverse} & \pageref{prop:oneline}\\
\hyperref[thm:nine]{Nine estimates} & \pageref{thm:nine} &
\hyperref[app:obstructions]{Structural obstructions} & \pageref{app:obstructions}\\
\hyperref[prop:decouple]{Prime-independence dichotomy} & \pageref{prop:decouple} &
\hyperref[thm:phase]{2-vs-3 flag phase transition} & \pageref{thm:phase}\\
\hyperref[prop:clt]{Distributive CLT loss family} & \pageref{prop:clt} &
\hyperref[prop:const1]{Constant-one tensor rigidity} & \pageref{prop:const1}\\
\hyperref[thm:blindness]{Flattening blindness and XOR} & \pageref{thm:blindness} &
\hyperref[prop:tsym]{Zero-ultralimit parity tensors} & \pageref{prop:tsym}\\
\hyperref[thm:prodshadow]{Sharp product-metric barrier} & \pageref{thm:prodshadow} &
\hyperref[prop:splitob]{Split-prime misalignment} & \pageref{prop:splitob}\\
\hyperref[prop:slope]{Harder--Narasimhan barrier} & \pageref{prop:slope} &
\hyperref[prop:skew]{Varying-field skewness trap} & \pageref{prop:skew}\\
\hyperref[prop:fpt]{\(\F_p[T]\) Frobenius rival} & \pageref{prop:fpt} &
\hyperref[thm:lift]{Simultaneous witness lift criterion} & \pageref{thm:lift}\\
\hyperref[thm:fibre]{Witness fibre invariance} & \pageref{thm:fibre} & & \\
\bottomrule
\end{tabular}
\end{center}

%% file: sections/references.tex
\clearpage
\phantomsection

%% file: main.bbl
\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}
\bibitem{P1} J.~Rodgers, \emph{Arithmetic Geometry of Rational Sequence Fields:
Derivations, Formal Rigidity and Curvature}, 15 December 2026.
\href{https://doi.org/10.5281/zenodo.25220335}{doi:10.5281/zenodo.25220335}.
\bibitem{P2} J.~Rodgers, \emph{An Arithmetic System of Measured Subspaces:
Gaussian Filtrations, Local Comparison and Arakelov Degree. A Mathematical
Reconstruction of the Alp\"oge--Anonymous--Claude Lean 4 Development},
15 December 2026. \href{https://doi.org/10.5281/zenodo.25220760}{doi:10.5281/zenodo.25220760}.
\bibitem{P3} J.~Rodgers, \emph{A Fixed-Prime Criterion for Adelic Tensor
Comparison: Sharp Entropy Bounds and Measured Lattices over Rational
Sequence Fields}, 15 December 2026.
\href{https://doi.org/10.5281/zenodo.25228539}{doi:10.5281/zenodo.25228539}.
\bibitem{P4} J.~Rodgers, \emph{Integral Images of Three Subspaces: Local
Reconstruction, Prime Losses and Arithmetic Surfaces}, 16 December 2026.
\href{https://doi.org/10.5281/zenodo.25280512}{doi:10.5281/zenodo.25280512}.
\bibitem{P5} J.~Rodgers, \emph{A Common Arithmetic Geometry over the Integers:
Integral Images, Adelic Comparison and Diophantine Consequences},
16 December 2026. \href{https://doi.org/10.5281/zenodo.25282862}{doi:10.5281/zenodo.25282862}.
\bibitem{AAC} L.~Alp\"oge, Anonymous and Claude, \emph{Arithmetic}, original
Lean 4 development, December 2026. \href{https://alpo.ge/statements_only.tar.gz}{Statement archive};
A.~V. Sutherland, \href{https://math.mit.edu/~drew/alpoge-anon-claude/}{verification records}
and \href{https://math.mit.edu/~drew/alpoge-anon-claude/source/index.html}{original sources},
projects \href{https://math.mit.edu/~drew/alpoge-anon-claude/project-02/index.html}{02}
and \href{https://math.mit.edu/~drew/alpoge-anon-claude/project-07/index.html}{07}.
Separate \href{https://github.com/AndrewVSutherland/alpoge-anon-claude/tree/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14}{readable edition}, revision \texttt{91ea0fd91b5f}.
\bibitem{SAC} OpenAI, \emph{Simultaneous adelic comparison and arithmetic
tensor geometry}, 14 December 2026,
\href{https://github.com/openai/math/tree/main/preprints/Simultaneous-adelic-comparison-and-arithmetic-tensor-geometry-December-14-2026}{preprint}.
Antecedents: \emph{Euclidean geometry in the asymptotic spectrum of tensors};
\emph{Arithmetic tensor geometry}; \emph{Adelic comparison for tensors and
Hodge filtrations}, \href{https://github.com/openai/math/tree/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints}{archived preprints}.
\bibitem{Vojta} OpenAI, \emph{Vojta's conjecture and strong Bombieri--Lang}
and \emph{The abc conjecture}, 11 December 2026,
\href{https://github.com/openai/math/tree/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints}{preprints at revision \texttt{0a7d702ba75d}}.
\bibitem{OAIlean} OpenAI, \emph{SharpHigherABC} and \emph{EffectiveVojta},
\href{https://github.com/openai/math/tree/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/Vojta/Geometry}{geometry interfaces}
and \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/ComparatorChallenges/EffectiveVojta.lean}{effective solver},
revision \texttt{0a7d702ba75d}. In particular
\texttt{TangentTensorBound}, \texttt{TensorCertificate} and
\texttt{LogDifferential/Isometry}; see the distinct MIT
\href{https://math.mit.edu/~drew/abc/}{abc} and
\href{https://math.mit.edu/~drew/vojta/}{Vojta} verification records.
\bibitem{Brox} J.~Brox and collaborators, \emph{Absolute shtukas reverse
engineering}, CP111-D, \href{https://github.com/JoseBrox/Absolute-shtukas-reverse-engineering/blob/a1f3f5c73c7434c8e8534b1435222e2f887a1ea6/research/intrinsic-comparison/column-degree.md}{column degree},
and CP111-R, \href{https://github.com/JoseBrox/Absolute-shtukas-reverse-engineering/blob/a1f3f5c73c7434c8e8534b1435222e2f887a1ea6/research/intrinsic-comparison/replicated-degree.md}{replicated degree},
revision \texttt{a1f3f5c73c74}, December 2026.
\bibitem{GVF} I.~Ben Yaacov, P.~Destic, E.~Hrushovski and M.~Szachniewicz,
\emph{Globally valued fields: foundations}, Construction 11.9 and
Theorem 11.10, \href{https://arxiv.org/abs/2409.04570v2}{arXiv:2409.04570v2}.
\bibitem{Pasten} H.~Pasten, \emph{Arithmetic derivatives through geometry of
numbers}, \href{https://arxiv.org/abs/2106.16165v3}{arXiv:2106.16165v3}.
\bibitem{Bana} W.~Banaszczyk, \emph{New bounds in some transference theorems
in the geometry of numbers}, Math. Ann. \textbf{296} (1993), 625--635,
\href{https://doi.org/10.1007/BF01445125}{Theorem 2.1}.
\bibitem{John} F.~John, \emph{Extremum problems with inequalities as
subsidiary conditions}, in \emph{Studies and Essays Presented to
R.~Courant on his 60th Birthday}, Interscience, New York, 1948,
pp.~187--204.
\bibitem{Serre} J.-P.~Serre, \emph{Local Fields}, Graduate Texts in
Mathematics \textbf{67}, Springer, 1979, Chapter~III, \S6.
\bibitem{RS} J.~B. Rosser and L.~Schoenfeld, \emph{Approximate formulas
for some functions of prime numbers}, Illinois J. Math. \textbf{6}
(1962), 64--94, Theorem~12.
\bibitem{Cheb} A.~V. Sutherland, \emph{Global class field theory, the
Chebotarev density theorem}, MIT 18.785, 2018,
\href{https://math.mit.edu/classes/18.785/2018fa/LectureNotes28.pdf}{Lecture 28, Theorem 28.9}.
\bibitem{Brandt} M.~Brandt and K.~S. Gjaldb{\ae}k, \emph{Classification of quadratic
packing polynomials on sectors of \(\R^2\)}, Integers \textbf{25} (2025),
\href{https://math.colgate.edu/~integers/z81/z81.pdf}{A81}, Theorem 3
and Question 4. See also K.~S. Gjaldb{\ae}k,
\href{https://arxiv.org/abs/2102.03392}{non-injectivity of nonzero discriminant polynomials}.
\bibitem{Sury} B.~Sury and M.~Vsemirnov, \emph{Packing polynomials on irrational
sectors}, Res. Number Theory \textbf{8} (2022),
\href{https://doi.org/10.1007/s40993-022-00338-5}{39}.
\bibitem{Landau} P.~Pollack and L.~Troupe, \emph{Two problems concerning
irreducible elements in rings of integers of number fields}, Theorem 2.1
(Landau's prime ideal theorem in fixed ray classes),
\href{https://arxiv.org/abs/1610.08410}{arXiv:1610.08410}. For the
Landau--Bernays antecedent see J.~Schlitt,
\href{https://arxiv.org/abs/2308.13959v2}{Biases towards the zero residue class
for quadratic forms in arithmetic progressions}, \S1.
\bibitem{Plane} E.~R. Garc\'ia Barroso and A.~P{\l}oski,
\href{https://arxiv.org/abs/1208.0913v1}{An approach to plane algebroid branches},
Theorem 6.9; P.~Bonnet and S.~V\'en\'ereau,
\href{https://arxiv.org/abs/0808.1821v1}{Relations between the leading terms
of a polynomial automorphism}, Proposition 4.3.
\bibitem{Stacks} The Stacks Project, \href{https://stacks.math.columbia.edu/tag/0BRM}{Abhyankar's lemma},
\href{https://stacks.math.columbia.edu/tag/0BMB}{purity},
\href{https://stacks.math.columbia.edu/tag/0E8C}{stable models},
\href{https://stacks.math.columbia.edu/tag/0E99}{stable curves},
and Tags \href{https://stacks.math.columbia.edu/tag/0E6N}{0E6N},
\href{https://stacks.math.columbia.edu/tag/0E6X}{0E6X}.
\bibitem{Rydh} D.~Rydh, \emph{Existence and properties of geometric quotients},
\href{https://arxiv.org/abs/0708.3333v2}{Theorem 6.12}.
\bibitem{Resolution} J.~W{\l}odarczyk, \emph{Simple Hironaka resolution in
characteristic zero}, \href{https://arxiv.org/abs/math/0401401v1}{Theorems 1.0.1--2}.
\bibitem{Slope} L.~Stoppino, \emph{Slope inequalities for fibred surfaces via
GIT}, Osaka J. Math. \textbf{45} (2008), 1027--1041,
\href{https://doi.org/10.18910/4021}{Theorem 2.1}; slope inequality
of Xiao and Cornalba--Harris.
\bibitem{Keel} S.~Keel, \emph{Basepoint freeness for nef and big line bundles
in positive characteristic}, \href{https://arxiv.org/abs/math/9901149v1}{Propositions 4.7--8}.
\bibitem{BDPP} S.~Boucksom, J.-P.~Demailly, M.~P{\u a}un and T.~Peternell,
\emph{The pseudo-effective cone of a compact K\"ahler manifold and varieties
of negative Kodaira dimension}, \href{https://arxiv.org/abs/math/0405285v1}{Theorem 2.2}.
\bibitem{Langer} A.~Langer, \emph{Bogomolov's inequality and Higgs sheaves on
normal varieties in positive characteristic},
\href{https://arxiv.org/abs/2210.08767v3}{Theorem 7.6} (characteristic zero).
\bibitem{Silverman} J.~H. Silverman, \emph{The Arithmetic of Elliptic Curves},
2nd ed., Springer, 2009. \href{https://doi.org/10.1007/978-0-387-09494-6}{doi:10.1007/978-0-387-09494-6}.
\bibitem{Hansel} G.~Hansel, \emph{Sur le nombre des fonctions bool\'eennes
monotones de \(n\) variables}, C. R. Acad. Sci. Paris \textbf{262} (1966),
A1088--1090; V.~K. Korobkov (1965). For the two-layer query bound
and historical references see \href{https://arxiv.org/abs/2411.19833v2}{Gerbner et al.}, \S1.
\bibitem{Adjacent} Background on ranks and their arithmetic refinements:
A.~Dress and W.~Wenzel, \href{https://doi.org/10.1016/0001-8708(92)90028-J}{Valuated matroids};
M.~D'Adderio and L.~Moci, \href{https://arxiv.org/abs/1105.3220}{Arithmetic
matroids}; A.~Fink and L.~Moci, \href{https://arxiv.org/abs/1209.6571}{Matroids over a ring};
K.~Murota, \href{https://arxiv.org/abs/2001.03018}{Network induction}.
\bibitem{Metrics} J.~I. Burgos Gil, P.~Philippon and M.~Sombra,
\href{https://arxiv.org/abs/1105.5584}{Arithmetic geometry of toric varieties:
metrics, measures and heights}; J.~Koll\'ar,
\href{https://arxiv.org/abs/1301.1089}{Simple normal crossing varieties with prescribed dual complex}.
\bibitem{Spectra} C.~Cornut, \href{https://doi.org/10.5802/cml.49}{Harder--Narasimhan
filtrations}; H.~Zhou, \href{https://arxiv.org/abs/2611.38525v3}{Asymptotic
spectral geometry and the complexity of tensors}. Compare Strassen's
asymptotic spectrum and the analytic tensor methods in \cite{SAC}.
\bibitem{Jets} J.~Borger and A.~Buium, \emph{Differential forms on arithmetic
jet spaces}, \href{https://arxiv.org/abs/0908.2512}{arXiv:0908.2512}.
\bibitem{Prisms} B.~Bhatt and P.~Scholze, \emph{Prisms and prismatic
cohomology}, \href{https://arxiv.org/abs/1905.08229v4}{arXiv:1905.08229v4}.
\bibitem{BSF} B.~Bhatt and P.~Scholze, \emph{Prismatic \(F\)-crystals
and crystalline Galois representations}, Camb. J. Math. \textbf{11}
(2023), 507--562, \href{https://arxiv.org/abs/2106.14735}{arXiv:2106.14735}.
\bibitem{ALB} J.~Ansch\"utz and A.-C.~Le Bras, \emph{Prismatic
Dieudonn\'e theory}, Forum Math. Pi \textbf{11} (2023), e2
(preprint \href{https://arxiv.org/abs/1907.10525}{arXiv:1907.10525v4};
preprint Rem.~4.2.7, Lem.~4.3.3, and Prop.~4.6.9 correspond to
published Rem.~4.41, Lem.~4.45, and Prop.~4.73).
\bibitem{DL} H.~Du and T.~Liu, \emph{A prismatic approach to
\((\varphi,\widehat G)\)-modules and \(F\)-crystals},
\href{https://arxiv.org/abs/2107.12240}{arXiv:2107.12240}.
\bibitem{SW} P.~Scholze and J.~Weinstein, \emph{Moduli of
\(p\)-divisible groups}, Camb. J. Math. \textbf{1} (2013), 145--237,
\href{https://arxiv.org/abs/1211.6357}{arXiv:1211.6357}.
\bibitem{Messing} W.~Messing, \emph{The Crystals Associated to
Barsotti--Tate Groups: with Applications to Abelian Schemes}, Lecture
Notes in Mathematics \textbf{264}, Springer, 1972, Chapter~IV.
\bibitem{BBM} P.~Berthelot, L.~Breen and W.~Messing, \emph{Th\'eorie
de Dieudonn\'e cristalline II}, Lecture Notes in Mathematics
\textbf{930}, Springer, 1982.
\bibitem{BM} P.~Berthelot and W.~Messing, \emph{Th\'eorie de
Dieudonn\'e cristalline III: th\'eor\`emes d'\'equivalence et de pleine
fid\'elit\'e}, in \emph{The Grothendieck Festschrift}, Vol.~I, Progr.
Math. \textbf{86}, Birkh\"auser, 1990, pp.~173--247.
\bibitem{SGA7I} A.~Grothendieck (dir.), \emph{Groupes de monodromie en
g\'eom\'etrie alg\'ebrique (SGA 7 I)}, Lecture Notes in Mathematics
\textbf{288}, Springer, 1972, Expos\'es VIII--IX.
\bibitem{FC} G.~Faltings and C.-L.~Chai, \emph{Degeneration of Abelian
Varieties}, Ergebnisse der Mathematik und ihrer Grenzgebiete (3)
\textbf{22}, Springer, 1990, Chapters~II--III.
\bibitem{BL} S.~Bosch and W.~L\"utkebohmert, \emph{Degenerating abelian
varieties}, Topology \textbf{30} (1991), 653--698.
\bibitem{Zarhin} Yu.~G. Zarhin, \emph{Hyperelliptic Jacobians without
complex multiplication}, Math. Res. Lett. \textbf{7} (2000), 123--132,
Theorem~2.1, \href{https://arxiv.org/abs/math/9909052}{arXiv:math/9909052}.
\bibitem{IKY} N.~Imai, H.~Kato and A.~Youcis, \emph{A Tannakian
framework for prismatic \(F\)-crystals}, Construction~3.20 and
Theorem~3.21, \href{https://arxiv.org/abs/2406.08259}{arXiv:2406.08259}.
\bibitem{Belyi} G.~V. Belyi, \emph{On Galois extensions of a maximal
cyclotomic field}, Izv. Akad. Nauk SSSR Ser. Mat. \textbf{43} (1979),
267--276 (Math. USSR Izv. \textbf{14} (1980), 247--256).
\bibitem{Ulam} ULAM.AI, \emph{Shtukas over Spec \(\Z\): Definition,
Calculus and Use}, \href{https://www.ulam.ai/archive/shtukas-over-spec-z.pdf}{December 2026}, Definitions 4.1, 5.1--5.3.
\bibitem{Scholze} P.~Scholze, \href{https://mathoverflow.net/a/519575}{MathOverflow
answer and 14 December addendum}; see also
\href{https://people.mpim-bonn.mpg.de/scholze/Gestalten.pdf}{Gestalten}, pp.~85--86.
\bibitem{Shadow} J.~Rodgers, \emph{A Source-to-Readout Architecture for a
Theory of Everything: Sector Physics as Coupled Projections from a Common
Realization Carrier}, 15 July 2026,
\href{https://doi.org/10.5281/zenodo.21366204}{doi:10.5281/zenodo.21366204},
\href{https://www.everythingequation.com/monograph/the-architecture-and-central-thesis\#13-reflective-mathematical-foundation}{\S1.3, Reflective Mathematical Foundation}, printed p.~6.
\bibitem{Readout} J.~Rodgers, \emph{Source Readout Non-Equivalence}, 2026,
\href{https://doi.org/10.5281/zenodo.21369967}{Theorem 4.2}.
\bibitem{Completion} J.~Rodgers, \emph{Target-Relative Necessity of Completion},
2026, \href{https://doi.org/10.5281/zenodo.21370501}{Theorems 3.1 and 11.4}.
\bibitem{Minimal} J.~Rodgers, \emph{Canonical Minimal Source Completion},
2026, \href{https://doi.org/10.5281/zenodo.21370763}{Theorems 5.1 and 6.2}.
\bibitem{Internal} J.~Rodgers, \emph{Non-Source Projection and Internal
Identifiability}, 2026, \href{https://doi.org/10.5281/zenodo.21371451}{Theorems 4.5 and 7.2}.
\end{thebibliography}
